\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage[
  colorlinks=true,
  linkcolor=magenta!52!black,
  citecolor=cyan!47!black,
  urlcolor=magenta!52!black,
  pdftitle={Absolute cohomology of arithmetic schemes and the Dedekind zeta function},
  pdfauthor={}
]{hyperref}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                
\newtheorem{corollary}[theorem]{Corollary}        

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}      
\newtheorem{notation}[theorem]{Notation}          
\newtheorem{setup}[theorem]{Set-up}               

\theoremstyle{remark}

\title{Absolute cohomology of arithmetic schemes\\
       and the Dedekind zeta function}
\author{Haoshuo Fu}
\date{December 2026}

\providecommand{\ZZ}{\mathbb Z} 
\providecommand{\QQ}{\mathbb Q} 
\providecommand{\QQbar}{\overline{\QQ}} 
\providecommand{\RR}{\mathbb R} 
\providecommand{\CC}{\mathbb C} 
\providecommand{\FF}{\mathbb F} 
\providecommand{\kk}{k} 
\providecommand{\Spec}{\operatorname{Spec}} 
\providecommand{\Gal}{\operatorname{Gal}} 
\providecommand{\tr}{\operatorname{tr}} 
\providecommand{\ord}{\operatorname{ord}} 
\providecommand{\im}{\operatorname{im}} 
\providecommand{\coker}{\operatorname{coker}} 
\providecommand{\gr}{\operatorname{gr}} 
\providecommand{\id}{\mathrm{id}} 
\providecommand{\Hom}{\operatorname{Hom}} 
\providecommand{\RHom}{\operatorname{RHom}} 
\providecommand{\Mapsp}{\operatorname{map}} 
\providecommand{\Fun}{\operatorname{Fun}} 
\providecommand{\Mod}{\operatorname{Mod}} 
\providecommand{\fib}{\operatorname{fib}} 
\providecommand{\cofib}{\operatorname{cofib}} 
\providecommand{\thick}{\operatorname{thick}} 
\providecommand{\Irr}{\operatorname{Irr}} 
\providecommand{\baseS}{S} 
\providecommand{\Mot}{\mathcal M} 
\providecommand{\unit}{\mathbf 1} 
\providecommand{\VD}{\mathbb D} 
\providecommand{\Tt}[1]{\langle #1\rangle} 
\providecommand{\gen}{h} 
\providecommand{\Heart}{{\mathcal H_{\QQ}}} 
\providecommand{\Values}{\mathcal D} 
\providecommand{\Line}{L} 
\providecommand{\dualval}{\mathfrak d} 
\providecommand{\wt}{w} 
\providecommand{\strip}{\mathcal S} 
\providecommand{\Susp}{\mathsf S} 
\providecommand{\peralg}{\mathcal L} 
\providecommand{\stalk}{\mathsf C} 
\providecommand{\costalk}{\mathsf B} 
\providecommand{\linkfun}{\mathsf R} 
\providecommand{\lowfun}{\mathsf J} 
\providecommand{\highfun}{\mathsf Q} 
\providecommand{\locfun}{\mathsf K} 
\providecommand{\Nori}{\mathcal N} 
\providecommand{\Tatevec}{{H_0}} 
\providecommand{\constfun}{\mathsf P} 
\providecommand{\finfun}{\mathsf E} 
\providecommand{\arch}{\mathsf A} 
\providecommand{\stripodd}{\mathsf Z} 
\providecommand{\stripeven}{\mathsf Y} 
\providecommand{\Ord}{\mathcal O} 
\providecommand{\Comp}{\mathcal C} 
\providecommand{\Img}{I} 
\providecommand{\markfun}{\mathfrak j} 
\providecommand{\coefs}{\mathcal K} 
\providecommand{\enHom}{\mathbb H} 
\providecommand{\Gabs}{\Gamma} 
\providecommand{\CL}{\mathfrak c} 
\providecommand{\integers}{\mathfrak o} 
\providecommand{\numobj}{A} 
\providecommand{\embfun}{U} 
\providecommand{\invar}{H} 
\providecommand{\frobg}{F} 
\providecommand{\froba}{\mathrm{Fr}} 
\providecommand{\regdet}{\Delta} 
\providecommand{\deck}{T} 
\providecommand{\deckchar}{D} 
\providecommand{\returnwt}{a} 
\providecommand{\returns}{Q} 
\providecommand{\gfin}{{\mathsf G_{\rm f}}} 
\providecommand{\gord}{\mathsf G} 
\providecommand{\Tgen}{\mathsf T} 
\providecommand{\ArchHom}{\mathsf D} 
\providecommand{\GammaR}{{\Gamma_{\RR}}} 
\providecommand{\GammaC}{{\Gamma_{\CC}}} 
\providecommand{\artord}{m} 
\providecommand{\polcorr}{b} 
\providecommand{\kernelK}{K} 
\providecommand{\Reg}{\mathrm{Reg}} 
\providecommand{\Indrep}{\operatorname{Ind}} 
\providecommand{\adeles}{\mathbb A} 
\providecommand{\stripdual}{\natural} 
\providecommand{\Lart}{\mathrm L} 
\providecommand{\hord}{{\mathsf G_0}} 
\providecommand{\ordbase}{{\Ord_0}} 
\providecommand{\Artpart}{\mathsf U} 
\providecommand{\ordbare}{\mathsf V} 
\providecommand{\qfun}{{\mathsf D_{\infty}}} 
\providecommand{\tracefun}{{\mathsf J_{\infty}}} 
\providecommand{\compval}{{\mathsf V_{\rm c}}} 
\providecommand{\Exfun}{\mathcal E} 
\providecommand{\repfun}{\mathsf Y} 
\providecommand{\dualline}{{\Line_1[-2]}} 
\providecommand{\bigcoefs}{\mathcal P} 
\providecommand{\dualcoef}{\mathfrak D} 
\providecommand{\opbase}{\Omega} 
\providecommand{\cpbase}{\Psi} 
\providecommand{\phasewin}{\mathcal U} 
\providecommand{\smoothwt}{W} 
\providecommand{\weighta}{\omega} 
\providecommand{\samplemap}{\mathfrak L} 
\providecommand{\avgmap}{\mathfrak P} 

\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
We construct ordinary and compact cohomology for separated schemes
of finite type over the integers, with a natural map from compact
to ordinary cohomology. Over a finite field the cohomology recovers
geometric Frobenius, and on a number ring its compact regularized
determinant is the Dedekind zeta function. For regular schemes
the image in degree $i$ is pure of weight $i$. On number rings
every zero in the open critical strip contributes to this image
in degree one, so purity implies the extended Riemann hypothesis.
We combine a realization of rational motives with signed Artin
orders and prove purity by applying OpenAI's arithmetic tensor
estimates to traces on finite Galois covers.
The main result of this paper was obtained using the Pharos system modified by Haoshuo Fu.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*\l@section{\vspace{1.5pt}\@dottedtocline{1}{0pt}{2.1em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:01-introduction}

\subsection*{Zeros and weights}

A closed point with residue field $\FF_q$ has zeta function
$(1-q^{-s})^{-1}$. Its poles occur at all the logarithms of the
eigenvalue $1$ of geometric Frobenius, in the normalization
\[
                   q^z=1,\qquad
                   z\in\frac{2\pi\mathrm i}{\log q}\ZZ .
\]
All these labels have weight $2\operatorname{Re}z=0$.
Deninger's regularized determinants use precisely this periodicity
to pass from a Frobenius operator to an infinitesimal operator
\cite[\S\S2--4]{deninger1994}.

For a number field $F$ write $\integers_F$ for its ring of integers
and $\zeta_F$ for its Dedekind zeta function, with the finite Euler
factors only. A zero in the open strip
\[
             \strip=\{z\in\CC:0<\operatorname{Re}z<1\}
\]
should contribute to cohomology in degree one. If that cohomology
is pure of weight one, then $2\operatorname{Re}z=1$.
To make this argument we need to specify the cohomology in which
a zero survives. A determinant gives a difference of multiplicities.
It cannot distinguish two equal contributions in consecutive degrees
from their absence.

We construct two cohomologies on separated schemes of finite type
over $\baseS=\Spec\ZZ$. The group in which a zero survives is the
image of compact cohomology in ordinary cohomology. This distinction
matters even on $\Spec\integers_F$. Its structure map is finite,
but the two cohomologies can differ because the comparison already
has content on $\baseS$.

\subsection*{Previous work}

Deninger proposes a global determinant for motivic $L$-functions
\cite[\S7]{deninger1994}. In the formulation of
\cite[\S2, Conjectures~1 and~2]{deninger2010}, a positive Hermitian
form obtained from cup product, trace and a conjectural star
operator would force the required real parts of the eigenvalues.
His dynamical construction gives packets with period $\log q$
over closed points with residue field $\FF_q$ for the admissible
classes of \cite[Theorem~6.1]{deninger2024a}. There is a restriction
on the coefficient field. Prescribing each equivariant multiplicity
at $1/2$ by the central Artin order, as in property~2.12 of
\cite{deninger2024b}, obstructs a real theory
\cite[Theorem~2.13]{deninger2024b}. We work over $\CC$.

Several constructions give cohomological interpretations of local
factors. Connes and Consani use cyclic homology for the archimedean
factors of smooth projective varieties over number fields
\cite[Theorem~1.1]{connes2012}. Hesselholt gives a determinant on
the two parities of topological periodic cyclic homology for smooth
proper schemes over a finite field \cite[Theorem~A]{hesselholt2017}.
Flach and Morin formulate comparisons with Weil--Arakelov cohomology
\cite[Conjectures~2.3 and~4.1]{flach2020}. Their finite-field
comparison in \cite[Theorem~4.3]{flach2020} assumes smoothness,
projectivity, connectedness and finite generation in the given twist.

Adelic test functions give a different way to recover a divisor.
The Sobolev quotient of Connes sees zeros on the critical line
with a cutoff on their multiplicities
\cite[\S III, Theorem~1 and Corollary~2]{connes1999}.
Meyer constructs a virtual representation of the id\`ele class
group whose character counts poles positively and zeros negatively
\cite[Theorems~5.8 and~5.11]{meyer2005}. For the Riemann zeta
function the generalized eigenspaces on the dual of his quotient
recover the zero multiplicities
\cite[Theorem~4.1 and Corollary~4.2]{meyer2013}.
Connes, Consani and Marcolli obtain an id\`ele class action on a
relative cyclic homology group and a positivity criterion for the
family of Hecke characters
\cite[Theorem~4.16 and Corollary~6.3]{connes2007}.
Dor describes the localization of the module of zeta integrals
and the two polar characters in the defect of Poisson summation
\cite[Theorem~5.11 and Proposition~6.16]{dor2020}.

OpenAI proves the extended Riemann hypothesis for all number
fields \cite[Theorem~1.1]{openai2026b}. Its consequence for Artin
functions allows poles \cite[Corollary~1.2]{openai2026b}. Even
with the location of the zeros known, one must fit the signed orders
into actual cohomology groups, functorially for all the intermediate
fields of a Galois extension. One must also relate these groups
to the cohomology of closed fibers and control the terms that
cancel in the determinant. We address these questions together.

\subsection*{The results}

We show that one pair of realizations has the cohomological
operations on arithmetic schemes, recovers geometric Frobenius
over finite fields and gives the Dedekind determinant and purity
of the comparison image on number rings.

An \emph{arithmetic scheme} is a separated scheme $f:X\to\baseS$
of finite type. We write $\Mot(X)$ for the stable category of
rational constructible Beilinson motives, $\unit_X$ for its unit
and $M\Tt{a}=M(a)[2a]$ for a Tate twist followed by a cochain
shift. We use the Chow weight structure
\cite[Theorem~2.1.1]{bondarko2015}. Over $\baseS$ the heart is
generated under finite sums and retracts by $g_*\unit_Y\Tt{a}$
for $g:Y\to\baseS$ projective with $Y$ regular and $a\in\ZZ$.
The shift $[b]$ adds $b$ to Chow weights. For the six operations
and the two weight bounds we use Section~\ref{sec:03-motives}.

The values of our realizations belong to
\[
 \Values=\prod_{z\in\CC}D(\kk[u]),\qquad
 \kk=\CC,\qquad \Theta|_{V_z}=z+u .
\]
Thus $V$ is a family of complexes $V_z$ with endomorphism $u$.
Tensor product adds labels and acts on $u$ by the sum of its
actions on the two factors. Write $\Line_z$ for the line in
degree zero at $z$ with $u=0$. A twist by $a$ tensors with
$\Line_{-a}$. We call a value \emph{finite} if its cohomology
is bounded, the blocks $H^i(V)_z$ are finite dimensional with
nilpotent $u$, and only finitely many occupied labels meet each
compact subset of $\CC$. We put
\[
    \wt(z)=2\operatorname{Re}z,\qquad
    W_b H^i(V)=\bigoplus_{\wt(z)\le b}H^i(V)_z \quad (b\in\RR).
\]
A weight bound applies at every occupied label. Purity of weight
$i$ means that each of these labels has weight $i$.

Fix the embeddings, places, Frobenius lifts and bases of the Tate
lines in Set-up~\ref{setup:places}. At each prime $p$ we choose an
$\ell$ distinct from $p$ among two fixed auxiliary primes and use
the fixed embedding $\overline{\QQ}_\ell\hookrightarrow\CC$.
Fix the models
of the irreducible finite-image representations and the strip
functors of Definition~\ref{def:strip}, with a pairing as in
Theorem~\ref{thm:strip}. The ordinary realization
$\Ord:\Mot(\baseS)\to\Values$ combines the finite and infinite
places with these strip terms. Its compact partner $\Comp$ is
determined by duality. For $M\in\Mot(\baseS)$ and
$\VD_\baseS M=[M,\unit_\baseS]_\baseS$ the internal dual, we have
\[
 H^i(\Comp(M))_z
       \simeq H^{2-i}(\Ord(\VD_\baseS M))_{1-z}^{\vee}
\]
with the negative transpose action of $u$. On $M\in\Mot(X)$ write
\[
  \Ord_X(M)=\Ord(f_*M),\qquad \Comp_X(M)=\Comp(f_!M),\qquad
  \Img^i(X,M)=\im\bigl(H^i(\Comp_X(M))\longrightarrow
                                      H^i(\Ord_X(M))\bigr).
\]
The arrow uses the comparison on $\baseS$ followed by the map
from $f_!$ to $f_*$. We omit $M$ for the unit coefficient.
Definitions~\ref{def:realizations} and~\ref{def:scheme} give the
construction.

For a prime power $q$ the \emph{suspension} of an automorphism
$F_q$ puts its generalized $q^z$-eigenspace at every logarithm
$z$ of the eigenvalue, with
\[
                   u=\frac{\log(q^{-z}F_q)}{\log q}
\]
on that space. Here $q^z=\exp(z\log q)$ and the numerator is the
finite logarithm of a unipotent operator. Write $\regdet(V,s)$
for the alternating regularized determinant
\[
          \prod_i\det\nolimits_\infty
                 \left(\frac{s-\Theta}{2\pi}\,\middle|\,H^i(V)\right)
                       ^{(-1)^{i+1}}
\]
when defined, with the convention of
Definition~\ref{def:determinant}. Orders $\ord_z$ count zeros
positively. Finally $\coefs(X)$ denotes the coefficient category
of Theorem~\ref{thm:coefficients}. It is generated by the images of
motives and their translates by $\Line_z$ under shifts, cones and
retracts. An orientation of $f$ of degree $e$ is an identification
$f^!\unit_\baseS\simeq\unit_X\Tt{e}$.

\begin{theorem}[Absolute cohomology]\label{thm:introduction-absolute}
Fix the choices of Set-up~\ref{setup:places} and the strip data of
Definition~\ref{def:strip}. With the arithmetic estimates of
Theorems~\ref{thm:comparison-input} and~\ref{thm:tensor-bounds},
the pair of Definition~\ref{def:realizations} has all the following
properties simultaneously.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The two realizations on arithmetic schemes are exact, with
finite values and a natural comparison. On motivic coefficients
they satisfy localization, excision, Mayer--Vietoris, reduction
invariance and the affine bundle formulas.
Both have \v Cech descent for finite jointly surjective proper
families, and ordinary cohomology also for finite jointly
surjective smooth families, as in Theorem~\ref{thm:supports}.
They have the products and integrations of
Theorem~\ref{thm:integration} and the Chern classes and projective
bundle formula of Proposition~\ref{prop:chern}.
Under an orientation of $f$ of degree $e$, cup product and trace
pair ordinary and compact cohomology perfectly in blocks
$(i,z)$ and $(2e+2-i,e+1-z)$ and give a perfect pairing on
$\Img^*(X)$ as in Theorem~\ref{thm:trace}.
\item The comparison extends to the enriched categories
$\coefs(X)$ with their six operations. For arithmetic schemes
$f:X\to\baseS$, $g:Y\to\baseS$, $A\in\coefs(X)$ and
$D\in\coefs(Y)$, let $p_1,p_2$ be the projections from
$X\times_\baseS Y$ and put $a=fp_1=gp_2$. In $\coefs(\baseS)$
there is a natural equivalence
\[
              f_!A\otimes g_!D\simeq a_!(p_1^*A\otimes p_2^*D).
\]
Cycle classes and correspondences act as in
Theorems~\ref{thm:cycle-class} and~\ref{thm:cycle-action}.
\item Over $\FF_q$ both supports on motives give the suspensions
of their geometric $\ell$-adic realizations. The operator
$\exp((\log q)\Theta)$ gives the full geometric Frobenius.
\item For every integer $b$, in degree $i$ the compact realization
of a motive over $\baseS$ of Chow weights $\le b$ has weights
$\le i+b$, and the ordinary realization of one of Chow weights
$\ge b$ has weights $\ge i+b$. On the unit of every arithmetic
scheme the compact weights are $\le i$. For regular $X$ the
ordinary weights are $\ge i$ and $\Img^i(X)$ is pure of weight $i$.
\item For every number field $F$ and $X=\Spec\integers_F$ one has
\[
   \regdet(\Comp_X,s)=\zeta_F(s),\qquad
   \dim H^1(\Comp_X)_z=\dim\Img^1(X)_z
            =\ord_z\zeta_F+\dim H^2(\Comp_X)_z \quad(z\in\strip).
\]
In particular purity of these degree-one images forces every zero
of every $\zeta_F$ in $\strip$ to have real part $1/2$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:introduction-absolute} is
Theorem~\ref{thm:absolute}, proved in Section~\ref{sec:24-cycles}.
The arithmetic inputs are the adelic comparison for tensors and
two estimates for the same class of tensor families. We use
\cite[Theorem~4.2, Lemmas~4.3--4.4 and Theorems~5.5--5.6]{openai2026b},
including the passage through totally imaginary extensions for
\cite[Theorem~A.1]{openai2026a}. This proof uses the arithmetic
method of those papers. It does not take the location of Dedekind
zeros as a premise. The following equivalence describes exactly
what follows if one starts with a bound on the zeros.

\begin{theorem}[Weights and the Dedekind divisor]\label{thm:introduction-bounds}
For the pair of Definition~\ref{def:realizations} and any real
$\delta\ge0$, the following are equivalent. The bounds in all
cohomological degrees refer to all occupied labels, with the
filtration of Definition~\ref{def:weights}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every number field $F$, each zero $\rho\in\strip$ of
$\zeta_F$ satisfies $|2\operatorname{Re}\rho-1|\le\delta$.
\item For every integer $b$, on motives $M\in\Mot(\baseS)$ of
Chow weights $\le b$, degree $i$ of $\Comp(M)$ has weights
$\le i+b+\delta$.
\item For every integer $b$, on motives $M\in\Mot(\baseS)$ of
Chow weights $\ge b$, degree $i$ of $\Ord(M)$ has weights
$\ge i+b-\delta$.
\item For every arithmetic scheme $X$, $H^i(\Comp_X)$ has
weights $\le i+\delta$.
\item For every regular arithmetic scheme $X$, $H^i(\Ord_X)$
has weights $\ge i-\delta$.
\item For every regular arithmetic scheme $X$, $\Img^i(X)$
has weights in $[i-\delta,i+\delta]$.
\end{enumerate}
Each of the last three conditions may also be tested just on
$\Spec\integers_F$ for all number fields $F$.
\end{theorem}

Theorem~\ref{thm:introduction-bounds} is Theorem~\ref{thm:bounds},
proved in Section~\ref{sec:23-purity}. It requires neither of
the arithmetic estimates. At $\delta=0$ it gives a second proof
of the weight assertions by inserting the extended Riemann
hypothesis of \cite[Theorem~1.1]{openai2026b}, as in
Corollary~\ref{cor:import}. In the other direction it suffices to
test purity in degree one on number rings. At a zero in $\strip$
the order is positive, and the correction in
Theorem~\ref{thm:introduction-absolute}\textup{(v)} can only
increase the dimension of the image.

\paragraph{Consequences and limits.}
On all number rings, equality of the image dimension with the
order at every point of $\strip$ is equivalent to entireness
of all nontrivial irreducible Artin $L$-functions over $\QQ$
(Proposition~\ref{prop:artin}). We leave this question open.
The determinant assertion concerns number rings. We make no
assertion identifying a zeta determinant on every arithmetic
scheme. The product formula in
Theorem~\ref{thm:introduction-absolute}\textup{(ii)} takes place
before evaluation. After evaluation, the ordinary K\"unneth map
fails for two distinct closed points of $\baseS$, even with
tensor product over $\Ord(\unit_\baseS)$
(Proposition~\ref{prop:product-failure}).

\paragraph{Two examples.}
For $\Spec\FF_2$ both supports give the same value, with comparison
the identity. In degree zero there is one line at each label
$2\pi\mathrm i n/\log 2$, $n\in\ZZ$, and all other degrees vanish.
Here $u=0$ and $\exp((\log 2)\Theta)=1$. The determinant is
$(1-2^{-s})^{-1}$, by Lemma~\ref{lem:progressions}. The point
trace on the dualizing twist is $\log 2$ times projection to label
one (Theorem~\ref{thm:vertical}).

For $\Spec\ZZ$ let $Z$ be the sum of $\ord_\rho\zeta_\QQ$ copies
of $\Line_\rho$ over the distinct zeros $\rho\in\strip$.
Theorem~\ref{thm:tables} applied to the trivial representation gives
\[
\begin{array}{c|ccc}
  & H^0 & H^1 & H^2\\ \hline
 \Comp_\baseS & 0 &
       \displaystyle Z\oplus\bigoplus_{j\ge1}\Line_{-2j}
                                  & \Line_1\\[4pt]
 \Ord_\baseS & \Line_0 &
       \displaystyle Z\oplus\bigoplus_{j\ge1}\Line_{1+2j}
                                  & 0
\end{array}.
\]
Other degrees vanish. Again $u=0$. The comparison identifies the
two copies of $Z$ and is zero on every other summand.
In particular the trivial zeros lie outside the image.

Regularity in the image theorem is essential. For
$X=\Spec(\ZZ[\sqrt{-1}]\otimes_{\ZZ}\ZZ[\sqrt{-1}])$ the
two branches over $2$ supply weight-zero lines in $\Img^1(X)$
at every nonzero $2\pi\mathrm i n/\log 2$
(Proposition~\ref{prop:normalization}). Ramification alone does
not cause this phenomenon. Every $\Spec\integers_F$ is regular,
including at the primes ramified over $\ZZ$.

\subsection*{The construction and the proof of purity}

\paragraph{From the closed fibers to a single comparison.}
At a closed prime we have two maps to relate. The special stalk
maps to the generic stalk, and cohomology with support in the fiber
maps to the special stalk. On regular projective generators the
last two groups have opposite weight bounds. Truncation at each
label extracts their common image. The negativity of the Chow
heart lets us extend from the generators with the products intact
(Sections~\ref{sec:04-extension} and~\ref{sec:06-truncation}).
One motivic class supplies compatible coordinates at all the
primes and in the Nori realization. For each generator only
finitely many exceptional primes have to be retained in addition
to the generic coordinates. The local self-dual images and the
paired degree-one part in the strip then define the comparison
on $\baseS$. To extend it to coefficients we express it by
postcomposition on enriched Hom objects. This commutes with
precomposition even for morphisms between cones in the enlarged
category (Proposition~\ref{prop:extension-support}).

\paragraph{Signed orders and actual groups.}
For a simple finite-image character $\chi$ over $\QQ$, let
$m_\chi(z)$ be the order of its Artin function at $z\in\strip$.
Products of Mellin ideals of additive tests give two local
quotients of dimensions
\[
             m_\chi(z)+2b_\chi(z),\qquad 2b_\chi(z).
\]
If the Artin function has no pole in the strip, $b_\chi$ is
identically zero. Otherwise $b_\chi(z)$ is the order at $z$ of
the Dedekind zeta function of the field cut out by $\chi$
(Proposition~\ref{prop:lengths}). This construction uses analytic
divisor data. For a finite-image representation $U$, the two
quotients contribute to compact degrees one and two, respectively,
each with the multiplicity of $\chi$ in the dual $U^\vee$.
Pairing the first and reflecting the second
makes comparison compatible with the maps between permutation
representations. A key point is detection on a Galois cover.
For $K/\QQ$ finite Galois, every strip label occurring on either
support for a representation through $\Gal(K/\QQ)$ has strictly
positive signed multiplicity on the regular representation
(Theorem~\ref{thm:visibility}). This is an extra property of the
construction. Proposition~\ref{prop:ambiguity} shows that even
all the alternating traces with deck transformations inserted can
miss additional pairs of summands.

\paragraph{A common average.}
On the reduced geometric fibers of $\Spec\integers_K$, pointwise
multiplication and its adjoint give projectors onto the fixed
points of a deck transformation composed with a Frobenius power.
Their traces count returns even at ramified primes. Inserting the
deck transformations into the compact trace formula relates these
counts to the strip labels. The tensor estimates give upper bounds
after averaging. A count of prime powers in factorials supplies
the lower bound for the sum over the group. We obtain one
probability law for all group elements and all the prescribed
translates (Theorem~\ref{thm:positive}). If a visible label lay
to the right of the critical line, a finite set of translates
would defeat every such law at sufficiently large scales
(Theorem~\ref{thm:inversion}). Detection and reflection now
control both degrees, including the terms which cancel.
This proves purity with the stated external estimates. It leaves
open a derivation of those estimates from the geometry of the
coefficient categories.

\subsection*{Organization}

Section~\ref{sec:02-notation} fixes conventions.
Sections~\ref{sec:03-motives} and~\ref{sec:04-extension} give the
motivic operations and the extension from generators.
Sections~\ref{sec:05-frobenius} and~\ref{sec:06-truncation}
construct the Frobenius suspensions and the local images.
Section~\ref{sec:07-nori} extracts Artin summands and Tate vectors.
Sections~\ref{sec:08-constants} and~\ref{sec:09-infinity} treat
simultaneous specialization and the term at infinity.
Sections~\ref{sec:10-orders} and~\ref{sec:11-mellin} pass from
Artin orders to the two strip functors.
Sections~\ref{sec:12-realization} and~\ref{sec:13-comparison}
assemble the realizations and prove linearity of the comparison.
Section~\ref{sec:14-operations} establishes the cohomological
operations. Section~\ref{sec:15-products} treats relative
K\"unneth formulas. Sections~\ref{sec:16-coefficients}
and~\ref{sec:17-weil} construct the coefficient categories and
identify them in finite characteristic.
Sections~\ref{sec:18-determinants} and~\ref{sec:19-returns}
compute the determinants and the traces with deck transformations.
Section~\ref{sec:20-tensors} gives the upper estimate,
Section~\ref{sec:21-averages} gives a common two-sided estimate,
and Section~\ref{sec:22-inversion} recovers the spectral bound.
Section~\ref{sec:23-purity} proves the weight assertions and
examines the correction terms. Section~\ref{sec:24-cycles}
constructs the cycle actions and proves the cohomology theorem.

\section*{Acknowledgements}

The main result of this paper was obtained using the Pharos
system modified by Haoshuo Fu, an automated mathematical reasoning system built on
Rethlas~\cite{Ju+26}. The authors thank Bin Dong, Guoxiong Gao, Jiedong Jiang,
Shurui Liu, Zeming Sun, and Bin Wu for developing and refining Pharos.
They also thank Jihao Liu, Bohan Fang, Jingjun Han, Guchuan Li,
Ruochuan Liu, Yujie Luo, Zhenfu Wang, and Yijun Yuan for their feedback
and suggestions on Pharos. The details of the use of generative AI are
documented in Appendix~\ref{app:ai} for transparency. The authors are fully
responsible for the correctness of the paper.

\section{Notation and terminologies}\label{sec:02-notation}

\begin{setup}\label{setup:base}
An arithmetic scheme is a separated scheme of finite type over
$\baseS=\Spec\ZZ$. Write $f:X\to\baseS$ for its structure map.
We use the generic point $\eta:\Spec\QQ\to\baseS$, the closed points
$i_p:\Spec\FF_p\to\baseS$ and their complementary opens $j_p$.
For an arithmetic scheme or a scheme of finite type over a field used
below, $\Mot(X)$ denotes the stable $\infty$-category of rational
constructible Beilinson motives. We write $\Mot(F)$ for $\Mot(\Spec F)$.
The unit is $\unit_X$. Put $\gen=\eta^*$ and
\[
  \omega_X=f^!\unit_\baseS,\qquad
  \VD_X M=[M,\omega_X]_X,\qquad
  M\Tt{a}=M(a)[2a]\quad(a\in\ZZ).
\]
Here the brackets denote internal Hom and $(a)$ is the Tate twist.
We write $\VD_{\QQ}$ for the duality into $\unit_{\QQ}$.
Over a finite field we specify whether the dualizing object is relative
to the field or to $\baseS$.
\end{setup}

\begin{notation}\label{not:stable}
We use cochain indexing, so that $H^i(V[n])=H^{i+n}(V)$.
All limits, colimits, tensor products and mapping objects in derived
categories are derived. In particular $\times_B$ denotes a homotopy
pullback. A triangle means a fiber and cofiber sequence.
For stable categories $\Mapsp$ denotes the mapping spectrum and $\Hom$
the morphisms in the homotopy category. We use small representatives
when forming functor categories. A thick subcategory is stable and
closed under retracts. A full additive subcategory contains a zero object
and finite sums, with the mapping spaces inherited from the ambient
category. It is negative if $\Hom(M,N[i])=0$ for every pair of its
objects and $i>0$. Tensor products of graded spaces use the cochain
signs. A dual of a graded vector space reverses degrees.
\end{notation}

\begin{definition}[Label and operator]\label{def:values}
Set $\kk=\CC$ and
\[
   \Values=\prod_{z\in\CC}D(\kk[u]),\qquad
   (V\otimes W)_z=\bigoplus_{x+y=z}V_x\otimes_{\kk}W_y .
\]
Here $D(\kk[u])$ is the unbounded derived category with its stable
enhancement. On the tensor product $u$ acts by $u\otimes 1+1\otimes u$.
At label $z$ put $\Theta=z+u$ and $\wt(z)=2\operatorname{Re}z$.
The line $\Line_z$ has label $z$, degree zero and $u=0$.
The unit is $\Line_0$, and $V(a)=V\otimes\Line_{-a}$,
$V\Tt{a}=V(a)[2a]$. The reflected dual is
\[
    (\dualval V)_z=\RHom_{\kk}(V_{1-z},\kk)[-2],
    \qquad u_{\dualval V}=-u_V^{\mathsf t}.
\]
A value is finite if its cohomology is bounded, each $H^i(V)_z$
is finite dimensional with nilpotent $u$, and only finitely many
occupied labels meet each compact subset of $\CC$. A label is occupied
if some cohomology group there is nonzero. We use $\dualval$ as a
biduality on finite values. For $R:\Mot(\baseS)\to\Values$ write
$R^\#=\dualval R\VD_\baseS$.
\end{definition}

\begin{definition}[Weights and translations]\label{def:weights}
On the direct sum of the blocks of $H^i(V)$ put
\[
    W_b H^i(V)=\bigoplus_{\wt(z)\le b}H^i(V)_z\qquad(b\in\RR).
\]
Purity of weight $b$ means that every occupied label in this degree
has weight $b$. Maps of label families preserve each block and are
strict for this filtration. An upper bound by $b$ means that all
weights in question are at most $b$, and similarly for a lower bound.
For a lax symmetric monoidal functor $R$ to $\Values$, multiplicative
Tate translations are compatible maps $\Line_{-a}\to R(\unit(a))$
whose products agree with addition of twists, whose term at $0$ is
the unit and which induce equivalences $R(M)(a)\to R(M(a))$ by
multiplication.
\end{definition}

\begin{setup}\label{setup:places}
Fix $\QQbar\subset\CC$, $\Gabs=\Gal(\QQbar/\QQ)$ and the complex
conjugation $\CL\in\Gabs$ defined by this embedding. For each rational
prime $p$ fix a place of $\QQbar$ over $p$ with residue field
$\overline{\FF}_p$, inertia $I_p$ and a lift of geometric Frobenius
$\frobg_p$. On the residue field arithmetic Frobenius $\froba_p$ is
$x\mapsto x^p$ and geometric Frobenius is its inverse. At $q=p^a$ we
use the $a$th powers. Frobenius on inertia invariants is independent
of the lift. Put $q^z=\exp(z\log q)$ with the real logarithm.
Fix two distinct auxiliary primes, embeddings of their algebraic
closures $\overline{\QQ}_{\ell}$ into $\kk$, and bases of the geometric
Tate lines, using tensor powers for all twists. At each $p$ choose one
of these $\ell$ different from $p$ and use it on all the schemes over
$\FF_p$. Geometric stalks and specialization maps use compatible
geometric points and identifications of Tate lines.
\end{setup}

\begin{notation}\label{not:arithmetic}
For a number field $F$ let $\integers_F$ be its ring of integers,
$f_F:\Spec\integers_F\to\baseS$ the structure map,
$\numobj_F=f_{F*}\unit$ and
$\embfun_F=\QQ^{\Hom(F,\QQbar)}$. Permutation modules carry the dot
product in the point basis. We use all equivariant rational matrices
between them. Extension to complex representations means complexifying
the additive category and splitting idempotents. For a representation
$U$ of finite image, $\invar(U)$ denotes the invariant space after
complexification and $U^\vee$ its contragredient. Representations of
$\Gabs$ with finite image are understood to factor through finite
continuous quotients. The open strip is
$\strip=\{z\in\CC:0<\operatorname{Re}z<1\}$.
We count zeros positively and poles negatively in $\ord_z$.
Dedekind zeta and Artin $L$-functions have the finite Euler factors
only, using arithmetic Frobenius on inertia invariants for Artin
$L$-functions. We use $\delta_x$ for unit mass at $x$, and test
distributions on $t>0$ against $C_c^\infty((0,\infty))$.
\end{notation}

\section{Motives over an arithmetic base}\label{sec:03-motives}

We retain the notation of Section~\ref{sec:02-notation}. We construct
the operations on $\Mot(X)$ for correspondences over $\baseS$ and
describe the localization at the generic point. We then give generators
for the two Chow weight bounds and determine how duality acts on them.

\begin{theorem}[Cisinski and D\'eglise]\label{thm:cd}
On the excellent noetherian schemes of finite dimension used here,
rational Beilinson motives have a stable model by localization of
rational Tate spectra, with the monoidal description by modules over
the cartesian Beilinson spectrum. This spectrum is the Adams weight
zero summand of $\mathrm{KGL}_{\QQ}$, compatibly with pullback.
The constructible subcategory is thickly generated by Tate twists
of smooth motives. The following assertions hold on the triangulated
categories.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The closed tensor structure and, for separated morphisms $g$
of finite type, the adjunctions $g^*\dashv g_*$ and $g_!\dashv g^!$
preserve constructibles. Pullback is symmetric monoidal. The exceptional
image satisfies base change and the projection formula, with comparison
$g_!\to g_*$ invertible for proper $g$. For an open immersion $j$ one
has $j^!=j^*$. For $j$ open and $p$ proper the canonical exchange
$j_!p'_*\to p_*j'_!$ for a cartesian square is invertible.
The two localization triangles hold for complementary closed and
open immersions. Passage to the reduction is an equivalence.
\item For smooth separated $g$ of finite type, pullback has a left
adjoint $g_\sharp$ with smooth base change and projection formula.
In pure relative dimension $e$,
$g_\sharp\simeq g_!(-)\Tt{e}$ and $g^!\simeq g^*(-)\Tt{e}$.
For a closed immersion $i$ of regular schemes of pure codimension $c$,
$i^!\unit\simeq\unit\Tt{-c}$. For $f:X\to B$ separated of finite
type with $B=\baseS$ or the spectrum of a field in use, Verdier
duality into $f^!\unit_B$ on constructibles is involutive and
exchanges the two direct images and the two inverse images.
\item For cofiltered limits of nonempty opens of $\baseS$ with
affine transitions and noetherian finite-dimensional limit, the
constructible categories satisfy continuity on objects and on
all shifted morphism groups. Over $\baseS$ and over fields here
one also has thick generation by all Tate twists of projective
direct images of units from regular schemes.
\item For regular $X$,
\[
 \Hom(\unit_X,\unit_X(n)[i])=K_{2n-i}(X)_{\QQ}^{(n)},
 \qquad K_m(X)_{\QQ}^{(n)}=\gr^n_\gamma K_m(X)_{\QQ}
\]
with Adams weight $n$. For a finite flat map between regular schemes
whose direct image of the structure sheaf is globally free of rank $d$,
pullback on the $K$-theory spectrum followed by its trace is
multiplication by $d$.
\end{enumerate}
\end{theorem}

For the model, the Adams summand and the generators see
\cite[\S14.1.1 (K5), Definition~14.1.2, \S14.1.3, Proposition~14.2.3,
Corollary~14.2.6, Theorem~14.2.9, \S14.2.15 and Definition~15.1.1]{cisinski2019}.
For (i) and (ii) we use
\cite[Definition~2.2.5, Theorem~2.2.14(3), Propositions~2.3.3 and 2.3.6,
Theorems~2.4.26(2), 2.4.50, 14.4.1, 15.2.1 and 15.2.4]{cisinski2019},
taking $B$ itself as the regular base for duality.
For (iii) see \cite[Proposition~4.3.4 (4.3.4.1), Corollary~4.4.3,
Propositions~14.3.1, 15.1.6 and 15.2.3]{cisinski2019}.
For (iv) see \cite[Corollary~14.2.14, Proposition~13.7.6 and the proof
of Theorem~14.3.3]{cisinski2019}. We apply the trace on the full
$K$-theory spectrum before projecting to Adams weight zero.

We test maps of enhanced functors on the triangulated categories
of Theorem~\ref{thm:cd}. To obtain compatible maps for all composites
we use correspondences.

\begin{definition}\label{def:motives-correspondences}
Let $\mathcal B$ be an ordinary category with finite limits.
Its \emph{category of correspondences} is the $\infty$-category with
the objects of $\mathcal B$ and with mapping spaces the groupoids of
spans $X\leftarrow Y\to Z$ and isomorphisms of spans fixing the ends.
We call the left leg backward and the right leg forward.
Composition uses fiber products, and the symmetric monoidal structure
uses products in $\mathcal B$.
\end{definition}

\begin{theorem}[Mann]\label{thm:spans}
Let a category with finite limits have two classes of maps $J,P$
containing the identities and stable under pullback. Assume every map
factors as $p j$ with $j\in J$, $p\in P$. In each class, if the outer
map belongs to the class, the composite belongs to it exactly when the
inner map does. Let a contravariant functor to closed symmetric monoidal
$\infty$-categories with strong monoidal functors be given.
Assume all pullbacks have right adjoints, $j^*$ has a left adjoint $j_!$
for $j\in J$, and $p_*$ has a right adjoint for $p\in P$. Require
arbitrary base change and projection formulas for $j_!$ and $p_*$ and
invertibility of the exchange $j_!p'_*\to p_*j'_!$ on their cartesian
squares. Then the functor extends to a six-operation formalism on
correspondences, with forward functors $j_!$ and $p_*$ on the two
classes.
\end{theorem}

In \cite[Definitions~A.5.1--A.5.7 and A.5.9, Proposition~A.5.10]{mann2022}
we take all maps as forward legs. The truncation condition on
$J\cap P$ holds since the mapping spaces of an ordinary category are
discrete. The theorem allows us to specify the forward functors by
adjunction on the two classes separately.

\begin{theorem}[Monoidal pullback model]\label{thm:plus}
Stable motivic homotopy categories on the schemes in use admit
coherent symmetric monoidal pullbacks. The rational plus summand
is canonically equivalent, as a symmetric monoidal motivic
$\infty$-category, to modules over the rational motivic cohomology
spectrum.
\end{theorem}

For the pullbacks we restrict \cite[\S6.1]{bachmann2020} to spans
with identity forward leg. The comparison in
\cite[Theorem~A(V) and \S3.1]{deglise2021} respects these pullbacks
and the tensor products.

\begin{theorem}[Nagata]\label{thm:nagata}
A separated morphism of finite type to a quasi-compact
quasi-separated scheme factors as an open immersion followed
by a proper morphism.
\end{theorem}

This compactification theorem \cite[Theorem~38.33.8, Tag~0F41]{stacks2026}
gives the factorization in Theorem~\ref{thm:spans} for open immersions
and proper maps.

\begin{proposition}[Enhanced operations and the generic point]\label{prop:motivic}
The operations in Theorem~\ref{thm:cd} on arithmetic schemes admit
enhancements in which the rule for a span $X\xleftarrow{a}Y
\xrightarrow{b}Z$ is $b_!a^*$. This is a lax symmetric monoidal
functor on correspondences for product over $\baseS$, with exterior
tensor as structure map. Adjunctions, exchanges, localization and
the comparison $b_!\to b_*$ are the motivic ones. The analogous
assertions hold over the fields in use.
Generic pullback $\gen$ is the symmetric monoidal localization
inverting the arrows which are equivalences on a nonempty open of
$\baseS$. It satisfies $\gen\VD_\baseS\simeq\VD_{\QQ}\gen$.
\end{proposition}

In particular, a functor on $\Mot(\baseS)$ descends to $\Mot(\QQ)$
as soon as it inverts the arrows specified in the proposition. The
same test applies in each variable of a tensor operation.

\begin{proof}
We lift the adjunctions, assemble the operations on spans and identify
the maps for supports and purity. We then pass to the generic point
by shrinking the base and check duality by testing internal Hom.

\smallskip
\noindent\emph{Pullbacks and adjunctions.}
Start with the coherent pullbacks on motivic spectra of
Theorem~\ref{thm:plus}. In the rational Tate spectrum model of
Theorem~\ref{thm:cd} we invert the maps that become equivalences
after tensoring with the Beilinson spectrum. Pullback preserves these
maps since the spectrum is cartesian, and tensoring with any object
preserves them as well. The universal property of localization, applied
in each variable, therefore gives the pullbacks with their composition
and symmetric monoidal constraints. They restrict to constructibles by
Theorem~\ref{thm:cd}(i). This also holds for $\gen$, since pullback
takes a twisted smooth motive to that of the base change. The thick
closure of this set of generators is essentially small. It is
idempotent complete since idempotents split by sequential colimits
in the ambient stable category.

For an exact functor $\Phi$ with a right adjoint on homotopy
categories, take a representative $R_N$ of the adjoint's value at $N$ and an
arrow $\Phi R_N\to N$ representing the counit. The induced map
\[
   \Mapsp(M,R_N)\longrightarrow \Mapsp(\Phi M,N)
\]
is an equivalence for every $M$. On $\pi_n$ it is the adjunction
isomorphism for $M[n]$. These universal arrows give the right adjoint
by Yoneda. The dual argument gives left adjoints. Thus we obtain
$g_*$, internal Hom, $g_\sharp$ for smooth $g$, $j_!$ for open $j$
and the right adjoint $p^!$ of $p_*$ for proper $p$ by
Theorem~\ref{thm:cd}(i),(ii). The base change and projection maps for
$j_!,p_*$ and $g_\sharp$ are the mates of the pullback and tensor
constraints. They and the mixed exchange $j_!p'_*\to p_*j'_!$ are
equivalences since on homotopy categories they are the maps of that
theorem. The proper base change mate applies also to pullback along
$\eta$.

\smallskip
\noindent\emph{Composition on spans.}
Use the category of separated schemes of finite type over $\baseS$,
or over one of the fields in question. It has finite limits, and the
graph factorization shows that all its maps are separated of finite
type. The schemes are excellent, noetherian and finite dimensional.
Open immersions and proper maps contain the identities and are stable
under composition and base change. If the outer map is an open
immersion, the inner map is the pullback of the composite along it.
If the outer map and the composite are proper, the inner map factors
as its closed graph over the final target followed by a base change of
the composite. This proves both cancellation conditions.
Theorem~\ref{thm:nagata} applies since the targets are noetherian,
and the intermediate scheme is again separated of finite type over
the base.

Theorem~\ref{thm:spans} now gives the lax symmetric monoidal functor.
A span is the composite of its backward and forward legs, hence acts
by $b_!a^*$. For a compactification $b=pj$ we have
\[
     b_!\simeq p_*j_!,\qquad b^!\simeq j^*p^!.
\]
These are the motivic functors by composition in
Theorem~\ref{thm:cd}(i). The base change maps paste the open and
proper mates above. The exterior product of two objects is the tensor
of their pullbacks along the projections. Restricting this product
along the diagonal gives the internal tensor, and composition with
the diagonal gives the projection formula. Indeed both sides of
$b_!(N\otimes b^*M)\simeq b_!N\otimes M$ use the span
\[
    Y\times Z \xleftarrow{(\id,b)} Y \xrightarrow{b} Z
\]
on the exterior product of $N$ on $Y$ and $M$ on $Z$, with product
over the chosen base.

\smallskip
\noindent\emph{The comparison of supports.}
Let $s,t$ be the projections of $Y\times_ZY$ and $d_b$ the closed
diagonal. Define $b_!\to b_*$ by adjunction from
\[
 b^*b_!\simeq t_!s^*
    \longrightarrow t_!d_{b*}d_b^*s^*\simeq\id .
\]
The arrow is the unit for $d_b^*\dashv d_{b*}$, and the last
identification uses $d_{b*}=d_{b!}$. For an open immersion the
display is the identity on restriction. For a proper map it is the
counit of $b^*\dashv b_*$, since the proper base change mate is
adjoint to the pullback of this counit and $s d_b=t d_b=\id$.

For $v:W\to Y$ the diagonal of $bv$ factors through
\[
     W\xrightarrow{d_v} W\times_Y W \longrightarrow W\times_Z W ,
\]
where the second map is a pullback of $d_b$. The unit of a composite
is the composite of the units. By proper base change, pulling back
the unit for a closed immersion gives the unit for the resulting
closed immersion. For a map $r$ with target the ambient scheme
of a closed immersion $i$, write $i',r'$ for the base changes. Then
\[
   r_!\longrightarrow i_*i^*r_!
       \simeq i_*r'_!i'^*\simeq r_!i'_*i'^*
\]
is $r_!$ applied to the $i'$-unit. Indeed both maps are adjoint to
the base change map $i^*r_!\simeq r'_!i'^*$, since the $i'$-unit
restricts to the identity. Thus the unit for the second inclusion
above gives the first arrow and the unit for $d_v$ the second in
\[
    (bv)_!\simeq b_!v_!\longrightarrow b_*v_!
        \longrightarrow b_*v_*\simeq (bv)_* .
\]
For longer strings the same successive pullbacks of diagonals give
the composition constraints of the units. In particular for $b=pj$
we recover the image under $p_*$ of the open support map $j_!\to j_*$.

\smallskip
\noindent\emph{Localization, purity and duality.}
For complementary closed and open immersions $i,j$, take the cofiber
of the open counit and the fiber of the open unit. The adjunction
maps give
\[
  \cofib(j_!j^*\to\id)\longrightarrow i_*i^*,
  \qquad
  i_*i^!\longrightarrow\fib(\id\to j_*j^*).
\]
The null composites come from $j^*i_*=0$ by adjunction. The first
map is an equivalence after $j^*$ and $i^*$, and the second after
$j^*$ and $i^!$, by full faithfulness of the extensions and
$i^*j_!=i^!j_*=0$. These pairs detect equivalences by
Theorem~\ref{thm:cd}(i). This also gives reduction invariance by
taking the open complement empty.

For a smooth $g:Y\to X$ of pure relative dimension $e$, let
$s_g,t_g$ be the projections of $Y\times_XY$ and $d_g$ its diagonal.
The smooth purity isomorphism of Theorem~\ref{thm:cd}(ii) has the
following adjunction description. Take the mate of
$(s_g)_!t_g^*\simeq g^*g_!$ in the smooth direction and apply it to
$(d_g)_!$ to obtain
\[
    g_\sharp\simeq g_\sharp(s_g)_!(d_g)_!
       \longrightarrow g_!(t_g)_\sharp(d_g)_! .
\]
By the two projection formulas $(t_g)_\sharp(d_g)_!$ is tensor
with its value on $\unit_Y$. That value is $\unit_Y\Tt{e}$ by
Theorem~\ref{thm:cd}(ii) for $t_g$ and $t_gd_g=\id$. With this
identification the display induces smooth purity on homotopy
categories, hence is an equivalence. It commutes with tensor by
objects from $X$ since the exchange is a mate under the projection
formulas. Taking right adjoints therefore gives
$g^!M\simeq g^*M\otimes g^!\unit_X$ with inverse the action map
adjoint to projection followed by the counit, and
$g^!\unit_X\simeq\unit_Y\Tt{e}$. For absolute purity we only need
a representative of the equivalence on the unit.

For arbitrary $g:Y\to X$ the duality exchanges come from
\[
    [g_!N,M]\simeq g_*[N,g^!M],
    \qquad g^![M,M']\simeq[g^*M,g^!M'] .
\]
Both follow by testing against an object, moving the tensor across
$g_!$ by the projection formula and applying the adjunctions. Insert
the dualizing object and use $g^!\omega_X\simeq\omega_Y$.
The evaluation biduality map is an equivalence by
Theorem~\ref{thm:cd}(ii), giving also the reverse exchanges.

\smallskip
\noindent\emph{Localization at the generic point.}
Order the nonempty opens $U$ of $\baseS$ by shrinking and let
$j_U:U\to\baseS$ denote the inclusion. Each such open is obtained by
inverting finitely many primes. Thus the transitions are affine and
the limit is $\Spec\QQ$. We claim that restriction induces
an equivalence
\[
      \operatorname*{colim}_{U}\Mot(U)\ \simeq\ \Mot(\QQ)
\]
of $\infty$-categories. In a filtered colimit each object comes from
a stage, and the mapping spaces of represented objects are the
filtered colimits of their mapping spaces at subsequent stages.
Indeed, in the model by complete Segal spaces take the colimit
degreewise in spaces. Filtered colimits commute with finite limits,
so the Segal conditions persist and the fibers defining mapping
spaces have the asserted description. An inverse and the two
homotopies witnessing it are finite data and hence appear at a
common stage. Thus the subspaces of equivalences also pass to the
colimit, giving completeness. This degreewise colimit therefore
computes the categorical colimit. Now Theorem~\ref{thm:cd}(iii)
gives essential surjectivity and the isomorphisms on all homotopy
groups of mapping spaces by testing shifted morphisms. Here we can
compute at zero since translation identifies the components of
each mapping space.

For any $\infty$-category $\mathcal V$, precomposition with $j_U^*$
identifies $\Fun(\Mot(U),\mathcal V)$ with the full subcategory of
$\Fun(\Mot(\baseS),\mathcal V)$ inverting the arrows inverted on $U$.
Indeed $j_{U*}$ is fully faithful, and the unit
$\id\to j_{U*}j_U^*$ is inverted on $U$. As $U$ shrinks these full
subcategories decrease. By the colimit description, precomposition
with $\gen$ identifies functors on $\Mot(\QQ)$ with their intersection.
For stable $\mathcal V$ this also applies to exact functors. An
exact functor on $\Mot(\baseS)$ in the intersection gives an exact
functor at each stage by precomposition with $j_{U*}$. Any cofiber
sequence over $\QQ$ comes from a stage by lifting its first arrow
and taking the cofiber. For an exact functor it suffices to kill all
closed point images $i_{p*}N$. Indeed the cofiber of an arrow
inverted on $U$ is a finite sum of such images by localization on
the reduced complement. Tensor with any object preserves the arrows
inverted on $U$. Applying the same full faithfulness in each variable
descends the tensor constraints and their coherences, giving the
symmetric monoidal localization.

\smallskip
\noindent\emph{Duality at the generic point.}
Write $M_U=j_U^*M$ for a motive $M$ on $\baseS$, and similarly for
$N$. For $P$ on $U$ we have
\[
\begin{aligned}
 \Mapsp(P,j_U^*[M,N]_{\baseS})
   &\simeq \Mapsp(j_{U!}P\otimes M,N)\\
   &\simeq \Mapsp(j_{U!}(P\otimes M_U),N)
    \simeq \Mapsp(P,[M_U,N_U]_U).
\end{aligned}
\]
These equivalences test the map induced by evaluation, so they are
compatible with further restriction. Every test object over $\QQ$
descends to such a $U$. Passing to the filtered colimit over smaller
opens proves that
$\gen[M,N]_{\baseS}\to[\gen M,\gen N]_{\QQ}$ is an equivalence.
Taking $N=\unit_{\baseS}$ gives the duality comparison, compatible
with biduality by its construction from evaluation.
\end{proof}

\begin{theorem}[Bondarko]\label{thm:bondarko}
For excellent separated schemes of finite type over an excellent
separated base of dimension at most two there is a Chow weight
structure on constructible rational Beilinson motives. Its heart
is the retract closure of finite sums of $g_*\unit_Y\Tt{a}$ with
$g$ projective and $Y$ regular. Write $\le m$ and $\ge m$ for
the two weight bounds, with $[m]$ adding $m$ to the index.
Objects of weights $\le 0$ are left orthogonal to objects of weights
$\ge 1$. Translations $\Tt{a}$ are weight-exact. For a closed immersion
followed by a smooth morphism, $g_!$ and $g^*$ preserve upper bounds,
and $g_*$ and $g^!$ preserve lower bounds.
\end{theorem}

We use the conventions and hypotheses of
\cite[Definitions~1.1.1 and 1.2.1, \S2.1, Theorems~2.1.1(I) and
2.2.1(I,II.1,V)]{bondarko2015}. The two one-sided assertions about
direct images apply in particular to the structure map of an affine
arithmetic scheme. Localization lets us use them on affine strata.

\begin{proposition}[Weight tests]\label{prop:chow}
Let $\Heart$ denote the full additive subcategory of $\Mot(\QQ)$
of finite sums of translates $g_*\unit_Y\Tt{a}$ for smooth projective
$Y$ over $\QQ$. It is negative, contains the unit, is closed under
tensor products and duality, and thickly generates $\Mot(\QQ)$.
Every generic motive is dualizable. Generic restriction takes the
indicated regular projective generators over $\baseS$ into $\Heart$.

Over $\baseS$ or $\QQ$ the objects of weights $\le b$ (respectively
$\ge b$) are obtained from the heart shifted by $i\le b$
(respectively $i\ge b$) by extensions and retracts. Duality interchanges
the bounds and negates the index. For every arithmetic scheme $X$,
$f_!\unit_X$ has weights $\le0$. If $X$ is regular,
$f_*\unit_X$ has weights $\ge0$.
\end{proposition}

Thus a bound stable under extensions and retracts can be tested on
the indicated shifts of regular projective generators. Over $\QQ$
these tests use only smooth projective schemes.

\begin{proof}
We first treat the smooth projective generators over $\QQ$. We then
order the shifts in extensions of heart objects, compute duality on
the heart and apply the two localization triangles to affine strata.

\smallskip
\noindent\emph{Generic generators and their tensor duals.}
Over the perfect field $\QQ$ a regular scheme of finite type is
smooth. Hence Theorem~\ref{thm:cd}(iii) gives thick generation by
$\Heart$. The unit comes from the identity, and negativity follows
from the orthogonality in Theorem~\ref{thm:bondarko} since $\Heart$
lies in the Chow heart. For two smooth projective structure maps
$g:Y\to\Spec\QQ$ and $g':Y'\to\Spec\QQ$, let $g''$ denote the
structure map of $Y\times_{\QQ}Y'$. Proper base change and the
projection formula of Proposition~\ref{prop:motivic} give
\[
     g_*\unit_Y\otimes g'_*\unit_{Y'}\simeq
     g_*(\unit_Y\otimes g^*g'_*\unit_{Y'})
     \simeq g''_*\unit_{Y\times_{\QQ}Y'} .
\]
The product is smooth projective, and translations add. Likewise
the generic fiber of a regular scheme projective over $\baseS$ is
regular by localization of its local rings. Proper base change along
$\eta$ therefore gives the asserted generic restriction, with the
empty fiber giving zero.

Suppose $Y$ has pure dimension $e$. For $N$ in $\Mot(\QQ)$ the
proper adjunction, smooth purity and the projection formula give
\[
   [g_*\unit_Y,N]_{\QQ}\simeq g_*g^!N
      \simeq g_*(g^*N\Tt{e})
      \simeq (g_*\unit_Y)\Tt{e}\otimes N .
\]
The inverse composite is the canonical map from the dual tensored
with $N$, since the purity map is adjoint to projection followed by
the counit. Thus $g_*\unit_Y$ is dualizable with dual
$(g_*\unit_Y)\Tt{e}$. We split $Y$ by dimension and use that duality
negates translations. This gives closure of $\Heart$ under duality.
For every $N$ the comparison
\[
    [M,\unit_{\QQ}]_{\QQ}\otimes N\longrightarrow[M,N]_{\QQ}
\]
is exact contravariantly in $M$ on both sides. It is therefore an
equivalence on the thick closure of $\Heart$, proving dualizability
for every generic motive.

\smallskip
\noindent\emph{The two ranges of shifts.}
Work over $B=\baseS$ or $B=\Spec\QQ$. Both weight bounds are closed
under extensions. Indeed the class of weights $\le b$ is the left
orthogonal of weights $\ge b+1$. For the reverse inclusion in this
description take a weight decomposition at $b$. An object in the
left orthogonal is a retract of the lower term, since its identity
lifts to that term. The dual argument gives the right orthogonal
description of weights $\ge b$. The exact sequences of morphisms
give extension closure.

By Theorems~\ref{thm:cd}(iii) and \ref{thm:bondarko}, every object
is a retract of a finite successive extension of shifts of Chow
heart objects. Indeed such extensions are closed under shifts and
cones by rebracketing triangles with the octahedral axiom. Their
retract closure remains closed under cones by extending a map by zero
on chosen complements and taking the corresponding summand of its
cone.

In a triangle $E'\to E\to E''$ list the factors of $E'$ before
those of $E''$.
An adjacent pair $C[i],C'[j]$ with $i>j$ can be interchanged.
Rebracketing isolates an extension of $C'[j]$ by $C[i]$, and it
splits because
\[
      \Hom(C'[j],C[i+1])=0
\]
by weight orthogonality. Hence we may take the shifts in nondecreasing
order. If $M$ is a retract of such an extension $E$, cut its filtration
at $b$ to obtain a triangle
\[
           E_{\le b}\longrightarrow E\longrightarrow E_{>b}
\]
with shifts in the indicated ranges. For $M$ of weights $\le b$,
the section $M\to E$ lifts through $E_{\le b}$ by orthogonality to
$E_{>b}$. Thus $M$ is a retract of $E_{\le b}$. For $M$ of weights
$\ge b$, cut instead at $b-1$. The retraction $E\to M$ factors
through $E_{\ge b}$ since $\Hom(E_{<b},M)=0$. This proves the
second retract assertion. Extension and retract closure give both
converses.

\smallskip
\noindent\emph{Duality reverses the bounds.}
For $q:Z\to B$ projective with $Z$ regular,
Theorem~\ref{thm:cd}(ii) gives
\[
     \VD_B\bigl((q_*\unit_Z)\Tt{a}\bigr)
        \simeq (q_*q^!\unit_B)\Tt{-a}.
\]
Factor $q$ as a closed immersion into $\mathbb P^n_B$ followed by
projection. The codimension $c$ is locally constant on $Z$. Indeed,
at $z\in Z$ consider the surjection of regular local rings
$\mathcal O_{\mathbb P^n_B,z}\to\mathcal O_{Z,z}$. Lifts in the
defining ideal of a basis of the kernel on cotangent spaces extend
to a regular system of parameters. The quotient by these lifts is a
regular local domain of the same dimension as $\mathcal O_{Z,z}$, so the
remaining ideal is zero. Hence the immersion is regular and $c$ is
the rank of its conormal bundle. On each component of codimension
$c$, smooth and absolute purity give
$q^!\unit_B\simeq\unit_Z\Tt{n-c}$. Here an invertible
Tate factor passes through exceptional pullback by adjunction and
the projection formula. Thus duality preserves the Chow heart.
It reverses triangles and negates shifts, so the two descriptions
by shifts give the claimed interchange in both directions by
biduality.

\smallskip
\noindent\emph{The bounds on schemes.}
For $f_!\unit_X$ we can pass to the reduction by
Theorem~\ref{thm:cd}(i). Starting with reduced $X_0=X$, choose a
nonempty regular affine open $U_r$ of each nonempty $X_r$ and let
$X_{r+1}$ be its reduced closed complement. Such an open exists
because the regular locus is open by excellence and contains the
generic points. The process stops by noetherianity. Write
$s_r:U_r\to X$ for the inclusions and $f_r=f s_r$. Each $f_r$
factors through a closed immersion into affine space over $\baseS$
followed by smooth projection. The unit on $U_r$ belongs to the Chow
heart by regularity and the identity map. Theorem~\ref{thm:bondarko}
therefore puts $f_{r!}\unit_{U_r}$ in weights $\le0$ and
$f_{r*}\unit_{U_r}$ in weights $\ge0$.

The localization triangles with open term given by extension by zero,
applied on the $X_r$ and pushed forward with compact supports,
express $f_!\unit_X$ as successive extensions of $f_{r!}\unit_{U_r}$.
This gives the upper bound.

Suppose now that $X$ is regular. For the closed inclusions
$\iota_r:X_r\to X$ apply the other localization triangle to
$\iota_r^!\unit_X$ and push forward by $(f\iota_r)_*$. Its terms are
\[
   (f\iota_{r+1})_*\iota_{r+1}^!\unit_X
     \longrightarrow (f\iota_r)_*\iota_r^!\unit_X
     \longrightarrow f_{r*}s_r^!\unit_X .
\]
The stratum $U_r$ is closed in the regular open
$X\setminus X_{r+1}$. By absolute purity $s_r^!\unit_X$ is
$\unit_{U_r}\Tt{-c}$ on each part of codimension $c$. These
translations preserve weights, so the last term has weights $\ge0$.
Induction from the empty complement gives the lower bound for
$f_*\unit_X$.
\end{proof}

\section{Extending functors from a negative subcategory}\label{sec:04-extension}

We retain the conventions of Notation~\ref{not:stable}. Our motivating
example is the negative subcategory $\Heart\subset\Mot(\QQ)$ of
Proposition~\ref{prop:chow}. We show how to extend an additive functor
on such generators to an exact functor, together with its products
and monoidal maps. In particular, we can apply cohomological
truncations on $\Heart$ before extending to $\Mot(\QQ)$.

We use additive Yoneda in the following form
\cite[Proposition~1.11 and Lemma~3.2]{sosnilo2017}.

\begin{theorem}[Sosnilo]\label{thm:sosnilo}
Let $\mathcal A$ be a small additive $\infty$-category. On additive
presheaves, taking the underlying infinite loop space gives an
equivalence from connective-spectrum values to space values.
In particular Yoneda lifts to a connective spectral embedding.
For a presentable stable $\mathcal V$, restriction along this embedding
induces an equivalence
\[
 \Fun^L\bigl(\Fun_{\rm add}(\mathcal A^{\rm op},\mathrm{Sp}),\mathcal V\bigr)
 \simeq \Fun_{\rm add}(\mathcal A,\mathcal V).
\]
Here $\mathrm{Sp}$ denotes spectra and $\Fun^L$ means
colimit-preserving functors.
\end{theorem}

In particular, a map of additive functors determines a map of their
colimit-preserving extensions. For products we use Day convolution
\cite[Definition~2.8, Lemma~2.10 and Propositions~2.11--2.12]{glasman2016}.

\begin{theorem}[Glasman]\label{thm:glasman}
For a small symmetric monoidal $\infty$-category $\mathcal B$ and a
cocomplete symmetric monoidal $\mathcal V$ with tensor preserving
colimits separately, Day convolution on
$\Fun(\mathcal B,\mathcal V)$ is symmetric monoidal. It is given by
left Kan extension of exterior tensor along tensor in $\mathcal B$.
Its commutative algebras are the lax symmetric monoidal functors.
\end{theorem}

By the Kan extension property we can describe a multiplication by
natural maps from the tensor of the values to the value on the tensor
of the inputs.

\begin{proposition}[Exact extension]\label{prop:extension}
Let $\mathcal A$ be a full negative additive subcategory thickly
generating a small idempotent-complete stable $\infty$-category
$\mathcal B$. For a stable presentable $\mathcal V$, restriction gives
an equivalence from exact functors $\mathcal B\to\mathcal V$ to
additive functors $\mathcal A\to\mathcal V$. The inverse sends $V$
to the functor
\[
  M\longmapsto
  \overline V\bigl(\Mapsp_{\mathcal B}(-,M)|_{\mathcal A^{\rm op}}\bigr),
\]
where $\overline V$ is the extension of Theorem~\ref{thm:sosnilo}.
If $\mathcal B$ has a separately exact symmetric tensor,
$\mathcal A$ contains the unit and is closed under tensor, and
$\mathcal V$ is symmetric monoidal with tensor preserving colimits
separately, lax symmetric monoidal structures and their monoidal
maps extend coherently. The extensions commute with compatible
autoequivalences preserving the indicated subcategories.
\end{proposition}

Negativity says that the mapping spectra between generators are
connective. Their infinite loop spaces can have higher homotopy, and
we take additive functors on the full $\infty$-category $\mathcal A$.

\begin{proof}
We identify the restricted Yoneda functor on the generators, use an
adjunction to recover every exact functor from its restriction, and
then apply the resulting equivalence in each variable of a product.

\smallskip
\noindent\emph{The exact extension.}
Write
\[
 \mathcal P_{\mathcal A}=\Fun_{\rm add}(\mathcal A^{\rm op},\mathrm{Sp}),
 \qquad
 J(M)=\Mapsp_{\mathcal B}(-,M)|_{\mathcal A^{\rm op}}.
\]
Limits and colimits in $\mathcal P_{\mathcal A}$ are pointwise, since
finite products in spectra are also finite sums. In particular
$\mathcal P_{\mathcal A}$ is stable. Mapping out of a sum gives a
product, and mapping into a finite limit preserves that limit. Thus
$J$ takes values in $\mathcal P_{\mathcal A}$ and is exact. For
$X,Y\in\mathcal A$ and $i>0$ we have
\[
  \pi_{-i}J(Y)(X)=\Hom_{\mathcal B}(X,Y[i])=0.
\]
Hence $J|_{\mathcal A}$ is connective and its underlying space
presheaves are representable by fullness. Theorem~\ref{thm:sosnilo}
identifies this restriction with additive Yoneda, which we denote by
$j$. Since $\overline V$ preserves colimits, $\overline V J$ is exact
and restricts naturally to $V$.

\smallskip
\noindent\emph{The right adjoint of $\overline V$.}
For $P\in\mathcal P_{\mathcal A}$ and $X\in\mathcal A$, evaluation
at $\id_X$ gives an equivalence
\[
   \Mapsp_{\mathcal P_{\mathcal A}}(jX,P)\simeq P(X).
\]
Indeed, on infinite loop spaces we may first replace $P$ by its
pointwise connective cover, since $jX$ is connective and the cover
preserves finite products. Theorem~\ref{thm:sosnilo} then reduces the
assertion to space-valued Yoneda. Applying the same evaluation to
every shift of $P$ gives the equivalence of spectra.

The $jX$ generate $\mathcal P_{\mathcal A}$ under shifts and colimits.
Start with $P_0=P$. Given $P_m$, for each $X\in\mathcal A$ and
$i\in\ZZ$ represent every element of $\pi_i P_m(X)$ by a map
$jX[i]\to P_m$. Take the coproduct $C_m$ of all these sources and put
$P_{m+1}=\cofib(C_m\to P_m)$. By construction $C_m(X)\to P_m(X)$
is surjective on all homotopy groups. Hence $P_m\to P_{m+1}$ is
zero on these groups at every $X$. Homotopy groups of spectra commute
with filtered colimits, so $\operatorname*{colim}_m P_m=0$. The
fibers of $P\to P_m$ start at zero and have successive cofibers $C_m$
by the fiber sequence for a composite. We obtain each fiber by a
finite succession of extensions, hence by shifts and cofibers.
Their colimit is $P$, as filtered colimits are exact.

For $Z\in\mathcal V$ define the additive presheaf $R_V(Z)$ by
$R_V(Z)(X)=\Mapsp_{\mathcal V}(V(X),Z)$. Applying $\overline V$ to
maps out of $jX$ gives, by evaluation, a natural map
$P\to R_V(\overline V P)$. Composition induces
\[
 \Mapsp_{\mathcal V}(\overline V P,Z)
   \longrightarrow \Mapsp_{\mathcal P_{\mathcal A}}(P,R_V(Z)).
\]
For $P=jX$ this is the identity of $\Mapsp_{\mathcal V}(V(X),Z)$
under evaluation. Both sides carry colimits in $P$ to limits and
shifts to opposite shifts. Generation proves the adjunction.
The comparison is contravariantly natural in $V$ on both sides.

\smallskip
\noindent\emph{Recovery of exact functors.}
Let $G:\mathcal B\to\mathcal V$ be exact. Its action on mapping
spectra gives a map $J(M)\to R_{G|_{\mathcal A}}(G(M))$ with
components
\[
 \Mapsp_{\mathcal B}(X,M)\longrightarrow
 \Mapsp_{\mathcal V}(G(X),G(M)).
\]
By adjunction we obtain
$\overline{G|_{\mathcal A}}\,J(M)\to G(M)$, natural in $M$ and $G$.
Indeed, for a transformation $G\to G'$ the two induced maps to
$\Mapsp_{\mathcal V}(G(X),G'(M))$ agree by naturality on mapping
spaces and all shifts. This argument applies to families of
transformations as well. On $M\in\mathcal A$ the adjoint map is
the identity under evaluation at $\id_M$. Both functors are exact,
so the objects where it is an equivalence form a thick subcategory.
Since $\mathcal A$ thickly generates $\mathcal B$, the comparison
is an equivalence everywhere. Together with $\overline V j\simeq V$
this proves the first assertion.

\smallskip
\noindent\emph{Restriction of monoidal operations.}
Assume the tensor hypotheses. In the Day convolution category of
Theorem~\ref{thm:glasman} we take the full suboperad on exact
functors $\mathcal B\to\mathcal V$, keeping all operations between
them. On $\mathcal A$ we take the full suboperad on additive functors.
For exact functors $G_1,\ldots,G_r,G$ the space of operations from
$(G_1,\ldots,G_r)$ to $G$ is the space of natural transformations
\[
  \bigotimes_{i=1}^r G_i(M_i)
      \longrightarrow G\Bigl(\bigotimes_{i=1}^r M_i\Bigr)
      \qquad (M_1,\ldots,M_r\in\mathcal B).
\]
This follows by the Kan extension adjunction. Substitution tensors
the inner transformations and applies the outer one to the resulting
tensor products. Indeed, successive Kan extensions compute the
extension along the composite, and tensor in $\mathcal V$ preserves
colimits separately. Thus restriction along the symmetric monoidal
inclusion preserves substitution, symmetries and units, and gives
a map of these operads.

For $r>0$ both sides of the displayed transformation are exact
separately. Fix a slot and regard the other variables as indexing
diagrams in the category of exact functors in that slot. The
equivalence already proved induces an equivalence on these diagram
categories, hence on the space of transformations. Restricting one
slot at a time gives the asserted equivalence of operation spaces.
For $r=0$ both spaces consist of maps from $\unit_{\mathcal V}$ to
$G(\unit_{\mathcal B})$, since $\mathcal A$ contains the unit.

Restriction is therefore an equivalence on colors and on all spaces
of operations. This gives an equivalence of $\infty$-operads. Indeed,
by the operadic Segal condition the mapping space over a map of finite
pointed sets is the product of the operation spaces for its non-basepoint
outputs. Passing to commutative algebras gives the extension
of lax symmetric monoidal functors and their monoidal transformations
by Theorem~\ref{thm:glasman}.

\smallskip
\noindent\emph{Compatibility with autoequivalences.}
Let $\alpha$ and $\beta$ be autoequivalences of $\mathcal B$ and
$\mathcal V$, respectively, with $\alpha$ preserving $\mathcal A$.
The exact functors $\overline V J\alpha$ and $\beta\overline V J$
restrict to $V(\alpha|_{\mathcal A})$ and $\beta V$. Thus any given
equivalence between the latter lifts through restriction, with a
contractible space of choices. The same holds for coherent diagrams
of such equivalences, and for monoidal equivalences when the
autoequivalences are symmetric monoidal.
\end{proof}

We now work in $\Values$ of Definition~\ref{def:values}. The weight
$\wt(z)$ of a label $z$ need not be integral. We single out the
cohomology in degree $\wt(z)$ whenever that degree exists.

\begin{definition}[Truncation at the weight]\label{def:truncation}
For $V\in\Values$, write $\tau_{\le\wt} V$, $\tau_{<\wt}V$,
$\tau_{\ge\wt}V$ for the usual cohomological truncations with the
indicated inequality on the degree at each label. Write $\partial V$
for the family with block $H^{\wt(z)}(V)_z[-\wt(z)]$ if $\wt(z)$ is an
integer and zero otherwise.
\end{definition}

\begin{lemma}\label{lem:boundary}
The diagram $\id\leftarrow\tau_{\le\wt}\to\partial$ lifts to
lax symmetric monoidal functors and monoidal maps. There is a
natural equivalence
\[
   \tau_{\le\wt}V\simeq V\times_{\tau_{\ge\wt}V}\partial V.
\]
The finite values form a thick subcategory of $\Values$.
\end{lemma}

Thus we can use the same truncation to map to the original functor
and to its cohomology at the weight. The pullback describes the
underlying objects of this diagram.

\begin{proof}
We construct the two monoidal maps by adjunction, identify the
fibers in the pullback, and check finiteness on cohomology.

\smallskip
\noindent\emph{The monoidal maps.}
Let $\Values_{\le\wt}$ and $\Values_{=\wt}$ be the full subcategories
where a nonzero $H^i(V)_z$ requires $i\le\wt(z)$ and $i=\wt(z)$,
respectively. Both contain $\Line_0$ and are closed under tensor.
Indeed, for $V,W\in\Values$ we have
\[
 H^n(V\otimes W)_z
   \simeq \bigoplus_{\substack{x+y=z\\ i+j=n}}
          H^i(V)_x\otimes_{\kk} H^j(W)_y .
\]
The map from the right is given by tensoring cycles. It respects
the sum action of $u$ and is an isomorphism since complexes over
$\kk$ split into their cohomology and contractible summands. For
$V,W\in\Values_{\le\wt}$ each nonzero summand satisfies
\[
 i+j\le\wt(x)+\wt(y)=\wt(z),
\]
with equality precisely when both degrees equal their weights.

The inclusion $\Values_{\le\wt}\subset\Values$ has right adjoint
$\tau_{\le\wt}$ by truncation at each label. The tensor of the
counits factors through the truncation of the tensor since its source
lies in $\Values_{\le\wt}$. This defines the lax operations in all
arities, including the unit. They are coherent and the counit is
monoidal, since composition with the counit induces an equivalence
on mapping spaces out of every object of $\Values_{\le\wt}$.

On $\Values_{\le\wt}$ the functor $\tau_{\ge\wt}$ retains only
cohomology in degree $\wt(z)$ at integral weights and vanishes at
the other labels. Thus it lands in $\Values_{=\wt}$, and the
truncation adjunction at each label makes it left adjoint to the
inclusion of this subcategory. For $V,W\in\Values_{\le\wt}$ the
tensor of the two projections therefore induces a map
\[
 \tau_{\ge\wt}(V\otimes W)
    \longrightarrow \tau_{\ge\wt}V\otimes\tau_{\ge\wt}W .
\]
The equality condition above makes this an equivalence, and the unit
is fixed. The same factorization for every arity is coherent, since
precomposition with the projection induces an equivalence of mapping
spaces into any object of $\Values_{=\wt}$. Inverting the comparisons
gives a strong symmetric monoidal functor with monoidal projection.
Composing with $\tau_{\le\wt}$ gives
$\tau_{\ge\wt}\tau_{\le\wt}\simeq\partial$ and the second monoidal
map of the diagram.

\smallskip
\noindent\emph{The pullback.}
Naturality of $\id\to\tau_{\ge\wt}$ gives the square
\[
 \begin{matrix}
 \tau_{\le\wt} V &\longrightarrow& V\\
 \big\downarrow && \big\downarrow\\
 \partial V &\longrightarrow& \tau_{\ge\wt} V .
 \end{matrix}
\]
The bottom arrow is $\tau_{\ge\wt}$ applied to the top one.
The map of vertical fibers is the natural equivalence
$\tau_{<\wt}\tau_{\le\wt}V\to\tau_{<\wt}V$. At an integral weight
$d$ both fibers are the truncation through $d-1$. At a nonintegral
weight $d$ both are the truncation through $\lfloor d\rfloor$.
Thus the square is cartesian.

\smallskip
\noindent\emph{Thickness of finite values.}
The zero object is finite, and shifts and retracts preserve finiteness.
For a map between finite values, the long exact sequence bounds the
cohomology of its cofiber in a finite range and confines the occupied
labels to the union of the two supports. This union meets each compact
set in a finite set. Each cohomology block of the cofiber is an
extension of a kernel by a cokernel of maps between finite-dimensional
blocks. It is finite dimensional, and if powers $u^s$ and $u^t$
annihilate the two ends of the extension, $u^{s+t}$ annihilates
the middle term.
\end{proof}

\section{Suspension of geometric Frobenius}\label{sec:05-frobenius}

We use the places and Tate bases of Set-up~\ref{setup:places} and the
tensor product of Definition~\ref{def:values}. Over $\FF_q$ we put
a copy of each generalized Frobenius eigenspace at every label $z$
with $q^z$ equal to its eigenvalue. We show how extension of the
finite field changes the periods of this \emph{suspension} and
construct the map from the special to the generic stalk in these
coordinates.

We use the comparisons of
\cite[Theorems~5.2.2 and~5.5.3, Corollary~5.5.4 and
Proposition~3.2.3]{cisinski2014} and the adic realization of
\cite[\S\S7.2.4--7.2.25, in particular Proposition~7.2.21 and
Theorem~7.2.24]{cisinski2014}.

\begin{theorem}[Cisinski and D\'eglise]\label{thm:adic}
On noetherian schemes of finite dimension rational $h$-motives
agree with rational Beilinson motives. With $\ell$ invertible the
torsion comparison identifies $h$-motives with $\ZZ/\ell^a$
coefficients with \'etale complexes and the Tate twist with the
Kummer twist. On the excellent schemes used here, completion and
rationalization give a monoidal $\ell$-adic realization on
constructibles compatible with the six operations. Over the fields
and schemes with $\ell$ invertible used below, the completed
constructible comparison is with the classical adic systems.
\end{theorem}

In particular we can take the geometric stalk at each torsion level.
We do this on the open where $\ell$ is invertible, including when the
input is a motive on $\baseS$.

The compatibility with the six operations in Theorem~\ref{thm:adic}
lets us apply \cite[\S\S3.4 and~3.6, Proposition~3.6.1(1--2)]{bondarko2015}
to the Chow weight structure of Theorem~\ref{thm:bondarko}.

\begin{theorem}[Bondarko]\label{thm:adic-weights}
On a finite field, for the \'etale realization compatible with
the motivic operations, Chow bounds $\le b$ and $\ge b$ imply the
corresponding bounds on mixed complexes. At a point this means
that the geometric Frobenius eigenvalues in degree $i$ have weights
$\le i+b$ and $\ge i+b$, respectively. A weight $m$ eigenvalue
has absolute value $q^{m/2}$ for every complex embedding.
\end{theorem}

Thus the absolute value of an eigenvalue determines the real part
of every label we assign to it. We first construct the stalks with
their actions, before passing to labels.

For a group $\Pi$ we write $B\Pi$ for its classifying groupoid.
We retain actions in $\Fun(B\Pi,\operatorname{Perf}(\kk))$, with
$\Pi$ viewed as a discrete group and $\operatorname{Perf}(\kk)$ the
category of perfect complexes. For a geometric point $\bar x$ over
$x$ write $\Pi_{\bar x}$ for the absolute Galois group of the
residue field with this choice of geometric point.

\begin{lemma}\label{lem:frobenius-stalks}
Fix one of the auxiliary primes $\ell$ and put
$X_\ell=\Spec\ZZ[1/\ell]$. Let $X$ be $X_\ell$, $\Spec\QQ$ or
$\Spec\FF_q$ with $\ell$ invertible. Let $x\in X$ and choose
a geometric point $\bar x$ above $x$.
Then the geometric $\ell$-adic stalk extended to $\kk$ gives an
exact strong symmetric monoidal functor
\[
    \Mot(X)\longrightarrow
    \Fun(B\Pi_{\bar x},\operatorname{Perf}(\kk))
\]
compatible with pullback to the point $x$.

For each $p\ne\ell$ the stalks on $X_\ell$ at the chosen geometric points
over $p$ and $\eta$ admit a monoidal specialization from the former to
the latter, equivariant for the decomposition group at $p$.

For each fixed $M\in\Mot(X_\ell)$ the specialization on $M$ is
an equivalence outside a finite set of primes depending on $M$.
\end{lemma}

The action on the source of specialization factors through the Galois
group of the residue field. On the target we retain the full action
of the decomposition group.

\begin{proof}
We construct the map on complexes with torsion coefficients, prove
that the inverse limit of the stalks preserves tensor products, and
then pass to rational motives.

\smallskip
\noindent\emph{Compatible stalks at finite levels.}
Put $R=\ZZ_{(\ell)}$ and $R_n=\ZZ/\ell^n$ for $n\ge1$. For an
integral constructible $h$-motive $M$ with coefficients in $R$, let
$E_n(M)$ be the \'etale complex corresponding to its derived reduction
over $R_n$ by Theorem~\ref{thm:adic}. These are the normalized levels
of the completed realization. They are bounded constructible and
\[
 E_{n+1}(M)\otimes_{R_{n+1}} R_n \simeq E_n(M).
\]

We recall how the comparisons act on the stable categories. In the
Tate spectrum model of Theorem~\ref{thm:cd} and
Proposition~\ref{prop:motivic}, the rational comparison is induced by
extension from smooth schemes to schemes of finite type and
$h$-sheafification. At a torsion level the functor from \'etale
complexes to $h$-motives extends sheaves from the small \'etale site
and then forms the free Tate spectrum in level zero. These functors
are monoidal on the models. Indeed both changes of site take free
sheaves on representables to free sheaves on the same schemes, and
pullback takes the schemes to their base changes. The product
identifications on these generators extend by resolutions and commute
with change of coefficients. Extension from the smooth site and
pullback preserve the reduced multiplicative group defining the Tate
coordinate, hence the free symmetric sequence algebra on it and
the tensor of spectra over this algebra. The free spectrum functor
is monoidal by the free module formula. Deriving on cofibrant inputs
and localizing gives the coherent comparisons.
The rational functor factors through Beilinson localization since
it inverts its defining arrows by Theorem~\ref{thm:adic}. The
comparison functors are equivalences on the indicated enhancements,
since the equivalences on homotopy categories apply to all shifts
and thus to all homotopy groups of mapping spectra. In particular
we can invert the torsion comparison compatibly with reduction and
pullback. This argument for pullback applies also to the generic
point, by base change of the same representables.

The stalk $C_n=E_n(M)_{\bar x}$ is exact in $M$ and preserves derived
tensor products. Indeed one may resolve by sums of free sheaves on
\'etale objects, which are flat and have free stalks. For $X=X_\ell$
and $p\ne\ell$, a pointed \'etale neighborhood of the geometric closed
point receives a unique pointed map from the strict henselization.
Evaluating there at the geometric generic point specified by the
place gives a map on stalks. It commutes with tensor products and
reduction already on sheaves.
The decomposition group transports these lifts compatibly with its
residue action, giving equivariance. Applying the maps on complexes
and localizing gives the monoidal transformation at every level.

\smallskip
\noindent\emph{Perfectness and tensor products.}
Form $C=\lim_n C_n$ in $\Fun(B\Pi_{\bar x},D(\ZZ_\ell))$. For
$n>r\ge1$ tensor the scalar exact sequence with quotient $R_r$
over $R_n$ with $C_n$. By compatibility of the reductions we get
triangles
\[
   C_{n-r}\xrightarrow{\ \ell^r\ } C_n\longrightarrow C_r .
\]
The first arrow is induced by $R_{n-r}\to R_n$, $1\mapsto\ell^r$.
Precomposing it with reduction from $C_n$ gives multiplication by
$\ell^r$. The triangles are compatible in $n$, so their limit
identifies $C\otimes_{\ZZ_\ell}R_r$ with $C_r$. By induction from
$C_1$ all the $C_n$ have finite cohomology groups in a common
bounded range. In each degree the difference of the identity and the
transition shift on the product of these groups is surjective.
Indeed any finite set of the equations can be solved backwards,
and the product is compact. The fiber formula for the limit gives
\[
    H^i(C)=\lim_n H^i(C_n).
\]
Reduction embeds $H^i(C)/\ell$ in $H^i(C_1)$. Lifts of generators
modulo $\ell$ generate $H^i(C)$ over $\ZZ_\ell$. Successively
subtracting combinations of the lifts and dividing by $\ell$ gives
convergent coefficients, since the remainder multiplied by $\ell^n$
vanishes in the $n$th coordinate. Thus $C$ is perfect, since every
finitely generated $\ZZ_\ell$-module has a finite free resolution
of length at most one. For a pair of inputs, the map from the tensor
of the limits to the limit of the levelwise tensors is an equivalence
modulo $\ell$, hence an equivalence. Indeed a perfect cone with
zero reduction has finitely generated cohomology on which $\ell$
is surjective. Expressing generators as $\ell$ times combinations
of themselves gives a relation matrix congruent to the identity
modulo $\ell$, hence invertible. The unit comparison holds by
$\lim_n R_n=\ZZ_\ell$. The tensor maps for any number of inputs
come from the limit projections, giving compatibility with composition,
symmetry and specialization. All limits here are exact and computed
on underlying complexes.

\smallskip
\noindent\emph{Rational stalks and the exceptional primes.}
Extend $C$ by $\ZZ_\ell\to\QQ_\ell\to\kk$. In the rationalization of
Theorem~\ref{thm:adic} (\cite[\S7.2.23]{cisinski2014}), one inverts
$\ell$ on shifted morphism groups of integral constructibles and
splits idempotents. To see the corresponding universal property on
stable categories, replace each integral object in the Ind-category
by its telescope under multiplication by $\ell$. Maps from this
telescope to an object on which $\ell$ is invertible are maps from
the original object, by the limit formula for maps. By compactness
of the original objects in their Ind-category the mapping spectra
between telescopes are therefore the original spectra with $\ell$
inverted. Thus extension of coefficients identifies this full
subcategory of telescopes with the rationalized integral objects,
by testing all shifts. It is stable since a map between telescopes
comes, up to an invertible power of $\ell$, from an integral map,
whose cone gives its cone after localization. An exact functor
inverting $\ell$ factors through the telescopes by extending to
filtered colimits in the Ind-category of its target. Indeed the
extension sends each telescope unit to an equivalence, naturally
also in the functor. Applying this in each variable and then
splitting idempotents gives the tensor functors and the monoidal
map asserted in the lemma.

For an integral input on $X_\ell$, the finitely many cohomology
sheaves of $E_1(M)$ are locally constant on a common nonempty open
by constructibility. On this open specialization is an isomorphism
on these stalk cohomology groups, as one sees by trivializing the
sheaves over the strict henselization. The map on perfect limits is
then an equivalence modulo $\ell$, hence an equivalence. The open
omits only finitely many primes, and the assertion passes to
rationalization and retracts.
\end{proof}

To suspend a stalk we restrict the action to the infinite cyclic
group generated by the chosen Frobenius. We record how to represent
this action on a bounded complex.

\begin{lemma}\label{lem:frobenius-cyclic}
Let $\mathcal R$ be the abelian category of finite-dimensional
$\kk$-spaces with an automorphism and intertwining maps, with
diagonal action on tensor products. Then passage from an automorphism
of a complex to the corresponding action induces an exact symmetric
monoidal equivalence
\[
    D^b(\mathcal R)\xrightarrow{\sim}
           \Fun(B\ZZ,\operatorname{Perf}(\kk)).
\]
\end{lemma}

In particular the automorphism can be treated termwise without
choosing a splitting of a stalk complex into its cohomology.

\begin{proof}
The functor on complexes preserves quasi-isomorphisms and tensor
products. It identifies the hearts for the bounded $t$-structures
and hence the maps of degree one between heart objects, since these
classify extensions. In the target the mapping complex between
$(V,\Phi)$ and $(V',\Phi')$ in the heart is the fiber of
\[
  \Hom_{\kk}(V,V')\longrightarrow\Hom_{\kk}(V,V'),\qquad
                         b\longmapsto \Phi'b\Phi^{-1}-b .
\]
Indeed sections of the mapping local system on the circle $B\ZZ$
are the homotopy equalizer of the identity and transport around
its single edge. Thus there are no maps of degree at least two.

In the source every map $X\to Y[j]$ between heart objects with
$j\ge2$ is a composite of shifted extension classes. In a roof
$X\leftarrow P\to Y[j]$ truncate $P$ to $[-j,0]$, taking cycles
at $0$ and dividing by boundaries at $-j$. The right arrow factors
through $P/P^0$, which represents $\ker(P^0\to X)[1]$. This
reduces the assertion to degree $j-1$. For a first extension
$0\to Z\to B\to X\to0$, every class $Z\to Y[1]$ lifts to
$B\to Y[1]$ in the target by the vanishing in degree two.
It therefore lifts in the source by the degree-one comparison.
Thus two consecutive extension classes have zero composite.
The functor is fully faithful on all shifts of heart objects,
and truncation triangles give full faithfulness and essential
surjectivity on bounded objects.
\end{proof}

\begin{definition}[Suspension]\label{def:suspension}
For $q=p^a$ put
\[
    \Lambda_q=\frac{2\pi\mathrm i}{\log q}\ZZ,\qquad
    \peralg_q=\bigoplus_{\mu\in\Lambda_q}\Line_\mu
\]
with the group algebra multiplication. For a finite-dimensional
$\kk$-space $V$ with automorphism $F$, define its suspension by
\[
 (\Susp_q(V,F))_z=V_{q^z},\qquad
 u=\frac{1}{\log q}\log(q^{-z}F)|_{V_{q^z}} .
\]
On the right the subscript means generalized eigenspace, and the
logarithm of a unipotent operator is the finite series.
The period $\mu$ acts by the identity from label $z$ to $z+\mu$.
We use the same notation for the derived suspension, and for its
composite with geometric $\ell$-adic realization on $\Mot(\FF_q)$.
\end{definition}

The group algebra identifies the copies belonging to the same
eigenvalue. In tensor products over this algebra one may therefore
choose just one logarithm for each eigenvalue.

\begin{proposition}[Finite fields and specialization]\label{prop:periodic}
The suspension on $\Mot(\FF_q)$ is exact strong symmetric monoidal
with target $\Mod_{\peralg_q}(\Values)$. After forgetting the module
structure it is lax symmetric monoidal and has finite values with
$\exp((\log q)\Theta)$ equal on each block to geometric Frobenius.
The twist $(1)$ subtracts one from the labels. Pullback and direct
image for $\FF_{q^a}/\FF_q$ are extension and restriction of scalars
for $\peralg_q\to\peralg_{q^a}$. On pulled back coefficients trace
uses the unnormalized algebra trace. The comparisons respect towers.

All occupied blocks have integral $\wt(z)$. For Chow bounds
$\le b$ and $\ge b$ on a motive over $\FF_q$, the degree $i$ weights
of its suspension are respectively $\le i+b$ and $\ge i+b$.
For a separated scheme of finite type over $\FF_q$ with structural map
$g$ the first bound with $b=0$ applies to $g_!\unit$, and the second
with $b=0$ to $g_*\unit$ when the source is smooth.

For each of the two auxiliary primes there is an exact tensor
functor $\Tgen_\ell$ on $\Mot(\QQ)$ given by the geometric generic stalk
with $\Gabs$-action, extended to $\kk$. For $\ell$ chosen at $p$,
write $T'_p$ for suspension of $\Tgen_\ell$ with the fixed lift of
$\frobg_p$. There is a monoidal specialization
\[
    \stalk_p=\Susp_p i_p^* \longrightarrow T'_p\gen
\]
which is an equivalence for all but finitely many $p$ on each motive.
Before suspension, on $\numobj_F$ it is pullback of functions along
reduction on geometric points and identifies the special functions
with $(\embfun_F\otimes\kk)^{I_p}$, including at ramified primes.
\end{proposition}

The trace normalization makes pullback followed by trace equal to
multiplication by the field degree. The last assertion describes
exactly which generic functions occur at a prime of ramification.

\begin{proof}
We first compute tensor products, change of field and trace for
suspensions. We then read the weight bounds on the blocks and
identify specialization for number rings by its effect on points.

\smallskip
\noindent\emph{The tensor product over the period algebra.}
By Lemmas~\ref{lem:frobenius-stalks} and~\ref{lem:frobenius-cyclic}
we may apply Definition~\ref{def:suspension} to a bounded complex
$V$ with automorphism $\Phi$. The construction is exact on the
heart. Indeed for any short exact sequence the primary projections
are polynomials in the automorphisms obtained from a common
annihilating polynomial.
Thus suspension commutes with cohomology and descends through
quasi-isomorphisms. In each degree only finitely many cosets of
$\Lambda_q$ occur, with finite-dimensional blocks and nilpotent
$u$. This gives finiteness in Definition~\ref{def:values}, since
each coset is discrete and closed. On the block at $z$ we have
\[
   \exp((\log q)\Theta)=q^z\exp((\log q)u)=\Phi
\]
by the inverse polynomial identities for exponential and logarithm
on nilpotent and unipotent operators.

For two actions $(V,\Phi)$ and $(V',\Phi')$ the map on the blocks
$x,y$ is the inclusion
\[
    V_{q^x}\otimes_{\kk}V'_{q^y}
        \longrightarrow (V\otimes_{\kk}V')_{q^{x+y}} .
\]
The logarithm of the unipotent part of the tensor action is the sum
of the two logarithms on the factors. Indeed their extensions to
the tensor product commute and their exponentials multiply to the
unipotent part. The inclusions thus commute with $u$ and are balanced
over $\peralg_q$, since period shifts are identities on vectors.
Choose one label above each eigenvalue occurring in the complex,
using the same label in every degree. Its suspension is the free
$\peralg_q$-module on the family of the chosen blocks with their
operators. The derived relative tensor of two such free modules
is free on the tensor of their generating families.
For each product eigenvalue its generalized space is the direct sum
over all pairs with that product, by primary decomposition on each
factor. Hence the balanced map is an equivalence, including when
several pairs give the same coset. The unit suspends to $\peralg_q$.
All comparisons use the tensor of vectors with the cochain signs,
so they satisfy the unit, symmetry and associativity laws on
complexes. Forgetting the action of $\peralg_q$ gives the lax
structure by the unit $\Line_0\to\peralg_q$ and passage to relative
tensor. By Theorem~\ref{thm:adic} the Tate line comes from roots of
unity, on which geometric Frobenius acts by $q^{-1}$. Multiplication
of $\Phi$ by this scalar replaces $z$ by $z-1$ and leaves $u$
unchanged.

\smallskip
\noindent\emph{Extension and restriction of scalars.}
Let $\rho:\Spec\FF_{q^d}\to\Spec\FF_q$ have degree $d$.
On stalks pullback replaces $\Phi$ by $\Phi^d$. For
$\mu\in\Lambda_{q^d}$ write $e_\mu$ for the period basis element. The map
\[
 \peralg_{q^d}\otimes_{\peralg_q}\Susp_q(V,\Phi)
       \longrightarrow \Susp_{q^d}(V,\Phi^d)
\]
sends $e_\mu\otimes v_z$ for $v_z\in V_{q^z}$ to the same vector
at label $z+\mu$. It respects $u$ because taking the $d$th power
multiplies the unipotent logarithm by $d$ and $\log(q^d)=d\log q$.
It is invertible since $\peralg_{q^d}$ is free over $\peralg_q$ on
representatives of $\Lambda_{q^d}/\Lambda_q$, and the generalized
spaces for $\Phi^d$ are the direct sums for eigenvalues of $\Phi$
with the same $d$th power.

For an action $(V',\Phi')$ over $\FF_{q^d}$ the stalk of $\rho_*$
has the model
\[
   \{\xi\in(V')^{\ZZ}:\xi_{j+d}=\Phi' \xi_j\ (j\in\ZZ)\},
   \qquad (\sigma \xi)_j=\xi_{j+1}.
\]
Indeed the direct image at each torsion level takes the product over
the $d$ sheets of the split cover. Indexing by consecutive powers of
geometric Frobenius gives these sequences, with the counit evaluation
at $0$. This finite product commutes with the limits of
Lemma~\ref{lem:frobenius-stalks}, and Theorem~\ref{thm:adic}
identifies the direct image with the motivic one under realization.

On the suspended sequences evaluation at $0$ identifies the block
at $z$ with $V'_{(q^d)^z}$. In fact put $\lambda=q^z$ and
\[
   N=\frac{\log(\lambda^{-d}\Phi')}{d\log q}
                \quad\text{on }V'_{\lambda^d}.
\]
The inverse sends $v$ to $\xi_j=\lambda^j\exp(j(\log q)N)v$.
This sequence satisfies the displayed relation and $\sigma$ acts
on these sequences by $\lambda\exp((\log q)N)$. Conversely $\sigma^d$
acts componentwise by $\Phi'$, so on the generalized $\lambda$-space
of $\sigma$ the normalized logarithm acts componentwise by $N$.
Evaluating $\sigma^j \xi$ at $0$ recovers the formula for $\xi_j$.
Evaluation respects the periods in $\Lambda_q$ and identifies
the direct image with restriction of scalars. It is the mate
of the pullback comparison, since it is given by the counit.
In particular this identification respects the projection formula.
After adjunction both maps apply the identity on the pulled back
factor and the counit on the direct image.

\smallskip
\noindent\emph{Trace in a tower.}
For pulled back coefficients the unit and trace on stalks are
\[
 v\longmapsto (\Phi^jv)_j,\qquad
 \xi\longmapsto\sum_{j=0}^{d-1}\Phi^{-j}\xi_j .
\]
Indeed after identifying sheet $j$ with the original fiber by
$\Phi^{-j}$ these are the diagonal and the sum, the two adjunction
maps for the split finite \'etale cover. At label $z+\mu$ the
element $e_\mu\otimes v_z$ therefore has entries
$q^{j\mu}\Phi^jv_z$ before trace. The scalar sum is
\[
   \sum_{j=0}^{d-1}q^{j\mu}
     =\begin{cases} d & \mu\in\Lambda_q,\\
                     0 & \mu\in\Lambda_{q^d}\setminus\Lambda_q .
       \end{cases}
\]
This is the action of the algebra trace tensored with the coefficient.
Multiplication by $e_\mu$ permutes the cosets in the free basis,
with no diagonal entries unless $\mu\in\Lambda_q$, when it acts
by the scalar $e_\mu$ on every summand. In particular the trace
after the unit is multiplication by $d$. The trace on the unit is
a map between objects concentrated in degree zero, hence determined
by this calculation. By the projection formula its tensor with the
coefficient gives the trace on pulled back complexes. For successive
degrees $d,e$, indices $j,r$ combine to $j+dr$. Evaluation uses
$(0,0)$, the two trace sums use each index from $0$ to $de-1$ once,
and the pullback comparisons multiply the two period elements.
These rules commute with further composition, proving compatibility
in towers.

\smallskip
\noindent\emph{Weights of the blocks.}
For an eigenvalue $\lambda=q^z$ the weight is
\[
      \wt(z)=\frac{2\log|\lambda|}{\log q}.
\]
Theorem~\ref{thm:adic-weights} now gives both inequalities. It
also gives weight $i$ in degree $i$ on the Chow heart. By
Theorems~\ref{thm:cd}(iii) and~\ref{thm:bondarko} the regular
projective generators with their Tate translations lie in this
heart and generate $\Mot(\FF_q)$ thickly. Integrality persists
under shifts and retracts and under triangles by the long exact
cohomology sequence. This proves it for every occupied block.

For affine source, $g$ factors as a closed immersion into affine
space and a smooth projection. Theorem~\ref{thm:bondarko} gives
the upper bound zero first for $g^*\unit$ and then for
$g_!g^*\unit$. For a finite affine cover remove one member.
The closed complement has a cover by fewer affines, and the
localization triangle of Theorem~\ref{thm:cd}(i) expresses
$g_!\unit$ as an extension of the compactly supported terms for
the two pieces. This gives the bound by induction, since the upper
weight class is extension closed. Indeed it is the left orthogonal
to weights $\ge1$, as the weight decomposition of any object in
that orthogonal exhibits it as a retract of its term of weights
$\le0$. For smooth source the unit belongs to the Chow heart by
regularity, and $g_*$ preserves the lower bound by
Theorem~\ref{thm:bondarko}.

\smallskip
\noindent\emph{Specialization at a prime.}
Take $\Tgen_\ell$ to be the functor of
Lemma~\ref{lem:frobenius-stalks} at the geometric point of
$\Spec\QQ$. For a motive on $\baseS$ restrict to
$\Spec\ZZ[1/\ell]$. Compatibility with pullback identifies the
two stalks of the lemma with the geometric realization of $i_p^*$
and with $\Tgen_\ell\gen$ for $p\ne\ell$. Restricting the actions
along the chosen lift of $\frobg_p$ and suspending gives the
monoidal map $\stalk_p\to T'_p\gen$. The union of the two finite
exceptional sets in the lemma is finite, and at each prime we
use an auxiliary prime different from it.

For a finite map to $\baseS$ the stalks of the direct image of
the unit are functions on the geometric fibers in degree zero.
Indeed proper base change in Theorems~\ref{thm:cd}(i)
and~\ref{thm:adic} reduces this at each torsion level to a finite
scheme over an algebraically closed field. Each local factor
is strictly henselian of dimension zero, so every \'etale cover
has a section there. Over the strict henselization at $p$ the
finite algebra splits into local factors indexed by the geometric
special points, by lifting the idempotents of the closed fiber.
The characteristic function of such a factor restricts to the
characteristic function of all geometric generic points reducing
to its special point. Thus specialization is pullback by reduction,
also after passage to $\kk$.

\smallskip
\noindent\emph{The fibers of reduction for a number ring.}
Let $B$ be the strict henselization of $\ZZ_{(p)}$ inside $\QQbar$
at our place. Each local factor of $\integers_F\otimes_{\ZZ} B$
is a domain. Indeed the local ring at its closed point is the
filtered union of the corresponding local rings after base change
to pointed \'etale neighborhoods. These rings are essentially
\'etale over the discrete valuation ring of $\integers_F$ at the
underlying prime. They are discrete valuation rings, since the old
uniformizer is a nonzero divisor generating the maximal ideal. The
transition maps are flat and local, hence injective. Each factor
after inverting $p$ is therefore a finite field extension of
$\operatorname{Frac}(B)$.
The embeddings of this field in $\QQbar$ over $\operatorname{Frac}(B)$
give exactly the geometric generic points reducing to the given
special point. They form a single nonempty orbit under
$\Gal(\QQbar/\operatorname{Frac}(B))$.

This group lies in $I_p$. Indeed for any algebraic integer
$\alpha\in\QQbar$ the finite domain $B[\alpha]$ is local by
henselianity, with residue field $\overline{\FF}_p$. Reduction
and reduction after any automorphism fixing $B$ agree on it,
since both induce the specified residue map on $B$. Thus these
automorphisms preserve the place and act trivially on residues.
Conversely inertia preserves every fiber of reduction by definition.
The transitivity just proved shows that each fiber is one inertia
orbit. Pullback therefore identifies the special functions for
$\numobj_F$ with $(\embfun_F\otimes\kk)^{I_p}$, equivariantly for
the chosen Frobenius, with no restriction on ramification.
\end{proof}

\section{Truncation at a finite prime}\label{sec:06-truncation}

We retain the suspension of Definition~\ref{def:suspension}.
At a prime $p$, cohomology with support in the special fiber maps
to the cohomology of the fiber. For motives of Chow weight zero
near $p$, the two groups satisfy opposite bounds at each label.
We use these bounds to realize the image on regular projective
generators by an exact functor and to prove its self-duality.

\begin{lemma}\label{lem:truncation-bounds}
Let $M\in\Mot(\baseS)$ have Chow weight zero on an open neighborhood
of $p$. Then for every $z\in\CC$ and $i\in\ZZ$,
\[
  H^i(\stalk_p(M))_z=0\quad\text{if }i<\wt(z),\qquad
  H^i(\Susp_p i_p^!M)_z=0\quad\text{if }i>\wt(z).
\]
\end{lemma}

Thus the only possible common degree at $z$ is the degree selected
by $\partial$ in Definition~\ref{def:truncation}.

\begin{proof}
Factor $i_p$ through the given open. The two inverse images along
the open immersion agree by Theorem~\ref{thm:cd}\textup{(i)}.
For the closed immersion into the open, ordinary pullback preserves
the upper Chow bound zero and exceptional pullback preserves the
lower bound zero by Theorem~\ref{thm:bondarko}. In degree $i$,
Proposition~\ref{prop:periodic} therefore bounds the weights of the
first value by $i$ from above and those of the second by $i$ from below.
\end{proof}

\begin{proposition}[The local triangle]\label{prop:local}
There is an exact lax symmetric monoidal functor
$\linkfun_p:\Mot(\QQ)\to\Values$ and a natural triangle
\[
  \costalk_p=\Susp_p i_p^! \longrightarrow
  \stalk_p \longrightarrow \linkfun_p\gen,\qquad
  \linkfun_p\gen\simeq \Susp_p i_p^*j_{p*}j_p^* .
\]
The second map is monoidal. Specialization in
Proposition~\ref{prop:periodic} factors through a monoidal map
$\linkfun_p\to T'_p$. The three functors in the triangle have
finite values with integral weights and commute with $\Tt{a}$.
Over $\baseS$ we have
$\costalk_p\simeq\stalk_p^\#$, and the first map is self-adjoint.
For $X\in\Heart$ the map
$\partial\linkfun_p(X)\to\partial T'_p(X)$ is an equivalence
for almost all $p$. For $X=\gen\numobj_F$, at every prime,
$\partial\linkfun_p(X)$ identifies via $\stalk_p(\numobj_F)$
with the suspension on the inertia invariants in
$\embfun_F\otimes\kk$, in degree zero. The map to $\partial T'_p(X)$
is induced by inclusion of the invariants.
\end{proposition}

The third term depends only on the generic motive. Wherever
specialization is injective on cohomology, the first map of the
triangle must vanish on cohomology.

\begin{proof}
We descend the third term by localization, identify the transpose
of the first map by evaluation, and use specialization to compute
the comparison in degree $\wt(z)$.

\emph{Descent to the generic point.}
For $M\in\Mot(\baseS)$ apply $\Susp_p i_p^*$ to the localization triangle
\[
  i_{p*}i_p^!M\longrightarrow M\longrightarrow j_{p*}j_p^*M
\]
of Proposition~\ref{prop:motivic}. The first term becomes
$\costalk_p(M)$ since $i_p^*i_{p*}\simeq\id$. The third functor kills
$i_{r*}\Mot(\FF_r)$ for every prime $r$. For $r=p$ this follows
from $j_p^*i_{p*}=0$. For $r\ne p$ both inverse images at $p$ vanish
on $i_{r*}$ by disjointness, so the assertion follows from the triangle.
An arrow invertible on a nonempty open has cofiber supported on its
finite complement. By localization this cofiber is a sum of such
closed direct images. Thus the third functor descends along $\gen$
by Proposition~\ref{prop:motivic}, giving $\linkfun_p$.
The descent is exact. Indeed, by continuity in
Theorem~\ref{thm:cd}\textup{(iii)}, any arrow over $\QQ$ is represented
on a nonempty open. Direct image from this open lifts its cofiber
diagram to $\baseS$, where the third functor is exact.

The right adjoint $j_{p*}$ is lax symmetric monoidal and the
adjunction unit is monoidal. With Proposition~\ref{prop:periodic}
this gives the lax structure and the monoidal second map, since
$\gen$ is a symmetric monoidal localization. Apply specialization
to $j_{p*}j_p^*M$ to obtain
\[
  \linkfun_p\gen M\longrightarrow T'_p\gen j_{p*}j_p^*M
       \simeq T'_p\gen M .
\]
The equivalence is inverse to the one induced by the unit. Hence
this monoidal map descends to $\linkfun_p\to T'_p$, and naturality
for the unit gives the required factorization.
Finiteness and integrality follow from Proposition~\ref{prop:periodic}
on the three inputs over $\FF_p$. Tensoring by a Tate twist commutes
with $i_p^!$ and $j_{p*}$ by adjunction and invertibility of the twist.
Together with the translation formula for $\Susp_p$ this proves
compatibility with $\Tt{a}$. For $\linkfun_p$ the comparison is
multiplication by the image of the translated unit, since for
$j_{p*}$ this multiplication is the projection formula for the twist.

\emph{The pairing of the first two terms.}
There are natural identifications
\[
  i_p^!M\simeq [i_p^*\VD_\baseS M,i_p^!\unit_\baseS]_{\FF_p},
  \qquad i_p^!\unit_\baseS\simeq\unit_{\FF_p}\Tt{-1}.
\]
Indeed, maps from $N\in\Mot(\FF_p)$ into either side of the first
identification are maps from $i_{p*}N\otimes\VD_\baseS M$ into
$\unit_\baseS$, by adjunction, the projection formula and biduality.
The second identification is absolute purity
(Theorem~\ref{thm:cd}\textup{(ii)}).

Every object of $\Mot(\FF_p)$ is tensor dualizable. For a smooth
projective $v:Z\to\Spec\FF_p$ of pure relative dimension $e$ and
$N\in\Mot(\FF_p)$, adjunction, smooth purity and the projection formula
give
\[
  [v_*\unit_Z,N]_{\FF_p}\simeq v_*v^!N
     \simeq (v_*\unit_Z\Tt{e})\otimes N .
\]
This makes the canonical tensor comparison an equivalence. The
criterion passes to shifts, cones and retracts by exactness, and Tate
twists are invertible. Since the field is perfect, the regular
projective generators of Theorem~\ref{thm:cd}\textup{(iii)} are
smooth, and we may separate their components by dimension.

Suspend evaluation and follow it by projection to the zero period
\[
  \stalk_p(\VD_\baseS M)\otimes\costalk_p(M)
       \longrightarrow\peralg_p\Tt{-1}
       \longrightarrow\dualline .
\]
By adjunction over $\kk$ this gives a map $\costalk_p\to\stalk_p^\#$.
The target line forces the labels to sum to one, and the tensor
action of $u$ gives the negative transpose on the dual. By
Proposition~\ref{prop:periodic}, suspension preserves tensor duals
over $\peralg_p$. On geometric cohomology, the twisted
dual pairs the generalized $p^z$-eigenspace in degree $i$ perfectly
with the generalized $p^{1-z}$-eigenspace in degree $2-i$. Among
the labels of the latter space, projection to period zero pairs
exactly $1-z$ with $z$, by Definition~\ref{def:suspension}. This
gives an equivalence in every block, compatible with biduality by
the cochain symmetry.

Before suspension, pair $i_p^!M$ with $i_p^!\VD_\baseS M$ by applying
the map from exceptional to ordinary pullback to either factor.
By the projection formula both pairings are adjoint to
\[
  i_{p*}i_p^!M\otimes i_{p*}i_p^!\VD_\baseS M
     \longrightarrow M\otimes\VD_\baseS M
     \longrightarrow\unit_\baseS ,
\]
with the two counits followed by evaluation. This identifies the
first map in the triangle with its transpose.

\emph{Comparison in the boundary degree.}
Suppose $M$ has Chow weight zero near $p$ and specialization on $M$
is injective on cohomology. By the factorization, so is the map
$\stalk_p(M)\to\linkfun_p(\gen M)$. At a label $z$ of integral weight
and $i=\wt(z)$, Lemma~\ref{lem:truncation-bounds} gives
$H^{i+1}(\costalk_p(M))_z=0$. The exact sequence therefore gives
\[
  \partial\stalk_p(M)\xrightarrow{\sim}\partial\linkfun_p(\gen M).
\]
For $X\in\Heart$ take as $M$ the corresponding sum of translates of
direct images of units on projective closures over $\baseS$. Proper
base change gives $\gen M\simeq X$. The nonsmooth loci have closed
images missing the generic point, so these closures are smooth over
a common nonempty open. There $M$ has Chow weight zero by
Theorem~\ref{thm:bondarko}. Specialization is an equivalence for
almost all $p$ by Proposition~\ref{prop:periodic}, proving the first
comparison.

For $M=\numobj_F$ the source $\Spec\integers_F$ is regular and
$f_F$ is finite, so $M$ has Chow weight zero over all of $\baseS$.
By Proposition~\ref{prop:periodic} specialization is the suspension
of the inclusion of inertia invariants, hence injective on cohomology
even at ramified primes. Both permutation functions and their
invariants are in degree zero with Frobenius of finite order, hence
all their labels have weight zero. Thus $\partial$ retains these
values in full, proving the assertion at every prime.
\end{proof}

We truncate on $\Heart$ before extending to all generic motives.
This subcategory is negative and thickly generates $\Mot(\QQ)$ by
Proposition~\ref{prop:chow}, and the truncation arrow of
Definition~\ref{def:truncation} is additive there.

\begin{definition}[The local contribution]\label{def:local}
Extend $\tau_{<\wt}\linkfun_p|_{\Heart}\to\linkfun_p|_{\Heart}$
by Proposition~\ref{prop:extension} to an arrow
$\lowfun_p\to\linkfun_p$ on $\Mot(\QQ)$. Define
\[
  \highfun_p=\cofib(\lowfun_p\to\linkfun_p),\qquad
  \locfun_p=\fib(\stalk_p\to\highfun_p\gen),\qquad
  \locfun=\bigoplus_p\locfun_p .
\]
\end{definition}

\begin{lemma}\label{lem:truncation-complement}
Let $\iota_p:\lowfun_p\gen\to\linkfun_p\gen$ be the arrow of
Definition~\ref{def:local} after generic restriction. Let
$\varepsilon_p:\linkfun_p\gen\xrightarrow{\sim}(\linkfun_p\gen)^\#[1]$
be the comparison of cofibers given by self-adjointness of the first
map in Proposition~\ref{prop:local}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The functors $\lowfun_p$ and $\highfun_p$ are exact with finite
values and commute with $\Tt{a}$.
\item The space of natural transformations from $\lowfun_p\gen$
to $\highfun_p\gen$ is contractible.
\item The composite $\iota_p^\#[1]\circ\varepsilon_p$ factors through
the quotient $\linkfun_p\gen\to\highfun_p\gen$ by an equivalence
\[
  \highfun_p\gen\xrightarrow{\sim}(\lowfun_p\gen)^\#[1].
\]
The space of such factorizations is contractible.
\end{enumerate}
\end{lemma}

The shift by one comes from dualizing the local triangle. It makes
the reflected strict inequality complementary to the original one.

\begin{proof}
We check translations on the generators and then compare the two
degree ranges there under duality.

\emph{Exactness and translations.}
By Proposition~\ref{prop:extension} and Definition~\ref{def:local},
both functors are exact, with restrictions to $\Heart$ given by
$\tau_{<\wt}\linkfun_p$ and $\tau_{\ge\wt}\linkfun_p$, respectively.
These have finite values with integral weights by
Proposition~\ref{prop:local}. Both properties pass to the thick
closure by Lemma~\ref{lem:boundary} and the cohomology exact sequence
at each label. Translation by $\Tt{a}$ subtracts $2a$ from both
the degree and the weight. Thus it preserves the truncation arrow
on $\Heart$, and Proposition~\ref{prop:extension} gives the same
compatibility for the extension and its cofiber.

\emph{The complementary degrees.}
Dualizing the local triangle gives
\[
  (\linkfun_p\gen)^\#\longrightarrow\stalk_p^\#
       \longrightarrow\costalk_p^\# .
\]
The second arrow identifies with $\costalk_p\to\stalk_p$, so its
cofiber gives the comparison $\varepsilon_p$.
Precomposition by $\gen$ is fully faithful by
Proposition~\ref{prop:motivic}. Moreover
$\gen\VD_\baseS\simeq\VD_\QQ\gen$, so $(\lowfun_p\gen)^\#[1]$
is pulled back from $(\dualval\lowfun_p\VD_\QQ)[1]$, and likewise
for $\linkfun_p$. Thus all the maps in question descend, and their
spaces are computed on $\Heart$ by Proposition~\ref{prop:extension}.

Fix a label $z$ of integral weight. On $\Heart$ the source
$\lowfun_p$ has degrees $<\wt(z)$ at $z$, and $\highfun_p$ has
degrees $\ge\wt(z)$. The latter bound holds also for
$(\dualval\lowfun_p\VD_\QQ)[1]$. Indeed $\VD_\QQ$ preserves $\Heart$
by Proposition~\ref{prop:chow}, and a degree $j$ at $1-z$ gives
degree $1-j$ at $z$, with
\[
  j<\wt(1-z)=2-\wt(z)
     \quad\Longleftrightarrow\quad 1-j\ge\wt(z).
\]
At nonintegral weights all these blocks vanish. For any two inputs
in $\Heart$ the mapping space from the first functor's value to
either of the other values is therefore contractible by the
cohomological $t$-structure, label by label. The spaces of natural
transformations are limits of these mapping spaces. This proves
\textup{(ii)} and gives a contractible space of nullhomotopies of
$\iota_p^\#[1]\circ\varepsilon_p\circ\iota_p$.

The resulting factorization through the cofiber is an equivalence.
On $\Heart$, dualizing the inclusion in degrees $j<2-\wt(z)$ and
shifting by one gives an isomorphism on cohomology in every degree
$\ge\wt(z)$ at $z$. This is precisely the range retained by the
quotient, and both sides vanish below it. Exact extension gives
\textup{(iii)} on all inputs.
\end{proof}

\begin{theorem}[Local purity and duality]\label{thm:local}
The $\locfun_p$ are exact with finite values and commute with
$\Tt{a}$. On each motive only finitely many $\locfun_p$ are nonzero.
For $M=g_*\unit_Y\Tt{a}$ with $Y$ regular and $g:Y\to\baseS$
projective,
\[
 H^i\locfun_p(M)=
 \im\bigl(H^i\costalk_p(M)\to H^i\stalk_p(M)\bigr)
 \quad\text{is pure of weight }i.
\]
For every number field $F$, $\locfun_p(\numobj_F)=0$.
The composite $\locfun_p i_{p*}$ is $\Susp_p$, and
$\locfun_p i_{r*}=0$ for distinct primes $p,r$.

Restriction to $i_{p*}\Mot(\FF_p)$ gives an equivalence on the
space of natural transformations from $\locfun_p^\#$ to $\locfun_p$.
There is a self-adjoint equivalence
$t_p:\locfun_p^\#\xrightarrow{\sim}\locfun_p$ whose inverse on this
subcategory is the pairing given by evaluation into
$i_p^!\unit_\baseS\simeq\unit_{\FF_p}\Tt{-1}$, suspension and
projection to the zero period of the translated unit, multiplied
by $\log p$. Write $t_{\rm loc}=\bigoplus_p t_p$.
\end{theorem}

The image description concerns individual cohomology groups.
The restriction assertion determines the duality on the exact
functor itself from the pairing on the closed point.

\begin{proof}
We use two triangles to compute the image and its support. We then
dualize one triangle and use the complementary truncation to recover
the other. Finally we prove the restriction assertion and normalize
the pairing.

\emph{The two triangles.}
Definition~\ref{def:local} gives a pullback
\[
  \locfun_p\simeq
     \stalk_p\times_{\linkfun_p\gen}\lowfun_p\gen .
\]
Together with Proposition~\ref{prop:local} it gives triangles
\[
  \costalk_p\longrightarrow\locfun_p\longrightarrow\lowfun_p\gen,
  \qquad
  \locfun_p\longrightarrow\stalk_p\longrightarrow\highfun_p\gen .
\]
The composite $\costalk_p\to\locfun_p\to\stalk_p$ is the original
map. Exactness, finiteness and compatibility with $\Tt{a}$ follow
from the second triangle, Lemma~\ref{lem:truncation-complement}
and Lemma~\ref{lem:boundary}. Since $\gen i_{r*}=0$, the same
triangle identifies $\locfun_p i_{r*}$ with $\Susp_p i_p^*i_{r*}$.
This is $\Susp_p$ for $r=p$ and zero otherwise.

\emph{Purity and the image.}
For the indicated $M=g_*\unit_Y\Tt{a}$, Theorem~\ref{thm:bondarko}
gives Chow weight zero and Proposition~\ref{prop:chow} gives
$\gen M\in\Heart$. At label $z$, Lemma~\ref{lem:truncation-bounds}
puts $\costalk_p(M)$ in degrees $\le\wt(z)$ and $\stalk_p(M)$ in
degrees $\ge\wt(z)$. On $\gen M$ the two truncations have degrees
$<\wt(z)$ and $\ge\wt(z)$, respectively. Thus the first triangle
puts $\locfun_p(M)$ in degrees $\le\wt(z)$ and the second puts it
in degrees $\ge\wt(z)$. In degree $i=\wt(z)$ their exact sequences give
\[
  H^i(\costalk_p(M))_z\twoheadrightarrow H^i(\locfun_p(M))_z
     \hookrightarrow H^i(\stalk_p(M))_z .
\]
In every other degree the image is zero by the same bounds. This
proves the claimed identification and purity.

\emph{Finiteness of the support.}
Whenever specialization on $M$ is injective on cohomology, the map
$\stalk_p(M)\to\linkfun_p(\gen M)$ is injective on cohomology by
Proposition~\ref{prop:local}. The image just computed is then zero.
By Proposition~\ref{prop:periodic} this holds for almost all $p$
on each regular projective generator, and for every $p$ on
$\numobj_F$. The objects with only finitely many nonzero
$\locfun_p$ form a thick subcategory by exactness. Hence
Theorem~\ref{thm:cd}\textup{(iii)} gives finite support on every
motive.

\emph{Duality of the fiber.}
The pullback gives a map from the first triangle to the local
triangle, with identity on $\costalk_p$. Dualizing and rotating both
rows gives the diagram
\[
\begin{array}{ccccc}
 \stalk_p^\# &\longrightarrow& \costalk_p^\#
     &\longrightarrow&(\linkfun_p\gen)^\#[1]\\
 \downarrow && \Vert && \downarrow{\scriptstyle\iota_p^\#[1]}\\
 \locfun_p^\# &\longrightarrow& \costalk_p^\#
     &\longrightarrow&(\lowfun_p\gen)^\#[1] .
\end{array}
\]
Here $\iota_p$ is the arrow of Lemma~\ref{lem:truncation-complement}.
Identify the top row with the local triangle by the pairings of
Proposition~\ref{prop:local} and the cofiber comparison
$\varepsilon_p$ of the lemma. By part \textup{(iii)} of that lemma,
the last map in the bottom row then identifies with
$\stalk_p\to\highfun_p\gen$. Taking fibers gives an equivalence
$t_p^0:\locfun_p^\#\xrightarrow{\sim}\locfun_p$ over $\stalk_p$.

\emph{Restriction of transformations.}
Write $\operatorname{Nat}$ for the space of natural transformations.
For any $E:\Mot(\baseS)\to\Values$ restriction induces
\[
  \operatorname{Nat}(E,\stalk_p)
      \simeq\operatorname{Nat}(E i_{p*},\Susp_p).
\]
Indeed, for $P\in\Mot(\baseS)$ apply a transformation on the right
to $i_p^*P$ after the map $E(P)\to E(i_{p*}i_p^*P)$ induced by the unit.
Naturality for the unit and $i_p^*i_{p*}\simeq\id$ give the two
inverse homotopies.

The two bidualities make $(-)^\#$ an involutive anti-equivalence
on functors with finite values, reversing shifts. Hence
Lemma~\ref{lem:truncation-complement}\textup{(iii)} gives
\[
  \operatorname{Nat}(\locfun_p^\#,\highfun_p\gen)
     \simeq\operatorname{Nat}((\lowfun_p\gen)[-1],\locfun_p).
\]
Apply $\operatorname{Nat}((\lowfun_p\gen)[-1],-)$ to the triangle
\[
  (\highfun_p\gen)[-1]\longrightarrow\locfun_p\longrightarrow\stalk_p .
\]
The space for the first term is contractible by canceling the shifts
and applying Lemma~\ref{lem:truncation-complement}\textup{(ii)}.
The space for the third term is contractible by the unit calculation
since $\gen i_{p*}=0$. Thus the middle space is contractible as well.
The defining fiber of $\locfun_p$ now gives equivalences
\[
  \operatorname{Nat}(\locfun_p^\#,\locfun_p)
     \xrightarrow{\sim}\operatorname{Nat}(\locfun_p^\#,\stalk_p)
     \xrightarrow{\sim}\operatorname{Nat}(\locfun_p^\# i_{p*},\Susp_p).
\]
Their composite is the asserted restriction since $i_{p*}$ is fully
faithful and $\locfun_p\to\stalk_p$ is an equivalence there.

\emph{Self-adjointness and normalization.}
For $N\in\Mot(\FF_p)$, adjunction and the projection formula give
\[
  \VD_\baseS i_{p*}N\simeq i_{p*}[N,i_p^!\unit_\baseS]_{\FF_p}.
\]
On these supported inputs both maps
$\costalk_p\to\locfun_p\to\stalk_p$ are the canonical identifications
with $\Susp_p$. Thus in the dual diagram the inverse of $t_p^0$ on
the closed point is the suspended evaluation followed by projection
to the zero period, as in Proposition~\ref{prop:local}. This pairing
agrees with its transpose under biduality by the cochain symmetry
and the even shift in $\dualline$. The restriction equivalence
therefore identifies $t_p^0$ with its transpose on all motives.
Taking $t_p=(\log p)^{-1}t_p^0$ gives the stated inverse pairing.
Finite support on each motive and its dual identifies the sum of
these equivalences with a self-adjoint equivalence
$\locfun^\#\simeq\locfun$.
\end{proof}

\section{Artin summands and Tate vectors}\label{sec:07-nori}

We retain the notation of Section~\ref{sec:02-notation} and work over
$\QQ$. To compare classes at different primes we need a common
space of generic classes. We lift the real Betti fiber of a Nori
motive to a mixed Hodge structure with geometric conjugation.
We then extract the Tate vectors
of each weight. On finite \'etale schemes these vectors are the
functions constant on each Galois orbit.

We use the Nori realization and the universal comparison at the
quasi-projective point $\Spec\QQ$
\cite[\S\S1.1--3, Proposition~3.20, Corollary~3.21, Theorems~4.1
and~4.5, Proposition~4.9 and Corollary~4.20]{tubach2025}.
For the abelian factorization and the weight filtration we use
\cite[\S1, Proposition~2.11, Corollary~6.16, Proposition~6.17 and
Theorem~6.24]{ivorra2023}, with the semisimplicity theorem
\cite[\S10.2, Theorem~10.2.7]{huber2025}.

\begin{theorem}[Nori realization at a point]\label{thm:nori-input}
Over $\QQ$ with its fixed embedding in $\CC$ there is an exact
symmetric monoidal realization
\[
       \nu:\Mot(\QQ)\longrightarrow D^b(\Nori)
\]
into the bounded derived category of rational mixed Nori motives.
It is the restriction of a realization compatible with the six
operations. The heart has faithful exact Betti and $\ell$-adic fiber
functors with the tensor comparisons. The Betti composite computes
usual rational Betti realization, and $H^0\nu$ is the universal
abelian factorization of degree-zero Betti cohomology. In particular
$\Nori$ is obtained from the Freyd category of the motivic homotopy
category by the Serre kernel of the extended degree-zero Betti functor.

The weight filtration is finite, exact and strict, with semisimple
pure subcategories. On a motive of Chow weights $\ge b$
\textup{(}respectively $\le b$\textup{)}, $H^i\nu$ has weights
$\ge i+b$ \textup{(}respectively $\le i+b$\textup{)}.
\end{theorem}

The universal property lets us construct the lift on degree-zero
cohomology of motives. To keep track of conjugation we use the
logarithmic complex over $\CC$ of
\cite[\S\S2--4, (5), Proposition~4.2, Proposition~6.1, (30) and
the proof of Lemma~6.3]{bunke2018}.

\begin{theorem}[Bunke, Nikolaus and Tamme]\label{thm:log-input}
The localization of real mixed Hodge complexes is symmetric
monoidally equivalent to the bounded derived category of real mixed
Hodge structures. On motivic spectra over $\CC$ there is a
colimit-preserving symmetric monoidal realization into its
Ind-completion, preserving compact objects. On smooth suspension
generators it gives the dual of the complex of real forms with
logarithmic singularities at infinity, with its weight and Hodge
filtrations, computing real cohomology with its mixed Hodge structure.
The reduced projective line goes to $\RR(1)[2]$. A symmetric
monoidal colimit-preserving functor from motivic spectra over $\CC$
to a pointed presentably symmetric monoidal target is determined
fully faithfully by restriction to smooth pointed generators.
\end{theorem}

The restriction assertion lets us compare realizations on smooth
schemes with all their pullbacks. In particular we can compare the
logarithmic complex of a variety with that of its conjugate before
passing to motives over $\QQ$.

\begin{proposition}[Real structure and Artin objects]\label{prop:nori}
There is a faithful exact symmetric tensor functor $B$ from $\Nori$
to real mixed Hodge structures with a real linear involution $\CL$
preserving $W$ and exchanging the Hodge filtration and its conjugate.
Its underlying vector space is Betti realization extended to $\RR$.
It carries $W$ to the Hodge-theoretic weights. The tensor on $\Nori$
is exact in each argument with weights given by convolution, and
$\QQ(a)$ is pure of weight $-2a$. Fix compatible generators $e_a$
of $B\QQ(a)=\RR(a)$ by powers of a generator $e_1$. Then
$\CL e_a=(-1)^a e_a$.

Write $R_{\log}$ for the logarithmic realization after base change
to $\CC$ and passage to rational Beilinson motives. There is a
natural identification
$B(H^0\nu M)\simeq H^0 R_{\log}M$
with geometric conjugation, compatible with cohomological
K\"unneth components and twists.

For a finite \'etale scheme over $\QQ$, its proper cohomological
motive realizes under $\nu$ in degree zero and weight zero.
Its Betti space consists of functions on the geometric points,
of type $(0,0)$, with $\CL$ permuting the points. These objects
and their summands give a full tensor subcategory of $\Nori$
equivalent to rational representations of $\Gabs$ of finite image.
We call them Artin objects.
\end{proposition}

Applying the comparison to $M[i]$ identifies the Hodge structure
and involution on each $H^i\nu M$. On a finite \'etale scheme this
involution is the action of the chosen element $\CL\in\Gabs$.

\begin{proof}
We compare the two Betti fibers on motivic spectra and construct
conjugation there. We then descend to the Nori heart, check tensor
products and weights, and compute the morphisms between finite
\'etale objects.

\smallskip
\noindent\emph{The Betti comparison.}
Write $\beta$ for the rational Betti fiber of $\Nori$ and its
termwise extension to complexes.
Let $R_{\CC}$ be the realization of Theorem~\ref{thm:log-input}.
It factors through the rational plus summand. Indeed the target is
rational, and the plus projector selects the sign $-1$ for the
switch on $(\mathbb G_m,1)^{\wedge 2}$. The cover by two affine
lines identifies the reduced projective line with
$\Sigma(\mathbb G_m,1)$. Thus $(\mathbb G_m,1)$ goes to
$\RR(1)[1]$, on whose tensor square the switch acts by $-1$.
Theorems~\ref{thm:plus} and~\ref{thm:cd} give the factor through
rational Beilinson motives. Base change preserves the smooth
generators and their twists, and $R_{\CC}$ preserves compact objects.
This gives $R_{\log}$ on $\Mot(\QQ)$ with values in the bounded derived
category of real mixed Hodge structures.

After forgetting the filtrations we claim a natural tensor equivalence
\[
              (\beta\nu M)\otimes_{\QQ}\RR \simeq R_{\log}M .
\]
By Theorem~\ref{thm:nori-input} the left side is ordinary Betti
realization with real coefficients. Ordinary Betti realization uses
the colimit-preserving tensor functor on motivic spectra induced by
chains on complex points. Taking complex points for our embedding
factors through base change to $\CC$, and scalar extension commutes
with chains. We can therefore make the comparison over $\CC$.

For a smooth complex variety $Y$ put $Y^{\rm an}=Y(\CC)$.
On the suspension of $Y$ with disjoint basepoint the dual Betti
complex is $R\Gamma(Y^{\rm an},\RR)$. Indeed singular cochains
compute these sections by the local resolution on balls and
subdivision of singular chains. Write $A_{\log}(Y)$ for the
logarithmic complex and $\mathcal{A}^{\bullet}$ for the sheaf of
smooth real forms. On underlying real complexes the maps
\[
 A_{\log}(Y) \longrightarrow \Gamma(Y^{\rm an},\mathcal{A}^{\bullet})
 \longrightarrow R\Gamma(Y^{\rm an},\mathcal{A}^{\bullet})
 \longleftarrow R\Gamma(Y^{\rm an},\RR)
\]
are equivalences. The last two follow from partitions of unity and
contraction on balls. The first is the logarithmic computation of
real cohomology in Theorem~\ref{thm:log-input}. The inclusions and
the natural map from sections to derived sections commute with
pullback and multiplication. Thus they compare the exterior products
as maps of lax symmetric monoidal functors. The complexes are perfect by the
finite-dimensional bounded Hodge realization. Dualizing gives the
tensor comparison on smooth suspensions. For a chosen point we take
the cofiber of the map from the unit. Fully faithful restriction now
gives the claimed comparison on spectra, hence on motives.

\smallskip
\noindent\emph{Geometric conjugation.}
Let $\sigma$ be conjugation of the base field $\CC$ and $J$ the
tensor involution replacing the Hodge filtration $F$ by $\overline F$
on the same real space. The antiholomorphic map from $Y^{\rm an}$ to
$(Y^\sigma)^{\rm an}$ pulls logarithmic forms back to logarithmic
forms. Indeed we can conjugate the compactification and its normal
crossing boundary. Pullback preserves logarithmic order and hence
the weight filtration with its d\'ecalage. It interchanges holomorphic
and antiholomorphic factors, so exchanges $F$ and $\overline F$.
This comparison commutes with the preceding maps of real complexes,
with pullback and with exterior products. Applying it twice gives
the identity.

On duals we thus have $R_{\CC}\sigma^*\simeq J R_{\CC}$ on smooth
generators. Theorem~\ref{thm:log-input} extends the equivalence and
its square identity to spectra. Base change from $\QQ$ is fixed by
$\sigma$ with its canonical descent isomorphism. We obtain on
$E_M=H^0R_{\log}M$ a natural real linear involution $\CL$ carrying
$F$ to $\overline F$. On the reduced projective line conjugation
reverses orientation, so it acts by $-1$ on $\RR(1)$.

\smallskip
\noindent\emph{Descent to the heart.}
Real mixed Hodge structures with such an involution form an abelian
category with faithful exact forgetful functor to real spaces.
Indeed kernels and cokernels carry the induced filtrations and the
induced isomorphism to their image under $J$.

We recall the strictness argument for the filtrations. For a morphism
$d$ of mixed Hodge structures, we proceed up the weight filtration.
Suppose strictness and the assertion on kernels and cokernels hold
on $W_{m-1}$. In $\ker\gr^W_m d$ take a vector of type $(p,q)$,
so $p+q=m$. Take two lifts after complexification, one in $F^p W_m$
and one in $\overline F^q W_m$. Their images under $d$ belong to
$W_{m-1}$ and give the same class in $\coker(W_{m-1}d)$. This class is zero,
since $F^p\cap\overline F^q$ vanishes there by passage through its
pure pieces of weights $<m$. Strictness on $W_{m-1}$ thus lets us
correct each lift in its filtration to lie in $\ker d$.
The pure decomposition shows that this lifts the entire graded
kernel, also on every Hodge filtration step. Subtracting these lifts
from preimages of vectors of weight $\le m-1$ gives strictness for
$W$. For an image in $F^p W_m$, lift its class of weight $m$ in
$F^p$ by the pure decomposition. The difference then lifts in
$F^p W_{m-1}$ by induction. Thus the graded kernels and cokernels
with their induced filtrations are the pure kernels and cokernels.

Put $V_M=H^0\nu M$. The functor $M\mapsto E_M$ takes triangles
to exact sequences upon including shifts. On the Freyd category
of Theorem~\ref{thm:nori-input} write $y_M$ for the representable
of $M$. Extend the functor by sending a presentation
\[
         y_M\longrightarrow y_{M'}\longrightarrow P\longrightarrow 0
         \qquad\text{to}\qquad
         \coker(E_M\longrightarrow E_{M'}).
\]
This right exact extension is exact. Completing $M\to M'$ to a
triangle continues the presentation to a projective resolution by
representables, and the extended sequence is exact in positive
resolution degrees. On real spaces this is the extension of
$\beta V_M$ followed by scalar extension, by the Betti comparison.
Hence its kernel is exactly the Serre kernel in
Theorem~\ref{thm:nori-input}. We obtain a faithful exact functor
$B$ with underlying functor $\beta(-)\otimes_{\QQ}\RR$ and with
$B(V_M)\simeq E_M$ naturally. The presentations also show that
every object of $\Nori$ is a quotient of some $V_M$.

\smallskip
\noindent\emph{Tensor products.}
The fiber $\beta$ detects exactness, so tensor in $\Nori$ is exact
in each variable. In particular there are natural maps
\[
   \bigoplus_{i+j=0} V_{M[i]}\otimes V_{M'[j]}
      \longrightarrow V_{M\otimes M'} .
\]
They are induced by tensoring cycles modulo boundaries and give an
isomorphism by the vector space K\"unneth formula after applying
$\beta$. The same argument applies to $M\mapsto E_M$ with its
involution. Apply $B$ to the inclusion of the $(0,0)$ summand.
By the Betti comparison its image in $E_{M\otimes M'}$ is the same
real subspace as the image of $E_M\otimes E_{M'}$. Both carry the
induced filtrations and involution.
Thus the tensor comparison on the fibers lifts to an isomorphism
$B(V_M)\otimes B(V_{M'})\simeq B(V_M\otimes V_{M'})$.

For arbitrary objects take quotients of $V_M$ and $V_{M'}$.
Tensoring the two epimorphisms still gives an epimorphism. On
applying $B$, the comparison therefore identifies the quotient
filtrations and involutions. The unit comparison comes from the
realization of $\unit_{\QQ}$. Faithfulness on real spaces gives
naturality and the symmetry, unit and associativity identities.
Shifting the inputs gives compatibility with every cohomological
K\"unneth component.

The Betti realization of $\unit_{\QQ}(a)$ is a line in degree zero,
so $\nu(\unit_{\QQ}(a))$ belongs to the heart. We denote it by
$\QQ(a)$. The reduced projective line computation gives $B\QQ(a)=\RR(a)$
and $\CL e_a=(-1)^a e_a$ by taking tensor powers and duals.
This also gives the comparison for twists.

\smallskip
\noindent\emph{The two weight filtrations.}
We show that the same Chow weight triangle computes both
filtrations. For $g:Z\to\Spec\QQ$ smooth projective, the dual of
$g_\sharp\unit_Z$ is $g_*\unit_Z$. Indeed for a motive $M$ the
projection formula and adjunction give
\[
 \Hom(M\otimes g_\sharp\unit_Z,\unit_{\QQ})
      \simeq \Hom(g^*M,\unit_Z)
      \simeq \Hom(M,g_*\unit_Z)
\]
by Proposition~\ref{prop:motivic}, and $g_\sharp\unit_Z$ is dualizable
by Proposition~\ref{prop:chow}. The smooth suspension $g_\sharp\unit_Z$
goes to the dual of $A_{\log}(Z_{\CC})$, so $R_{\log}(g_*\unit_Z)$
is the cochain complex itself. Since $Z_{\CC}$ is projective we
can take the boundary to be empty. The filtration by logarithmic
order is concentrated at zero, giving pure weight $i$ in degree $i$
after d\'ecalage. The shift and the twist in $\Tt{a}$ cancel in
this calculation, since $(a)$ changes the weight by $-2a$ and the
old degree is $i+2a$.

By Theorem~\ref{thm:bondarko} the Chow heart over $\QQ$ is the
retract closure of $\Heart$. Thus $E_M$ has weights $\le m$ for
$M$ of Chow weights $\le m$, and likewise for the lower bound.
Indeed a shift by $j$ of a heart object gives weight $j$ in degree
zero, and both bounds pass to extensions and retracts by exactness
of the graded pieces and Proposition~\ref{prop:chow}.
For an integer $m$ take a weight triangle
\[
    M_{\le m}\longrightarrow M\longrightarrow M_{\ge m+1}
                      \longrightarrow M_{\le m}[1].
\]
Theorem~\ref{thm:nori-input} gives weights $\le m$ on $V_{M_{\le m}}$
and $\ge m+1$ on $V_{M_{\ge m+1}}$. Hence
\[
 W_m V_M=\im(V_{M_{\le m}}\to V_M),\qquad
 W_m E_M=\im(E_{M_{\le m}}\to E_M).
\]
In each case the image has weights $\le m$ and the quotient
embeds in an object of weights $\ge m+1$. Exactness of $B$ identifies
these images. Strictness for quotients gives the identification on
all of $\Nori$. In particular $\QQ(a)$ has weight $-2a$.
For $V,V'\in\Nori$ it follows that
\[
     W_m(V\otimes V')=\sum_{j+l=m} W_j V\otimes W_l V' .
\]
Indeed this is the tensor filtration after applying $B$, and equality
of subobjects is detected by testing the maps to the opposite
quotients under a faithful exact functor.

\smallskip
\noindent\emph{The Artin subcategory.}
For $v:X\to\Spec\QQ$ finite \'etale put $C_X=H^0\nu(v_*\unit_X)$.
The cochain calculation gives the functions on $X(\QQbar)$ in degree
zero with Hodge type $(0,0)$. Conjugation permutes the points.
Thus $\nu(v_*\unit_X)$ is concentrated in degree zero by faithfulness
of $\beta$, and $C_X$ has weight zero.
Products of schemes give tensor products by proper base change and
the projection formula in Proposition~\ref{prop:motivic}.

The maps $\QQ(0)\to C_X$ obtained by pullback of constants on each
connected component give the characteristic functions of the
$\Gabs$-orbits. They span the entire morphism space. Indeed the unit
is simple with endomorphisms $\QQ$ since its rational fiber is a
line. Any $s$ linearly independent maps from the unit to $C_X$
give a monomorphism $\QQ(0)^{\oplus s}\to C_X$, since a nonzero
kernel would contain a copy of the unit and give a relation.

Write $R_\ell$ for the $\ell$-adic realization over $\QQ$.
The tensor comparison of Theorem~\ref{thm:nori-input} identifies
the $\ell$-adic realization of $H^0\nu M$ with $H^0 R_\ell M$,
equivariantly for $\Gabs$. Apply it to $M=v_*\unit_X$.
By Theorem~\ref{thm:adic} the geometric stalk of the direct image
is a copy of $\QQ_\ell$ for each point of the split cover.
Descent permutes the copies, giving $\QQ_\ell^{X(\QQbar)}$ with
its permutation action.
The monomorphism gives $s$ independent invariant vectors, so $s$
is at most the number of components.

The characteristic function of the diagonal of $X\times X$ gives
a map $\QQ(0)\to C_X\otimes C_X$. The dual of $C_X$ exists in the
heart, since $\nu$ preserves duals and the dual Betti complex is in
degree zero. The resulting map $C_X^\vee\to C_X$ is an isomorphism
by its Betti matrix, the identity in the point bases. Thus for a
second finite \'etale scheme $X'$ we have
\[
 \Hom_{\Nori}(C_X,C_{X'})
 \simeq\Hom_{\Nori}(\QQ(0),C_{X\times X'})
 \simeq \bigl(\QQ^{X(\QQbar)\times X'(\QQbar)}\bigr)^{\Gabs}.
\]
These are precisely the equivariant matrices, with composition
and tensor products read on the faithful Betti fiber. Finally
every rational representation of a finite quotient of $\Gabs$
is a quotient of a finite sum of its regular representation.
Averaging a linear section over the quotient splits this surjection.
The regular representation comes from the corresponding finite
Galois extension. Passing to summands proves the asserted tensor
equivalence.
\end{proof}

We now retain the maps from a Tate line into the graded piece of
the same weight.

\begin{definition}[Tate vectors]\label{def:tate-vectors}
On $V\in\Nori$ put
\[
  (\Tatevec(V))_r
    =\Hom_{\Nori}\bigl(\QQ(-r),\gr^W_{2r}V\bigr)\otimes_{\QQ}\kk
    \qquad (r\in\ZZ).
\]
Use zero at all other labels and put $u=0$. Extend termwise to
bounded complexes and write $\Tatevec$ also for the composite with
the Nori realization $\nu$. Multiplication tensors the two morphisms
and uses the maps on graded pieces.
\end{definition}

\begin{proposition}\label{prop:tate-vectors}
The functor $\Tatevec:\Mot(\QQ)\to\Values$ is exact lax symmetric
monoidal with finite values and multiplicative Tate translations.
On motives of Chow weights $\ge b$, degree $i$ has weights
$\ge i+b$. On $\Heart$ the block $r$ is concentrated in degree $2r$.
On an Artin object associated with $U$ one obtains $\invar(U)$ in
degree and label zero.
\end{proposition}

Thus on a smooth projective generator the label determines the
cohomological degree. For a finite \'etale scheme the only label
that can occur is zero.

\begin{proof}
We check exactness and the tensor maps in the heart, pass to
complexes, and read the bounds from the weights of Nori cohomology.

\smallskip
\noindent\emph{Exactness and products.}
For each $r\in\ZZ$, the functor $\gr^W_{2r}$ is exact and takes
values in a semisimple category by Theorem~\ref{thm:nori-input}.
The source $\QQ(-r)$ in Definition~\ref{def:tate-vectors} is pure
of weight $2r$ by Proposition~\ref{prop:nori}. Thus taking Hom from
it is exact on this piece. The Hom spaces are finite dimensional
by the faithful rational Betti fiber. For $V\in\Nori$ evaluation
at $e_{-r}$ embeds $(\Tatevec(V))_r$ into the component of type
$(r,r)$ of $(\gr^W_{2r} B(V))_{\CC}$ with sign $(-1)^r$ under
$\CL$. Indeed a rational basis of maps gives a monomorphism from
a sum of copies of the simple line $\QQ(-r)$ as for the unit.
It remains monic on complexified fibers.

For $V,V'\in\Nori$ and $r,s\in\ZZ$ we tensor the maps from
$\QQ(-r)$ and $\QQ(-s)$ and compose with
\[
 \gr^W_{2r}V\otimes\gr^W_{2s}V'
        \longrightarrow \gr^W_{2r+2s}(V\otimes V').
\]
The convolution formula of Proposition~\ref{prop:nori} gives these
maps with the associativity and symmetry of tensor products.
The Tate lines have the ordinary symmetry by their Betti fibers.
The identity of $\QQ(0)$ gives the unit.

\smallskip
\noindent\emph{Complexes and translations.}
The termwise functor preserves shifts and cones and commutes with
cohomology by exactness. Hence it preserves quasi-isomorphisms.
The products with the cochain signs satisfy the lax symmetric
monoidal identities on complexes. Both tensor products preserve
quasi-isomorphisms in each argument, by exactness in $\Nori$ on
bounded complexes and by tensoring over $\kk$ in the target.
Thus the products descend with their coherences under localization.
Composition with $\nu$ gives the asserted exact lax symmetric
monoidal functor.
Only finitely many weights occur in the finitely many terms of a
bounded complex. Thus there are finitely many labels, with bounded
finite-dimensional cohomology and $u=0$.

For $a\in\ZZ$ write $V(a)=V\otimes\QQ(a)$ in $\Nori$.
The identity of $\QQ(a)$ defines
$\Line_{-a}\to\Tatevec(\unit_{\QQ}(a))$. These identities multiply
by addition of twists and give the unit for $a=0$. Multiplication
on the block of label $r$ after translation is the isomorphism
\[
 \begin{aligned}
   (\Tatevec(V))_{r+a}
    &\xrightarrow{\ \otimes\,\id_{\QQ(a)}\ }
      \Hom_{\Nori}\bigl(\QQ(-r),(\gr^W_{2(r+a)}V)(a)\bigr)
             \otimes_{\QQ}\kk \\
    &\simeq (\Tatevec(V(a)))_r .
 \end{aligned}
\]
The inverse tensors with $\QQ(-a)$. This works termwise and gives
the multiplicative Tate translations.

\smallskip
\noindent\emph{Weights and invariants.}
For $M\in\Mot(\QQ)$ we have
\[
       H^i(\Tatevec(M))_r=(\Tatevec(H^i\nu M))_r .
\]
If $M$ has Chow weights $\ge b$, Theorem~\ref{thm:nori-input}
forces $\wt(r)=2r\ge i+b$ for a nonzero block.
For $M\in\Heart$ both Chow bounds hold with $b=0$ by
Proposition~\ref{prop:chow} and Theorem~\ref{thm:bondarko}.
The two bounds on $H^i\nu M$ then force $2r=i$.
An Artin object associated with $U$ has degree and weight zero.
By the full tensor equivalence of Proposition~\ref{prop:nori},
maps from $\QQ(0)$ give $U^{\Gabs}$. After scalar extension this
is $\invar(U)$, since the averaging projector commutes with scalar
extension.
\end{proof}

\section{Simultaneous specialization of Tate classes}\label{sec:08-constants}

We keep the auxiliary primes of Set-up~\ref{setup:places} and the local
triangles of Proposition~\ref{prop:local}. We construct an exact
functor on $\Mot(\baseS)$ whose projection to the generic Tate
classes has fiber $\locfun$ of Definition~\ref{def:local}. To specify
a class at every prime, we evaluate a single motivic morphism in
all the realizations at once.

For $a\in\ZZ$ the translated unit at $p$ is the composite
\[
  \Line_{-a}[2a]\longrightarrow
  \stalk_p(\unit_{\baseS}\Tt{a})\longrightarrow
  \linkfun_p(\unit_{\QQ}\Tt{a}).
\]
The first arrow includes the zero period in $\peralg_p\Tt{a}$.
These maps respect addition of twists by Propositions~\ref{prop:periodic}
and~\ref{prop:local}. Under specialization to $T'_p$ they give the
chosen geometric Tate vectors at label $-a$.

\begin{definition}[Simultaneous image]\label{def:constants}
For $X\in\Heart$ and $r\in\ZZ$, let $\constfun_r(X)$ be the image
of $\Hom(\unit_{\QQ}\Tt{-r},X)\otimes_{\QQ}\kk$ in
\[
 \left(\bigoplus_{\ell} H^{2r}(\Tgen_\ell X)(r)^{\Gabs}\right)
 \ \oplus\ H^{2r}(\Tatevec(X))_r
 \ \oplus\ \prod_p H^{2r}(\linkfun_p(X))_r .
\]
Here the sum uses both auxiliary primes. In the first term the twist
is the geometric Tate twist. In every term apply the functor to the
morphism and evaluate on the translated unit, using the fixed Tate
bases. At label $r$ put this image in degree $2r$ with $u=0$,
and set the other, nonintegral blocks to zero. The projected maps
to $\partial\linkfun_p(X)$ use the coordinate at $p$.
\end{definition}

\begin{proposition}\label{prop:constants}
The simultaneous image is finite on each $X\in\Heart$ and vanishes
for all but finitely many $r$. It has coordinatewise products and
monoidal projections to $\Tatevec$ and each $\partial\linkfun_p$.
The functors on $\Heart$ given by $\constfun$ and
\[
  \gfin=\constfun\times_{\prod_p\partial\linkfun_p}
                     \prod_p\tau_{\le\wt}\linkfun_p
\]
extend to exact lax symmetric monoidal functors on $\Mot(\QQ)$.
They have monoidal maps $\gfin\to\constfun\to\Tatevec$ and
$\gfin\to\linkfun_p$ extending the indicated projections and
truncation maps. These data have compatible multiplicative Tate
translations. On the thick subcategory generated by all twists of
finite \'etale motives, $\constfun\to\Tatevec$ is an equivalence.
\end{proposition}

The two generic stalks determine the local coordinates outside a
finite set of primes depending only on $X$. Keeping the Nori
coordinate in the same image gives the comparison with $\Tatevec$.

\begin{proof}
We first reduce to finitely many coordinates. We then construct the
products and translations on the generators, extend the diagram and
compute it on finite \'etale motives.

\emph{Finitely many coordinates suffice.}
Fix $X\in\Heart$. By Proposition~\ref{prop:local} there is a finite
set of primes $\Sigma_X$ outside which
$\partial\linkfun_p(X)\to\partial T'_p(X)$ is an equivalence.
For the auxiliary prime $\ell$ chosen at $p$, suspension identifies
\[
  H^{2r}(T'_p(X))_r
  =\bigcup_{m\ge 1}\ker\bigl((\frobg_p-p^r)^m
                    \mid H^{2r}(\Tgen_\ell X)\bigr).
\]
For $\alpha:\unit_{\QQ}\Tt{-r}\to X$, naturality of
$\linkfun_p\to T'_p$ sends its local coordinate to the value of
$\Tgen_\ell\alpha$ on the chosen basis of the source Tate line.
This is the $\ell$-coordinate of Definition~\ref{def:constants} with
the twist removed. In fact $\Gabs$-invariance after twisting gives
eigenvalue $p^r$ before twisting. Thus the two generic coordinates,
the Nori coordinate and the local coordinates in $\Sigma_X$ determine
the tuple, also for $\kk$-linear combinations of morphisms.

Each $\Tgen_\ell X$ has finite-dimensional total cohomology. Indeed
$X$ is dualizable by Proposition~\ref{prop:chow}, and the tensor
functor of Proposition~\ref{prop:periodic} preserves duals. On graded
vector spaces the coevaluation is a finite sum of simple tensors,
whose factors on the $X$ side span by the triangle identity.
The remaining coordinates have finite-dimensional blocks and bounded
cohomology by Propositions~\ref{prop:tate-vectors} and~\ref{prop:local}.
Since we use degree $2r$ at label $r$, this proves both finiteness
assertions.

\emph{Products and projections on the generators.}
The simultaneous image is additive by naturality of evaluation and
its compatibility with direct sums. For $s\in\ZZ$, $Y\in\Heart$ and
$\beta:\unit_{\QQ}\Tt{-s}\to Y$, the product of the tuples of
$\alpha$ and $\beta$ is the tuple of
\[
 \alpha\otimes\beta:\unit_{\QQ}\Tt{-(r+s)}\longrightarrow X\otimes Y .
\]
Indeed the Tate bases multiply, as do the translated units in
$\Tatevec$ and $\linkfun_p$. This proves closure under products by
bilinearity. The identity of the unit gives the unit tuple. The
coordinate products supply associativity and symmetry, with even
degrees $2r$. Each local coordinate is killed by $u$ since it comes
from $\Line_r[-2r]$. Thus it gives a map to $\partial\linkfun_p(X)$.
The Nori projection lands in $\Tatevec(X)$ by the concentration in
Proposition~\ref{prop:tate-vectors}.

These are monoidal maps on the full additive $\infty$-category
$\Heart$. Indeed the families concentrated in degree $\wt(z)$ at
each label $z$ are closed under tensor by additivity of $\wt$ and
the K\"unneth formula over $\kk$. Their mapping spaces are discrete
by vanishing of negative Ext between modules in the same degree.
Cohomology therefore identifies this subcategory with the ordinary
category of the corresponding graded modules. The product identities
and naturality on the homotopy category give all the required
coherences there.

\emph{Extension and Tate translations.}
Lemma~\ref{lem:boundary} gives the monoidal arrows from
$\tau_{\le\wt}\linkfun_p$ to $\partial\linkfun_p$ and $\linkfun_p$.
Consequently the pullback defining $\gfin$ is additive and lax
symmetric monoidal with the indicated maps. Indeed limits commute
with finite products. For each arity the operations at the vertices
give a compatible family of maps from the tensor of the limits.
The universal property of the limit gives the operation and its
coherences, including the monoidal projections.

The identity of $\unit_{\QQ}\Tt{a}$ gives a map
$\Line_{-a}[2a]\to\constfun(\unit_{\QQ}\Tt{a})$. Its Nori projection
is the translated unit of $\Tatevec$. Its $p$-coordinate agrees on
the boundary with the translated unit at $p$. The latter
lifts through $\tau_{\le\wt}$ by truncation adjunction, since the
source is in degree $\wt(-a)$. The same adjunction applies to all
tensor products of these lines. Hence the lifts respect products
coherently, and their boundary identifications are in discrete
mapping spaces. We obtain compatible translated units in the
pullback for all $a$.

By Proposition~\ref{prop:chow}, $\Heart$ is negative, contains the
unit, is tensor closed and generates $\Mot(\QQ)$ thickly. The target
$\Values$ is stable and presentable, and convolution preserves
colimits separately since it uses sums and tensor over $\kk$.
Proposition~\ref{prop:extension} now extends $\constfun,\gfin$ and
their monoidal maps to the exact diagram in the statement. The
translated units multiply by addition of indices. Multiplication
by the term at $a$ thus has inverse given by the term at $-a$ after
cancelling the two lines. Removing the even shifts by exactness
gives the translations of Definition~\ref{def:weights}.

\emph{Finite \'etale motives.}
For a number field $F$ put $X=\gen\numobj_F$. By proper base change
in Proposition~\ref{prop:motivic}, this is the direct image of the
unit of $\Spec F$ over $\QQ$. Both geometric generic stalks and the
Betti realization give functions on the embeddings in degree zero
by Propositions~\ref{prop:periodic} and~\ref{prop:nori}. Thus
$\Tatevec(X)$ gives $\invar(\embfun_F)$ in degree and label zero by
Proposition~\ref{prop:tate-vectors}. At every $p$, including the
ramified primes, $\partial\linkfun_p(X)$ is in degree zero by
Proposition~\ref{prop:local}. Thus only $r=0$ contributes.
Adjunction and Theorem~\ref{thm:cd}\textup{(iv)}
\cite[Corollary~14.2.14]{cisinski2019},
with the rank isomorphism for a field, give
\[
 \Hom(\unit_{\QQ},X)=\Hom(\unit_F,\unit_F)
    =K_0(F)_{\QQ}^{(0)}=\QQ .
\]
The generator corresponding to $\id_{\unit_F}$ pulls functions back
from the point. It gives the constant function $1$ in both stalks
and in $\Tatevec(X)$, spanning the invariants by transitivity.
Its local coordinate is the same constant in the inertia invariants
at label zero, since the boundary map to $\partial T'_p(X)$ is the
inclusion there.
The projection to $\Tatevec$ is therefore an isomorphism for each
such $X$. This gives the assertion for finite sums and their twists
by the translations, and for their thick closure by exactness.
\end{proof}

We now impose the matching condition with the ordinary stalks.
On $\Heart$ the fiber of $\gfin\to\constfun$ consists of the strict
truncations of the local boundaries. After extension and pullback
these give the local contributions.

\begin{theorem}[Finite-place gluing]\label{thm:finite}
The functor
\[
  \finfun=\gfin\gen\times_{\prod_p\linkfun_p\gen}\prod_p\stalk_p
       :\Mot(\baseS)\longrightarrow\Values
\]
is exact lax symmetric monoidal and fits into a triangle
$\locfun\to\finfun\to\constfun\gen$. Both $\finfun$ and
$\constfun$ have finite values, with compatible multiplicative
Tate translations. On motives of Chow weights $\ge b$, their
degree $i$ weights are $\ge i+b$.

The projection $\finfun i_{p*}\to\Susp_p$ is an equivalence with
products. On $\numobj_F$ the projection to $\Tatevec\gen$ is
an equivalence, giving the constants in degree and label zero.
Restriction to the fiber at $p$ is restriction of these constants in
the zero period. These descriptions are compatible with the
equivariant matrices on the generic permutation modules whenever
realized by motivic morphisms.
\end{theorem}

A motive supported at $p$ retains all its periods. On a number ring,
only the zero period receives the generic constants.

\begin{proof}
We identify the fiber of the projection to the generic term, use it
to prove finiteness and the weight bound, and compute restriction
on the two kinds of input in the statement.

\emph{The fiber is the sum of the local contributions.}
The maps in the pullback are monoidal by
Propositions~\ref{prop:motivic}, \ref{prop:local} and~\ref{prop:constants}.
As in the preceding proof, the pointwise limit carries the induced
products. It is exact since limits commute with finite limits.
The translated units in $\gfin\gen$ and $\stalk_p$ agree in
$\linkfun_p\gen$ by construction. They give multiplicative Tate
translations on $\finfun$ since tensoring with an invertible line
commutes with the pullback.

On $\Heart$ the arrow from $\fib(\gfin\to\constfun)$ to
$\prod_p\linkfun_p$ identifies with
\[
  \prod_p\tau_{<\wt}\linkfun_p\longrightarrow\prod_p\linkfun_p .
\]
Indeed the fiber of $\tau_{\le\wt}\to\partial$ is $\tau_{<\wt}$
at each label. Products of exact functors are exact, so full
faithfulness in Proposition~\ref{prop:extension} identifies this
arrow on $\Mot(\QQ)$ with $\prod_p\lowfun_p\to\prod_p\linkfun_p$
of Definition~\ref{def:local}. Pulling back along the stalk maps
now gives
\[
 \begin{aligned}
  \fib(\finfun\to\constfun\gen)
    &\simeq \left(\prod_p\lowfun_p\gen\right)
      \times_{\prod_p\linkfun_p\gen}\prod_p\stalk_p \\
    &\simeq \prod_p\fib(\stalk_p\to\highfun_p\gen)
     =\prod_p\locfun_p .
 \end{aligned}
\]
The second equivalence uses the cofiber defining $\highfun_p$.
Since only finitely many $\locfun_p$ are nonzero on each motive
by Theorem~\ref{thm:local}, the canonical map from $\locfun$ to
this product is an equivalence. This gives the triangle. Its maps
respect translations since $\Tt{a}$ subtracts $2a$ from both the
degree and the weight in the truncation arrows.

\emph{Finiteness and the lower bound.}
Proposition~\ref{prop:constants} gives finite values of $\constfun$
on $\Heart$, hence on $\Mot(\QQ)$ by thick generation and
Lemma~\ref{lem:boundary}. Theorem~\ref{thm:local} gives finite
values of $\locfun$ by the same finite support, so the triangle
gives finiteness of $\finfun$.

The degree $i$ part of $\constfun$ on $\Heart$ has weight $i$ by
definition. For a translate of a regular projective generator over
$\baseS$, Proposition~\ref{prop:chow} puts its generic restriction
in $\Heart$, and Theorem~\ref{thm:local} gives weight $i$ in degree
$i$ for $\locfun$. At any other weight the two outer cohomology
groups in degree $i$ vanish, hence so does the middle one. This
proves purity on the generators for both bases, hence on the
retracts of their finite sums. These form the Chow hearts by
Theorem~\ref{thm:bondarko}
\cite[Theorem~2.1.1(I)]{bondarko2015}. A shift $[j]$ with $j\ge b$
uses degree $i+j$, of weight at least $i+b$. The bound passes
through extensions by the cohomology sequence at each label and
through retracts. Proposition~\ref{prop:chow} gives the assertion
for all objects of Chow weights $\ge b$.

\emph{Closed fibers and number rings.}
On $i_{p*}N$ the generic restriction and the stalks at the other
primes vanish by localization. The projection to the remaining
stalk identifies $\finfun i_{p*}$ with $\Susp_p$, with products
by the monoidal counit $i_p^*i_{p*}\simeq\id$. By naturality,
applying $\finfun$ to $M\to i_{p*}i_p^*M$ gives the projection
$\finfun(M)\to\stalk_p(M)$ under this identification.

On $\numobj_F$ every $\locfun_p$ vanishes by Theorem~\ref{thm:local}.
The triangle and Proposition~\ref{prop:constants} therefore identify
\[
  \finfun(\numobj_F)\xrightarrow{\sim}
     \constfun(\gen\numobj_F)\xrightarrow{\sim}
     \Tatevec(\gen\numobj_F)=\invar(\embfun_F).
\]
Both the source of restriction and $\stalk_p(\numobj_F)$ are in
degree zero with weights zero, so $\partial$ preserves them.
Apply $\partial$ to the matching maps into
$\linkfun_p(\gen\numobj_F)$. On the stalk side this gives the
identification with the suspension of inertia invariants of
Proposition~\ref{prop:local}. On the generic side the map goes
through $\tau_{\le\wt}\linkfun_p$ on $\Heart$, so on the boundary
it is exactly the $p$-coordinate of the tuple. This sends $1$ to
the constant residue function $1$ in the zero period.

Finally a motivic map between the number-ring motives acts on
both geometric generic stalks by its generic matrix. Indeed over
a common finite splitting field the generic map is a matrix between
sums of units, with rational entries by the rank computation above.
The projection to either generic coordinate identifies the tuples
with the invariant functions. On the special functions, naturality
of specialization in Proposition~\ref{prop:periodic} restricts the
same matrix to inertia invariants. The inclusion of invariant
constants in these functions thus commutes with the matrices,
including at ramified primes.
\end{proof}

\section{The term at infinity}\label{sec:09-infinity}

We retain the real Betti functor $B$ of Proposition~\ref{prop:nori}
and the Tate vectors of Definition~\ref{def:tate-vectors}.
We construct the term at infinity by adjoining a second column to
the Tate vectors. To define the differential we compare two splittings
of the weight filtration.

\begin{lemma}[The splitting]\label{lem:hodge-splitting}
For $V\in\Nori$ write $\ArchHom^{p,q}(V)$ for the component of
type $(p,q)$ of $(\gr^W_{p+q} B(V))_{\CC}$. Put
$\ArchHom(V)=\bigoplus_{p,q}\ArchHom^{p,q}(V)$.
There is a unique complex splitting
$s:\ArchHom(V)\longrightarrow B(V)_{\CC}$
of $W$ inducing the identity on its graded pieces, preserving the
Hodge filtration and satisfying
\[
           \overline{s}=s\exp N_V
\]
for an endomorphism $N_V$ strictly decreasing both Hodge indices.
The bar uses the real Betti forms on source and target.
The splitting is natural and compatible with tensor products.
The endomorphism $N$ is a tensor derivation and anticommutes with
the complex-linear involution $\CL$ on $\ArchHom(V)$.
\end{lemma}

Thus $N_V$ takes a $\CL$-eigenvector of type $(n,n)$ to the opposite
eigenspace in the sum of the types $(p,q)$ with $p,q<n$.

\begin{proof}
We first construct a unique pair of splittings adapted to the two
conjugate filtrations. We then use uniqueness to compare the two
conjugations and to prove the functorial and tensor identities.

\emph{Existence and uniqueness of the pair.}
Write $\mathrm{Fil}$ for the Hodge filtration. On $\ArchHom(V)$ it
is given by the first index and its conjugate by the second.
To split $W$ compatibly with $\mathrm{Fil}$, lift a basis
of each $\ArchHom^{p,q}(V)$ to
$W_{p+q}B(V)_{\CC}\cap\mathrm{Fil}^p B(V)_{\CC}$
using the induced filtration on the graded piece. The resulting map
$\sigma$ is a filtered isomorphism on each weight graded piece,
hence on the filtered spaces by induction on the weights.
Choose a splitting $\tau$ in the same way for the conjugate filtration.

We factor the change of splitting uniquely as
\[
             \sigma^{-1}\tau=g_1\exp(N_V)g_2 .
\]
Here $g_1-\id$ and $g_2-\id$ strictly lower weight, $g_1$ preserves
the first filtration, $g_2$ preserves the second, and $N_V$ strictly
lowers both indices. The exponential is a finite sum since $N_V$
lowers weight. For a weight drop $d>0$, the entries
from type $(p,q)$ to type $(p',q')$ with $p'+q'=p+q-d$ fall into
three disjoint classes
\[
     p'\ge p,\qquad (p'<p,\ q'<q),\qquad q'\ge q .
\]
In the product above, the part of drop $d$ is the sum of the parts of
$g_1-\id$, $N_V$ and $g_2-\id$ of that drop, plus products involving
only smaller positive drops. After subtracting these products we read
off the three parts in the indicated classes. This determines the
factors successively, and the weight range is finite.

Thus $s=\sigma g_1$ and $s'=\tau g_2^{-1}$ satisfy
$s'=s\exp(N_V)$. Conversely any such pair respecting the respective
filtrations and inducing the identity on graded pieces gives a
factorization with $g_1=\sigma^{-1}s$ and $g_2=(s')^{-1}\tau$.
This proves uniqueness independently of the lifts.

\emph{The two conjugations.}
Coefficient conjugation interchanges the filtrations. Hence
$(\overline{s'},\overline{s})$ is another such pair, with logarithm
$-\overline{N_V}$. In particular $s'=\overline{s}$, and every
splitting in the lemma gives such a pair. By
Proposition~\ref{prop:nori}, $\CL$ also interchanges the filtrations.
Write $\CL_{\ArchHom}$ for its induced action on $\ArchHom(V)$.
The pair
$(\CL s'\CL_{\ArchHom},\CL s\CL_{\ArchHom})$
has logarithm $-\CL_{\ArchHom}N_V\CL_{\ArchHom}$, since
$\CL_{\ArchHom}$ interchanges the indices. Uniqueness gives
$\CL_{\ArchHom}N_V\CL_{\ArchHom}=-N_V$.

\emph{Naturality and tensor products.}
The pair is invariant under transport by isomorphisms and commutes
with direct sums by uniqueness. For a morphism $f:V\to V'$ apply
this to the automorphism of $V\oplus V'$ with diagonal entries
$\id$ and sole off-diagonal entry $f$ from $V$ to $V'$.
The off-diagonal identities give naturality of both splittings
and of $N$. The tensor product of the pairs respects the two
filtrations and splits the convolution weight filtration. Its
change of splitting is
\[
     \exp(N_V)\otimes\exp(N_{V'})
       =\exp\bigl(N_V\otimes\id+\id\otimes N_{V'}\bigr).
\]
Both summands strictly lower both total indices, so uniqueness
identifies their sum with $N_{V\otimes V'}$ and the tensor splittings
with the pair for $V\otimes V'$. On a pure object the splitting
is the identity and $N$ vanishes.
\end{proof}

For $V\in\Nori$ and $n\in\ZZ$, evaluation at $e_{-n}$ embeds
$(\Tatevec(V))_n$ in $\ArchHom^{n,n}(V)$. Indeed, rational Betti
realization is faithful since its real extension underlies $B$.
The induced injection on morphisms from $\QQ(-n)$ to $\gr^W_{2n}V$
remains injective after extension to $\kk$, and $e_{-n}$ spans the
complexified source line. By Proposition~\ref{prop:nori} this
generator has type $(n,n)$ and $\CL$-sign $(-1)^n$, both preserved
by the morphisms. Thus Lemma~\ref{lem:hodge-splitting} puts the
image under $N_V$ in the eigenspace below, which also contains the
Tate vectors of label $n-1$.

\begin{definition}[Archimedean functor]\label{def:infinity}
Embed $(\Tatevec(V))_n$ in $\ArchHom^{n,n}(V)$ by evaluation at
$e_{-n}$. At $n\in\ZZ$ take the complex in degrees zero and one
\[
    \arch(V)_n=
    \left[
      (\Tatevec(V))_n
      \xrightarrow{\ N_V\ }
      \left(\bigoplus_{p,q<n}\ArchHom^{p,q}(V)\right)^{
                   \CL=(-1)^{n-1}}\big/(\Tatevec(V))_{n-1}
    \right].
\]
The arrow includes evaluation and passage to the quotient. Set
$u=0$ and take zero at nonintegral labels. Multiply by Tate vectors
by tensor insertion and set products of degree-one terms to zero.
For complexes in $\Nori$, totalize with the displayed degree first.
We write $\arch$ also for the composite with $\nu$.
\end{definition}

\begin{proposition}\label{prop:infinity}
Projection to the first column gives a monoidal transformation
$\arch\to\Tatevec$ of exact lax symmetric monoidal functors on
$\Mot(\QQ)$ with finite values and compatible multiplicative Tate
translations. On objects of Chow weights $\ge b$, degree $i$ of
$\arch$ has weights $\ge i+b$, and degree $i$ of the fiber of
$\arch\to\Tatevec$ has weights $\ge i+b+1$.

For an Artin object $U$ the only terms in cohomology are
$\invar(U)$ in degree and label zero and, in degree one at $n\ge1$,
\[
  \begin{cases}
     (U\otimes\kk)^{\CL=1}/\invar(U),&n=1,\\
     (U\otimes\kk)^{\CL=(-1)^{n-1}},&n>1 .
  \end{cases}
\]
These formulas are functorial for the equivariant matrices and
extend by complex linearity. Products between positive-degree terms
of these objects vanish.
\end{proposition}

The strict inequalities on the two Hodge indices bound their sum
by $2n-2$. Placing the second column in degree one leaves one
extra unit in the lower weight bound for the fiber.

\begin{proof}
We check the products on the two columns, pass to complexes and
identify the Tate translations. We then compute the fiber to obtain
the weight bounds and specialize the columns to Artin objects.

\emph{Products on the quotient.}
In Definition~\ref{def:infinity}, tensoring with a Tate vector of
label $r$ adds $r$ to both indices and multiplies the $\CL$-sign
by $(-1)^r$. Hence it takes the eigenspace at $n$ into that at
$n+r$. It takes the subspace divided out at $n$ into the one
divided out at $n+r$, since the tensor of the two Tate morphisms
has label $n-1+r$. Evaluation respects this product by the choice
of the generators $e_a$.

On two first-column vectors the Leibniz rule is the derivation
identity of Lemma~\ref{lem:hodge-splitting} followed by passage to
the quotient. With a second-column input both sides vanish, since
the differential on that column and products within it are zero.
Associativity and graded symmetry follow from tensor insertion for
at most one second-column input, and all products with two such
inputs vanish. The identity of $\QQ(0)$ is closed since $N$ vanishes
on Tate lines, and acts as the unit. Projection preserves the unit
and products.

\emph{Exactness on complexes.}
Write $\arch^1(V)_n$ for the second term at $n$ on $V\in\Nori$.
Both columns are exact on $\Nori$. Indeed, the weight graded pieces
are exact and the pure categories semisimple by
Theorem~\ref{thm:nori-input}
\cite[Corollary~6.16, Proposition~6.17 and Theorem~6.24]{ivorra2023}.
This gives exactness of the first column. On pure structures the
maps preserve the direct decomposition into Hodge types, so each
type is exact by exactness of $B$. The indicated eigenspace is the
image of the projector $(\id+(-1)^{n-1}\CL)/2$ on the sum of types.
Quotienting this exact functor by the exact subfunctor of Tate
vectors preserves exactness by the kernel-cokernel sequence.

For a bounded complex $V^\bullet$, in column $\epsilon$ and input
degree $j$ the differential is the column arrow plus $(-1)^\epsilon$
times the input differential. The product with a second factor in
column $\epsilon'$ carries the sign $(-1)^{j\epsilon'}$ from
interchanging the two middle degrees. These are the tensor signs
for the displayed order of totalization. Filtering by columns gives
first the columns on $H^j(V^\bullet)$, so totalization preserves
quasi-isomorphisms. It commutes with cones by multiplying the
shifted summand in column $\epsilon$ by $(-1)^\epsilon$.
Tensor products preserve quasi-isomorphisms in each variable by
exactness of tensor on $\Nori$ and boundedness on the source, and
by tensoring over $\kk$ on the target. Thus the products, unit
and projection descend together to the derived localization.
Composing with the exact symmetric monoidal $\nu$ of
Theorem~\ref{thm:nori-input}
\cite[Theorems~4.1 and~4.5]{tubach2025}
gives the asserted exact lax symmetric monoidal functors and
monoidal transformation. The two columns enlarge the degree range
of a bounded complex by at most one. Each block is finite
dimensional in each degree by the Betti description, $u=0$, and
only integral labels occur. This gives finite values.

\emph{Tate translations.}
For $a\in\ZZ$ the identity of $\QQ(a)$ is closed in the first
column at label $-a$. It gives the map
$\Line_{-a}\to\arch(\unit_{\QQ}(a))$.
Multiplication by it identifies $\arch(V)_{n+a}$ with
$\arch(V(a))_n$. Indeed, twisting subtracts
$a$ from both indices and multiplies the sign by $(-1)^a$.
It carries the Tate spaces at $n+a$ and $n+a-1$ to those at $n$
and $n-1$, respectively, and leaves $N$ unchanged by the tensor
identity. These identifications hold termwise. The identities of
the Tate lines multiply by addition of twists and project to the
translated units of Proposition~\ref{prop:tate-vectors}.

\emph{The fiber and the weight bounds.}
For $M\in\Mot(\QQ)$ the projection is termwise surjective on a
bounded representative of $\nu M$. Its kernel is the second
column shifted by $[-1]$. Exactness of this column gives
\[
 H^i\bigl(\fib(\arch(M)\to\Tatevec(M))\bigr)_n
       \simeq \arch^1(H^{i-1}\nu M)_n .
\]
Suppose that $M$ has Chow weights $\ge b$. If the right hand side
is nonzero, some type $(p,q)$ of $H^{i-1}\nu M$ has $p,q<n$.
By Theorem~\ref{thm:nori-input}
\cite[Proposition~4.9]{tubach2025} and Proposition~\ref{prop:nori},
\[
             i-1+b\le p+q\le 2n-2 .
\]
Thus $\wt(n)=2n\ge i+b+1$ on the fiber. In the cohomology sequence
of the projection this bound on the fiber and the bound $i+b$ on
$\Tatevec$ from Proposition~\ref{prop:tate-vectors} give the
bound $i+b$ on $\arch$.

\emph{Artin objects.}
By Proposition~\ref{prop:nori} only type $(0,0)$ occurs, with
complexified Betti space $U\otimes\kk$, so $N_U=0$.
Proposition~\ref{prop:tate-vectors} gives $\invar(U)$ at zero
in the first column. For $(p,q)=(0,0)$ the inequalities $p,q<n$
hold exactly for $n\ge1$. We take the $(-1)^{n-1}$-eigenspace
of $\CL$ there and divide by $\invar(U)$ only when $n-1=0$.
Equivariant matrices commute with
$\CL$ and carry invariants to invariants. The formulas therefore
respect these matrices and extend by complex linearity and passage
to summands. All positive-degree classes lie in the second column,
so their pairwise products vanish.
\end{proof}

\section{Artin orders in the open strip}\label{sec:10-orders}

We turn from the integral labels of the term at infinity to the
open strip $\strip$ of Notation~\ref{not:arithmetic}. Fix a finite
Galois extension $K/F$ of number fields with group $G$. We collect the
Artin orders at each $z\in\strip$ in a virtual character of $G$.
Its fixed dimensions recover the orders of the Dedekind zeta functions
of all intermediate fields. Restriction to cyclic subgroups bounds
each coefficient. By passing to characters of dimension one we also
bound the sum of absolute orders in each interval of unit height.

Write $\Irr G$ for the irreducible complex characters, $\Reg_G$ for
the regular character and $\Indrep_H^G$ for induction from $H\le G$.
We use the inner product
\[
  (\alpha,\beta)_G=\frac{1}{|G|}\sum_{x\in G}
                           \alpha(x)\overline{\beta(x)}.
\]
For characters of representations $P,Q$, respectively, this is the
trace of the averaging projector on $\Hom_{\CC}(Q,P)$, hence the
dimension of $\Hom_G(Q,P)$. At a finite place $v$ of $F$ we take
inertia $I_v$ and a lift of arithmetic Frobenius $\froba_v$ at a
place of $K$ above $v$.

\begin{definition}[Completion]\label{def:completion}
Let $K/F$ be finite Galois with group $G$ and let $V$ be a
finite-dimensional complex representation of $G$. Write $\Lart_F(V,s)$
for its Artin function, with local factors
$\det(1-q_v^{-s}\froba_v\mid V^{I_v})^{-1}$, where $q_v$ is the
residue cardinality at $v$. Define
\[
  \GammaR(s)=\pi^{-s/2}\Gamma(s/2),\qquad
  \GammaC(s)=2(2\pi)^{-s}\Gamma(s).
\]
Let $\Gamma_\infty(V,s)$ be the product over real places of
$\GammaR(s)^{d_v^+}\GammaR(s+1)^{d_v^-}$ and over complex places
of $\GammaC(s)^{\dim V}$. Here $d_v^\pm$ are the dimensions of the
eigenspaces of conjugation at $v$. Put
\[
 \begin{aligned}
   A_V&=|\operatorname{disc} F|^{\dim V}
         N_{F/\QQ}\mathfrak f_V, &
   \Lambda_F(V,s)&=A_V^{s/2}\Gamma_\infty(V,s)\Lart_F(V,s),\\
   h_V&=\dim V^G,&
   X_F(V,s)&=(s(s-1))^{h_V}\Lambda_F(V,s),
 \end{aligned}
\]
where $\mathfrak f_V$ is the Artin conductor ideal. We also use
characters in place of representations and omit $F$ when $F=\QQ$.
Write $\artord_\chi(z)=\ord_z\Lart_F(\chi,s)$ for $z\in\strip$.
\end{definition}

We shall use the identities
\[
  \GammaR(s)\GammaR(s+1)=\GammaC(s),\qquad
  \Gamma(z)\Gamma(1-z)=\frac{\pi}{\sin\pi z}.
\]
Indeed, in the product of two gamma integrals the variables
$t_1+t_2$ and $x=t_1/(t_1+t_2)$ give
\[
  \frac{\Gamma(z)\Gamma(z')}{\Gamma(z+z')}
    =\int_0^1 x^{z-1}(1-x)^{z'-1}\,dx
    \qquad(\operatorname{Re}z,\operatorname{Re}z'>0).
\]
For $z=z'=s/2$ the substitution $y=(2x-1)^2$ on the two halves
gives $2^{1-s}$ times the same integral with parameters $1/2,s/2$.
This gives the first identity since $\Gamma(1/2)=\sqrt\pi$.
For $z'=1-z$ put $t=x/(1-x)$. Integrating $t^{z-1}/(1+t)$ around
the cut along the positive axis, with $0<\arg t<2\pi$, gives
\[
  (1-e^{2\pi i z})\int_0^\infty\frac{t^{z-1}}{1+t}\,dt
       =2\pi i e^{\pi i(z-1)} .
\]
The integrals over the two circular arcs tend to zero for
$0<\operatorname{Re}z<1$. This proves the second identity by
continuation. Together with $\Gamma(z+1)=z\Gamma(z)$ it shows
that the gamma factors are
holomorphic and nonvanishing on $\operatorname{Re}s>0$.

\begin{theorem}[Artin formalism and functional equation]\label{thm:artin}
In Definition~\ref{def:completion} the Euler product converges absolutely
for $\operatorname{Re}s>1$. It is unchanged by inflation, takes sums
to products and induction from a subgroup $H\le G$ to change of base
from $K^H$ to $F$. The trivial and regular representations give
$\zeta_F$ and $\zeta_K$, respectively. Every character is an integral
linear combination of inductions of characters of dimension one.
The latter characters on their fields give Hecke functions, entire
for nontrivial characters, with just a simple pole at $1$ for the
trivial character. In general there is meromorphic continuation and
\[
    \Lambda_F(V^\vee,1-s)=W(V)\Lambda_F(V,s),
    \qquad |W(V)|=1.
\]
\end{theorem}

We use the normalization and the meromorphic continuation of
\cite[Definitions~4.4.2 and~4.4.7, Proposition~4.4.3 and
Theorem~4.4.8, with the clarification on p.~90]{kahn2016}.
For induction, the zeta functions and the one-dimensional case see
\cite[Definition~2.1, Lemma~2.2, Corollary~2.4 and the proof of
Corollary~2.6]{hu2021}. In the induction identity the factor at $v$
is the product over \emph{all} places of $K^H$ above $v$.
Negative coefficients in the character decomposition allow poles.

\begin{theorem}[Fr\"ohlich--Queyrut]\label{thm:sign}
For a representation $V$ as in Definition~\ref{def:completion}
which admits a real form, the global sign $W(V)$ is $1$.
\end{theorem}

This is \cite[Th\'eor\`eme, p.~133]{queyrut1974} applied to an
actual real representation. To use it at the center we shall exhibit
the real form.

\begin{proposition}[Virtual characters of orders]\label{prop:orders}
For $z\in\strip$ form the virtual character
\[
     \deckchar_z=\sum_{\chi\in\Irr G}\artord_\chi(z)\chi,
        \qquad d_H(z)=\ord_z\zeta_{K^H}(s).
\]
Then $\dim\deckchar_z^H=d_H(z)$ and for every linear character
$\mu$ of $H$,
\[
   (\deckchar_z,\Indrep_H^G\mu)_G
        =\ord_z\Lart_{K^H}(\mu,s)\ge0 .
\]
In particular the restrictions to cyclic subgroups are characters,
$\sum_\chi\artord_\chi(z)^2\le d_{\{1\}}(z)^2$, and passage to a
quotient amounts to invariants under its kernel. We have
\[
  \artord_\chi(z)=\artord_{\chi^\vee}(1-z)
                 =\artord_{\chi^\vee}(\overline z).
\]
For a self-dual irreducible admitting an invariant symmetric
nondegenerate bilinear form, $\artord_\chi(1/2)$ is even.
\end{proposition}

In particular, away from the zeros of $\zeta_K$ in $\strip$ every
coefficient of $\deckchar_z$ vanishes.

\begin{proof}
We compute the pairings by induction, use cyclic restrictions for
the norm estimate and apply the functional equation to the orders
and to the leading Laurent coefficient at the center.

\smallskip
\noindent\emph{Pairings and quotients.}
By Theorem~\ref{thm:artin} each Artin function is meromorphic on
$\CC$. Absolute convergence gives nonvanishing on
$\operatorname{Re}s>1$, so all its orders are defined and integral.
Multiplicativity gives, for every character $\psi$ of $G$,
\[
  (\deckchar_z,\psi)_G
    =\sum_{\chi\in\Irr G}\artord_\chi(z)(\chi,\psi)_G
    =\ord_z\Lart_F(\psi,s).
\]
A $G$-map out of an induced representation is determined by its
restriction to the fiber at the identity coset, and each $H$-map
there extends by translation to a $G$-map. Thus for a linear
character $\mu$ of $H$ we have
\[
  (\deckchar_z|_H,\mu)_H
    =(\deckchar_z,\Indrep_H^G\mu)_G
    =\ord_z\Lart_{K^H}(\mu,s)\ge0
\]
by Theorem~\ref{thm:artin}, since the function of a line is
holomorphic in $\strip$. For $\mu=1$ the first term is the virtual
fixed dimension and the last order is $d_H(z)$.
For $N\triangleleft G$ the $N$-fixed space in
an irreducible is $G$-stable. It is the whole space for an inflation
from $G/N$ and zero otherwise. Inflation preserves the Artin function,
so $\deckchar_z^N$ is the character of orders for $K^N/F$.

\smallskip
\noindent\emph{The norm estimate.}
Every irreducible of a cyclic subgroup is linear, so the pairings
above give a genuine character on that subgroup. On $\langle g\rangle$
its degree is $\deckchar_z(1)=d_{\{1\}}(z)$ and its value at $g$
is a sum of that many roots of unity. Character orthogonality gives
\[
  \sum_{\chi\in\Irr G}\artord_\chi(z)^2
    =\frac{1}{|G|}\sum_{g\in G}|\deckchar_z(g)|^2
    \le d_{\{1\}}(z)^2 .
\]

\smallskip
\noindent\emph{Reflection and conjugation.}
The factors completing $\Lart_F$ are regular and nonzero in $\strip$,
so the functional equation gives
$\artord_\chi(z)=\artord_{\chi^\vee}(1-z)$.
A $G$-invariant positive Hermitian metric, obtained by averaging,
identifies the dual with the conjugate representation. Conjugating
each Euler factor on $\operatorname{Re}s>1$ and continuing gives
\[
  \Lart_F(\chi^\vee,\overline{s})=\overline{\Lart_F(\chi,s)}.
\]
This proves the second symmetry of the orders.

\smallskip
\noindent\emph{Parity at the center.}
Let $B$ be the symmetric form in the assertion. Take the Hermitian
metric linear in the first argument and write
$B(x,y)=\langle x,Jy\rangle$. Then $J$ is invertible, antilinear
and $G$-equivariant. By irreducibility $J^2=c\,\id$, and
\[
  \langle Jx,Jx\rangle=B(Jx,x)=B(x,Jx)=\langle x,J^2x\rangle
\]
gives $c>0$. The involution $J_0=c^{-1/2}J$ defines a real form,
since $(x+J_0x)/2$ and $(x-J_0x)/(2i)$ are fixed by $J_0$ and
give the real and imaginary parts of $x$. By Theorem~\ref{thm:sign}
the self-dual completion is invariant under $s\mapsto1-s$.
Reflection multiplies its leading Laurent term at $1/2$ by
$(-1)^{\artord_\chi(1/2)}$, even for a pole. The exponent is
therefore even.
\end{proof}

\begin{lemma}[Positive induction]\label{lem:induction}
For a finite group $G$ and $\chi\in\Irr G$, put
\[
   b^\pm(C,\mu)=\sum_{\langle x\rangle=C}
                      |\mu(x)\pm\chi(x)|^2
\]
for $C\le G$ cyclic and $\mu\in\Irr C$, including $C=\{1\}$.
These are nonnegative integers, and as virtual characters
\[
   2|G|(\Reg_G\pm\chi)=
     \sum_{C,\mu} b^\pm(C,\mu)\Indrep_C^G\mu .
\]
\end{lemma}

The two signs give decompositions with the same multiplier and
the same family of inducing characters.

\begin{proof}
Put $\chi_C=\chi|_C$. The function $x\mapsto|\mu(x)\pm\chi(x)|^2$
on $C$ is the virtual character
$(\mu\pm\chi_C)(\mu^\vee\pm\chi_C^\vee)$.
Its sum on each subgroup is an integer, since its average is the
virtual fixed dimension. Subtracting the sums over generators of
proper subgroups inductively gives integrality of $b^\pm(C,\mu)$.
Nonnegativity follows from the squares.

Fix $\theta\in\Irr G$ and let $n_{C,\mu}$ be the multiplicity of
$\mu$ in $\theta|_C$. By evaluation on the identity coset this is
the multiplicity of $\theta$ in $\Indrep_C^G\mu$. For each $x\in G$
take $C=\langle x\rangle$. The sums of $n_{C,\mu}$ and of
$n_{C,\mu}\mu(x)$ over $\mu$ are $\theta(1)$ and $\theta(x)$,
respectively. Expanding the squares and using orthogonality, we get
\[
 \begin{aligned}
   \sum_{C,\mu} b^\pm(C,\mu)n_{C,\mu}
     &=\sum_{x\in G}\bigl(\theta(1)(1+|\chi(x)|^2)
             \pm2\operatorname{Re}(\theta(x)\overline{\chi(x)})\bigr)\\
     &=2|G|\bigl(\theta(1)\pm(\theta,\chi)_G\bigr).
 \end{aligned}
\]
This is the required multiplicity since $\Reg_G$ contains $\theta$
with multiplicity $\theta(1)$.
\end{proof}

\begin{lemma}\label{lem:induced-x}
The entire or meromorphic functions $X_F(V,s)$ take sums to products,
are unchanged by inflation and satisfy
$X_F(\Indrep_H^G V,s)=X_{K^H}(V,s)$ for every representation $V$
of a subgroup $H\le G$. Consequently they are signed products of the
cleared completions of characters of dimension one over intermediate
fields.
\end{lemma}

The equality includes the conductor powers. In particular the
signed product, in which negative integral exponents are allowed,
retains the normalization of $X_F$.

\begin{proof}
We compare the finite and infinite factors and the powers clearing
the poles. The functional equation then determines the remaining
positive scale.

\smallskip
\noindent\emph{Euler factors, invariants and gamma factors.}
The finite factors agree by Theorem~\ref{thm:artin}. The dimensions
$h_V$ are additive and unchanged by inflation. An invariant vector
of an induction is specified by an invariant vector of the inducing
subgroup on the identity coset, so the clearing powers agree as well.

For the gamma factors, sums add the exponents and inflation preserves
the conjugation actions. In the induction formula, extend an embedding
representing an infinite place of $F$ to $K$. The cosets $G/H$ index
the extensions of the embedding to $K^H$. Over a complex place each
coset contributes one copy of the inducing space at a complex place.
Over a real place the fixed cosets of conjugation $c_v$ give the
real places above it. On the fiber of a fixed coset $gH$ the action
is that of $g^{-1}c_vg\in H$, conjugation at the corresponding place.
Each exchanged pair gives one complex place. On such a pair the two
eigenspaces have dimension $\dim V$ each, since projection to one
fiber identifies each eigenspace with that fiber. The identity
$\GammaR(s)\GammaR(s+1)=\GammaC(s)$ gives the required contribution.

\smallskip
\noindent\emph{Equality of the scales.}
By Definition~\ref{def:completion} the quotient in each comparison is
$c^{s/2}$ for some $c>0$. The comparison for the duals gives a
quotient $(c')^{s/2}$ with $c'>0$. Indeed induction commutes with
duality by pairing the corresponding fibers and summing over cosets.
Also $h_{V^\vee}=h_V$ by averaging, and $s(s-1)$ is invariant under
reflection. Dividing the functional equations of
Theorem~\ref{thm:artin} therefore gives
\[
     (c')^{(1-s)/2}=\eta_0\,c^{s/2},\qquad |\eta_0|=1 .
\]
Taking absolute values at $s=0,1$ after meromorphic cancellation
gives $c'=c=1$. Applying the sum and induction formulas to the two
sides of an integral character decomposition in
Theorem~\ref{thm:artin}, with negative terms moved to the other
side, gives the signed product.
\end{proof}

Write $\adeles_F$ for the ring of ad\`eles of $F$. We specify the
reciprocity convention to identify the finite Euler product and the
signs at infinity on each inducing line.

\begin{theorem}[Reciprocity on finite characters]\label{thm:cft}
For a number field $F$, arithmetic reciprocity identifies a
one-dimensional character $\mu$ of a finite Galois group over $F$
with a finite-order character $\lambda$ on
$\adeles_F^\times/F^\times$. At finite places the units map
onto inertia in the abelian quotient and a uniformizer acts by
arithmetic Frobenius on the unramified part. At a real place a
negative number acts by conjugation.
\end{theorem}

We use \cite[Ch.~I, \S1, Ch.~V, \S5 and Summary~5.10,
Ch.~VII, \S\S8--9]{milne2020} and
\cite[\S4.1 and Theorem~4.2]{niibo2016}.
In particular, ramification in the Euler product of a line is
detected by the restriction of its own local character to the units.

\begin{theorem}[Landau]\label{thm:landau}
Let $\chi$ be a primitive finite-order narrow ray class character
of a number field, with finite modulus its conductor. Use its Euler
product with all factors away from the conductor and the real signs
of the character in the gamma factors. The completion of
Definition~\ref{def:completion}, multiplied by $s(s-1)$ only for
the trivial character, is entire of order at most one and nonzero
on $\operatorname{Re}s=1$.
\end{theorem}

For the primitive character see
\cite[Definition~XII, S\"atze~XLVII, LVI, LVIII, LXI--LXIV and
LXXIII, especially pp.~100--101, 103--104 and~109]{landau1918}.
With $r_2$ complex places and $q$ odd real places, the completion
using the ray class conductor before clearing is
$2^{r_2}\pi^{-q/2}\Phi(s,\chi)$ in Landau's notation.
The factors $2$ come from $\GammaC(s)$ and the extra powers
$\pi^{-1/2}$ from $\GammaR(s+1)$.

\begin{lemma}[Growth and boundary]\label{lem:growth}
For every one-dimensional $\mu$ over $F$, the function
$X_F(\mu,s)$ is entire and has zeros only in $\strip$.
For $R\ge2$ we have
\[
  \max_{|s|\le R}\log^+|X_F(\mu,s)|\ll_{F,\mu} R\log R .
\]
The number of strip zeros of $\zeta_F$ with
$T\le\operatorname{Im}s\le T+1$, counted with multiplicity, is
$O_F(\log(2+|T|))$ for $T\in\RR$. For arbitrary $V$ the divisor
of $X_F(V,s)$ is supported in $\strip$ and the sum of the absolute
orders in the same interval is $O_{F,V}(\log(2+|T|))$.
\end{lemma}

We count zeros on each inducing line before cancellation in a
signed product. This gives an estimate for zeros and poles together.

\begin{proof}
We first match the inducing line with its primitive ray class
character. We then use the functional equation and growth on
exterior vertical lines to count zeros and bound the maximum on
disks.

\smallskip
\noindent\emph{The primitive character.}
By Lemma~\ref{lem:induced-x} we may pass to the cyclic quotient
cut out by $\mu$. Let $\lambda$ be the continuous character of
Theorem~\ref{thm:cft}, with local components $\lambda_v$.
At a finite place $v$ write $\mathfrak p_v$ for the prime and
$\integers_v$ for the local ring of integers. Put
\[
 U_v(0)=\integers_v^\times,\qquad
 U_v(j)=1+\mathfrak p_v^j\integers_v\quad(j\ge1),\qquad
 n_v=\min\{j\ge0:\lambda_v|_{U_v(j)}=1\}.
\]
The kernel of $\lambda$ is open, so the minima exist and only
finitely many are positive. Set $\mathfrak f=\prod_v\mathfrak p_v^{n_v}$
over the finite places. On fractional ideals prime to $\mathfrak f$
define $\xi$ multiplicatively by
$\xi(\mathfrak p_v)=\lambda_v(\varpi_v)$ for a uniformizer $\varpi_v$.
This is independent of the uniformizer. A continuous finite-order
character is trivial on the connected groups $\CC^\times$ and
$\RR_{>0}$. At each real place take $e_v\in\{0,1\}$ with
$\lambda_v(-1)=(-1)^{e_v}$. For $a\in F^\times$ a unit at the
primes dividing $\mathfrak f$, triviality on the principal id\`ele gives
\[
   \xi((a))=\prod_{v\mid\mathfrak f}\lambda_v(a)^{-1}
             \prod_{v\ {\rm real}}\operatorname{sgn}(a_v)^{e_v}.
\]
The first product is $1$ when $a$ is congruent to $1$ modulo
$\mathfrak f$. Thus $\xi$ is a narrow ray class character with
the indicated signs. All real sign patterns occur in
$1+\mathfrak f$, since the image
of $\mathfrak f$ is a full lattice at infinity and each open
orthant contains arbitrarily large balls.

For $n_v>0$ choose $r_v\in U_v(n_v-1)$ with $\lambda_v(r_v)\ne1$.
By the Chinese remainder theorem choose $a\in\integers_F$ congruent
to $r_v$ modulo $\mathfrak p_v^{n_v}$ and to $1$ at the other prime
powers in $\mathfrak f$. Adding a sufficiently large positive
rational integer in $\mathfrak f$ makes $a$ totally positive.
Now $(a)$ is prime to $\mathfrak f$ and
$\xi((a))=\lambda_v(r_v)^{-1}\ne1$, although $a$ is congruent to $1$
modulo $\mathfrak f/\mathfrak p_v$. Hence no exponent can be lowered,
so $\xi$ is primitive of finite conductor $\mathfrak f$.
If $\xi$ is trivial, $\mathfrak f$ is the unit ideal, the signs
are trivial and all uniformizers have value $1$. Then $\lambda$
and $\mu$ are trivial. The converse follows from their definitions.

\smallskip
\noindent\emph{The divisor of a line.}
By Theorem~\ref{thm:cft}, $n_v>0$ exactly when inertia acts
nontrivially on the line, in which case the local invariant space
is zero. At every other finite place arithmetic Frobenius acts by
$\xi(\mathfrak p_v)$, even if $K/F$ ramifies there. Thus the
primitive Euler product agrees with $\Lart_F(\mu,s)$.
The exponents $e_v$ give precisely the negative conjugation
eigenspace dimensions at the real places. The clearing powers
agree by the triviality criterion. Replacing the scale of the
primitive completion by the Artin scale amounts to a factor
\[
   \left(\frac{A_\mu}{|\operatorname{disc}F|\,
                          N_{F/\QQ}\mathfrak f}\right)^{s/2}.
\]
This factor is entire of order at most one and nowhere zero.
Theorem~\ref{thm:landau} therefore gives entireness, order at most
one and nonvanishing on $\operatorname{Re}s=1$ for $X_F(\mu,s)$.
The Euler product gives nonvanishing to the right of that line.
Applying this to the dual and using the functional equation of
Theorem~\ref{thm:artin} excludes zeros on $\operatorname{Re}s\le0$.

\smallskip
\noindent\emph{Estimates on exterior lines.}
Put $\beta=\pi[F:\QQ]/4$. For $\operatorname{Re}s\ge2$ the
Euler products of $\mu$ and $\mu^\vee$ and their reciprocals have
modulus at most $\zeta_F(2)$, by comparison at each prime with
$(1-q_v^{-2})^{-1}$. Gamma reflection and recurrence give, for
$y\in\RR$ and with the limiting value at zero,
\[
   |\Gamma(1+iy)|^2=\frac{\pi y}{\sinh\pi y},\qquad
   |\Gamma(1/2+iy)|^2=\frac{\pi}{\cosh\pi y}.
\]
On $\operatorname{Re}s=2,4$ all gamma arguments have positive
integral or half-integral real part. Recurrence thus gives the
decay $e^{-\pi|t|/4}$ per real place and $e^{-\pi|t|/2}$ per complex
place at height $t$, up to upper and lower powers of $2+|t|$.
Reflecting the line at $4$ for the dual gives the line at $-3$.
Consequently for some integer $M\ge0$ depending on $F,\mu$,
\[
 \begin{aligned}
   e^{\beta|t|}|X_F(\mu,\sigma+it)|
      &\ll_{F,\mu}(2+|t|)^M &&(\sigma\in\{-3,4\}),\\
   e^{\beta|t|}|X_F(\mu,2+it)|
      &\gg_{F,\mu}(2+|t|)^{-M} &&(t\in\RR).
 \end{aligned}
\]

\smallskip
\noindent\emph{Zeros in a unit interval.}
Take a finite multiset $\mathcal Z$ of zeros of $X_F(\mu,s)$,
each taken at most with its multiplicity. For either sign put
\[
   P_\pm(s)=\frac{e^{\pm i\beta s}X_F(\mu,s)}{(4+s)^M}
               \prod_{\rho\in\mathcal Z}\frac{3}{s-\rho}.
\]
After cancellation these functions are holomorphic on
$-3\le\operatorname{Re}s\le4$. On the two vertical edges each
factor in the product has modulus at most one since $\rho\in\strip$.
Thus $|P_\pm|$ is bounded there independently of $\mathcal Z$.
Apply the maximum principle on rectangles of height tending to
infinity to $e^{\varepsilon s^2}P_\pm(s)$, $0<\varepsilon\le1$.
On the vertical edges the new factor has modulus at most $e^{16}$.
On the horizontal edges the product tends uniformly to zero for
each fixed $\varepsilon$ and $\mathcal Z$, since order at most one
gives $\log^+|X_F(\mu,s)|=O_{F,\mu}(|s|^{3/2})$ as $|s|\to\infty$.
Letting the height tend to infinity and then $\varepsilon$ to zero
gives $|P_\pm(s)|\ll_{F,\mu}1$ for $-3\le\operatorname{Re}s\le4$,
uniformly in $\mathcal Z$.

Now take all zeros at heights in $[T,T+1]$ with multiplicity.
There are finitely many since they lie in a compact rectangle and
the entire function is nonzero at $2$. At $s=2+iT$ we have
$|s-\rho|\le\sqrt5$ for each of them. Choosing the sign for which
the exponential has modulus $e^{\beta|T|}$, the lower estimate at
$2+iT$ gives
\[
   (3/\sqrt5)^{|\mathcal Z|}
      \ll_{F,\mu}(2+|T|)^{2M}.
\]
This proves the logarithmic count for a line.

\smallskip
\noindent\emph{Growth on disks.}
Taking $\mathcal Z$ empty and the sign giving
$|e^{\pm i\beta s}|\ge1$ bounds the cleared completion $X_F(\mu,s)$
by $O_{F,\mu}((4+R)^M)$ on the part of $|s|\le R$ between the
two vertical edges.
For $\operatorname{Re}s\ge2$ we use the Euler product bound and
\[
    |\Gamma(x+iy)|\le\Gamma(x)\le 1+\lceil x\rceil!
       \qquad(x\ge1),
\]
by splitting the defining integral at $1$. All gamma arguments
have real part at most $R+1$ on this part of the disk. The gamma
factors thus contribute $O_F(R\log R)$ to the upper bound for the
logarithm, and the scale and clearing powers contribute
$O_{F,\mu}(R+\log R)$. Reflection applies the same bound with
radius $R+1$ to the dual for $\operatorname{Re}s\le-1$.
Together the three regions give the asserted disk estimate.

\smallskip
\noindent\emph{Dedekind zeros and arbitrary representations.}
For the trivial character the zeros in $\strip$ are exactly those
of $\zeta_F$, with the same orders. For a general $V$ use
Lemma~\ref{lem:induced-x} in the field cut out by $V$ to write
\[
   X_F(V,s)=\prod_j X_{F_j}(\mu_j,s)^{a_j}
\]
with $F_j$ intermediate fields, $\mu_j$ linear characters and
$a_j\in\ZZ$. The divisor is supported in the union of the zero
sets of these factors, hence in $\strip$. At each point its absolute
order is at most the sum of their orders weighted by $|a_j|$.
The unit interval estimates for these finitely many lines give
the required bound for $V$.
\end{proof}

\section{Artin multiplicities from additive tests}\label{sec:11-mellin}

We retain the notation of Section~\ref{sec:10-orders}. We construct two
multiplicity spaces at each point of $\strip$ from ideals generated by
Mellin transforms. The difference of their dimensions gives the Artin
order, so a pole of order $r$ contributes $-r$. The construction
needs no bound on the real parts of the zeros within $\strip$.

Let $F$ be a number field, $\mu$ a one-dimensional character of a finite
Galois group over $F$, and $\lambda$ its id\`ele class character under
the arithmetic reciprocity of Theorem~\ref{thm:cft}. We also write
$\lambda$ for its pullback to $\adeles_F^\times$ and $\lambda_v$
for its restriction to $F_v^\times$.

\begin{definition}[Additive tests]\label{def:tests}
Let $\mathcal R$ be the sheaf of holomorphic functions on $\strip$.
Write $I_{F,\mu}$ for the ideal sheaf generated by the continuations
to $\strip$ of
\[
    \int_{\adeles_F^\times}\Phi(x)\lambda(x)|x|^s\,d^\times x,
       \qquad \Phi(0)=\int_{\adeles_F}\Phi(x)\,dx=0 .
\]
Here $\Phi$ ranges over additive Schwartz--Bruhat functions, $dx$ is
any additive Haar measure, and the integral on the left starts on
$\operatorname{Re}s>1$. Use the product of normalized absolute values,
with the squared complex modulus. Give finite units mass one and
take angular probability times $d\log|x|_v$ at each infinite place.
Write $I_F=I_{F,1}$.
\end{definition}

\begin{lemma}[One test on each line]\label{lem:gaussian}
The indicated continuations exist and are holomorphic on $\strip$.
In fact $I_{F,\mu}=X_F(\mu,-)\mathcal R$.
A single test with the two constraints gives exactly $X_F(\mu,s)$.
It can be obtained from Gaussians times monomials at infinity,
integral-ring indicators at unramified finite places and inverse
characters on the units, extended by zero, at ramified places, by
linear combinations of dilations and derivatives of dilations.
\end{lemma}

Thus one test attains the least order of vanishing at every point
of the strip simultaneously.

\begin{proof}
We first factor the finite Euler product out of every integral.
We then obtain the completion from a product test and impose the two
constraints by dilation.

\emph{Every transform is divisible by the completion on the strip.}
Write $\mathcal Z(\Phi,s)$ for the integral of Definition~\ref{def:tests},
initially allowing arbitrary additive Schwartz--Bruhat tests.
Each test is a finite sum of products of a Schwartz function on the
full archimedean space and local tests $\Phi_v$ at the finite places.
Indeed the finite part has compact support and is constant on cosets
of a compact open subgroup, which we can take to be a product.
Outside finitely many places $\Phi_v$ is the indicator of the local
ring of integers $\integers_v$ and $\lambda_v$ is unramified.

At a finite place $v$ choose a uniformizer $\varpi_v$. The local
integral is
\[
  \sum_{n\in\ZZ}
  \bigl(\lambda_v(\varpi_v)q_v^{-s}\bigr)^n
  \int_{\integers_v^\times}
      \Phi_v(\varpi_v^n \xi)\lambda_v(\xi)\,d^\times \xi .
\]
Compact support cuts off the sum below. For $n$ sufficiently large,
local constancy gives $\Phi_v(\varpi_v^n \xi)=\Phi_v(0)$ on the units.
The unit average of $\lambda_v$ is $1$ in the unramified case and
zero otherwise. Hence the tail is geometric in the first case and
vanishes in the second. By Theorem~\ref{thm:cft} the local Artin
factor is $(1-\lambda_v(\varpi_v)q_v^{-s})^{-1}$ in the first
case and $1$ in the second. Thus the local integral is that factor
times a Laurent polynomial in $q_v^{-s}$. For the unramified
indicator test the polynomial is $1$.

The archimedean integral is holomorphic for $\operatorname{Re}s>0$.
In each radial variable $r=|x|_v$ the weight at zero is
$r^{\operatorname{Re}s}\,d\log r$, and rapid decay in all variables
gives integrable bounds at infinity, locally uniformly in $s$.
On $\operatorname{Re}s>1$ the integral converges absolutely, since
the product of the integrals of the absolute values at unexceptional
places is bounded by $\zeta_F(\operatorname{Re}s)$.
Consequently $\mathcal Z(\Phi,s)$ continues as $\Lart_F(\mu,s)$
times a holomorphic function on $\operatorname{Re}s>0$.
Theorem~\ref{thm:artin} gives holomorphy of this Artin function on
$\strip$. The factors multiplying it in Definition~\ref{def:completion}
are units there, so every such transform belongs to
$X_F(\mu,-)\mathcal R$ on $\strip$.

\emph{A product test gives the completion.}
Use the indicator of $\integers_v$ at each unramified finite place.
At a ramified place use $\lambda_v^{-1}$ on $\integers_v^\times$
and zero elsewhere. Its local integral is $1$.
At a real place write $\lambda_v(x)=\operatorname{sgn}(x)^{\epsilon_v}$
with $\epsilon_v\in\{0,1\}$ and take $2x^{\epsilon_v}e^{-\pi x^2}$.
By Theorem~\ref{thm:cft}, $(-1)^{\epsilon_v}$ is the sign of
conjugation on $\mu$.
At a complex place $\lambda_v$ is trivial by connectedness, and we take
$2e^{-2\pi x\overline x}$. With angular mass one the respective
integrals are
\[
 \begin{aligned}
  2\int_0^\infty r^{s+\epsilon_v}e^{-\pi r^2}\,d\log r
    &=\GammaR(s+\epsilon_v),\\
  2\int_0^\infty r^s e^{-2\pi r}\,d\log r
    &=\GammaC(s).
 \end{aligned}
\]
Here $r=x\overline x$ at the complex place. For an id\`ele $y$ put
$\tau_y\Phi(x)=\Phi(y^{-1}x)$. Change of variables gives
\[
  \mathcal Z(\tau_y\Phi,s)=\lambda(y)|y|^s\mathcal Z(\Phi,s),
  \qquad \int_{\adeles_F}\tau_y\Phi\,dx=|y|\int_{\adeles_F}\Phi\,dx .
\]
Take $y_t$ equal to $e^{t/[F:\QQ]}$ at every infinite place and
$1$ elsewhere. Then $|y_t|=e^t$ and $\lambda(y_t)=1$.
Applying $\tau_{y_t}$ at $t=(\log A_\mu)/2$ to the product test
gives a test $\Phi_1$ with transform $\Lambda_F(\mu,s)$.

\emph{Dilation imposes both constraints.}
If $\mu$ is nontrivial, choose $y$ of norm one with $\lambda(y)\ne1$.
Such a $y$ exists since the $y_t$ give a section of the norm on which
$\lambda$ is trivial. The test
\[
    \frac{\tau_y\Phi_1-\Phi_1}{\lambda(y)-1}
\]
vanishes at the origin, has additive integral zero and retains
the same transform.
For $\mu=1$ take instead
\[
    \left.(\partial_t^2-\partial_t)\tau_{y_t}\Phi_1\right|_{t=0}.
\]
The value at zero is constant under these dilations and the additive
integral scales by $e^t$. The transform scales by $e^{ts}$, so the
operator multiplies it by $s(s-1)$. The derivatives preserve the
Schwartz class and pass under the integrals on $\operatorname{Re}s>1$
by Gaussian decay, uniform for $t$ near zero. In both cases we have
obtained $X_F(\mu,s)$, proving the reverse inclusion of ideals.
\end{proof}

We now work over $\QQ$ with finite-dimensional complex representations
of finite image. Positive induction gives two products of test ideals
for each simple character. We combine these with the test ideal of
the kernel field to form two quotients without first listing any
zeros or poles.

\begin{definition}[Two ideals]\label{def:ideals}
For an irreducible $\chi$ of $\Gabs$ of finite image, let
$\kernelK_\chi$ be the field of its kernel. Write $K=\kernelK_\chi$,
$G=\Gal(K/\QQ)$, $q=2|G|$ and $D=I_K$. Form the sheaves
\[
   J_\pm=\prod_{C,\mu}I_{K^C,\mu}^{\,b^\pm(C,\mu)},\qquad
   X_\pm=\{f\in\mathcal R:f^q\in J_\pm\},
\]
using Lemma~\ref{lem:induction}. Set
\[
  (J_\chi,H_\chi)=
  \begin{cases}
   ((X_+:D),\mathcal R), & X_+\subseteq D,\\
   (X_+ D,D^2), & \text{otherwise}.
  \end{cases}
\]
The inclusion is tested on the whole strip and the colon denotes
the sheaf of germs multiplying $D$ into $X_+$.
Put $M_{\chi,z}=(\mathcal R/J_\chi)_z$ and
$N_{\chi,z}=(\mathcal R/H_\chi)_z$.
\end{definition}

\begin{proposition}[Lengths]\label{prop:lengths}
The $X_\pm$ are ideal sheaves with $X_+X_-=D^2$. Write
\[
 \polcorr_\chi(z)=
 \begin{cases}
   0,& \artord_\chi(w)\ge0\text{ for all }w\in\strip,\\
   \ord_z\zeta_{\kernelK_\chi},&\text{otherwise}.
 \end{cases}
\]
The two cases here coincide in order with the two cases of
Definition~\ref{def:ideals}. The spaces are finite dimensional, with
\[
   \dim M_{\chi,z}=\artord_\chi(z)+2\polcorr_\chi(z),
      \qquad \dim N_{\chi,z}=2\polcorr_\chi(z).
\]
In both formulas the dimensions are unchanged by simultaneous
duality of $\chi$ and reflection $z\mapsto 1-z$.
\end{proposition}

A pole of $\Lart(\chi,s)$ anywhere in the strip selects the second
pair of ideals at every point. In that case both lengths include
twice the local order of the zeta function of the kernel field.

\begin{proof}
We find generators for $X_\pm$ by Artin induction and then compute
the lengths in the local rings.

\emph{The power conditions give principal ideals.}
On $\strip$ put
\[
   g_\pm(s)=\zeta_K(s)\Lart(\chi,s)^{\pm1}.
\]
By Lemma~\ref{lem:induction} and Artin formalism
(Theorem~\ref{thm:artin}) we have the meromorphic identities
\[
   g_\pm(s)^q
     =\prod_{C,\mu}\Lart_{K^C}(\mu,s)^{b^\pm(C,\mu)} .
\]
Indeed $\Reg_G$ gives $\zeta_K$, and induction from $C$ gives the
factor over $K^C$. Neither $g_+$ nor $g_-$ is identically zero, by
absolute Euler product convergence for $\operatorname{Re}s>1$.
By Lemma~\ref{lem:gaussian} the right sides
generate $J_\pm$, since completion changes each factor by a unit
on $\strip$. Likewise $D=\zeta_K\mathcal R$.
A meromorphic germ with holomorphic $q$th power has no pole.
This applies first to $g_\pm$ and then to $f/g_\pm$ whenever
$f^q\in J_\pm$. Conversely every multiple of $g_\pm$ by a
holomorphic germ satisfies the power condition. Hence
\[
  X_\pm=g_\pm\mathcal R,\qquad X_+X_-=D^2 .
\]

\emph{The inclusion determines both lengths.}
Cancelling $\zeta_K$ in the field of meromorphic germs shows that
$X_+\subseteq D$ exactly when $\Lart(\chi,-)$ is holomorphic
throughout $\strip$. In this case the same cancellation gives
$(X_+:D)=\Lart(\chi,-)\mathcal R$, and $H_\chi=\mathcal R$.
If the inclusion fails, the generators of $J_\chi$ and $H_\chi$ are
$\zeta_K^2\Lart(\chi,-)$ and $\zeta_K^2$, respectively.
A nonzero holomorphic germ of order $n$ at $z$ generates
$(s-z)^n\mathcal R_z$. Taylor expansion identifies the quotient of
$\mathcal R_z$ by this ideal with the polynomials of degree less
than $n$ in $s-z$. Taking the orders of the two generators in each
case gives the asserted dimensions.

Finally $\chi^\vee$ has the same kernel as $\chi$.
Proposition~\ref{prop:orders} identifies their orders at $1-z$ and
$z$, respectively, so the global choice of case agrees for the two
characters. The same reflection for the trivial character over $K$
preserves the order of $\zeta_K$. Thus both lengths are preserved.
\end{proof}

We use these lengths as multiplicities in degrees one and two.
We keep the full vector space of each local quotient, even when its
length exceeds one. At label $z$ we let $\Theta$ act by the scalar
$z$ as in Definition~\ref{def:values}.

\begin{definition}[Strip functors]\label{def:strip}
For a finite-image complex representation $U$ of $\Gabs$ through
$G=\Gal(K/\QQ)$ let $L_\chi(U)=(U\otimes V_\chi)^G$ for a fixed
model $V_\chi$ of each simple representation, chosen once up to
inflation. For $z\in\strip$ put
\[
 \begin{aligned}
   \stripodd(U)_z
     &=\bigoplus_{\chi\in\Irr G}
           \bigl(L_\chi(U)\otimes M_{\chi,z}\bigr)[-1],\\
   \stripeven(U)_z
     &=\bigoplus_{\chi\in\Irr G}
           \bigl(L_\chi(U)\otimes N_{\chi,z}\bigr)[-2].
 \end{aligned}
\]
Use the underlying vector spaces of the local quotients, set
$u=0$ and give both functors zero outside $\strip$.
For a prescription $R$ on such representations put
$R^\stripdual(U)=\dualval R(U^\vee)$.
\end{definition}

\begin{theorem}[Pairing and detection]\label{thm:strip}
The strip functors are finite and independent of the quotient
through which $U$ is presented. They are additive on all intertwiners
and have $O_U(\log(2+|T|))$ dimensions in each unit interval of
imaginary height $T$. The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item One can choose a perfect graded symmetric pairing of
$\stripodd(U)$ and $\stripodd(U^\vee)$ into $\Line_1[-2]$,
natural with transpose on the second argument. Equivalently there
is a self-adjoint isomorphism
$t_Z:\stripodd^\stripdual\xrightarrow{\sim}\stripodd$.
\item At $z\in\strip$ the dimension in degree one minus that in
degree two equals $\ord_z\Lart(U^\vee,s)$. The degree-zero dimension
of $\stripeven^\stripdual(U)_z$ equals the degree-two dimension of
$\stripeven(U)_z$. The even term vanishes identically on $U$
exactly when $\Lart(\chi,s)$ is holomorphic throughout $\strip$ for
each $\chi$ occurring in $U^\vee$.
\item For $K/\QQ$ finite Galois and $z\in\strip$, occurrence at $z$
in either functor for some $U$ through $\Gal(K/\QQ)$ is equivalent
to occurrence in $\stripodd(\embfun_K)_z$, and also to
$\ord_z\zeta_K>0$.
\end{enumerate}
\end{theorem}

To detect every label occurring in either degree over a fixed Galois
group, it suffices to look at degree one of its regular representation.

\begin{proof}
We first bound the contributions of the simple types independently
of the presenting quotient. We construct the pairing by reflection,
then use the difference of the two lengths to prove the order formula
and detection.

\emph{The functors descend and have finite values.}
For each simple type in Definition~\ref{def:strip} we have
\[
   L_\chi(U)\simeq\Hom_G(U^\vee,V_\chi).
\]
Every subrepresentation splits by averaging a projection. A nonzero
map of simples is invertible, and every endomorphism of a simple is
scalar by considering an eigenspace. Thus $\dim L_\chi(U)$ is the
multiplicity of $\chi$ in $U^\vee$. An intertwiner $\varphi:U\to U'$
acts by $\varphi\otimes\id$ on invariant tensors, so the construction
is additive on objects and linear on maps.
On enlarging the quotient, the kernel of the projection to $G$ acts
trivially on $U$. Its invariants on a simple representation form a
subrepresentation by normality, hence vanish unless the simple
descends to $G$. The descending terms are unchanged since the ideals
use $\kernelK_\chi$ and the models are fixed up to inflation.
Passing to the compositum of two presenting fields therefore
identifies the spaces and the maps for both presentations.

Apply Proposition~\ref{prop:orders} over $\QQ$ to the group of
$\kernelK_\chi$. Its square bound gives
\[
  |\artord_\chi(z)|\le \ord_z\zeta_{\kernelK_\chi}.
\]
By Proposition~\ref{prop:lengths}, the sum of the dimensions of
$M_{\chi,z}$ and $N_{\chi,z}$ is at most
$5\ord_z\zeta_{\kernelK_\chi}$. Lemma~\ref{lem:growth} bounds the
sum of these orders over a unit interval of imaginary height.
Summing over the finitely many types with their multiplicities gives
the asserted $O_U(\log(2+|T|))$ bound. In particular the labels are
locally finite in $\CC$. The degrees lie in $\{1,2\}$ and $u=0$.

\emph{The odd pairing is perfect and graded symmetric.}
Consider the involution
\[
      (\chi,z)\longmapsto(\chi^\vee,1-z).
\]
On each two-element orbit pair $V_\chi$ with $V_{\chi^\vee}$ by an
invariant perfect pairing. Pair $M_{\chi,z}$ with
$M_{\chi^\vee,1-z}$ by any perfect bilinear form, possible by
Proposition~\ref{prop:lengths}. Use the tensor product in one
direction and its negative transpose in the reverse direction.

A fixed point has $z=1/2$ and $\chi=\chi^\vee$. An invariant
isomorphism $V_\chi\to V_\chi^\vee$ gives a form which is symmetric
or alternating, since transposition is an involution on the
one-dimensional space of invariant forms. In the symmetric case
$\artord_\chi(1/2)$ is even by Proposition~\ref{prop:orders}.
The correction $2\polcorr_\chi(1/2)$ is even as well, so
$M_{\chi,1/2}$ admits a perfect alternating form. In the alternating
case use a perfect symmetric form on $M_{\chi,1/2}$, available in
every dimension. The tensor product is alternating in both cases.

Make these choices once up to inflation. Tensor with evaluation on
$U$ and $U^\vee$ and restrict to $G$-invariants, pairing all other
summands by zero. The restriction remains perfect. Indeed, if an
invariant vector pairs nontrivially with a vector on the other side,
it pairs to the same value with its $G$-average.
Evaluation moves $\varphi$ in the first argument to
$\varphi^\vee$ in the second, giving the transpose rule. Paired
labels add to $1$ and paired degrees to $2$, and all operators $u$
vanish. Thus the negative transpose rule under exchange is precisely
graded symmetry into $\Line_1[-2]$. The adjoint map
$\stripodd\to\stripodd^\stripdual$ is a self-adjoint isomorphism,
whose inverse gives $t_Z$.

\emph{The signed dimensions give the Artin orders.}
By Proposition~\ref{prop:lengths} the second length cancels the
correction in the first.
By multiplicativity in Theorem~\ref{thm:artin} we obtain
\[
 \begin{aligned}
    \dim H^1(\stripodd(U))_z-\dim H^2(\stripeven(U))_z
      &=\sum_{\chi\in\Irr G}\dim L_\chi(U)\,\artord_\chi(z)\\
      &=\ord_z\Lart(U^\vee,s).
 \end{aligned}
\]
The degree-zero block of $\stripeven^\stripdual(U)$ at $z$ is dual
to the degree-two block of $\stripeven(U^\vee)$ at $1-z$.
The summands indexed by $\chi^\vee$ in the latter block have the
same dimensions as those indexed by $\chi$ in $\stripeven(U)_z$,
since
\[
  \dim L_{\chi^\vee}(U^\vee)=\dim L_\chi(U),\qquad
  \dim N_{\chi^\vee,1-z}=\dim N_{\chi,z}.
\]
The first equality follows by dualizing the simple decomposition
and the second by Proposition~\ref{prop:lengths}.

If every constituent of $U^\vee$ has a holomorphic Artin function
on $\strip$, all the contributing $N_{\chi,z}$ vanish. Conversely,
a pole at $w\in\strip$ for the Artin function of a constituent
$\chi$ of $U^\vee$ forces
$\ord_w\zeta_{\kernelK_\chi}>0$ by the square bound. The second
case of Proposition~\ref{prop:lengths} gives $N_{\chi,w}\ne0$,
so the even functor is nonzero on $U$.

\emph{The regular representation detects every occupied label.}
Fix $K/\QQ$ as in (iii) and $G=\Gal(K/\QQ)$. If
$\ord_z\zeta_K=0$, Proposition~\ref{prop:orders} gives
$\deckchar_z=0$ by its square bound for $G$. For each $\chi\in\Irr G$
the same proposition gives
\[
   \ord_z\zeta_{\kernelK_\chi}
       =\dim\deckchar_z^{\Gal(K/\kernelK_\chi)}=0.
\]
Thus both lengths vanish for every type, including those with a pole
elsewhere. Conversely $\embfun_K$ complexifies to the self-dual regular
representation. By (ii) and Theorem~\ref{thm:artin} its degree-one
dimension minus its degree-two dimension is $\ord_z\zeta_K$.
A positive order therefore forces occurrence in
$\stripodd(\embfun_K)_z$, which itself gives an occurrence through
$G$. This proves (iii), since $\zeta_K$ is holomorphic on $\strip$.
\end{proof}

\section{The two realizations and their comparison}\label{sec:12-realization}

We retain the conventions of Definition~\ref{def:values} for labels
and duality. We extend the functors of Definition~\ref{def:strip} to
the generic point and combine them with the finite and infinite
places over $\baseS$. We then compute the two realizations and their
comparison on number rings, including the maps to and from closed
fibers.

We use the convention of Notation~\ref{not:arithmetic} on passing
from rational to complex representations. In the proofs we write
$R(U)$ for $R(U\otimes_{\QQ}\kk)$ when $U$ is rational.

\begin{definition}[Extension of a strip functor]\label{def:generic-strip}
For $V\in\Nori$ let $\Artpart_r(V)$ be the rational representation
corresponding to the maximal Artin subobject of $(\gr^W_{2r}V)(r)$.
If $R$ is an additive prescription of finite graded values on
finite-image representations, supported in $\strip$ with $u=0$,
form
\[
   R_g(V)=\bigoplus_{r\in\ZZ}\Line_r\otimes
                        R(\Artpart_r(V)\otimes_{\QQ}\kk).
\]
There is no shift in this formula. Use totalization on complexes
and precompose with $\nu$ to define $R_g$ on $\Mot(\QQ)$.
\end{definition}

\begin{proposition}\label{prop:generic-strip}
The construction gives an exact functor with finite values at
nonintegral labels, compatible with Tate translations. There is
a coherent external action $\Tatevec(M)\otimes R_g(N)\to
R_g(M\otimes N)$ by tensor insertion of invariant vectors. The
restriction to Artin objects is $R$. There are natural equivalences
\[
      (R^\stripdual)_g\simeq\dualval R_g\VD_\QQ
\]
compatible with biduality. In particular $t_Z$ induces a self-adjoint
equivalence on the extended odd term. If $\wt(z)\ge i-\delta$
in degree $i$ on $R$ for permutation modules, then $\wt(z)\ge
i+b-\delta$ in degree $i$ on $R_g$ for Chow weights $\ge b$.
\end{proposition}

The weight-zero Artin summand of $(\gr^W_{2r}V)(r)$ contributes
at labels translated by $r$. Its cohomological degree enters
separately in the total complex.

\begin{proof}
We construct the action on the Artin summands, compute the weights
on cohomology and extend pairings by testing against invariant forms.

\smallskip
\noindent\emph{The Artin summands and their action.}
By Theorem~\ref{thm:nori-input}, the graded pieces for $W$ are
exact functors and the pure categories are semisimple
\cite[Proposition~6.17 and Theorem~6.24]{ivorra2023}.
The faithful exact Betti fiber bounds the length of each object.
By Proposition~\ref{prop:nori}, the Artin objects are closed under
sums, summands, tensor products and duals. Thus in weight zero the
sum of the isotypic components of Artin type is the maximal Artin
subobject. Projection to this sum is functorial and exact. In
particular $\Artpart_r$ is exact, and
\[
    \invar(\Artpart_r(V))=(\Tatevec(V))_r,\qquad
    \Artpart_r(V(a))=\Artpart_{r+a}(V).
\]
Indeed, after twisting by $r$ the maps in
Definition~\ref{def:tate-vectors} are maps from the unit, hence
have Artin image. Twisting by $a$ lowers the weight by $2a$.

Tensoring the inclusions into the twisted graded pieces gives maps
\[
  \Artpart_s(V')\otimes\Artpart_r(V)
       \longrightarrow \Artpart_{s+r}(V'\otimes V).
\]
The factorization through the indicated subobject holds because
the image is Artin. Associativity, symmetry and the unit law follow
after composition with its inclusion, by the tensor rule for $W$
in Proposition~\ref{prop:nori}. For a rational invariant $a'$ in
$\Artpart_s(V')$ apply $R$ to the composite of $x\mapsto a'\otimes x$
with this map and extend the operation linearly in $a'$ over $\kk$.
This gives the required action, adding $s$ to the label. Successive
insertions compose to insertion of the tensor product. In particular
the Tate units of Proposition~\ref{prop:tate-vectors} act by the
displayed reindexing, subtracting $a$ from the labels on twist $(a)$.

The functor $R$ is exact on finite-image representations since
short exact sequences split by averaging over a common finite
quotient. Each bounded complex in $\Nori$ involves finitely many
weights and each of the resulting values of $R$ has bounded degrees.
Thus totalization preserves quasi-isomorphisms and gives an exact
functor with finite values. The insertion maps on complexes, with
the tensor signs of totalization, satisfy the module identities
before localization. Since the tensor products preserve
quasi-isomorphisms in each variable, these maps give a coherent
action after localization and composition with $\nu$. On an Artin
object only $r=0$ occurs and $\Artpart_0$ gives its representation.

\smallskip
\noindent\emph{The weight bound.}
The strips $r+\strip$ are disjoint and miss the integers.
Write $R^d$ for the part of $R$ in degree $d$. For $z\in\strip$
exactness on the heart gives
\[
  H^i(R_g(M))_{r+z}
     \simeq \bigoplus_{j+d=i}
          R^d\bigl(\Artpart_r(H^j\nu M)\bigr)_z .
\]
If $M$ has Chow weights $\ge b$, a nonzero summand requires
$2r\ge j+b$ by Theorem~\ref{thm:nori-input}
\cite[Proposition~4.9]{tubach2025}.
Every finite-image representation is a summand of a finite sum
of regular representations of a finite quotient, by splitting a
surjection from a free module. The assumed bound therefore gives
$\wt(z)\ge d-\delta$. Adding gives $\wt(r+z)\ge i+b-\delta$.

\smallskip
\noindent\emph{Extension of pairings.}
Let $R'$ be another strip prescription and suppose given pairings
\[
   R'(U^\vee)\otimes R(U)\longrightarrow\dualline
\]
natural with transposition. For finite-image rational representations
$U',U$ we obtain a natural map
\[
 R'(U')\otimes R(U)
    \longrightarrow \invar(U'\otimes U)\otimes\dualline .
\]
To test the output against an invariant form
$\lambda:U'\otimes U\to\QQ$, apply $R'$ to its adjoint
$U'\to U^\vee$ and use the given pairing. This determines the map
since averaging pairs invariants perfectly with invariant
functionals after scalar extension. Precomposing the form in either
variable proves naturality by the transpose rule. Testing with
the transposed form shows that the construction commutes with
transposition, using graded symmetry to exchange the arguments.

Take $U'=\Artpart_s(V')$ and $U=\Artpart_r(V)$. Their tensor
map sends the invariants to $(\Tatevec(V'\otimes V))_{s+r}$.
With the label lines included, totalization gives pairings
\[
 R'_g(M)\otimes R_g(N)
       \longrightarrow \Tatevec(M\otimes N)\otimes\dualline .
\]
Set $N=\VD_\QQ M$ and use evaluation followed by
$\Tatevec(\unit_\QQ)=\Line_0$. All the maps are defined on complexes
over $\kk$ with $u=0$, so adjunction block by block gives a natural
map $R'_g\to\dualval R_g\VD_\QQ$. Opposite Tate factors cancel
under evaluation.

This last map is an equivalence for perfect input pairings.
Indeed, $M$ is dualizable by Proposition~\ref{prop:chow}, and
$\nu$ preserves its duality. Cohomology with its grading is
monoidal here, since the K\"unneth map is an isomorphism on
the faithful exact Betti fiber. Passing also to $\gr^W$ pairs
opposite degrees and weights perfectly. In particular
\[
  \Artpart_{-r}(H^{-j}\nu(\VD_\QQ M))
       \simeq \Artpart_r(H^j\nu M)^\vee .
\]
To see this restriction of the pairing, maps from an Artin simple
into one of the two twisted weight-zero objects correspond to
maps from the other to the dual simple. The latter maps factor
through its Artin summand by semisimplicity. This proves the
isomorphism on maps from every Artin simple. Evaluation thus tests
against the ordinary duality of these representations. In the
cohomology formula the term indexed by $(j,d,r,z)$ pairs perfectly
with the term indexed by $(-j,2-d,-r,1-z)$, in total degree $2-i$
and at label $1-r-z$.

Taking $R'=R^\stripdual$ with the evaluation pairing proves the
asserted equivalence. Compatibility with transposition gives
compatibility with biduality, since the transpose of evaluation
is evaluation on the bidual with the cochain symmetry. Applying
the same construction to the graded symmetric pairing of
Theorem~\ref{thm:strip}(i) and inverting the resulting isomorphism
gives the self-adjoint extension of $t_Z$.
\end{proof}

\begin{definition}[Realizations on the base]\label{def:realizations}
Use the following functors on $\Mot(\QQ)$ and $\Mot(\baseS)$,
respectively,
\[
 \begin{aligned}
   \hord&=\constfun\times_{\Tatevec}\arch,
       &\ordbase&=\finfun\times_{\Tatevec\gen}\arch\gen,\\
   \mathsf W&=(\stripeven^\stripdual)_g,
       &\Ord&=\ordbase\oplus\stripodd_g\gen\oplus\mathsf W\gen .
 \end{aligned}
\]
Give the last two summands together zero product and let $\ordbase$
act on them through $\Tatevec\gen$. Use $v:\locfun\oplus
\stripodd_g\gen\to\Ord$ given by the fiber of
$\ordbase\to\hord\gen$ and the indicated summand inclusion. Put
\[
     \Comp=\Ord^\#,\qquad
     \alpha=v(t_{\rm loc}\oplus t_Z)v^\#:\Comp\longrightarrow\Ord ,
\]
using generic compatibility with duality in the odd term.
\end{definition}

\begin{theorem}[Ordinary and compact realizations]\label{thm:realizations}
The functors $\Ord,\Comp:\Mot(\baseS)\to\Values$ are exact with finite
values, with a self-adjoint comparison $\alpha$. The functor $\Ord$
is lax symmetric monoidal with multiplicative Tate translations.
Both functors and their comparison respect twists.
There is a triangle
\[
 \locfun\longrightarrow\Ord\longrightarrow
         (\hord\oplus\stripodd_g\oplus\mathsf W)\gen .
\]
On $i_{p*}\Mot(\FF_p)$ both functors are identified with $\Susp_p$
and $\alpha$ with the identity. The identification on $\Ord$ uses
projection to the stalk, and on $\Comp$ it uses $t_p$. Thus duality
on this subcategory uses the zero period and the factor $\log p$.
On nonintegral labels the cofiber of $\alpha$ is
$\mathsf W\gen\oplus(\mathsf W\gen)^\#[1]$.
\end{theorem}

The local contribution and the odd strip term each carry a perfect
pairing. The even term contributes both an ordinary summand and
a shifted compact summand to the cofiber.

\begin{proof}
We compute the fiber of the ordinary pullback, apply duality to
its inclusion together with the odd summand, and then restrict
the comparison to closed points and to nonintegral labels.

\smallskip
\noindent\emph{The ordinary functor and its fiber.}
The maps $\finfun\to\constfun\gen\to\Tatevec\gen$ and
$\arch\to\Tatevec$ are monoidal and preserve the Tate units by
Theorem~\ref{thm:finite} and Propositions~\ref{prop:constants}
and~\ref{prop:infinity}. Pasting the pullbacks gives
\[
   \ordbase\simeq\finfun\times_{\constfun\gen}\hord\gen,
   \qquad
   \locfun\longrightarrow\ordbase\longrightarrow\hord\gen ,
\]
where the triangle is obtained by taking the fiber of
$\finfun\to\constfun\gen$. These pullbacks are computed pointwise.
Products at the vertices induce compatible maps into the pullback
in every arity. Exactness passes to finite limits, and finiteness
follows from Lemma~\ref{lem:boundary} and
Proposition~\ref{prop:tate-vectors}. The matching Tate units
act by equivalences since tensoring with $\Line_{-a}$ commutes
with limits.

By Proposition~\ref{prop:generic-strip}, the last two summands of
$\Ord$ form a module over $\Tatevec\gen$ and hence over $\ordbase$.
This gives the lax symmetric monoidal structure of
Definition~\ref{def:realizations}. Operations with one module input
are the action, and all composites with two or more such inputs
are zero. The Tate units act by the same translations on the
module. Adding these exact finite-valued summands to both of the
last two terms of the triangle gives the asserted triangle for
$\Ord$.

\smallskip
\noindent\emph{The self-adjoint map.}
Both dualities are exact contravariantly and $\dualval$ preserves
finite values. Hence $\Comp$ is exact with finite values.
By Proposition~\ref{prop:motivic}, $\gen\VD_\baseS\simeq
\VD_\QQ\gen$, so Proposition~\ref{prop:generic-strip} gives
$t_Z:(\stripodd_g\gen)^\#\simeq\stripodd_g\gen$.
By Theorem~\ref{thm:local} only finitely many local terms occur
on each motive and on its dual. Thus $\locfun^\#$ is the sum
of the $\locfun_p^\#$ and $t_{\rm loc}$ is a self-adjoint
equivalence. With $t=t_{\rm loc}\oplus t_Z$ we obtain, under
biduality,
\[
    \alpha^\#=(v^\#)^\# t^\# v^\#=v t v^\#=\alpha .
\]

Each duality takes twist $(a)$ to twist $(-a)$, so the two
reversals give the translation on $\Comp$. The fiber map in $v$
commutes with translations by the pullback description, and the
odd pairing does so by Tate cancellation. For $t_p$ we may check
the same compatibility on $i_{p*}\Mot(\FF_p)$ by
Theorem~\ref{thm:local}. Indeed, the restriction equivalence of
transformation spaces commutes with conjugation by the translations,
hence also induces an equivalence on their homotopy fixed points.
Here compatibility with $\Tt{a}$ gives that with $(a)$ by exactness.
On the closed point the opposite twists cancel in evaluation and
leave both the zero period and $\log p$ unchanged. This proves
compatibility for $t$ and hence for $\alpha$.

\smallskip
\noindent\emph{Closed points and the cofiber.}
Since $\gen i_{p*}=0$, the ordinary projection to $\finfun$ on
this subcategory is an equivalence. Its projection to the stalk
is the equivalence with $\Susp_p$ of Theorem~\ref{thm:finite}.
Under this projection $v$ reduces to the identification
$\locfun_p i_{p*}\simeq\Susp_p$ of Theorem~\ref{thm:local}.
Indeed, the fiber in Definition~\ref{def:local} projects to
the stalk over a zero generic term, and the other local terms
vanish.
Duality preserves closed support, so $t_p$ after $v^\#$ identifies
the compact value with the same suspension and the comparison
with the identity. The inverse of $t_p$ gives exactly the stated
normalization.

The functor $\hord$ is supported on the integers. Indeed,
$\arch$ and $\Tatevec$ have this support by construction, and for
$\constfun$ it passes from Definition~\ref{def:constants} on
$\Heart$ to its thick closure by Propositions~\ref{prop:constants}
and~\ref{prop:chow}. Reflection preserves the integers. Thus off
the integers both $\locfun\to\ordbase$ and its dual are equivalences.
In the direct sum of Definition~\ref{def:realizations}, the first
block of $\alpha$ is therefore invertible by $t_{\rm loc}$ and
the second is $t_Z$. There are no cross terms even where the two
blocks have a common label. The remaining block is the zero map
$(\mathsf W\gen)^\#\to\mathsf W\gen$, whose cofiber is
$\mathsf W\gen\oplus(\mathsf W\gen)^\#[1]$.
\end{proof}

\begin{proposition}[Matrices at the finite primes]\label{prop:matrices}
Generic restriction identifies the morphisms $\numobj_F\to\numobj_E$
in the homotopy category with all equivariant rational matrices
$\embfun_F\to\embfun_E$. The dual $\VD_\baseS\numobj_F$ identifies
with $\numobj_F$ by the generic dot product, taking dual morphisms
to transposes. Over $\FF_p$ the analogous matrix statement for
finite reduced schemes uses geometric Frobenius equivariance and
duality into $\unit_{\FF_p}$.

Write $R_p(U)=U^{I_p}$ in the basis of orbits for embedding modules,
and $r_F$ for reduction of embeddings. On the reduced fiber the
matrix $T:\embfun_F\to\embfun_E$ has entries
\[
   R_p(T)_{y,z}=\sum_{a\in r_F^{-1}z}T_{x,a},
                       \qquad r_E(x)=y .
\]
For $F\subset E$, pullback is pullback on embeddings and its generic
transpose acts on the reduced fiber by summing over lifts with
weights $e(w/v)$, the relative ramification indices at primes over
$p$. For Galois $E/F$ the subgroup average cuts out $\numobj_F$
also at these primes.
\end{proposition}

The formula sums entries over an inertia orbit in the source.
In particular, reducing a generic transpose can introduce
multiplicities even though we take the reduced fiber.

\begin{proof}
We compute the morphisms over fields and show by localization
that the generic matrices extend uniquely. We then specialize
these matrices and count the lifts of each residue embedding.

\smallskip
\noindent\emph{Matrices over fields.}
Let $X,Y$ be finite \'etale over $k_0=\QQ$ or $\FF_p$, with
structure maps $g_X,g_Y$. Put $Z_0=X\times_{k_0}Y$ and let
$c:Z_0\to Y$ be the projection. Proper base change and
$c^!=c^*$ give
\[
 \begin{aligned}
 \Hom(g_{X*}\unit_X,g_{Y*}\unit_Y)
     &\simeq \Hom(c_*\unit_{Z_0},\unit_Y)\\
     &\simeq \Hom(\unit_{Z_0},\unit_{Z_0})
       \simeq \QQ^{\pi_0(Z_0)} .
 \end{aligned}
\]
Here we use Theorem~\ref{thm:cd}(i),(ii),(iv). The last group
is rational $K_0$ in Adams weight zero
\cite[Corollary~14.2.14]{cisinski2019}, given by rank on each
component.

Pullback to a common finite Galois splitting field
$b:\Spec k_1\to\Spec k_0$ is faithful. Indeed, consider
\[
   \unit\longrightarrow b_*\unit
            \simeq b_!b^!\unit\longrightarrow\unit ,
\]
with the adjunction unit and counit. After pullback the first
map is the diagonal and the second is a row constant on the
sheets by Galois invariance. This row is nonzero since applying
$b^!=b^*$ to the counit gives a split epimorphism by the triangle
identity. Thus the composite is a nonzero scalar. After rescaling,
the projection formula makes every object a natural retract of
$b_*b^*$ applied to it. This proves faithfulness.

After splitting, morphisms are matrices in the point bases, and
those defined over $k_0$ are Galois equivariant. The orbits on
pairs of points correspond to the connected components of $Z_0$, so the
dimension calculation proves surjectivity. Composition is matrix
composition, and pullback along a map of finite schemes pulls back
functions, by the adjunction unit on the split schemes.
Over $\FF_p$ equivariance is precisely commutation with geometric
Frobenius. The dual of $g_{X*}\unit_X$ into the field unit is
$g_{X*}g_X^!\unit\simeq g_{X*}\unit_X$. Pullback by $b$ preserves
internal Hom by $b_!\dashv b^*$ and the projection formula.
Consequently the invariant dot product on the split object
specifies a unique self-duality, with transposes on morphisms.

\smallskip
\noindent\emph{Extension over $\baseS$.}
We have $\VD_\baseS\numobj_F\simeq f_{F*}f_F^!\unit_\baseS
\simeq\numobj_F$. Indeed, present $\Spec\integers_F$ as a closed
subscheme of $\mathbb A^m_\baseS$ by $m$ algebra generators.
Both schemes are regular and the codimension is $m$. Smooth
purity for the projection and absolute purity for the immersion
cancel the twists by Theorem~\ref{thm:cd}(ii)
\cite[Theorem~14.4.1]{cisinski2019}.

Write $P_{F,p}$ for the motive over $\FF_p$ of the reduced fiber
of $f_F$. Proper base change and invariance under reduction give
$i_p^*\numobj_F\simeq P_{F,p}$. Using the self-duality just obtained
and $i_p^!\unit_\baseS\simeq\unit_{\FF_p}\Tt{-1}$ gives
\[
 i_p^!\numobj_F
    \simeq [P_{F,p},i_p^!\unit_\baseS]_{\FF_p}
    \simeq P_{F,p}\Tt{-1}.
\]
The first isomorphism follows by adjunction and the projection
formula for $i_{p*}$. For $j=0,1$ we have
\[
  \Hom(\numobj_F,i_{p*}i_p^!\numobj_E[j])
     \simeq\Hom(P_{F,p},P_{E,p}\Tt{-1}[j])=0 .
\]
For $j=0$ the field calculation with the twist gives the Adams
weight $-1$ part of rational $K_0$ on a product of finite fields,
which vanishes since rank has weight zero. For $j=1$ both
$P_{F,p}$ and $P_{E,p}\Tt{-1}$ belong to the Chow heart, so
the vanishing is the orthogonality of Theorem~\ref{thm:bondarko}
\cite[Theorems~2.1.1(I) and~2.2.1(I)]{bondarko2015}.

Localization at any finite set of closed points now gives an
isomorphism on the morphism group from $\numobj_F$ to $\numobj_E$
upon restriction to the complementary open. By continuity,
Theorem~\ref{thm:cd}(iii) \cite[Proposition~15.1.6]{cisinski2019},
the same holds at the generic point. By
Proposition~\ref{prop:motivic} this restriction
commutes with duality. We can therefore compose the self-duality
of $\numobj_F$ with the unique automorphism giving the dot product
generically. Since generic restriction is faithful on these
morphisms, dual maps are transposes in the resulting coordinates.

\smallskip
\noindent\emph{Specialization of a matrix.}
The geometric stalk of a finite \'etale motive over either field
takes a morphism to the same matrix over $\kk$, as we may compute
it after splitting into copies of the unit. Naturality of the
specialization of Proposition~\ref{prop:periodic} thus gives
\[
      r_E^*\, i_p^*T=T\,r_F^*
\]
on functions. Indeed the suspended equality gives this equality
on each Frobenius eigenspace, and the Frobenius actions here have
finite order. The maps $r_F^*,r_E^*$ identify functions on the
reduced fibers with inertia invariants. The delta function at $z$
pulls back to the characteristic function of $r_F^{-1}z$.
Evaluating its image at any $x$ over $y$ gives the displayed
entry of $R_p(T)$, independently of $x$. The identity holds
over $\QQ$ since the matrices and the orbit bases are rational.

\smallskip
\noindent\emph{Multiplicity of the lifts.}
Let $F\subset E$, put $d=[E:F]$ and fix an embedding $a$ of $F$
reducing to $z$ at $v\mid p$. The generic transpose of pullback
sums over the extensions $x$ of $a$ to $E$. To count their
reductions, localize $\integers_F$ at $v$ and choose a basis
$b_1,\ldots,b_d$ of $\integers_E\otimes_{\integers_F}(\integers_F)_v$
over $(\integers_F)_v$. This module is free since it is finite
and torsion free over a discrete valuation ring. For independent
variables $t_0,\ldots,t_d$ let $\beta$ be the generic element in
this basis and $m_\beta$ multiplication by it. By separability,
after applying $a$ we have
\[
    \beta=\sum_{j=1}^d t_j b_j,\qquad
    \det(t_0\,\id-m_\beta)
       =\prod_{x|_F=a}\left(t_0-\sum_{j=1}^d t_j x(b_j)\right).
\]
The coefficients of each linear factor are integral at the
chosen place. On reduction by $z$, the algebra
over $\overline{\FF}_p$ has one local factor for each residue
embedding $y$ extending $z$. For $y$ at $w\mid v$ this factor
has length $e(w/v)$. Indeed, at $w$ the ideal of $v$ is the
$e(w/v)$-th power of the maximal ideal, and the successive
quotients are copies of $\kappa(w)$, which splits over the
residue closure. On each resulting one-dimensional quotient
multiplication acts by the residue scalar $y(\beta)$. Distinct
$y$ give distinct linear forms since the $b_j$ span the fiber
algebra.
Unique factorization therefore counts $e(w/v)$ extensions $x$
reducing to each $y$. This gives the claimed weights on summing
a function pulled back from the reduced fiber.

For Galois $E/F$, write $\rho$ for pullback. On embeddings,
\[
 \rho^{\mathsf t}\rho=d\,\id,\qquad
 \frac{1}{d}\rho\rho^{\mathsf t}
       =\frac{1}{d}\sum_{\sigma\in\Gal(E/F)}\sigma^* ,
\]
since the extensions of each embedding form a free transitive
$\Gal(E/F)$-set. The first identity splits $\rho$ and the second
identifies its projector. Both hold over $\baseS$ by generic
faithfulness and hence on every reduced fiber.
\end{proof}

\begin{definition}[Values on representations]\label{def:tables}
Use the invariant space $\invar(U)$ in degree and label zero.
For a finite-image $U$ put
\[
 \begin{aligned}
    \qfun(U)&=\left(\bigoplus_{m\ge0} U^{\CL=(-1)^m}\otimes
                   \Line_{-m}\right)/\invar(U),&
    \tracefun(U)&=\invar(U)\Tt{-1},\\
    \compval&=\tracefun\oplus\qfun[-1]\oplus\stripodd\oplus\stripeven,&
    \ordbare&=\invar\oplus(\qfun[-1])^\stripdual
              \oplus\stripodd\oplus\stripeven^\stripdual .
 \end{aligned}
\]
Take the quotient at $m=0$ and complexify rational inputs. On all
these prescriptions $u=0$.
\end{definition}

We write $Nv=|\kappa(v)|$ for the norm of a finite place $v$.

\begin{theorem}[The calculation on number rings]\label{thm:tables}
On $\numobj_F$ the values of $\Ord$ and $\Comp$ are
$\ordbare(\embfun_F)$ and $\compval(\embfun_F)$, respectively,
with the indicated maps on all matrices. The comparison is the
identity on $\stripodd$ and zero elsewhere. In the ordinary ring
the invariant vectors act by tensor insertion followed by pointwise
product, and the product of two elements from the other summands
is zero. The calculation extends additively to summands after
complexification. In particular for either support the signed
multiplicity at $z\in\strip$ with signs $(-1)^{i+1}$ on $U$
is $\ord_z\Lart(U^\vee,s)$.

For a finite reduced $p$-scheme with motive $P$ over $\FF_p$ and
geometric function space $N$, a morphism
$\numobj_F\to i_{p*}P$ is given by a Frobenius-equivariant matrix
$B:R_p(\embfun_F)\to N$. On $\Ord$ it acts only on constants by
$B h_F$ at label zero, where $h_F$ is restriction of constants to
the reduced geometric fiber. On $\Comp$ it is zero. A morphism
$i_{p*}P\to\numobj_F\Tt{1}$ dual to such a morphism, with matrix
$B^{\mathsf t}$ in dual coordinates, acts only on $\Comp$, by
\[
   (\log p)\,h_F^{\mathsf t} B^{\mathsf t}
       : H^0(\Susp_p P)_0\longrightarrow
              \tracefun(\embfun_F)\Tt{1}.
\]
Here the target is identified with the dual of $\invar(\embfun_F)$
by the generic dot product. For restriction to a residue field
at $v$ the resulting functional on the constant $1$ there, evaluated
on the global constant $1$, is $\log N v$.
\end{theorem}

Thus the odd term measures the image of comparison. The signed
multiplicity also counts the even term, which occurs in different
degrees for the two supports.

\begin{proof}
We identify the ordinary value by projection to the generic point,
dualize to compute the compact value, and use the local pairing
to transpose restriction to a closed fiber.

\smallskip
\noindent\emph{The ordinary value and its product.}
By Theorem~\ref{thm:finite} the map
$\finfun\to\Tatevec\gen$ is an equivalence on $\numobj_F$.
Hence projection from the pullback identifies
$\ordbase(\numobj_F)$ with $\arch(\gen\numobj_F)$. By
Proposition~\ref{prop:nori} the generic motive realizes as the
Artin object with representation $\embfun_F$. For any Artin
object with representation $U$, we claim that the two columns of
the archimedean value give, in the notation of
Definition~\ref{def:tables},
\[
       \invar(U)\oplus(\qfun[-1])^\stripdual(U).
\]
The differential vanishes since the two columns have disjoint
labels on this object by Definition~\ref{def:infinity}. Reflection
takes label $-m$ in degree one to $n=1+m$ in degree one. For
$m>0$ the dual of the $(-1)^m$ eigenspace on $U^\vee$ is the
corresponding eigenspace on $U$. For $m=0$ dualizing the quotient
on $U^\vee$ gives the annihilator of $\invar(U^\vee)$ in
$U^{\CL=1}$. If $e$ is the averaging projector over a finite
quotient acting on $U$, this annihilator is $(1-e)U^{\CL=1}$,
canonically identified with $U^{\CL=1}/\invar(U)$. These are the
terms of Proposition~\ref{prop:infinity}, functorially in $U$.
Adding the two strip terms by Proposition~\ref{prop:generic-strip}
gives $\ordbare(\embfun_F)$.

The projection to $(\arch\oplus\stripodd_g\oplus\mathsf W)\gen$
is monoidal for the action through $\Tatevec\gen$ and is an
equivalence on the target $\numobj_F$ of multiplication. Hence
we may compute the product there. The generic diagonal induces
pointwise multiplication on functions. Invariant vectors act by
tensor insertion before this multiplication. Two degree-one
archimedean inputs multiply to zero by
Proposition~\ref{prop:infinity}. Such an input acts by zero on the
strip terms because its projection to $\Tatevec$ is zero, and
products of two strip inputs vanish by definition.

\smallskip
\noindent\emph{The compact value and signed multiplicities.}
The identity $\Comp=\dualval\Ord\VD_\baseS$ and the transpose
rule of Proposition~\ref{prop:matrices} identify the compact
prescription with $\ordbare^\stripdual$. Averaging identifies
$\invar(U^\vee)^\vee$ with $\invar(U)$, so reflection sends
$\invar$ to $\tracefun$. Biduality on the quotient and the even
term, together with $t_Z$ on the odd term, now gives $\compval$.
By Theorem~\ref{thm:local}, $\locfun(\numobj_F)=0$, also on
the dual input. Thus in Definition~\ref{def:realizations} only
$t_Z$ contributes to $\alpha$, giving the identity in the chosen
odd coordinates.

All identifications commute with equivariant rational matrices,
using the transpose on the dual inputs. Matrices constant on
orbits of pairs are spanned over $\kk$ by the rational orbit
matrices. The formulas thus extend by linearity and passage to
images of idempotents. At $z\in\strip$ the odd dimension enters
with sign $+1$, and the even dimension with sign $-1$ in degree
two for $\Comp$ and degree zero for $\Ord$. The two even dimensions
agree by Theorem~\ref{thm:strip}(ii), which gives the stated order
for their respective signed sums.

\smallskip
\noindent\emph{Restriction and its transpose.}
By $i_p^*\dashv i_{p*}$ and Proposition~\ref{prop:matrices}, a
map $g:\numobj_F\to i_{p*}P$ factors as restriction to the
reduced fiber followed by $i_{p*}$ of the map with matrix $B$.
Projection $\Ord\to\finfun$ reads off the constants on
$\numobj_F$ and is an equivalence on the closed point. By
Theorems~\ref{thm:finite} and~\ref{thm:realizations} the restriction
therefore gives $h_F$ in the zero period, followed by $B$ on the
suspension.

By Theorem~\ref{thm:cd}(ii) and the field duality of
Proposition~\ref{prop:matrices}, the dot product coordinates give
$\VD_\baseS i_{p*}P\simeq i_{p*}P\Tt{-1}$. Thus
$g^\dagger=(\VD_\baseS g)\Tt{1}$ is the reverse arrow in the
statement, with matrix $B^{\mathsf t}$ on the dual spaces.
The ordinary projection to the generic
terms used above is an equivalence on its translated target and
vanishes on its source. Hence $\Ord(g^\dagger)=0$, which by
duality gives $\Comp(g)=0$.

Finally $\Comp(g^\dagger)$ is the translated dual of $\Ord(g)$.
Only label zero contributes. There
$H^0(\Susp_p P)_0=(N\otimes_{\QQ}\kk)^{\frobg_p=1}$ by
Definition~\ref{def:suspension}. The inverse of the compact
identification $t_p$ pairs this space with the degree-two block
at label one on $\Susp_p(P\Tt{-1})$. Both have period zero
relative to their twists. Theorem~\ref{thm:local} therefore
gives the dot product multiplied by $\log p$. For $x$ in the
first space and $a\in\invar(\embfun_F)$ we obtain
\[
   \bigl(\Comp(g^\dagger)x\bigr)(a)
       =(\log p)\,\langle x,Bh_F a\rangle_N
       =(\log p)\,\langle h_F^{\mathsf t}B^{\mathsf t}x,a
                                      \rangle_{\embfun_F}.
\]
The last pairing uses the generic dot product on invariants.
For restriction at $v$, both $x=1$ and $Bh_F 1$ are constant
one on the $[\kappa(v):\FF_p]$ residue embeddings. The value is
therefore $[\kappa(v):\FF_p]\log p=\log Nv$.
\end{proof}

\section{The transpose action and compact products}\label{sec:13-comparison}

We retain the notation of Definition~\ref{def:realizations}. We prove that
the comparison $\alpha$ is linear for the action obtained by transposing
ordinary multiplication. This gives the product on compact values. We
first describe the tensor product of exact functors in which we take
modules.

For the Day product of Theorem~\ref{thm:glasman} we use the stable
Yoneda theorem of Bunke, Nikolaus and Tamme
\cite[Appendix~B, Propositions~B.1 and~B.3]{bunke2018}.

\begin{theorem}[Stable Yoneda]\label{thm:stable-yoneda}
For a small stable symmetric monoidal $\infty$-category
$\mathcal B$ with separately exact tensor product, the stable
Yoneda embedding $\mathcal B\to\Fun(\mathcal B^{\rm op},\mathrm{Sp})$
has a lax symmetric monoidal refinement for Day convolution.
\end{theorem}

We apply this theorem to $\mathcal B^{\rm op}$. For the tensor product
on exact functors constructed below, the lax structure maps on the
covariant representables are equivalences.

\begin{proposition}[Exact Day convolution]\label{prop:exact-day}
Let $\mathcal B$ be as in Theorem~\ref{thm:stable-yoneda}. The category
$\Exfun(\mathcal B)=\Fun^{\rm ex}(\mathcal B,\Values)$ has a symmetric
monoidal product $\star$ preserving colimits separately. Multi-input
operations are natural transformations
\[
     \bigotimes_i T_i(P_i)\longrightarrow T\left(\bigotimes_iP_i\right)
\]
in independent variables with the usual substitutions.
Thus commutative algebras are exact lax symmetric monoidal functors.
The opposite representables
$y_M(P)=\Mapsp_{\mathcal B}(M,P)\odot\Line_0$, using the action
of spectra, form a strong symmetric monoidal exact functor from
$\mathcal B^{\rm op}$. For a commutative algebra $A$ put
$\repfun_A(M)=A\star y_M$. This functor is strong symmetric monoidal
for $\star_A$ in $A$-modules. With the enrichment representing
$V\mapsto\operatorname{Map}(V\otimes E,F)$ for pointwise tensor
by $V\in\Values$, we have
\[
       \enHom_A(\repfun_A(M),F)\simeq F(M).
\]
Multiplication on the represented classes is the given multiplication.
\end{proposition}

Tensoring maps out of free modules thus computes the product of
classes in $A(M)$ and $A(N)$, and likewise the action on $F(N)$.
This description retains every label and the action of $u$.

\begin{proof}
We evaluate operations on representables, extend their universal
property by colimits and then pass to free modules.

\smallskip
\noindent\emph{Evaluation on exact functors.}
The category $\Values$ of Definition~\ref{def:values} is stable and
presentable. Its tensor preserves colimits separately. Indeed the
internal Hom has blocks
\[
   [V,W]_{\Values,b}
      =\prod_z\RHom_{\kk}(V_z,W_{z+b}),
      \qquad u(f)=u_W f-fu_V .
\]
The cochain tensor--Hom adjunction with this action descends to the
derived categories since acyclic complexes split over $\kk$ and
products of modules are exact. In particular
$[V,\dualline]_{\Values}=\dualval V$.

For Day convolution on all functors we use Theorem~\ref{thm:glasman}
\cite[Definition~2.8, Lemma~2.10 and Propositions~2.11--2.12]{glasman2016}.
The adjunction for left Kan extension gives the operations in the
statement. We retain all these operations between exact functors.
Limits and colimits of exact functors are pointwise, using preservation
of finite limits for the first assertion and of finite colimits for
the second.

For $V\in\Values$ we have
$(V\otimes y_M)(P)\simeq\Mapsp_{\mathcal B}(M,P)\odot V$ by colimit
preservation. For exact $T$, evaluation at $\id_M$ gives
\begin{equation}\label{eq:comparison-evaluation}
   \operatorname{Map}_{\Exfun(\mathcal B)}(V\otimes y_M,T)
      \simeq \operatorname{Map}_{\Values}(V,T(M)).
\end{equation}
Indeed, adjunction gives maps of spectrum-valued functors from
$\Mapsp_{\mathcal B}(M,-)$ to $\Mapsp_{\Values}(V,T(-))$.
In level $n\ge0$ the source is represented in spaces by $M[-n]$,
so space Yoneda gives
$\operatorname{Map}_{\Values}(V,T(M[-n])[n])$. The pointing is
automatic since the target vanishes at the zero object, which
represents the one-point functor. The loop transitions in this tower
are the suspension identifications for $T$, by naturality in the
suspension squares. Exactness makes them equivalences, so the limit
is the space in level zero.

The $V\otimes y_M$ generate under colimits. Take for $V$ all shifts of
the free $\kk[u]$ in each single label. Starting with $T^{(0)}=T$, map a
coproduct of these generators to $T^{(j)}$ hitting every cohomology class
at every argument and label by \eqref{eq:comparison-evaluation}.
Let $T^{(j+1)}$ be its cofiber. Each transition is zero on cohomology,
so $\operatorname*{colim}_j T^{(j)}=0$ by exactness of filtered colimits.
The fibers of $T\to T^{(j)}$ are successive extensions by the coproducts
and have colimit $T$. This proves generation since the generators
include all shifts.

\smallskip
\noindent\emph{Universal operations.}
For inputs $V_i\otimes y_{M_i}$ apply \eqref{eq:comparison-evaluation}
in each variable, keeping the others as parameters. The target on
tensor tuples is separately exact. Thus the operation space into $T$
is
\[
   \operatorname{Map}_{\Values}
        \left(\bigotimes_i V_i,T\left(\bigotimes_i M_i\right)\right),
\]
represented in $\Exfun(\mathcal B)$ by
$(\bigotimes_i V_i)\otimes y_{\bigotimes_i M_i}$. This includes the
empty tuple, represented by $y_{\unit_{\mathcal B}}$.
A colimit in one input gives a limit of operation spaces, represented
by the colimit of the representing objects. The diagram of these
objects is functorial by full faithfulness of Yoneda. Applying
generation one variable at a time gives representatives for all
tuples, preserving colimits separately.

Substitution of a universal operation in any larger tuple induces
an equivalence on operation spaces. By separate colimit preservation
we can again take all inputs to be generators. Then both spaces
evaluate on the same tensors of the $V_i$ and $M_i$, and substitution
is the identity under evaluation at the tensor of the identities.
This also checks substitution of the unit. Thus the universal
operations are cocartesian over folds of inputs. Taking a fold on
each fiber over a non-basepoint gives the cocartesian operations
over every finite pointed map. This gives the symmetric monoidal
product $\star$ with the stated substitutions. In particular
commutative algebras, modules and their maps use precisely the
corresponding Day operations on these exact functors.

For the opposite representables we use the lax symmetric monoidal
refinement of Theorem~\ref{thm:stable-yoneda} given by tensoring
arrows. On maps $M_i\to P_i[n_i]$ this gives the tensor map with target
$(\bigotimes_i P_i)[\sum_i n_i]$, compatibly with suspension in
each variable by separate exactness. Acting on $\Line_0$ preserves
these operations. They take the identities to the identity and hence
are universal by the preceding calculation. Exactness in $M$ on
$\mathcal B^{\rm op}$ follows from exactness of mapping spectra.
The same calculation with one input $V\otimes y_{\unit_{\mathcal B}}$
gives, first on generators and then by colimits,
\[
       (V\otimes y_{\unit_{\mathcal B}})\star T\simeq V\otimes T .
\]

\smallskip
\noindent\emph{Free modules and classes.}
The free module on $T$ is $A\star T$, by insertion of the unit
and extension by the action. Limits and colimits of modules are
computed on underlying functors, using the projections for limits
and colimit preservation of $A\star -$ for colimits. The relative
product $E\star_A F$ realizes the two-sided bar with terms
$E\star A^{\star m}\star F$ for $m\ge0$. Its faces multiply or
act and its degeneracies insert the unit. Iteration gives the same
multiple bar in any order since colimits commute, and permutation
of the factors uses commutativity of $A$. A regular $A$ factor
contracts the bar by extra unit insertion. In particular
\[
     (A\star T_1)\star_A(A\star T_2)\simeq A\star(T_1\star T_2).
\]
Thus the free functor is strong symmetric monoidal, and so is
$\repfun_A$.

The free resolution of $E$ with terms $A\star A^{\star m}\star E$
realizes to $E$ by the same contraction after forgetting the action.
Consequently $\enHom_A(E,F)$ is the totalization of the ends
\[
     \int_{P\in\mathcal B}
       [(A^{\star m}\star E)(P),F(P)]_{\Values} .
\]
Indeed mapping $V$ into each end gives the space of natural
transformations from $V\otimes(A^{\star m}\star E)$ to $F$, and the
pointwise tensor by $V$ commutes with the resolution. For a free
source $\repfun_A(M)$ the free adjunction and
\eqref{eq:comparison-evaluation} now give $F(M)$. Tensoring maps of
free modules and evaluating on the generating identities applies the
given product to the corresponding classes, by the computation of
substitution above.
\end{proof}

\begin{lemma}[Transpose]\label{lem:transpose}
Take $\mathcal B=\Mot(\baseS)$. For a commutative algebra
$A\in\Exfun(\mathcal B)$ and an $A$-module $F$ the functor $F^\#$
is naturally an $A$-module. The action of $A(X)$ on $F^\#(Y)$
is adjoint to the pairing against $F(\VD_\baseS(X\otimes Y))$
given by the action on $F$ and contraction along
\[
      X\otimes\VD_\baseS(X\otimes Y)\longrightarrow\VD_\baseS Y .
\]
This construction transposes module maps and respects biduality on
finite values. For an $A$-module $E$, maps $E\to A^\#$ of modules
correspond to maps $E(\unit_\baseS)\to\dualline$.
The analogous statement holds over a finite field with
$[{-},J]$ in place of $\VD_\baseS$, evaluating at $J$ in place of
$\unit_\baseS$, for $J=\unit_{\FF_p}\Tt{-1}$.
\end{lemma}

Thus a single functional on the value at the dualizing object
determines a module map into the transpose of the algebra.

\begin{proof}
We identify the transpose by a tensor adjunction and then impose
balancing over $A$.

\smallskip
\noindent\emph{Pairings at the dualizing object.}
Write $J_0=\unit_\baseS$ over $\baseS$ and $J_0=J$ over $\FF_p$,
and put $D_{J_0}X=[X,J_0]$ in the respective motivic category.
By Proposition~\ref{prop:motivic} these are dualities, since the
twist and shift in $J$ are invertible. Work first on all functors
with Day product $\star_{\rm all}$. Let $\mathcal R_{J_0}$ be the
right Kan extension of $\dualline$ from the object $J_0$, so maps
from $G$ to $\mathcal R_{J_0}$ are maps $G(J_0)\to\dualline$.
We have
\[
 \operatorname{Map}(G\star_{\rm all} F,\mathcal R_{J_0})
    \simeq \operatorname{Map}(G,\dualval F D_{J_0}).
\]
Indeed the left side consists of compatible pairings
$G(X)\otimes F(Y)\to\dualline$ for arrows $X\otimes Y\to J_0$.
For fixed $X$ these arrows are parametrized by $Y\to D_{J_0}X$,
with terminal object the identity. A map $X\to X'$ imposes
compatibility on $G(X)\otimes F(D_{J_0}X')$ between acting on the
first variable and applying the dual map on the second. This
description holds on strings of arrows by naturality of the
adjunction. It gives exactly the naturality of the curried map on
the right.

\smallskip
\noindent\emph{The transpose module.}
In this description $F^\#=\dualval F D_{J_0}$ is the internal Hom
from $F$ to $\mathcal R_{J_0}$. We transpose the action by moving the
$A$ inputs to $F$ before evaluation. Iterated currying is adjoint to
tensoring all these inputs, so the unit, substitution and symmetry
homotopies are those of the original action with the symmetric
reordering. For the test at $X\otimes Y$ this gives the composite
\[
 A(X)\otimes F(D_{J_0}(X\otimes Y))
   \longrightarrow F(X\otimes D_{J_0}(X\otimes Y))
   \longrightarrow F(D_{J_0}Y)
\]
paired with $F^\#(Y)$. The second arrow uses contraction, adjoint
to evaluation. This construction is contravariant on module maps.
Exchanging the two test arguments induces the biduality map
$F\to F^{\#\#}$, hence this map is linear and is an equivalence on
finite values by Definition~\ref{def:values}.

Both duals are contravariantly exact, so $F^\#$ is exact for exact
$F$. Proposition~\ref{prop:exact-day} therefore retains this module
structure and the full spaces of module maps. In particular, for the
relative bar product $\star_{{\rm all},A}$ on all functors we obtain
\begin{equation}\label{eq:comparison-balanced}
  \operatorname{Map}_{\Mod_A}(E,F^\#)
     \simeq\operatorname{Map}_{\Values}
        \bigl((E\star_{{\rm all},A}F)(J_0),\dualline\bigr).
\end{equation}
Indeed applying the pairing adjunction in each term of the free
resolution of $E$ identifies the action faces with the two balancing
faces of the bar. For $F=A$ the regular factor contracts, giving
evaluation on $E(J_0)$ as asserted.
\end{proof}

\begin{lemma}[Restriction to the closed points]\label{lem:closed-action}
View $\locfun$ as an $\ordbase$-module by the fiber in
Definition~\ref{def:realizations}. Then restriction induces an
equivalence of mapping spaces
\[
 \operatorname{Map}_{\Mod_{\ordbase}}(\locfun^\#,\locfun)
   \simeq\prod_p
 \operatorname{Map}_{\Mod_{\Susp_p}}
   (\locfun^\# i_{p*},\locfun i_{p*})
\]
in the corresponding exact functor categories. Under this equivalence
the inverse of the periodic pairing with factor $\log p$ lifts to
an $\ordbase$-module equivalence $t_{\rm loc}$.
\end{lemma}

The restriction in the lemma recovers the homotopies expressing
linearity as well as the underlying transformation.

\begin{proof}
We show that the generic quotients $\highfun_p$ receive only the
zero operation from each term used to test linearity. We then
restrict the remaining operations to the closed points and identify
the local traces.

\smallskip
\noindent\emph{Passage to the generic point.}
For a nonempty open immersion $j_U:U\to\baseS$ put
$\mathcal J_U=j_{U*}j_U^*$. For a functor $T$ on $\Mot(\baseS)$
with values in $\Values$ form
\[
        T_\eta\gen=\operatorname*{colim}_{U} T\mathcal J_U
\]
over opens ordered by shrinking, with transitions from the adjunction
units. These compose by the adjunctions for successive open immersions.
The colimit inverts every arrow which becomes invertible on a nonempty
open, so it descends as indicated by Proposition~\ref{prop:motivic}.
For a functor $G$ on $\Mot(\QQ)$ the unit induces an equivalence
\[
    \operatorname{Map}(T_\eta\gen,G\gen)
        \simeq \operatorname{Map}(T,G\gen).
\]
For each $U$ the inverse for $T\mathcal J_U$ is given by applying a
transformation at $\mathcal J_U$ and using $\gen \mathcal J_U\simeq\gen$.
The two inverse identities follow from naturality and the equality
of the two units $\mathcal J_U\to\mathcal J_U^2$ under idempotence.
Passing to the limit gives the assertion since the indexing poset
has initial object $\baseS$. We may do this in each variable with
the others as parameters.

Once $U$ omits $p$, $\mathcal J_U$ takes values in the image of $j_{p*}$.
Thus $\stalk_p\mathcal J_U\to\linkfun_p\gen\mathcal J_U$ is an
equivalence by Proposition~\ref{prop:local}. Definition~\ref{def:local}
identifies $\locfun_p\mathcal J_U$ with $\lowfun_p\gen$, compatibly
with further shrinking. Commuting the colimit with direct sums and the
fiber in Definition~\ref{def:realizations} gives
\[
      \locfun_\eta\simeq\bigoplus_p\lowfun_p,\qquad
      \locfun_\eta\longrightarrow(\ordbase)_\eta
                         \longrightarrow\hord
      \quad\text{a triangle}.
\]
Each $\lowfun_p$ is exact, and $\hord$ is a finite limit of exact
functors by Propositions~\ref{prop:constants} and~\ref{prop:infinity}.
Thus both descended functors are exact.

\smallskip
\noindent\emph{Vanishing for the generic quotients.}
For $m\ge0$ put $T_m=\ordbase^{\star m}\star\locfun^\#$.
We claim that for every $p$
\begin{equation}\label{eq:comparison-vanishing}
    \operatorname{Map}_{\Exfun(\Mot(\baseS))}
         (T_m,\highfun_p\gen)\simeq * .
\end{equation}
By Theorem~\ref{thm:local} we may replace $\locfun^\#$ by $\locfun$
as an underlying functor. Indeed the sum defining $\locfun$ is
pointwise finite, also on dual inputs, so $t_{\rm loc}$ gives this
equivalence before any assertion of linearity. By
Proposition~\ref{prop:exact-day} we have an operation in $m+1$
independent variables. The target factors through $\gen$ in each.
Since tensor in $\Values$ preserves colimits separately, the preceding
equivalence and generic localization reduce its source and target to
\[
   \bigotimes_{j=1}^m(\ordbase)_\eta(X_j)\otimes\locfun_\eta(Y),
   \qquad
   \highfun_p\left(\bigotimes_{j=1}^m X_j\otimes Y\right)
\]
on $\Mot(\QQ)$. Both are separately exact. By
Propositions~\ref{prop:chow} and~\ref{prop:extension} we can restrict
to $\Heart$ in each variable. Indeed full faithfulness in one variable
persists for diagrams in the remaining variables.

At label $z$ on $\Heart$, $\locfun_\eta$ has degrees $i<\wt(z)$ by
strict truncation. The projection $\hord\to\constfun$ has fiber
$\fib(\arch\to\Tatevec)$, with degrees $i\le\wt(z)-1$ by
Proposition~\ref{prop:infinity}. The simultaneous image has only
$i=\wt(z)$ by Definition~\ref{def:constants}. Thus $\hord$ and then
$(\ordbase)_\eta$ have degrees $i\le\wt(z)$. Tensoring over $\kk$
adds degrees and weights, so the source still has $i<\wt(z)$.
The tensor of the arguments belongs to $\Heart$, where $\highfun_p$
has degrees $i\ge\wt(z)$. These bounds give contractible mapping
spaces by the cohomological $t$-structure, even from a source value
at one tuple to a target value at another. Indeed every nonnegative
suspension of the source satisfies the same strict upper bound.
Taking the end for natural transformations proves
\eqref{eq:comparison-vanishing}.

\smallskip
\noindent\emph{Restriction of module maps.}
Pointwise finite support and Definition~\ref{def:local} give
\[
       \locfun\simeq\fib\left(
         \prod_p\stalk_p\longrightarrow\prod_p\highfun_p\gen
                         \right).
\]
By \eqref{eq:comparison-vanishing}, maps from $T_m$ to $\locfun$
are therefore equivalent to the product of the spaces of maps from
$T_m$ to $\stalk_p$. In the corresponding operations the target at
$p$ is $\Susp_p$ applied to the tensor of the $i_p^*$ of all inputs.
It inverts the units $X\to i_{p*}i_p^*X$ in every variable.
Restriction to $i_{p*}$ in all variables is consequently an
equivalence on these operation spaces. Its inverse applies the
source to the units before using the restricted operation, by
$i_p^*i_{p*}\simeq\id$ and naturality.

The lax tensor maps of $i_{p*}$ in positive arities are equivalences
by the projection formula and full faithfulness. Its unit is
$\unit_\baseS\to i_{p*}\unit_{\FF_p}$. Projection to the stalk
identifies $\ordbase i_{p*}$ with $\Susp_p$ as algebras by
Theorem~\ref{thm:realizations}, since the generic summands vanish.
The fiber inclusion then identifies $\locfun i_{p*}$ with the
regular module. Its projection is the one used above. Indeed on
these inputs the generic vertices of the pullback in
Theorem~\ref{thm:finite} vanish and only the $p$-th stalk remains,
as in the fiber formula for $\locfun_p$. Thus the equivalences just
proved are restriction of operations, with factors
\[
   \operatorname{Map}_{\Exfun(\Mot(\FF_p))}
    \bigl(\Susp_p^{\star m}\star(\locfun^\# i_{p*}),
                \locfun i_{p*}\bigr).
\]
They commute with multiplication and action faces by substitution,
and with unit degeneracies by naturality along the unit of $i_{p*}$.
By free adjunction these are the spaces obtained by mapping the
simplicial free resolutions into the respective targets. Taking
totalizations, which commute with products, proves the asserted
equivalence of module mapping spaces.

\smallskip
\noindent\emph{The periodic trace.}
By Proposition~\ref{prop:motivic},
$\VD_\baseS i_{p*}Y\simeq i_{p*}[Y,J]$ for
$J=i_p^!\unit_\baseS\simeq\unit_{\FF_p}\Tt{-1}$. This identifies
the restricted transpose action with the transpose over $\FF_p$.
Indeed the tests
\[
 \operatorname{Map}\left(\bigotimes_j i_{p*}X_j,\unit_\baseS\right)
       \simeq\operatorname{Map}\left(\bigotimes_j X_j,J\right)
\]
for nonempty tuples use the tensor comparison and adjunction.
They commute with contraction of subtuples by naturality in their
tensor product, and with unit insertion by the lax unit above.
Lemma~\ref{lem:transpose} now gives a module map from the regular
module to its transpose by the functional
\[
     \Susp_p(J)\simeq\peralg_p\otimes\dualline
           \xrightarrow{\,(\log p)\operatorname{pr}_0\,}\dualline ,
\]
where the projection takes period zero. Its pairing multiplies,
applies motivic evaluation and then takes this trace. This is exactly
the perfect pairing of Theorem~\ref{thm:local}. The inverses therefore
lift by the module mapping equivalence. The restriction equivalence
for $m=0$ identifies the underlying map with $t_{\rm loc}$, so the
lift is an equivalence.
\end{proof}

\begin{theorem}[The support map is linear]\label{thm:comparison}
In $\Exfun(\Mot(\baseS))$ give $\Comp$ the transpose $\Ord$-action.
The arrow $\alpha$ lifts to a map of $\Ord$-modules. On
$\Comp(M)\otimes\Comp(N)$ use $\alpha$ on the first variable
and then the action to define the compact product with target
$\Comp(M\otimes N)$. This product is associative and symmetric
up to natural homotopy, with multiplicative $\alpha$, and all the
maps are compatible with Tate translations. The compact trace
$\Comp(\unit_\baseS)\to\dualline$ is dual to the ordinary unit.
\end{theorem}

Thus the compact product is determined by the ordinary multiplication,
the support map and duality.

\begin{proof}
We prove linearity on the two summands through which $\alpha$ factors.
For the local summand we use the fiber action. For the odd summand we
construct a balanced pairing. We then deduce symmetry of the product
from self-adjointness.

\smallskip
\noindent\emph{The two module inclusions.}
We use the operations in independent variables of
Proposition~\ref{prop:exact-day}. Put $B=\Tatevec\gen$ and
$Z=\stripodd_g\gen$. By
Definition~\ref{def:realizations} and Proposition~\ref{prop:generic-strip}
we have a cartesian square of algebras
\[
 \begin{matrix}
  \Ord &\longrightarrow&(\hord\oplus\stripodd_g\oplus\mathsf W)\gen\\
  \downarrow &&\downarrow\\
  \ordbase &\longrightarrow&\hord\gen .
 \end{matrix}
\]
Indeed the vertical maps forget the same square-zero summands, with
actions through $B$. Pullback on underlying functors gives exactly
these products since the operations on a limit are determined by its
projections. View the square in $\Ord$-modules. The top horizontal
fiber is the restriction of the bottom horizontal fiber along
$\Ord\to\ordbase$. Thus the local part of $v$ is linear with the
action of Lemma~\ref{lem:closed-action}. The inclusion of $Z$ is
linear for its action through $\Ord\to B$ since the two added
summands have zero products with each other and themselves.
Transposition in Lemma~\ref{lem:transpose} commutes with restriction
of scalars by its action formula. It follows that $v^\#$ is linear
and that the lift of $t_{\rm loc}$ is $\Ord$-linear.

\smallskip
\noindent\emph{Balancing the odd pairing.}
Write $b_U$ for the pairing of Theorem~\ref{thm:strip}(i) on a
finite-image representation $U$ and its dual. For two such complex
representations $U,V$ define
\[
 q_{U,V}:\stripodd(U)\otimes\stripodd(V)
       \longrightarrow (U\otimes V)^{\Gabs}\otimes\dualline
\]
by testing against invariant functionals $\lambda:U\otimes V\to\kk$.
For the adjoint $\lambda^\flat:V\to U^\vee$ require
\[
   (\lambda\otimes\id)q_{U,V}
      =b_U\bigl(\id\otimes\stripodd(\lambda^\flat)\bigr).
\]
This determines the map since averaging over a common finite quotient
pairs invariants perfectly with invariant functionals, and
$\stripodd$ is linear on morphisms by Definition~\ref{def:strip}.
Transposition in $b$ gives naturality in both arguments and graded
symmetry. In particular, inserting an invariant vector in either
argument inserts the same vector in the output after reordering.
Indeed testing either insertion amounts to precomposing $\lambda$
with that insertion.

For $V_1,V_2\in\Nori$ use $q$ on the complexified Artin parts of
Definition~\ref{def:generic-strip}, followed on invariants by the map
induced by
\[
   \Artpart_r(V_1)\otimes\Artpart_s(V_2)
       \longrightarrow\Artpart_{r+s}(V_1\otimes V_2).
\]
We tensor the inclusions into the twisted weight graded pieces.
The tensor of the two subobjects is Artin by Proposition~\ref{prop:nori},
so the map factors through the displayed target. Its inclusion into
the graded piece is monic, giving associativity and symmetry. The
invariant vectors of each Artin part are the Tate vectors since a
map from the unit has Artin image. Adding the labels $r,s$ thus
gives, after totalization and composition with $\nu\gen$, an operation
\[
      Z(M)\otimes Z(N)\longrightarrow B(M\otimes N)\otimes\dualline .
\]
It is coherently balanced over $B$. On every bar term insert the
intervening Tate vectors in the tensor product in their given order.
Combining two vectors, acting on either end or inserting a unit
gives the prescribed faces and degeneracies by the insertion identity
for $q$. These are identities on the graded objects before
totalization, hence hold on bounded complexes with the cochain
permutations. They descend with the exact functors of
Proposition~\ref{prop:generic-strip}.

For each test $M\otimes N\to\unit_\baseS$ apply $B$ to the test and
use $B(\unit_\baseS)=\Line_0$ from Proposition~\ref{prop:tate-vectors}.
With the intervening inputs included, these pairings give by
\eqref{eq:comparison-balanced} a $B$-module map $Z\to Z^\#$.

To identify this map, first replace $\stripodd(U)$ in the first
slot of $q$ by $\stripodd^\stripdual(U)$ and $b_U$ by evaluation.
The test for the adjoint at $N=\VD_\baseS M$ becomes generic
evaluation by Proposition~\ref{prop:motivic}. Only $s=-r$ survives
on the unit. The functional $\lambda$ is then evaluation on the
opposite Artin parts, and $\lambda^\flat$ identifies the second
part with the dual of the first. This is the evaluation giving
the reflected duality
\[
     (\stripodd^\stripdual)_g\gen\simeq Z^\#
\]
of Proposition~\ref{prop:generic-strip}. Precomposing in the first
slot by $t_Z^{-1}$ turns this evaluation into $b_U$ for every
$\lambda^\flat$. This identity holds before totalization and hence
with the same cochain signs on complexes. Thus our map is precisely
$t_Z^{-1}$ on the extended odd term. Its inverse is $B$-linear,
and therefore $\Ord$-linear.

The local lift and the inverse of this odd pairing now give a module
equivalence on the two summands of the middle arrow. Consequently
\[
       \alpha=v(t_{\rm loc}\oplus t_Z)v^\#
\]
is a map of $\Ord$-modules.

\smallskip
\noindent\emph{The compact product.}
Write $x*y=\alpha(x)\cdot y$. Here letters denote tensor inputs and
all permutations use the cochain symmetry. Linearity gives
$\alpha(x*y)=\alpha(x)\alpha(y)$, so the action law identifies
$(x*y)*z$ with $x*(y*z)$.

Write $\langle-,-\rangle_M$ for evaluation of $\Comp(M)$ against
$\Ord(\VD_\baseS M)$ and $c_{M,N}$ for the contraction in
Lemma~\ref{lem:transpose}. For inputs $x,y,a$ in $\Comp(M),\Comp(N)$
and $\Ord(\VD_\baseS(M\otimes N))$, respectively, we have
\[
 \begin{aligned}
   \langle x*y,a\rangle_{M\otimes N}
      &=\langle y,\Ord(c_{M,N})(\alpha(x)\cdot a)\rangle_N\\
      &=\langle y,\alpha(\Comp(c_{M,N})(a\cdot x))\rangle_N\\
      &=\langle\Comp(c_{M,N})(a\cdot x),\alpha(y)
                                            \rangle_{\VD_\baseS N}\\
      &=\langle x,\Ord(c_{N,M})(\alpha(y)\cdot a)\rangle_M .
 \end{aligned}
\]
The first equality is the transpose action and the second uses
linearity and naturality. The third uses self-adjointness from
Theorem~\ref{thm:realizations} and biduality. For the last equality
move $c_{M,N}$ to the other argument and transpose the action of $a$.
The resulting contraction of $N$ with $\VD_\baseS(M\otimes N)$ is
$c_{N,M}$, since both are adjoint to evaluation on
$M\otimes N\otimes\VD_\baseS(M\otimes N)$ after reordering.
The last line therefore pairs $y*x$ with $a$. Adjunction with
$\dualval$ gives symmetry up to natural homotopy.

\smallskip
\noindent\emph{Translations and trace.}
Acting on $\Comp(M)$ by the translated ordinary unit at twist $n$
gives the equivalence $\Comp(M)(n)\simeq\Comp(M(n))$. Indeed under
$\VD_\baseS(M(n))\simeq(\VD_\baseS M)(-n)$ the transpose formula
pairs this action with multiplication by the translated unit from
$\Line_{-n}\otimes\Ord((\VD_\baseS M)(-n))$ to $\Ord(\VD_\baseS M)$,
an equivalence by Theorem~\ref{thm:realizations}. The action law and
linearity of $\alpha$ give compatibility of the action, comparison
and product with these translations. Finally, evaluation of the
transpose module at the ordinary unit gives the compact trace
\[
   \Comp(\unit_\baseS)=\dualval\Ord(\unit_\baseS)
      \longrightarrow\dualval\Line_0=\dualline .
\]
Thus the trace is dual to the unit, with its translates given by
the same evaluation.
\end{proof}

\section{Cohomology of arithmetic schemes}\label{sec:14-operations}

We use the motivic operations of Proposition~\ref{prop:motivic} and
the realizations of Theorems~\ref{thm:realizations}
and~\ref{thm:comparison}. For an arithmetic scheme $X$ with structure
map $f:X\to\baseS$, comparison involves two changes of supports,
one in the realization and one in the direct image. We prove descent
for both cohomologies and show how cup product and integration
give a perfect pairing on the comparison image under an orientation
of $f$.

\begin{definition}[Arithmetic cohomology]\label{def:scheme}
For $f:X\to\baseS$ and $M\in\Mot(X)$ put
\[
  \Ord_X(M)=\Ord(f_*M),\qquad
  \Comp_X(M)=\Comp(f_!M).
\]
Write $\sigma_X(M):\Comp_X(M)\to\Ord_X(M)$ for the composite of
$\alpha$ with the ordinary realization of $f_!M\to f_*M$. Write
$\Img^i(X,M)=\im H^i(\sigma_X(M))$, retaining all labels.
Use no argument for $M=\unit_X$. In particular
\[
  H^i_o(X,n)=H^i(\Ord_X(n))_0,\qquad
  H^i_c(X,n)=H^i(\Comp_X(n))_0
\]
use the twist of the unit value. Unless the integer groups are
specified, both cohomologies include every label with its operator.
\end{definition}

Both functors of $M$ are exact and have finite values. Twists can be
taken on the coefficient or on the value. Indeed the projection formula
moves an invertible Tate line through $f_!$, and adjunction with $f^*$
does the same for $f_*$. We then use the translations of
Theorem~\ref{thm:realizations}.

\begin{proposition}[Representation and duality]\label{prop:representation}
The cohomology complexes are naturally
\[
 \begin{aligned}
   \Ord_X(M)&\simeq\enHom_{\Ord}(\repfun_{\Ord}(f_*M),\Ord),\\
   \Comp_X(M)&\simeq\enHom_{\Ord}(\repfun_{\Ord}(f_!M),\Comp)
                     \simeq\dualval\Ord_X(\VD_X M).
 \end{aligned}
\]
Postcomposition by $\alpha$ and precomposition by the represented
change of supports give $\sigma_X(M)$. For $g:Y\to\baseS$,
$N\in\Mot(Y)$ and $r:X\times_\baseS Y\to\baseS$ there is an
equivalence
\[
 \repfun_{\Ord}(f_! M)\star_{\Ord}\repfun_{\Ord}(g_! N)
       \simeq \repfun_{\Ord}(r_!(M\boxtimes N)).
\]
Here $\boxtimes$ tensors the pullbacks along the projections.
\end{proposition}

The tensor formula concerns the representing modules. Evaluation
against $\Ord$ or $\Comp$ recovers each complex with its operator.
In particular, to extract the underlying cohomology at label $z$
from the enriched Hom we can test it by the free $\kk[u]$-module
in that label. Homotopy classes of maps from this module into the
shift by $i$ give $H^i$ of the block, with $u$ acting by
precomposition.

\begin{proof}
Apply Proposition~\ref{prop:exact-day} with algebra $\Ord$ and target
module $\Ord$ or $\Comp$. By Theorem~\ref{thm:comparison}, $\alpha$
is a module map. The arrow $f_!M\to f_*M$ induces an arrow of free
modules in the opposite direction. Naturality of the two evaluations
therefore gives precisely the composite in Definition~\ref{def:scheme}.
By Definition~\ref{def:realizations} and the duality of
Proposition~\ref{prop:motivic},
\[
 \Comp(f_!M)=\dualval\Ord(\VD_\baseS f_!M)
      \simeq\dualval\Ord(f_*\VD_X M).
\]
For the projections $p$ to $X$ and $q$ to $Y$, the projection formula
and base change give
\[
 f_!M\otimes g_!N
 \simeq f_!(M\otimes f^*g_!N)
 \simeq f_!(M\otimes p_!q^*N)
 \simeq r_!(p^*M\otimes q^*N).
\]
Now use strong monoidality of $\repfun_{\Ord}$ on the opposite
category.
\end{proof}

We next treat descent for an arbitrary coefficient $M\in\Mot(X)$.
The distinction between proper and smooth covers enters in the
choice of inverse image on a closed stratum.

\begin{lemma}[Descent after exact realization]\label{lem:descent}
For a proper or smooth surjection $a:Y\to X$ of arithmetic schemes
write $a_n:Y^{\times_X(n+1)}\to X$ for the structure map of a
\v Cech level. If $\Phi:\Mot(X)\to\mathcal V$ is exact and
$\mathcal V$ stable with small limits, then
\[
   \Phi(M)\xrightarrow{\sim}
     \lim_{[n]\in\Delta}\Phi(a_{n*}a_n^*M).
\]
\end{lemma}

The lemma requires only exactness of $\Phi$. We form the limit
after applying $\Phi$.

\begin{proof}
We establish two base change formulas for the augmented diagram.
A section and a finite trace then give descent over a dense open,
and localization reduces the rest to the closed complement.

\smallskip
\noindent\emph{Base change of the diagram.}
Write $Y_n=Y^{\times_X(n+1)}$ for $n\ge 0$ and put
$Y_{-1}=X$, $a_{-1}=\id_X$. Let $E^\bullet(a,M)$ be the augmented
diagram with $M$ in degree $-1$. For an $X$-map $b:Y_m\to Y_n$
between levels, write $q'=a_m$ and $q=a_n$. The arrow
$q_*q^*M\to q'_*q'^*M$ is adjoint to the pullback by $b$ of the
counit $q^*q_*q^*M\to q^*M$. This describes the diagram on strings
of maps by composition of adjunctions in Proposition~\ref{prop:motivic}.

For a map $g:X'\to X$ write $a'$ for the base change of $a$.
We claim that as augmented diagrams
\[
 \begin{aligned}
   g^*E^\bullet(a,M)&\simeq E^\bullet(a',g^*M)
                   &&\text{for proper }a,\\
   g^!E^\bullet(a,M)&\simeq E^\bullet(a',g^!M)
                   &&\text{for smooth }a.
 \end{aligned}
\]
For proper $a$, every $q$ is proper. The base change maps of
Theorem~\ref{thm:cd}(i) are adjoint to the pulled back counits,
so they intertwine the displayed description of every arrow.

For smooth $a$, set $T_q=q_\sharp\unit_{Y_n}$ for each level.
The two adjunctions for $q^*$ and the smooth projection formula
give
\[
             q_*q^*M\simeq [T_q,M]_X .
\]
Indeed maps from a test object $A$ on the left are maps from
$q_\sharp q^*A\simeq T_q\otimes A$ to $M$. The arrow for $b$
becomes precomposition by $T_{q'}\to T_q$. Its adjoint is the
pullback by $b$ of the unit $\unit_{Y_n}\to q^*T_q$, as one sees by
tensoring this unit with $q^*A$. The smooth base change isomorphism
for $q_\sharp$ is adjoint to the pullback of the unit. Thus it
identifies the units on the two bases and respects the maps of
smooth motives even when $b$ is not smooth. Finally
\[
          g^![A,M]_X\simeq [g^*A,g^!M]_{X'}
\]
by adjunction and the projection formula for $g_!$. These natural
identifications give the second equivalence. For open $g$ both
rules use ordinary restriction.

\smallskip
\noindent\emph{A section makes the augmentation a limit.}
Suppose $a$ has a section. Let $\Delta_\perp$ be the category of
finite nonempty linearly ordered sets and weakly increasing maps
preserving the least element. Form the fiber product indexed by
all coordinates except the least, whose value is fixed by the
section. Maps of ordered sets pull back these tuples, inserting
the section for coordinates sent to the least element. Applying the preceding
direct image construction gives a diagram on $\Delta_\perp$ with
value $M$ on the singleton. Its restriction along
$\Delta\to\Delta_\perp$ adjoining a new least element is the
unaugmented diagram.

Adjoining a least element is left adjoint to forgetting the marking
and keeping all elements. Restriction along this left adjoint
preserves the limit. Indeed a cone on the restriction extends by
the right adjoint followed by the counit, and the triangle identities
and naturality give the inverse identities on cones. The singleton
is initial in $\Delta_\perp$. This proves the claim even after
applying any functor into a category with the indicated limits.

\smallskip
\noindent\emph{Descent from a finite multisection.}
Suppose $\pi:T\to X$ is finite flat between regular schemes and
the direct image of the structure sheaf of $T$ is globally free
of rank $d>0$ on $X$. Suppose also that $a$ admits a section over
$T$. The unit $\unit_X\to\pi_*\unit_T$ has a retraction.
Write $\mathrm{H}_{\mathrm B}$ for the Beilinson spectrum.
By Theorem~\ref{thm:cd} it is the Adams weight zero summand of
$\mathrm{KGL}_{\QQ}$, compatibly with pullback. Use the composite
\[
 \pi_*\mathrm{H}_{\mathrm B,T}
 \longrightarrow\pi_*\mathrm{KGL}_{\QQ,T}
 \xrightarrow{\,d^{-1}\tr_\pi\,}\mathrm{KGL}_{\QQ,X}
 \longrightarrow\mathrm{H}_{\mathrm B,X}.
\]
The first and last arrows are inclusion and projection. Precomposing
the first arrow with the unit gives the inclusion over $X$ followed
by pullback on the full rational $K$-theory spectrum. By
Theorem~\ref{thm:cd}(iv) this pullback followed by $d^{-1}\tr_\pi$
is the identity. Thus the composite with the unit reduces to
inclusion followed by projection, hence is the identity
\cite[Proposition~13.7.6 and proof of Theorem~14.3.3]{cisinski2019}.
In the localization model of Theorem~\ref{thm:cd} both endpoints
are local spectra. Indeed direct image preserves local objects by
adjunction, since pullback preserves the equivalences inverted in
the localization. Thus the retraction is a map of motives, and its
endpoints are constructible.

Tensoring the splitting with $A$ makes $A$ a natural retract of
$\pi_*\pi^*A$ by the projection formula. Applying $[{-},A]_X$
to the splitting instead makes $A$ a natural retract of
\[
      [\pi_*\unit_T,A]_X\simeq \pi_*\pi^!A,
\]
by properness and exceptional adjunction. A homotopy for the
splitting on the unit induces the required homotopies of functors.
Use the first retract for proper $a$ and the second for smooth $a$
on the entire augmented diagram. By the base change formulas the
larger diagram is $\pi_*$ of the diagram for the cover over $T$.
The section argument applies there with $\Phi\pi_*$. Hence the
comparison for $\Phi$ is a retract of an equivalence.

\smallskip
\noindent\emph{Localization gives descent on $X$.}
We argue by noetherian induction. For the empty scheme every
term is zero. We may pass to the reduction of $X$ since, for
the closed reduction map, both inverse images are inverse to
direct image by localization with empty open complement. We use
the base change formulas and compose $\Phi$ with that direct image.

On a dense open of the reduced $X$ the preceding finite
multisections exist. Separate the finitely many irreducible
components by removing their intersections. On each integral
component choose a closed point of an affine open in the nonempty
generic fiber of $a$. Its residue field is finite over the function
field. Indeed a field finitely generated as an algebra is integral
over a polynomial ring on a transcendence basis chosen among the
generators, after inverting one nonzero polynomial $h'$ to clear
denominators. Such a subring must be a field by integrality.
If the basis contained a variable $t$, then $1+t h'$ would
still be a nonunit since it is nonconstant and prime to $h'$.

Take the reduced closure of the point in an affine open of $Y$
over an affine open of the component. Its coordinate ring becomes
finite over the base after clearing denominators in monic equations
for its generators. A basis over the function field can be chosen
in this ring and becomes a free basis on shrinking, by killing the
finite torsion cokernel. We may make both schemes regular. Their
regular loci are open by excellence and the finite image of the
nonregular locus upstairs is closed and misses the generic point.
The map from the closure to $Y$ gives the required section after
base change. We thus obtain a dense open $j:U\to X$ on which the
assertion holds, taking finite direct sums over the disjoint
components to allow different ranks.

Let $i:Z\to X$ be the reduced closed complement. Of the triangles
\[
 j_!j^*\longrightarrow\id\longrightarrow i_*i^*,
 \qquad
 i_*i^!\longrightarrow\id\longrightarrow j_*j^*
\]
we apply the first to $E^\bullet(a,M)$ for proper $a$ and the
second for smooth $a$.
The open terms satisfy descent after $\Phi$ by the multisection
argument with $\Phi j_!$ or $\Phi j_*$. The closed terms do so by
induction with $\Phi i_*$, using $i^*M$ or $i^!M$ as dictated by
base change. Since $\Phi$ is exact and limits in $\mathcal V$
preserve fiber sequences, the middle terms satisfy descent as well.
\end{proof}

\begin{theorem}[Supports and descent]\label{thm:supports}
Ordinary cohomology has pullback and compact cohomology has proper
pullback and extension by zero along opens, using pulled back
coefficients. For closed $i:Z\to X$ with complementary open
$j:U\to X$ the localization triangles are
\[
 \begin{aligned}
  \Ord_Z(i^!M)&\longrightarrow\Ord_X(M)\longrightarrow\Ord_U(j^*M),\\
  \Comp_U(j^*M)&\longrightarrow\Comp_X(M)\longrightarrow\Comp_Z(i^*M).
 \end{aligned}
\]
The first term of the first triangle gives ordinary cohomology with
supports in $Z$, unchanged on restriction to an open neighborhood
of $Z$. Both theories are invariant under reduction and have
Mayer--Vietoris for open covers, using extension by zero for compact
cohomology. Both take the square of a proper modification which is
an isomorphism off $Z$, together with $Z$ and its inverse image,
to a cartesian square. Both have \v Cech descent for finite jointly
surjective proper families, and ordinary cohomology also for finite
jointly surjective smooth families. For a Zariski locally trivial
affine space bundle $a:Y\to X$ of rank $r$,
\[
     \Ord_X(M)\simeq\Ord_Y(a^*M),\qquad
     \Comp_Y(a^*M)\simeq\Comp_X(M)\Tt{-r}.
\]
\end{theorem}

The order of the open and closed terms in localization reflects
the two maps available for compact supports. We extend from the
open and restrict to the closed subscheme.

\begin{proof}
We first apply the two exact realizations to localization and its
finite gluing diagrams. We use Lemma~\ref{lem:descent} for covers
and the smooth adjunction for affine space bundles.

\smallskip
\noindent\emph{Functoriality and localization.}
Use Theorem~\ref{thm:cd} with the enhancements of
Proposition~\ref{prop:motivic}. For $b:X'\to X$, ordinary pullback
comes from the unit $M\to b_*b^*M$ by applying $\Ord f_*$.
For proper $b$ use $b_*=b_!$ and apply $\Comp f_!$ to the same
unit. For an open immersion $j$ apply $\Comp f_!$ to the counit
$j_!j^*M\to M$. Units and counits for composite adjunctions give
the composition laws. Applying $\Ord f_*$ and $\Comp f_!$,
respectively, to
\[
 i_*i^!M\longrightarrow M\longrightarrow j_*j^*M,
 \qquad
 j_!j^*M\longrightarrow M\longrightarrow i_*i^*M
\]
gives the asserted triangles. If $i$ factors as $v i'$ through an
open neighborhood, then $i^!M\simeq i'^!v^*M$ since $v^!=v^*$.
This proves excision. For the reduction $\iota:X_{\mathrm{red}}\to X$
the second motivic triangle identifies $M$ with $\iota_*\iota^*M$
since the open complement is empty.

\smallskip
\noindent\emph{Gluing over opens and proper modifications.}
For opens $V,W$ covering $X$, let $j_R:R\to X$ denote the inclusion
of any of $V,W,V\cap W$. Put $M_R=j_R^*M$. There is a triangle
\[
 j_{V\cap W,!}M_{V\cap W}\longrightarrow
 j_{V,!}M_V\oplus j_{W,!}M_W\longrightarrow M
\]
with the difference of extensions followed by the sum of counits.
The induced map from the cofiber to $M$ restricts to an equivalence
on $V$ and on $W$ by open base change. These restrictions detect
equivalences by localization, since the closed complement of $V$
lies in $W$. Applying $\Comp f_!$ gives compact Mayer--Vietoris.
The same triangle for $\VD_X M$, dualized on $X$, expresses $M$
as the pullback of the two ordinary direct images over the one
from $V\cap W$. Apply $\Ord f_*$ for ordinary Mayer--Vietoris.
Iteration gives the formulas over intersections indexed by
nonempty subsets of a finite cover. For a general cover fix a
finite subcover by quasi-compactness. The diagram of finite
intersections is the filtered union of the diagrams for finite
subfamilies containing this subcover. After realization the space
of cones from any test object is the limit of the cone spaces
on these diagrams, since every finite string of arrows lies in
one of them. Each of the latter spaces is represented by the
same ordinary complex via restriction. Dually the cocones for
extension by zero are represented by the same compact complex.

For a proper $p:\widetilde X\to X$ inducing an isomorphism over $U$,
let $s:\widetilde X\times_X Z\to X$ be the composite. The units
give an equivalence
\[
     M\xrightarrow{\sim}
        p_*p^*M\times_{s_*s^*M} i_*i^*M .
\]
Indeed over $U$ the map to the first factor is invertible and
the other two terms vanish. Over $Z$ the map
$p_*p^*M\to s_*s^*M$ is invertible by proper base change,
and $M\to i_*i^*M$ becomes an equivalence. The two
restrictions are conservative by localization. Both $\Ord f_*$
and $\Comp f_!$ preserve this pullback, and all the direct images
inside it are proper. Thus its arrows give the asserted pullbacks
on both cohomologies.

\smallskip
\noindent\emph{Descent for families.}
Take the disjoint union of the family. The resulting map is
surjective and of the indicated type. Each fiber power is a finite
disjoint union of the corresponding fiber products, and direct
image gives the finite sum of the level terms. Apply
Lemma~\ref{lem:descent} with $\Phi=\Ord f_*$ and, in the proper
case, also with $\Phi=\Comp f_!$. In the latter case the levels
are proper over $X$, as are all maps between them by the closed
graph factorization. Thus for the structure map $d_n$ of each
level we have $d_{n*}=d_{n!}$, and the compact diagram uses
exactly the proper pullbacks just constructed.

\smallskip
\noindent\emph{Affine space bundles.}
The smooth counit $a_\sharp\unit_Y\to\unit_X$ is invertible on
each trivializing open by affine line homotopy invariance. Indeed
the smooth motive there is obtained from the representable by the
motivic localization of Theorem~\ref{thm:cd}, which inverts the
affine line projections. Smooth base change and conservativity
on the cover give the assertion on $X$. The projection formula
then gives $a_\sharp a^*M\simeq M$ by the counit. This makes
$a^*$ fully faithful, so $M\to a_*a^*M$ is invertible as well.
On the compact side $a_\sharp\simeq a_!(-)\Tt{r}$ gives
$a_!a^*M\simeq M\Tt{-r}$. Realizing the unit on the ordinary
side and this translated counit on the compact side proves both
formulas.
\end{proof}

\begin{definition}[Direct image actions]\label{def:operations-action}
For $f:X\to\baseS$ and $M\in\Mot(X)$ write
\[
 B_f=f_*\unit_X,\qquad P_f=f_!\unit_X,\qquad
 \rho_f(M):f_!M\longrightarrow f_*M
\]
for the two direct images of the unit and the change of supports
on $M$. Write $\rho_f=\rho_f(\unit_X)$ and let
$\epsilon_f:f^*B_f\to\unit_X$ be the counit. The lax product of
$f_*$ makes $B_f$ an algebra acting on $f_*M$. The
\emph{action on the exceptional direct image} is
\[
 B_f\otimes f_!M \simeq f_!(f^*B_f\otimes M)
        \xrightarrow{\,f_!(\epsilon_f\otimes\id)\,} f_!M .
\]
Write $\lambda_f:B_f\otimes P_f\to P_f$ for this map at the unit.
\end{definition}

\begin{theorem}[Products and integration]\label{thm:integration}
There are associative graded commutative exterior and cup products
on each cohomology, unital on ordinary cohomology. Restriction along
the diagonal gives cup product. Ordinary cohomology acts by cup on
compact cohomology, and $H^*(\sigma_X)$ is linear and multiplicative.
Ordinary products with supports take intersections of the closed
supports. Labels, twists and degrees add, and $u$ is a derivation.

An orientation $a^!\unit_X\simeq\unit_Y\Tt{e}$ on $a:Y\to X$
gives integration
$\Comp_Y\to\Comp_X\Tt{-e}$, and if $a$ is proper also
$\Ord_Y\to\Ord_X\Tt{-e}$ compatibly with comparison. Integration
satisfies the projection formula against ordinary classes on $X$.
This applies to smooth maps of pure relative dimension $e$ and to
closed immersions of regular schemes of pure codimension $c$ with
$e=-c$. In the latter case the ordinary complex with these supports
and unit coefficient identifies with $\Ord_Y\Tt{-c}$.
A motivic class $\unit_X\to\unit_X\Tt{l}$ gives an ordinary class
in $H^{2l}_o(X,l)$ by the unit. Cup with it on either support is
induced by the original motivic morphism. These classes respect
products and pullback.
\end{theorem}

In particular, one can multiply two compact classes by first
changing the supports of either one and then using the ordinary
action. We verify the diagonal description of this rule also
for nonproper $X$.

\begin{proof}
We construct the exterior products and compare the two direct
image actions on a compactification. We then restrict to the
diagonal, treat closed supports, and deduce the projection and
class formulas from naturality of the actions.

\smallskip
\noindent\emph{Exterior products and change of supports.}
For $g:X'\to\baseS$ and $r:X\times_\baseS X'\to\baseS$ we use
\[
        B_f\otimes B_g\longrightarrow B_r,\qquad
        P_f\otimes P_g\xrightarrow{\sim}P_r .
\]
The first map is adjoint to the tensor of the pulled back counits
$\epsilon_f,\epsilon_g$. The second is the exceptional exterior
product in the proof of Proposition~\ref{prop:representation}.
For any number of factors the first map is adjoint to the tensor
of all the counits, and the second is compatible with regrouping
and symmetry by the correspondence functor of
Proposition~\ref{prop:motivic}. For proper maps these two rules
agree, also with coefficients. Indeed the proper base change map
is adjoint to the pulled back counit and the projection map to
tensoring that counit with the identity. Thus the composite giving
the second rule is adjoint to the two counits in the first.

Choose compactifications $f=qj$ and $g=q'j'$ with $j,j'$ open and
$q,q'$ proper by Theorem~\ref{thm:nagata}. For $f$ the comparison
is $q_*$ of the map $j_!M\to j_*M$ adjoint to the identity on
$M$, and likewise for $g$. On the product
compactification, base change and projection identify the exterior
product of the two extensions by zero with extension by zero along
$j\times j'$. The two maps from this extension to
$(j\times j')_*\unit_{X\times_\baseS X'}$, by change of supports or
by the two open comparisons and ordinary exterior product, agree.
Both are adjoint to the identity on the product open. Applying the
proper exterior product just described shows that $\rho_f,\rho_g$
intertwine the two exterior products with $\rho_r$.

Use the ordinary and compact products of
Theorems~\ref{thm:realizations} and~\ref{thm:comparison} followed
by realization of the respective maps to $B_r$ and $P_r$.
Associativity and symmetry on cohomology follow from those of the
two operations and the motivic maps. The ordinary unit on $X$
comes from $\Line_0\to\Ord(\unit_\baseS)\to\Ord(B_f)$ by the
adjunction unit. Multiplicativity of $\alpha$ and the compatibility
of change of supports give multiplicativity of comparison for
exterior products.

\smallskip
\noindent\emph{Linearity and the compact multiplication.}
In Definition~\ref{def:operations-action}, $\epsilon_f$ is an
algebra map by the adjunction defining the lax product. Projecting
two $B_f$ factors inside $f_!$ therefore gives the action law,
and the unit acts identically. The map $\rho_f(M)$ is linear.
Indeed the actions are obtained by the lax product
of $q_*$ and the two actions of $j_*\unit_X$ on $j_!M$ and
$j_*M$. For the exceptional action this follows by projecting
inside $q_!=q_*$ and then $j_!$ and composing the counits.
Linearity for the open immersion can be tested by $j^*$ since the
target is $j_*M$. It reduces there to the unit action on $M$.

In particular
\[
       P_f\otimes P_f\xrightarrow{\rho_f\otimes\id}
       B_f\otimes P_f\xrightarrow{\lambda_f}P_f
\]
is obtained by the lax product of $q_*$ from
$j_!\unit_X\otimes j_!\unit_X\simeq j_!\unit_X$. Indeed the
projection formula identifies this source with extension by zero
and the product restricts to the identity. This gives symmetry
and associativity. Realize the actions using the ordinary product
and the transpose action of Theorem~\ref{thm:comparison}. Then
$\sigma_X$ is linear by linearity of $\alpha$ and $\rho_f$.
By naturality, acting through $\sigma_X$ on the first compact
factor is precisely the compact product of that theorem followed
by $\Comp$ of the displayed composite. It is associative and
symmetric, and linearity gives multiplicativity of $\sigma_X$.

\smallskip
\noindent\emph{Restriction to the diagonal.}
The ordinary exterior product restricted to the diagonal is the
lax product for $f_*$ by the formula with the two counits. For
compact cohomology the diagonal $\Delta_X$ is proper since $X$ is
separated. Write $\bar X$ for the source of $q$. The inverse
image of $X\times_\baseS X$ under $\Delta_{\bar X}$ is $X$.
Apply the open and proper exchange of Theorem~\ref{thm:cd}(i)
to this square. It identifies the target of
\[
 (j\times j)_!\unit_{X\times_\baseS X}
      \longrightarrow (j\times j)_!\Delta_{X*}\unit_X
      \simeq \Delta_{\bar X*}j_!\unit_X
\]
with the target of ordinary diagonal restriction on $\bar X$
with coefficient $j_!\unit_X\boxtimes j_!\unit_X$. The sources
also agree by the exterior formula for opens. The maps agree
since the source is extended by zero and on the open both maps
are the unit for $\Delta_X^*\dashv\Delta_{X*}$. Applying
$(q\times q)_*$ now identifies compact diagonal restriction of
the exterior product with the lax product of $q_*$ followed by
multiplication on $j_!\unit_X$. This is exactly the compact
multiplication above.

\smallskip
\noindent\emph{Products with closed supports.}
For a closed immersion $i:Z\to X$ set $E_Z=i_*i^!\unit_X$.
By Theorem~\ref{thm:supports} the ordinary complex with these
supports is $\Ord_X(E_Z)$. For two closed subsets $Z,Z'$ the
tensor $E_Z\otimes E_{Z'}$ vanishes off $Z\cap Z'$ by restriction
to the two complementary opens. Hence the tensor of the counits
to $\unit_X$ factors canonically through $E_{Z\cap Z'}$.
Indeed for any object supported there, maps from it to the last
term of the ordinary localization triangle vanish by adjunction
in every shift. This gives uniqueness on mapping spaces and so
also compatibility with iterated products and the unrestricted
action. Apply the lax products of $f_*$ and $\Ord$ to obtain the
assertion on cohomology.

All products add degrees and use the cochain symmetry. The tensor
in Definition~\ref{def:values} adds labels and carries the action
$u\otimes 1+1\otimes u$, which gives the derivation rule.
The Tate translations are multiplicative, so twists add as well.

\smallskip
\noindent\emph{Integration and the projection formula.}
For $a:Y\to X$ the orientation gives the map
\[
     a_!\unit_Y\simeq (a_!a^!\unit_X)\Tt{-e}
              \longrightarrow\unit_X\Tt{-e}
\]
by the counit. Apply $\Comp f_!$ and, if $a$ is proper, also
$\Ord f_*$ using $a_!=a_*$. In the proper case
$\rho_{fa}=\rho_f(a_*\unit_Y)$ by composition of the motivic
comparisons, since $\rho_a$ is the proper identification.
Naturality of $\rho_f(-)$ and of $\alpha$ now gives compatibility
with $\sigma_X$ and $\sigma_Y$.

The action of $B_f$ via ordinary pullback $B_f\to B_{fa}$ on
$P_{fa}$ is the action on $f_!(a_!\unit_Y)$ of
Definition~\ref{def:operations-action}. Indeed after projection
inside both direct images the map on the first factor is
\[
    (fa)^*B_f\longrightarrow (fa)^*B_{fa}
                       \xrightarrow{\epsilon_{fa}}\unit_Y ,
\]
which equals $a^*\epsilon_f$ by adjunction. The same computation
with the lax products gives the ordinary action on
$f_*(a_*\unit_Y)$. Both actions are natural in the coefficient
on $X$, hence commute with the counit map defining integration.
After realization this says that integrating $a^*v\cup y$
gives $v$ cupped with the integral of $y$ for ordinary $v$.
Theorem~\ref{thm:cd}(ii) supplies the two purity isomorphisms
in the statement. In the closed case substitute
$a^!\unit_X\simeq\unit_Y\Tt{-c}$ into the ordinary localization
triangle to obtain the formula with supports.

\smallskip
\noindent\emph{Realization of motivic classes.}
For $x:\unit_X\to\unit_X\Tt{l}$ let
$\widetilde x:\unit_\baseS\to B_f\Tt{l}$ be its adjoint.
Take the degree and label zero class of
\[
        \Line_0\longrightarrow\Ord(\unit_\baseS)
        \xrightarrow{\Ord(\widetilde x)}\Ord_X\Tt{l}.
\]
It belongs to $H^{2l}_o(X,l)$. Inserting $\widetilde x$ in
the first factor of either direct image action inserts
$\epsilon_f\Tt{l}\circ f^*\widetilde x=x$ inside the direct image.
The ordinary unit acts identically on both realizations. Thus cup
with the indicated class is induced by $f_*x$ or $f_!x$ with the
translation moved to the target. The formula with $f_*x$ gives
compatibility with products, and the adjunction formula for
ordinary pullback carries $\widetilde x$ to the adjoint of
$a^*x$. This proves the pullback assertion.
\end{proof}

\begin{theorem}[The image pairing]\label{thm:trace}
Given $f^!\unit_\baseS\simeq\unit_X\Tt{e}$, cup and compact
integration followed by trace pair $\Ord_X$ with $\Comp_X$ into
$\Line_{e+1}[-2e-2]$. The pairing is perfect on cohomology in
blocks $(i,z)$ and $(2e+2-i,e+1-z)$, with $u$ acting by opposite
transposes. On compact cohomology the radical of cup followed by
trace is exactly the kernel of $H^*(\sigma_X)$, inducing a perfect
graded pairing on $\Img^*(X)$. The hypothesis holds, in particular,
for a regular $X$ with a chosen factorization as a closed immersion
of pure codimension $c$ into a smooth $\baseS$-scheme of pure
relative dimension $r$, with $e=r-c$.
\end{theorem}

The image has a perfect pairing one pair of complementary blocks
at a time. The key point is to identify the duality isomorphism
of Proposition~\ref{prop:representation} with the specified cup
and trace.

\begin{proof}
We compute motivic evaluation, apply the transpose action, and
then pass from compact cohomology to its quotient by the radical.

\smallskip
\noindent\emph{Evaluation is the integrated action.}
Use Definition~\ref{def:operations-action} and let
$t_f:P_f\to\unit_\baseS\Tt{-e}$ be the oriented counit of
Theorem~\ref{thm:integration}. The equivalence
\[
     B_f\Tt{e}\simeq f_*f^!\unit_\baseS
                        \simeq\VD_\baseS P_f
\]
is adjoint to
\[
    B_f\Tt{e}\otimes P_f
       \xrightarrow{\,\lambda_f\Tt{e}\,}P_f\Tt{e}
       \xrightarrow{\,t_f\Tt{e}\,}\unit_\baseS .
\]
Indeed for any test motive $A$, a map $A\to f_*f^!\unit_\baseS$
corresponds to a map $f^*A\to f^!\unit_\baseS$, then to a map
$f_!f^*A\simeq A\otimes P_f\to\unit_\baseS$. On the identity
of $f_*f^!\unit_\baseS$ these adjunctions use exactly the ordinary
counit in $\lambda_f$ and the exceptional counit in $t_f$.

\smallskip
\noindent\emph{The transpose gives the block pairing.}
After the transpose action, the pairing uses
\[
  \Comp(B_f\otimes P_f)
       \xrightarrow{\Comp(t_f\circ\lambda_f)}
  \Comp(\unit_\baseS\Tt{-e})
       \longrightarrow\dualline\Tt{-e}.
\]
By Theorem~\ref{thm:comparison} the last arrow is dual to the
translated unit $\Line_0\Tt{e}\to\Ord(\unit_\baseS\Tt{e})$.
Move the translation to the ordinary input. By
Lemma~\ref{lem:transpose} we multiply that input by the translated
unit, apply the ordinary realization of the following composite,
and evaluate against the compact input.
\[
 \begin{aligned}
 B_f\otimes\unit_\baseS\Tt{e}
   &\xrightarrow{\,\id\otimes\VD_\baseS(t_f\circ\lambda_f)\,}
          B_f\otimes\VD_\baseS(B_f\otimes P_f)\\
   &\longrightarrow\VD_\baseS P_f .
 \end{aligned}
\]
By definition of contraction this composite is adjoint to the
evaluation just computed. Multiplication by the translated unit
implements the Tate translation. Hence the cup and trace pairing
induces exactly
\[
       \Comp_X\simeq\dualval(\Ord_X\Tt{e})
                     \simeq(\dualval\Ord_X)\Tt{-e}.
\]
Undoing the translation gives target
$\dualline\Tt{-e}=\Line_{e+1}[-2e-2]$.
By Definition~\ref{def:values} the dual of $H^i(\Ord_X)_z$
is $H^{2e+2-i}(\Comp_X)_{e+1-z}$ with negative transpose
operator. These blocks are finite dimensional by
Theorem~\ref{thm:realizations}.

\smallskip
\noindent\emph{The radical and the image.}
By Theorem~\ref{thm:integration} the compact form applies
$H^*(\sigma_X)$ to the first argument of the perfect pairing.
Perfection identifies the left radical with the kernel, and
graded symmetry identifies the right radical with the same
kernel. The quotient in each block is its comparison image.
The induced pairings are nondegenerate on both sides, hence
perfect by finite dimensionality.

Finally, write the given factorization as
$X\xrightarrow{\iota}Z\xrightarrow{q}\baseS$. The smooth
ambient scheme $Z$ is regular since $\baseS$ is regular. By
Theorem~\ref{thm:cd}(ii),
\[
    f^!\unit_\baseS\simeq \iota^!q^!\unit_\baseS
       \simeq (\iota^!\unit_Z)\Tt{r}
       \simeq\unit_X\Tt{r-c}.
\]
Here the invertible Tate line passes through $\iota^!$ by adjunction
and the projection formula for $\iota_!$.
\end{proof}

We use the canonical orientation of the Beilinson spectrum and its
projective bundle theorem
\cite[Example~2.1.4(5), \S\S2.1.8--10, Theorem~2.1.13,
Definition~2.1.16 and \S2.1.17]{deglise2018}.

\begin{theorem}[Beilinson orientation]\label{thm:orientation}
Rational Beilinson cohomology on finite-dimensional noetherian
schemes has a canonical orientation. For a vector bundle $V$ of rank
$n>0$, on the bundle of lines $\pi:\mathbb P(V)\to X$ its
bigraded cohomology is free over that of $X$ by pullback, with
basis $1,\xi,\ldots,\xi^{n-1}$, where $\xi$ is the first Chern
class of the tautological line. The relation
$\sum_{l=0}^n\pi^*c_l(V)(-\xi)^{n-l}=0$, with $c_0=1$,
defines the higher Chern classes.
\end{theorem}

In the module description of Theorem~\ref{thm:cd}, the unit is
the free Beilinson module on the sphere. Thus the bigraded groups
in this theorem are $\Hom(\unit_X,\unit_X(l)[i])$ with product
induced by tensor. The use of the tautological line fixes the
sign in the relation.

\begin{proposition}[Projective bundles]\label{prop:chern}
A vector bundle $V$ on an arithmetic scheme $X$ has natural classes
$c_l(V)\in H^{2l}_o(X,l)$, normalized by $c_0=1$, zero above the
rank and satisfying the Whitney sum formula. The projective bundle
relation of Theorem~\ref{thm:orientation} holds for their images.
With the notation there, pullback followed by cup with the powers
$\xi^l$ gives the cohomology maps of equivalences
\[
   \bigoplus_{l=0}^{n-1}\Ord_X\Tt{-l}\xrightarrow{\sim}
                  \Ord_{\mathbb P(V)},\qquad
   \bigoplus_{l=0}^{n-1}\Comp_X\Tt{-l}\xrightarrow{\sim}
                  \Comp_{\mathbb P(V)} .
\]
\end{proposition}

The same powers of the ordinary class act on both cohomologies.
The projective bundle isomorphisms hold for the complexes with
all labels.

\begin{proof}
We first prove the Whitney formula in Beilinson cohomology. We
then test the projective bundle map on smooth motives before
applying the two realizations.

\smallskip
\noindent\emph{The motivic Chern classes satisfy Whitney sum.}
Denote the motivic classes of Theorem~\ref{thm:orientation} by
$\widetilde c_l$ and the tautological class by $\widetilde\xi$.
Put the classes above the rank equal to zero. The free basis
makes the coefficients of the relation unique. Since the oriented
first Chern class of a line bundle commutes with pullback, the same
holds for all the coefficients. We work on the open and closed
pieces of constant rank and give a rank zero bundle total class $1$.

For an exact sequence of vector bundles
$0\to V'\to V\to V''\to0$, the splittings form a torsor under
the bundle of homomorphisms from $V''$ to $V'$. The sequence
splits locally in the Zariski topology, so this torsor is an
affine space bundle. Its pullback is injective on Beilinson
cohomology by the motivic unit equivalence for affine space
bundles in the proof of Theorem~\ref{thm:supports}. We may
therefore take $V=V'\oplus V''$ with both ranks positive,
since a zero summand gives the identity.

For a bundle $V_0$ of rank $n_0$ put
\[
       p_{V_0}(t)=\sum_{l=0}^{n_0} \widetilde c_l(V_0)t^{n_0-l}.
\]
The two opens of $\mathbb P(V)$ where the projection of the
tautological line to $V'$ or to $V''$ is nonzero cover
$\mathbb P(V)$. Each maps to the projective bundle of the
corresponding summand and pulls back its tautological line.
Consequently $p_{V'}(-\widetilde\xi)$ and $p_{V''}(-\widetilde\xi)$,
with coefficients pulled back to $\mathbb P(V)$, vanish on the
respective opens. Apply maps from the unit to the twisted motivic
localization triangle for each open. This lifts the two classes
to classes supported on the respective complements. The tensor
of their targets is supported on the empty intersection by the
argument in the proof of Theorem~\ref{thm:integration}. Thus
their product vanishes. The uniqueness of the monic relation
in degree $n$ gives $p_V=p_{V'}p_{V''}$, which is the Whitney
formula.

\smallskip
\noindent\emph{The projective bundle map is a motivic equivalence.}
Take the map
\[
     \bigoplus_{l=0}^{n-1}\unit_X\Tt{-l}
                   \longrightarrow\pi_*\unit_{\mathbb P(V)}
\]
adjoint on summand $l$ to $\widetilde\xi^l$ with its translation
moved to the source. For smooth $b:T\to X$ test by maps from
$b_\sharp\unit_T(-s)[-i]$ for all $s,i\in\ZZ$. Adjunction and
proper base change give the maps
\[
 \bigoplus_{l=0}^{n-1}\Hom(\unit_T,\unit_T(s-l)[i-2l])
     \longrightarrow
 \Hom(\unit_{\mathbb P(b^*V)},\unit_{\mathbb P(b^*V)}(s)[i]).
\]
They are pullback followed by multiplication by the corresponding
powers of the tautological class, by naturality of that class.
Theorem~\ref{thm:orientation} makes each map invertible. Thus all
maps from the shifted and twisted smooth generators to the cofiber
vanish. The sources with this vanishing in all shifts form a thick
subcategory, so by Theorem~\ref{thm:cd} it contains the cofiber
itself. The cofiber is zero.

\smallskip
\noindent\emph{Passage to both supports.}
Define $c_l(V)$ and $\xi$ as the ordinary images of
$\widetilde c_l(V)$ and $\widetilde\xi$ by
Theorem~\ref{thm:integration}. Its product and pullback formulas
preserve the relation, normalization and Whitney sum. Apply
$\Ord f_*$ and $\Comp f_!$ to the motivic equivalence, using
$\pi_*=\pi_!$ by properness. Each component first uses the
adjunction unit for $\pi$ and then the direct image of the
translated $\widetilde\xi^l$. Theorem~\ref{thm:supports} identifies the
units with the two pullbacks, and Theorem~\ref{thm:integration}
identifies the remaining maps on cohomology with cup by the
ordinary powers. This gives both asserted equivalences.
\end{proof}

\section{Relative K\"unneth formulas}\label{sec:15-products}

We retain the notation of Proposition~\ref{prop:exact-day} for exact
Day convolution and of Definition~\ref{def:scheme} for ordinary
cohomology. We prove a relative K\"unneth formula by allowing a
test motive over $\QQ$ to vary in the diagram defining $\Ord$.
Enriched maps from the unit of the resulting module category
recover ordinary cohomology. For finite schemes over $\baseS$
we determine when the formula survives this evaluation.

\begin{lemma}\label{lem:products-evaluation}
Let $\mathcal B$ be a small stable symmetric monoidal category with
separately exact tensor. Put $J(X)=y_\unit\odot X$ for $X\in\Values$,
using pointwise tensor. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J$ is a strong symmetric monoidal left adjoint to evaluation
at $\unit$. For $E\in\Exfun(\mathcal B)$ and $X\in\Values$ we have
$E\star J(X)\simeq E\odot X$.
\item For a dual pair $M,M^\vee$ in $\mathcal B$ and
$E\in\Exfun(\mathcal B)$ we have naturally in $P\in\mathcal B$
\[
       (E\star y_{M^\vee})(P)\simeq E(P\otimes M).
\]
\end{enumerate}
\end{lemma}

Thus we can use convolution to tensor the values by $X$ or the
argument by $M$.

\begin{proof}
Fix $E,E'\in\Exfun(\mathcal B)$, $B\in\mathcal B$ and $X\in\Values$.
Maps $E\star(y_B\odot X)\to E'$ correspond to operations
\[
 E(P)\otimes y_B(R)\otimes X\longrightarrow E'(P\otimes R).
\]
The target is exact in $R$. By Proposition~\ref{prop:exact-day}
with the unit algebra, evaluation at $\id_B$ identifies the space of
these operations with that of natural maps
\[
        E(P)\otimes X\longrightarrow E'(P\otimes B).
\]
For $B=\unit$ this gives the tensor formula in (i). Evaluation at
$\id_\unit$ also identifies maps $J(X)\to E'$ with maps
$X\to E'(\unit)$, giving the adjunction. In particular
$J(X)\star J(Y)\simeq J(X\otimes Y)$ and $J(\Line_0)=y_\unit$.
These identifications respect substitution and symmetry since on
any tuple they evaluate on the tensor of the unit identities.

For $B=M^\vee$ and $X=\Line_0$ we get natural maps
$E(P)\to E'(P\otimes M^\vee)$. By the adjunction
$-\otimes M^\vee\dashv -\otimes M$ these correspond to natural
maps $E(P\otimes M)\to E'(P)$. In particular the identity of
$E(-\otimes M)$ corresponds to applying $E$ to
\[
       P\longrightarrow P\otimes M^\vee\otimes M
\]
given by coevaluation. This proves (ii).
\end{proof}

\begin{lemma}[Tensoring with a test object]\label{lem:test}
Let $\mathcal B\subseteq\mathcal B_0$ be a full stable symmetric
monoidal subcategory of a small stable symmetric monoidal category
with separately exact tensor. For $T:\mathcal B_0\to\Values$ exact
lax symmetric monoidal write $A=T|_{\mathcal B}$ and put
$T_M(P)=T(P\otimes M)$ for $P\in\mathcal B$. This gives an exact
lax symmetric monoidal functor to $A$-modules in
$\Exfun(\mathcal B)$, with $T_{\unit}=A$. If $M$ has a tensor
dual $M^\vee$ and both belong to $\mathcal B$, there are equivalences
\[
   T_M\simeq A\star y_{M^\vee},\qquad
   T_M\star_A T_N\xrightarrow{\sim} T_{M\otimes N}
                     \qquad(N\in\mathcal B_0).
\]
The construction respects monoidal maps of $T$.
\end{lemma}

Only the first tensor factor needs to have a dual among the tests.
Its coevaluation supplies a free generator for the module.

\begin{proof}
We construct the module products and then compute multiplication
by the coevaluation class.

\smallskip\noindent
\emph{The module products.}
For $P_i\in\mathcal B$ and $M_i\in\mathcal B_0$, the operations
of Proposition~\ref{prop:exact-day} are given here by
\[
 \bigotimes_i T(P_i\otimes M_i)
       \longrightarrow
 T\left(\left(\bigotimes_i P_i\right)\otimes
         \left(\bigotimes_i M_i\right)\right).
\]
We use the lax products of $T$ and the indicated permutation.
Substitution agrees with that for $T$. Taking the $M_i$ to be
units gives the algebra $A$, and leaving one $M_i$ arbitrary gives
its module action. With two arbitrary inputs, the operations give
an augmentation
\[
     T_M\star A^{\star n}\star T_N\longrightarrow T_{M\otimes N}
        \qquad(n\ge0)
\]
of the two-sided bar construction. Its faces and degeneracies use
multiplication, action and unit insertion. Realization gives the
relative product. For several inputs one uses a bar between each
successive pair. The realizations commute since $\star$ preserves
colimits separately, and the augmentations respect substitutions
and permutations by the same operations of $T$. This gives the lax
symmetric monoidal lift. Exactness follows by evaluation at each $P$.

\smallskip\noindent
\emph{Multiplication by coevaluation.}
Consider the free module map $A\star y_{M^\vee}\to T_M$ determined
by Proposition~\ref{prop:exact-day} from the class
\[
       \Line_0\longrightarrow T(\unit)
         \xrightarrow{T(\mathrm{coev})} T(M^\vee\otimes M).
\]
Tensor this map over $A$ with $T_N$ and compose with the relative
product. The source identifies with $T_N\star y_{M^\vee}$ since
the bar with a regular $A$ factor contracts by an extra unit
insertion next to that factor. By naturality and the unit law for
$T$, evaluation at $\id_{M^\vee}$ gives the map
\[
  T(P\otimes N)\longrightarrow T(P\otimes M^\vee\otimes M\otimes N)
\]
obtained by inserting coevaluation.
By Lemma~\ref{lem:products-evaluation}(ii) with $E=T_N$, this
corresponds to the identity on $T_{M\otimes N}$. Taking $N=\unit$
proves that the free module map is an equivalence. The same
calculation for arbitrary $N$ now proves the claim for the canonical
relative product. Monoidal transformations preserve the operations
and the defining class, giving compatibility over the induced maps
of algebras.
\end{proof}

\begin{definition}[Relative diagram]\label{def:diagram}
For full tests take $\mathcal B=\Mot(\QQ)$, and for Artin tests
take its thick subcategory generated by the untwisted finite \'etale
motives. Use the generic algebra
\[
   \gord=(\gfin\times_{\Tatevec}\arch)
                   \oplus\stripodd_g\oplus\mathsf W
\]
with the same square-zero rule as in
Definition~\ref{def:realizations}. A diagram consists of one common
left vertex and arrows $U\to V_p\leftarrow y_{\unit}\odot W_p$
in $\Exfun(\mathcal B)$ for each $p$, where $W_p\in\Values$ and
$\odot$ on $y_\unit$ is pointwise tensor. Use vertexwise tensor.
For $M\in\Mot(\baseS)$ write $\mathcal F(M)$ for the diagram
\[
   \bigl(P\mapsto\gord(P\otimes\gen M)\bigr)
      \longrightarrow
   \bigl(P\mapsto\linkfun_p(P\otimes\gen M)\bigr)
      \longleftarrow y_\unit\odot\stalk_p(M).
\]
The left arrow is induced by projection through $\gfin$ and the
right one by adjunction from $\stalk_p(M)\to\linkfun_p(\gen M)$.
\end{definition}

In both cases $\mathcal B$ is closed under tensor and duality.
Indeed every generic motive is dualizable by
Proposition~\ref{prop:chow}. For a finite \'etale morphism $a$ over
$\QQ$, the dual of $a_*\unit$ is $a_*a^!\unit\simeq a_*\unit$ by
purity. Tensoring two such generators gives the motive of their
fiber product by base change and the projection formula. Here we use
Theorem~\ref{thm:cd}(i),(ii) \cite[Theorem~2.4.50]{cisinski2019}
with the enhancements of Proposition~\ref{prop:motivic}. Exactness
in each variable and preservation of retracts give the assertions
on the thick closure.

We take $W_p$ itself as the right vertex. A morphism gives maps
on $U,V_p,W_p$ in their respective categories, with a homotopy
for each square, using $J$ of Lemma~\ref{lem:products-evaluation}
on the right. For $Z\in\Values$ the action $-\odot Z$ tensors the
first two vertices pointwise by $Z$ and the last by $Z$ in $\Values$.
This is tensoring with the diagram of vertices $J(Z),J(Z),Z$
and identity arrows by Lemma~\ref{lem:products-evaluation}(i).
We use this action also on modules to define enriched maps as in
Proposition~\ref{prop:exact-day}.

\begin{theorem}[Relative K\"unneth]\label{thm:product}
Put $\mathcal A=\mathcal F(\unit_\baseS)$. This is a commutative
algebra in diagrams. There is an exact lax symmetric monoidal lift
of $\mathcal F$ to $\mathcal A$-modules. Enriched maps
$\enHom_{\mathcal A}(\mathcal A,\mathcal F(M))$ recover $\Ord(M)$
with its products. With full tests the canonical product
\[
      \mathcal F(M)\otimes_{\mathcal A}\mathcal F(N)
                    \longrightarrow\mathcal F(M\otimes N)
\]
is an equivalence for all $M,N$. With Artin tests it is an equivalence
whenever one generic argument belongs to the thick subcategory
generated by all Tate twists of finite \'etale motives. In particular,
on exceptional direct images the right hand side is the diagram of
the exceptional direct image of the exterior tensor product.
\end{theorem}

The product is computed at each vertex. Taking maps from the unit
then imposes the compatibility of the generic class with all its
specializations.

\begin{proof}
We lift the operations to diagrams, compute maps from the unit,
check the product at each vertex and identify its target for
exceptional direct images.

\smallskip\noindent
\emph{The algebra and the module lift.}
The diagram category is stable with colimits and finite limits
computed at the vertices. Indeed, the maps out of a colimit are
specified by the vertex maps and the homotopies on the squares,
since $J$ preserves colimits. The same argument for maps into a
finite limit uses exactness of $J$. The tensor preserves colimits
separately, with the right arrows supplied by the strong monoidal
structure of $J$. Equivalences are detected on the vertices.

In Definition~\ref{def:diagram} the generic functors $\gord$ and
$\linkfun_p$ are exact lax symmetric monoidal, with compatible
multiplicative Tate translations. For $\linkfun_p$ we use
Propositions~\ref{prop:local} and~\ref{prop:constants}.
For $\gord$ we use Propositions~\ref{prop:constants},
\ref{prop:infinity} and~\ref{prop:generic-strip}. Tensor by a line
preserves the pullback, and the two additional summands are
modules via $\Tatevec$.
The projection through $\gfin$ to $\linkfun_p$ is monoidal by
Proposition~\ref{prop:constants}. Apply Lemma~\ref{lem:test} to
these functors and their maps with argument $\gen M$, using
monoidality of $\gen$. On the right we keep the lax products of
$\stalk_p$. Under $J\dashv\mathrm{ev}_{\unit}$, compatibility of
the right arrow with any product is precisely
compatibility of $\stalk_p\to\linkfun_p\gen$ with that product by
Proposition~\ref{prop:local}. Indeed the test arguments on this
arrow are all $\unit$, whose tensor is $\unit$. This proves that
$\mathcal F$ is exact lax symmetric monoidal. Its value $\mathcal A$
at the unit is therefore a commutative algebra. Inserting unit
arguments and realizing the bars as in Lemma~\ref{lem:test} gives
the module lift, with relative tensor computed at the vertices.

\smallskip\noindent
\emph{Maps from the unit.}
The tensor unit in diagrams has vertices $y_\unit,y_\unit,\Line_0$
and identity arrows. The regular module $\mathcal A$ is free on
this diagram. Thus for a module $\mathcal V$ with vertices $U,V_p,W_p$
and $Z\in\Values$, a module map $\mathcal A\odot Z\to\mathcal V$
amounts to a map from the diagram with vertices $J(Z),J(Z),Z$ to
the underlying diagram of $\mathcal V$. By adjunction the vertex
maps are maps from $Z$ to $U(\unit),V_p(\unit),W_p$. The middle
map at $p$, with its homotopy to the composite through $U(\unit)$,
is a contractible choice. The remaining homotopy matches that
composite with the one through $W_p$. Thus
\[
   \enHom_{\mathcal A}(\mathcal A,\mathcal V)\simeq
      U(\unit)\times_{\prod_p V_p(\unit)}\prod_p W_p .
\]
For modules of the form $\mathcal F(M)$, tensoring the maps and
applying the relative product evaluates the operations on the tensor
of the unit identities on the left and in the middle. On the right
it uses the products of $\stalk_p$. The matching homotopies agree by
the same adjunction. Thus we obtain, with products,
\[
     \gord(\gen M)\times_{\prod_p\linkfun_p(\gen M)}
                        \prod_p\stalk_p(M)
       \simeq \Ord(M).
\]
Indeed replacing $\gord$ by $\gfin$ gives $\finfun(M)$ by
Theorem~\ref{thm:finite}. Pulling back along $\arch\to\Tatevec$
then gives $\ordbase(M)$. The two remaining summands of $\gord$
map to zero in each $\linkfun_p$, so they split off with the
square-zero product and the action through $\Tatevec\gen$ of
Definition~\ref{def:realizations}. This recovers the lax products
of Theorem~\ref{thm:realizations}.

\smallskip\noindent
\emph{Invertibility at the vertices.}
At $p$ the right vertex has algebra $\peralg_p$. The comparison
is an equivalence there by monoidality of $i_p^*$ and the strong
tensor formula over $\peralg_p$ in Proposition~\ref{prop:periodic}.
For $T=\gord$ or $\linkfun_p$, Lemma~\ref{lem:test} gives the
equivalence over $T|_{\mathcal B}$ whenever $\gen M\in\mathcal B$,
since its dual also belongs to $\mathcal B$. This proves the claim
for full tests.

For Artin tests fix $T$ as above. The class of $B\in\Mot(\QQ)$
for which the relative product of $T_B$ with every $T_{B'}$,
$B'\in\Mot(\QQ)$, is invertible is thick by separate exactness.
For each $a\in\ZZ$, multiplication by the translated unit gives
\[
          T_B\odot\Line_{-a}\xrightarrow{\sim}T_{B(a)}
\]
at every test object. It commutes with the module action by
associativity and symmetry. The same translation in the target
identifies the product for $B(a),B'$ with that for $B,B'$ tensored
by $\Line_{-a}$, since the line factors out of the bar. Thus the
class contains all twists of the finite \'etale generators. This
proves invertibility on the left and middle vertices under the
stated hypothesis, in either argument by symmetry. Together with
the right vertices this gives the desired equivalence of diagrams.

\smallskip\noindent
\emph{Exceptional direct images.}
For $f:X\to\baseS$, $g:Y\to\baseS$, write $s,t$ for the projections
of $X\times_\baseS Y$ to $X,Y$ and $r=fs=gt$. For $E\in\Mot(X)$
and $E'\in\Mot(Y)$ the motivic formula underlying
Proposition~\ref{prop:representation} gives
\[
   f_!E\otimes g_!E'
       \simeq f_!(E\otimes s_!t^*E')
       \simeq r_!(s^*E\otimes t^*E')
\]
by base change and the projection formula
(Proposition~\ref{prop:motivic}). Applying $\mathcal F$ identifies
the target on exceptional direct images.
\end{proof}

For a finite $f:X\to\baseS$ the reduced generic fiber is finite
\'etale over $\QQ$. By proper base change and reduction, $f_*\unit_X$
thus satisfies the generic hypothesis for Artin tests in
Theorem~\ref{thm:product}. We study the effect of evaluation on
these schemes.

\begin{lemma}[Finite schemes]\label{lem:finite-schemes}
For $f:X\to\baseS$ finite put $U_X,N_{p,X}$ equal to the rational
functions on the geometric generic and geometric special sets of
points, respectively. For a Frobenius permutation module $N$ let
$W_p(N)$ consist, in degree zero at $z$, of the $p^z$-eigenspace of
geometric Frobenius on $N\otimes\kk$, with $u=0$. Then
\[
   \Ord_X\simeq
    \ordbare(U_X)\times_{\prod_p W_p(U_X^{I_p})}
                         \prod_p W_p(N_{p,X}).
\]
The maps use restriction of constants at zero and pullback of
functions along reduction.
\end{lemma}

At each prime we compare the special fiber with that of the
normalization of the components dominating $\baseS$. Only finitely
many primes can contribute a difference.

\begin{proof}
We use the square of the normalization and its exceptional fibers,
then compute the two restriction maps.

\smallskip\noindent
\emph{The normalization square.}
By Theorem~\ref{thm:supports} we may reduce $X$. Each irreducible
component over a closed point of $\baseS$ is a single closed point
disjoint from every other component, hence open and closed. When
$X$ consists of one such component over $p$, the generic set is
empty and the formula is
$\Ord_X\simeq W_p(N_{p,X})$ by Theorem~\ref{thm:realizations}
and Proposition~\ref{prop:periodic}. Both sides are additive for
finite disjoint unions, so assume that every component dominates
$\baseS$.

Write $\widetilde X$ for the normalization of $X$. Its coordinate
ring is the product of the rings of integers of the field factors
of the generic algebra. Indeed the reduced coordinate ring of $X$
embeds in this algebra since all its minimal primes lie over zero.
It is finite over $\ZZ$, so integrality over it is equivalent to
integrality over $\ZZ$. Both rings are finite over $\ZZ$ with
this generic algebra, so the inclusion has finite index. Choose a
finite set $\Sigma$ of primes outside which normalization is an
isomorphism. With $X_p$ and $\widetilde X_p$ denoting the fibers,
the proper modification assertion of Theorem~\ref{thm:supports}
gives
\[
    \Ord_X \simeq
    \Ord_{\widetilde X}
       \times_{\prod_{p\in\Sigma}\Ord_{\widetilde X_p}}
                    \prod_{p\in\Sigma}\Ord_{X_p}.
\]

\smallskip\noindent
\emph{The restriction maps.}
Theorem~\ref{thm:tables} gives
$\Ord_{\widetilde X}\simeq\ordbare(U_X)$. By
Propositions~\ref{prop:periodic} and~\ref{prop:matrices}, reduction
identifies the functions on the geometric $p$-fiber of
$\widetilde X$ with $U_X^{I_p}$. Each point of $X_p$ lifts to
$\widetilde X_p$ by integrality, and each embedding of its residue
field extends to the residue field of a lift. Pullback of functions
along reduction therefore gives an inclusion
\[
              \rho_{p,X}:N_{p,X}\hookrightarrow U_X^{I_p}.
\]
On both fibers the ordinary realization is suspension by
Theorem~\ref{thm:realizations}. Geometric Frobenius has finite
order on their functions, so suspension gives $W_p$ and the arrow
is $W_p(\rho_{p,X})$. The other arrow is restriction of constants
in label zero by Theorem~\ref{thm:tables}. These descriptions
determine the maps in $\Values$ since on the common labels the
source and target are concentrated in degree zero. For
$p\notin\Sigma$ the map $\rho_{p,X}$ is invertible. Including
all such factors in both products leaves the pullback unchanged.
\end{proof}

\begin{proposition}[The comparison after evaluation]\label{prop:product-failure}
For $f:X\to\baseS$ finite the map
\[
   \Ord_X\otimes_{\Ord(\unit_\baseS)}\Ord(M)
                  \longrightarrow\Ord(f_*\unit_X\otimes M)
\]
is an equivalence for all $M\in\Mot(\baseS)$ exactly when
$f_*\unit_X$ is a finite sum of copies of $\unit_\baseS$.
For two distinct closed points of $\baseS$ this comparison fails,
as does the comparison using $\otimes_{\kk}$.
\end{proposition}

The obstruction is already visible on the imaginary axis. There the
base contributes only the tensor unit, while a closed point retains
all its periods.

\begin{proof}
We prove sufficiency by additivity. For necessity we project to
the imaginary axis and test first the closed components, then
the normalization map, and finally each number ring.

\smallskip\noindent
\emph{Sums of units satisfy the formula.}
Write $M_X=f_*\unit_X$ and $M_p=i_{p*}\unit_{\FF_p}$ for each
prime $p$. The comparison is an equivalence for the unit by the
regular module identity. It is additive and natural in the first
motive, so the property of being an equivalence for every second
motive passes to finite sums and retracts. This gives sufficiency,
including the empty sum.

\smallskip\noindent
\emph{The product on the imaginary axis.}
Let $\pi$ retain the labels with $\operatorname{Re}z=0$. On values
supported in $\operatorname{Re}z\ge0$ this projection preserves
colimits and is strong symmetric monoidal. Indeed a sum of
nonnegative real parts vanishes only when each vanishes. For
a permutation module $U$, Definition~\ref{def:tables} gives
$\pi\ordbare(U)=\invar(U)$ in degree and label zero, since the
other labels are positive integers or lie in $\strip$. Also
$W_p$ is supported on the imaginary axis. By
Lemma~\ref{lem:finite-schemes} all finite schemes therefore give
values in this half-plane, and the unit identifies
$\pi\Ord(\unit_\baseS)$ with $\Line_0$ by
Theorem~\ref{thm:tables}. For any finite $Y$ over $\baseS$ the
two-sided bar thus gives
\[
    \pi\bigl(\Ord_X\otimes_{\Ord(\unit_\baseS)}\Ord_Y\bigr)
          \simeq \pi\Ord_X\otimes\pi\Ord_Y .
\]
The target before projection is $\Ord_{X\times_\baseS Y}$ by the
exceptional image formula of Theorem~\ref{thm:product}, since
finite maps are proper.

\smallskip\noindent
\emph{Closed components obstruct the comparison.}
For distinct primes $p,q$ the target for $M_p,M_q$ vanishes
because the fiber product is empty.
The projected source is $\peralg_p\otimes\peralg_q$ by
Proposition~\ref{prop:periodic} and Theorem~\ref{thm:realizations}.
The two zero periods give a summand $\Line_0\otimes\Line_0$.
This also proves failure for the absolute tensor over $\kk$.
More generally the same test with $M_q$ excludes any nonempty
finite reduced scheme over $\FF_p$, since the constant function
gives a nonzero vector at label zero.

For $b:X_{\rm red}\hookrightarrow X$ the complementary open is
empty. Localization in Proposition~\ref{prop:motivic} gives
$\unit_X\simeq b_*\unit_{X_{\rm red}}$, so reduction leaves $M_X$
unchanged. A component over a closed point would give a direct
summand failing the comparison by the decomposition in the proof of
Lemma~\ref{lem:finite-schemes}. We can therefore suppose that
all components dominate $\baseS$.

\smallskip\noindent
\emph{The normalization must induce an equivalence.}
Use the normalization $\widetilde X$, the exceptional set $\Sigma$
and the maps $\rho_{p,X}$ from the proof of
Lemma~\ref{lem:finite-schemes}. Suppose $\rho_{p,X}$ has nonzero
cokernel for some $p$. Choose a Frobenius eigenvalue $\lambda$ on
its complexified cokernel and choose a nonzero purely imaginary
$z$ with $p^z=\lambda$. This is possible even for $\lambda=1$
by adding a period. Since Frobenius has finite order, passage
to this eigenspace is exact. At $z$ the term $\ordbare(U_X)$
vanishes, so the pullback gives
\[
 H^1(\Ord_X)_z \simeq
   \bigoplus_{r\in\Sigma}
    \coker\bigl(W_r(N_{r,X})_z\longrightarrow W_r(U_X^{I_r})_z\bigr)
   \ne 0 ,
\]
since the summand at $p$ is nonzero. For any prime $q$, the
projected source against $M_q$ therefore has nonzero degree-one
cohomology, since $\peralg_q$ contains $\Line_0$ as a summand.
The target is the periodic value of the finite $q$-fiber of $X$,
concentrated in degree zero. This rules out every such cokernel.

Thus all $\rho_{p,X}$ are isomorphisms. Write $\widetilde f$ for
the structure map of $\widetilde X$. The motivic map
$M_X\to\widetilde f_*\unit_{\widetilde X}$ is an equivalence away
from $\Sigma$. By proper base change its restriction at each
$p\in\Sigma$ is the pullback on the reduced finite fibers,
represented by $\rho_{p,X}$ by Proposition~\ref{prop:matrices}.
The inverse matrix is again Frobenius equivariant, hence gives a
motivic inverse. Localization in Proposition~\ref{prop:motivic}
now proves the equivalence over $\baseS$.

\smallskip\noindent
\emph{Each field factor is rational.}
It suffices to test each direct summand $\numobj_F$ of this
normalization against itself. Suppose $[F:\QQ]>1$. The projected
source is $\Line_0$ since $\Gabs$ acts transitively on the
embeddings of $F$. The target comes from
$\Spec(\integers_F\otimes_{\ZZ}\integers_F)$. This ring is finite
free over $\ZZ$ and embeds in the finite \'etale algebra
$F\otimes_\QQ F$. Hence it is reduced and has no component
supported at a closed point, which would give a torsion summand.
If any residue inclusion for the square has nonzero cokernel,
the degree-one calculation above excludes the equivalence.
Otherwise the target is computed by its normalization. Its projected
degree zero has dimension
\[
           \dim_\kk\invar(\embfun_F\otimes_\QQ\embfun_F)\ge2,
\]
since the diagonal and its nonempty complement in the set of
embedding pairs are both invariant. Again the comparison fails.
Every field factor must therefore be $\QQ$, and the motivic
normalization equivalence expresses $M_X$ as a finite sum of
$\unit_\baseS$.
\end{proof}

\section{Coefficients and the six operations}\label{sec:16-coefficients}

We retain the motives of Proposition~\ref{prop:motivic} and the
realizations of Theorem~\ref{thm:realizations}. For $M,N\in\Mot(X)$
we prescribe $\Ord(f_*[M,N]_X)$ as the enriched Hom from the image
of $M$ to that of $N$. We construct coefficient categories with
these morphisms, transfer the six operations and extend the map
from compact to ordinary cohomology to the resulting categories.

We use the following results of Reutter and Zetto. For (i) we use
\cite[Propositions~2.17 and~2.19, Lemma~2.25]{reutter2025}, for (ii)
\cite[Reminder~2.20, Definition~2.38, Propositions~2.41 and~2.42,
Theorem~4.7]{reutter2025}, and for (iii)
\cite[Proposition~3.39 and Corollary~3.40]{reutter2025}.

\begin{theorem}[Presentable modules]\label{thm:rz}
Use presentably monoidal categories $\mathcal V$ and presentable
right modules, with linear colimit-preserving functors. Here a
presentably monoidal category is presentable with tensor product
preserving colimits separately.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The categories of such functors are presentable and give
internal Homs for the action of presentable categories. Relative
tensor with a bimodule is left adjoint to taking the corresponding
linear functor category. The free presentable $\mathcal V$-module
on a small category $I$ is the tensor of its space-valued presheaf
category with $\mathcal V$.
\item For a presentable $\mathcal V$-module $\mathcal P$, sending
an algebra $T$ in $\operatorname{End}^L_\mathcal V(\mathcal P)$
to the free module functor $\mathcal P\to\operatorname{LMod}_T
(\mathcal P)$ is fully faithful into presentable modules under
$\mathcal P$. The right adjoint takes $F:\mathcal P\to\mathcal M$
to the internal end representing $K\mapsto
\operatorname{Map}(FK,F)$. For $\mathcal P=\mathcal V^I$ with
$I$ a small set, evaluation at $i$ on the underlying family is
right adjoint to tensoring the free $T$-module on the $i$th
basis object with a scalar.
\item Extension by relative tensor with a presentable bimodule
preserves adjunctions internal to the linear colimit-preserving
functors, tensoring both adjoints.
\end{enumerate}
\end{theorem}

Part (ii) lets us form a category of modules from a matrix of
enriched Homs. Part (iii) lets us change the scalars in
the adjunctions that read off its entries.

\begin{definition}\label{def:coefficients-linearity}
Let $\mathcal W$ be presentably symmetric monoidal. We write its
actions on the left by symmetry. For an integer $n\ge0$ and
presentable $\mathcal W$-modules
$\mathcal Q_1,\ldots,\mathcal Q_n,\mathcal A$, a \emph{coherently
lax linear} operation $G:\prod_s\mathcal Q_s\to\mathcal A$ is a lax
module functor for $\mathcal W^n$, acting on the target by tensor
product. Thus we have natural maps
\[
   \left(\bigotimes_s v_s\right)\cdot G((Z_s)_s)
          \longrightarrow G((v_s\cdot Z_s)_s)
\]
with the unit and substitution coherences for all strings of
scalars. We write $\operatorname{Lax}$ for the category of these
operations with transformations respecting the action diagrams.
Write $\operatorname{Lin}$ for the full subcategory of operations
preserving colimits separately for which the displayed maps are
equivalences. For $n=0$ both categories are $\mathcal A$.
For objects $Z,Z'$ of a presentable module, $\enHom(Z,Z')$ denotes
the object representing $v\mapsto\operatorname{Map}(v\cdot Z,Z')$
in the scalar category.
\end{definition}

\begin{lemma}\label{lem:coefficients-generators}
Let $\mathcal W$ be stable presentably symmetric monoidal and let
$\mathcal A$ be a presentable $\mathcal W$-module. Fix an integer
$n\ge0$. For $1\le s\le n$ let $I_s$ be a small set and $T_s$ an algebra in
$\operatorname{End}^L_{\mathcal W}(\mathcal W^{I_s})$.
Put $\mathcal Q_s=\operatorname{LMod}_{T_s}(\mathcal W^{I_s})$
and for $i\in I_s$ let $Y_{s,i}$ be free on the family with the
unit at $i$ and zero elsewhere.
For operations from $(\mathcal Q_s)_s$ to $\mathcal A$ the inclusion
$\operatorname{Lin}\to\operatorname{Lax}$ of
Definition~\ref{def:coefficients-linearity} has a right adjoint.
A map $H\to G$ from an object of $\operatorname{Lin}$ exhibits $H$
as the value of this right adjoint at $G$ if and only if it is
invertible on every tuple $(Y_{s,i_s})_s$.
\end{lemma}

Thus we can replace a lax operation by a multilinear one without
changing its values on the free generators.

\begin{proof}
We compute maps out of a family of multilinear operations and
resolve every multilinear operation by this family. For $n=0$
the inclusion is the identity.

\smallskip
\noindent\emph{Evaluation at a free generator.}
Write $F_s\dashv U_s$ for the free and forgetful functors and
$U_{s,i}$ for the $i$th component of $U_s$. The forgetful functor
creates limits and colimits. For limits the projections induce the
action, and for colimits the same assertion uses preservation of
colimits by $T_s$. The module identities follow on the same cones.
In particular $\mathcal Q_s$ is stable. Tensoring the underlying
family by a scalar induces the action on modules by linearity of
$T_s$. Thus $F_s,U_s$ are linear, as are the unit and counit given
by the monad unit and the module action. In particular the adjunction
of Theorem~\ref{thm:rz}(ii)
\[
              (v\longmapsto v\cdot Y_{s,i})
                        \quad\dashv\quad U_{s,i}
\]
is internal to the linear colimit-preserving functors.

For $\mathbf i=(i_s)_s$ and $m\in\mathcal A$ set
\[
    H_{\mathbf i,m}((Z_s)_s)
        =\left(\bigotimes_s U_{s,i_s}Z_s\right)\cdot m .
\]
This operation belongs to $\operatorname{Lin}$. For any lax $G$,
\[
  \operatorname{Map}_{\operatorname{Lax}}(H_{\mathbf i,m},G)
       \simeq\operatorname{Map}_{\mathcal A}
                   \bigl(m,G((Y_{s,i_s})_s)\bigr).
\]
Indeed, taking mates moves precomposition by the $U_{s,i_s}$
on the source to precomposition by their left adjoints on the
target. This works for lax operations since the units and counits
are linear. For the resulting lax functor $J$ on $\mathcal W^n$ we
evaluate at the unit tuple $\unit$. The inverse takes a map
$m\to J(\unit)$ to
\[
  \left(\bigotimes_s v_s\right)\cdot m
     \longrightarrow \left(\bigotimes_s v_s\right)\cdot J(\unit)
     \longrightarrow J((v_s)_s).
\]
Substitution makes this a module transformation. The unit law and
compatibility of transformations with the scalar action give the
two inverse homotopies.

\smallskip
\noindent\emph{Generation by the operations $H_{\mathbf i,m}$.}
The augmented free resolution of the identity of $\mathcal Q_s$
has terms $(F_s U_s)^{r+1}=F_s T_s^r U_s$ for $r\ge0$. It realizes
to the identity since $U_s$ detects equivalences and makes the
augmentation split by insertion of the unit. Write $(T_s^r)_{i\nu}$
for component $i$ of the value at basis object $\nu$. The free module
description of Theorem~\ref{thm:rz}(i) gives
\[
     F_s T_s^r U_s Z\simeq
        \coprod_{i,\nu\in I_s}
            \bigl((T_s^r)_{i\nu}\otimes U_{s,\nu}Z\bigr)\cdot Y_{s,i}.
\]
Insert these resolutions in the independent variables of
$H\in\operatorname{Lin}$. Separate preservation of colimits gives
$H$ on realization. Distributing the coproducts and moving the
scalars through $H$ gives sums of $H_{\mathbf i,m}$ in each degree,
with the matrix entries acting on the value of $H$ at free generators.

\smallskip
\noindent\emph{The right adjoint.}
Colimits of lax operations are pointwise. For each string of scalars
the target action preserves colimits, so the colimit of the action
diagrams gives the constraints and all their substitution diagrams.
The resulting cone is universal on every such diagram. These colimits
preserve $\operatorname{Lin}$ by interchange of colimits. Also
$\operatorname{Lin}$ is presentable by iterated currying in
Theorem~\ref{thm:rz}(i). The compatible linearities in the separate
variables give the action of $\mathcal W^n$ by factoring a scalar
tuple into tuples with just one entry different from the unit.

For fixed $G$ the presheaf
$H\mapsto\operatorname{Map}_{\operatorname{Lax}}(H,G)$ on
$\operatorname{Lin}$ takes small colimits to limits. Its values are
small by the resolution and the evaluation formula, even if we form
the category of lax operations in a larger universe. Hence it is
representable. Indeed, precompose with a presentation of
$\operatorname{Lin}$ as a localization of a presheaf category on a
small category. The resulting presheaf is represented by its
restriction to the Yoneda objects, by colimit density. This representing
object is local since the presheaf inverts the localized equivalences.
We obtain the right adjoint. The evaluation formula tests its universal
property on $H_{\mathbf i,m}$ by letting $m$ vary, and the resolution
extends this test to all of $\operatorname{Lin}$.
\end{proof}

\begin{proposition}[Changing the enriched morphisms]\label{prop:change}
Let $\mathcal B,\mathcal V$ be stable presentably symmetric monoidal
categories and $A:\mathcal B\to\mathcal V$ a colimit-preserving
lax symmetric monoidal functor. On each of a set of stable presentable
$\mathcal B$-modules $\mathcal C$ fix a small full stable subcategory
$\mathcal C_0$. Denote by $h_\mathcal C(x,y)$ the object of $\mathcal B$
right adjoint in $y$ to $b\mapsto b\cdot x$.

There are stable presentable $\mathcal V$-modules $\bigcoefs_\mathcal C$
and exact functors $j:\mathcal C_0\to\bigcoefs_\mathcal C$ with
\[
    \enHom(jx,jy)\simeq A(h_\mathcal C(x,y)).
\]
Composition uses the lax structure of $A$. The objects $jx$ generate
by colimits and scalar action, and $\enHom(jx,-)$ preserves colimits
and is $\mathcal V$-linear.

This construction transfers simultaneously functors of finite lists
of the modules which take the distinguished subcategories into the
corresponding subcategory and are coherently lax linear. For $n$
inputs the scalar action on the output uses multiplication of the
$n$ scalars. The transferred operations are multilinear and preserve
colimits separately. They agree on the distinguished objects via
$j$. Transfer respects symmetric substitution, nullary operations
and transformations compatible with lax linearity, with their higher
coherences. An adjunction of such functors with strong linear left
adjoint and mate structure on the right transfers with its unit
and counit.
\end{proposition}

The distinguished objects need not generate the original modules.
Their images generate the new modules, and enriched Hom out of
each image commutes with colimits. This allows us to transfer even
a right adjoint that does not preserve colimits.

\begin{proof}
We factor the change of morphisms through a larger scalar category,
form free modules there and transfer operations by
Lemma~\ref{lem:coefficients-generators}. We then extend scalars to
$\mathcal V$.

\smallskip
\noindent\emph{Two strong monoidal projections.}
Take $\mathcal W$ to be the category of triples
$(b,v,\lambda:v\to A b)$, with projections $p$ to $\mathcal B$
and $t$ to $\mathcal V$. Colimits and finite limits are componentwise
since $A$ preserves colimits and is exact. Thus $\mathcal W$ is stable.

For presentability, choose a regular cardinal $\kappa$ for which
both categories admit $\kappa$-filtered presentations by
$\kappa$-compact objects. Triples with $\kappa$-compact components
are $\kappa$-compact by the pullback formula for their mapping spaces.
They form an essentially small $\kappa$-filtered diagram over each
triple, since they are closed under $\kappa$-small colimits.
The first projection to the $\kappa$-compact stages of $b$ has left
adjoint $b'\mapsto(b',0,0)$, hence is final. For the second, fix a
$\kappa$-compact stage $v'\to v$ and write $\gamma$ for its composite
with $\lambda$. The category of factorizations of $\gamma$ through
$A b'$ at $\kappa$-compact stages $b'\to b$ has classifying space
\[
   \operatorname*{colim}_{b'\to b}\fib_\gamma
     \bigl(\operatorname{Map}(v',A b')\to
                   \operatorname{Map}(v',A b)\bigr)\simeq * .
\]
Indeed a map from this category to a space is a compatible family
of maps from the displayed fibers. The colimit commutes with the
fiber and $\operatorname{Map}(v',A(-))$ preserves it.
In the category of triples over $(b,v,\lambda)$ with $\kappa$-compact
components and a map from $v'$ to the second component over $v$,
restriction along this map retracts onto those factorizations,
with a natural arrow from the restriction to the original triple.
Thus the second projection is final over the $\kappa$-compact stages
of $v$. This gives the required presentations.

Tensor triples componentwise using
\[
   \bigotimes_i v_i\longrightarrow\bigotimes_i A b_i
        \longrightarrow A\left(\bigotimes_i b_i\right)
\]
also for the empty list. The lax symmetric monoidal diagrams of $A$
give the substitution diagrams for these arrows. Tensor preserves
colimits separately and both projections are strong symmetric
monoidal. The right adjoint of $p$ is $r(b)=(b,A b,\id)$ by the
mapping pullback. Its mate structure uses the lax maps of $A$
in the second component, so $t r=A$ as lax symmetric monoidal
functors. Restrict all actions and operations along $p$. The
$\mathcal W$-valued Hom in $\mathcal C$ is now $r h_{\mathcal C}$,
with composition given by the lax structure of $r$ since the
counit $p r\to\id$ is the identity.

\smallskip
\noindent\emph{A category with the prescribed generators.}
For each $\mathcal C$ choose a small set $(x_i)_{i\in I}$ of
representatives in $\mathcal C_0$. Let
\[
     E:\mathcal W^I\longrightarrow\mathcal C,\qquad
       (\xi_i)_i\longmapsto\coprod_i \xi_i\cdot x_i ,
\]
and take its internal end $T$ from Theorem~\ref{thm:rz}(ii).
For a colimit-preserving linear endofunctor $K$ of $\mathcal W^I$,
a transformation $E K\to E$ is specified on the basis objects
$\nu\in I$ by Theorem~\ref{thm:rz}(i). It amounts to maps from the
matrix entries $K_{i\nu}$ to $r h_{\mathcal C}(x_i,x_\nu)$. Hence
\[
     \bigl(T((\xi_\nu)_\nu)\bigr)_i=
       \coprod_{\nu\in I}r h_{\mathcal C}(x_i,x_\nu)\otimes \xi_\nu .
\]
The universal map $E T\to E$ is evaluation. Its iterates give the
multiplication by composition, and the unit names the identities.

Put $\mathcal Q_{\mathcal C}=\operatorname{LMod}_T(\mathcal W^I)$,
with free generators $Y_i$ and evaluations $U_i$ as in
Lemma~\ref{lem:coefficients-generators} and its proof.
The counit in Theorem~\ref{thm:rz}(ii) gives a colimit-preserving
linear functor $L:\mathcal Q_{\mathcal C}\to\mathcal C$ sending
$Y_i$ to $x_i$. On morphism objects its map
\[
      \enHom(Y_i,Y_\nu)=U_iY_\nu
           \longrightarrow r h_{\mathcal C}(x_i,x_\nu)
\]
is the matrix identification. Indeed the counit corresponds to
$\id_T$ under the adjunction, so it gives the universal evaluation
$E T\to E$ on the free modules. Let $R$ be the
right adjoint of $L$. We have $U_i R y\simeq r h_{\mathcal C}(x_i,y)$
by the two adjunctions. The $U_i$ jointly detect equivalences,
so the unit $Y_\nu\to R L Y_\nu$ is invertible. Thus $L$ and $R$
restrict to inverse equivalences between the full subcategories
of the $Y_i$ and of the $x_i$, up to equivalence. We can use
$Y_x=R x$ for all $x\in\mathcal C_0$, functorially on all their
maps. This functor is exact since $R$ preserves finite limits
between stable categories.

\smallskip
\noindent\emph{Transfer with substitution.}
For a lax operation $F:\prod_s\mathcal C_s\to\mathcal C$
preserving the distinguished objects, consider pairs consisting
of a multilinear, separately colimit-preserving operation
$H:\prod_s\mathcal Q_{\mathcal C_s}\to\mathcal Q_{\mathcal C}$
preserving the free generators up to equivalence and a lax linear
comparison
\[
               L H\longrightarrow F((L_s)_s)
\]
invertible on tuples of free generators. Here $L_s$ is the functor
$L$ for the $s$th input. Use the mate lax structure on $R$,
whose constraint $\xi\cdot R y\to R(\xi\cdot y)$ for $\xi\in\mathcal W$
is adjoint to
\[
          L(\xi\cdot R y)\simeq \xi\cdot L R y\longrightarrow \xi\cdot y .
\]
Iterating this formula gives the constraints on strings, and the
triangle identities make the unit and counit lax linear. Thus we
can equally use the mate
\[
                  H\longrightarrow R F((L_s)_s).
\]
The two comparisons are invertible on the indicated tuples
simultaneously, since the adjunction restricts to an equivalence
there. By Lemma~\ref{lem:coefficients-generators} the mates we
seek are precisely the universal arrows. They exist and their
sources automatically preserve the free generators.

Allow $F$ to vary and take transformations of these diagrams.
Projection to $F$ is an equivalence of operation categories.
Indeed, over a transformation $F\to F'$ the space of compatible
maps $H\to H'$ is the fiber of the mapping equivalence for the
receiving universal arrow at the prescribed composite
$H\to R F((L_s)_s)\to R F'((L_s)_s)$. This fiber is contractible.
The comparisons before taking mates compose by pasting, first
using the outer comparison and then applying the outer operation
to the inner comparisons. The composite is invertible on free
generators because each inner operation preserves them. On a tree
these pastings move $L$ from the root to the inputs. Disjoint
branches commute by functoriality of products, and composition of
strings of transformations supplies the higher associativities.
This also respects permutations, identities and empty lists.
Projection is therefore an equivalence compatible with symmetric
substitution, being the identity on the module indices and an
equivalence on the operation categories at every vertex. Inverting
it and retaining $H$ gives the simultaneous transfer.

In particular nullary operations and their maps give agreement with
$x\mapsto Y_x$. On morphism objects between generators the operation
is adjoint to the lax constraint of $F$ followed by $F$ of the
evaluations. Indeed, apply $L$ to the evaluations through $H$,
use linearity of the comparison at the source tuple, and then its
naturality for the evaluations to the target tuple. This uses
invertibility of the comparison only at these two tuples.

\smallskip
\noindent\emph{Extension to $\mathcal V$.}
Use $t$ to form
\[
    \bigcoefs_{\mathcal C}=\mathcal Q_{\mathcal C}
                        \otimes_{\mathcal W}\mathcal V,\qquad
          jx=Y_x\otimes_{\mathcal W}\unit_{\mathcal V}.
\]
By Theorem~\ref{thm:rz}(i), multilinear colimit-preserving operations
on the extended inputs with values in a $\mathcal V$-module are
equivalent by restriction to such $\mathcal W$-operations on the
original inputs. Indeed one curries in each variable and uses the
extension and restriction adjunction. Thus $H$ followed by extension
of its output extends in all the inputs. On pure tensors it acts by
$H$ on the objects and by the product on the $\mathcal V$-scalars.
This rule commutes with substitution including the empty product.
The restriction equivalence on functor categories gives the same
compatibility for transformations and all higher diagrams.

Write $\overline U_i$ for the extension of $U_i$.
Theorem~\ref{thm:rz}(iii) gives
\[
    (v\mapsto v\cdot jx_i)\dashv\overline U_i,\qquad
    \overline U_i(jx_\nu)\simeq t(U_iY_\nu)
                         \simeq A(h_{\mathcal C}(x_i,x_\nu)).
\]
This is adjoint to the extended evaluation. Hence units, composition
and the operations on morphisms computed above use $t r=A$ with
its lax constraints. Explicitly, for distinguished tuples $z,z'$
put $h_s=h_{\mathcal C_s}(z_s,z'_s)$. The operation is
\[
      \bigotimes_s A(h_s)\longrightarrow A\left(\bigotimes_s h_s\right)
               \longrightarrow A\bigl(h_{\mathcal C}(Fz,Fz')\bigr),
\]
where the second map uses the lax linearity of $F$ and evaluation.
An arrow in $\mathcal C_0$ acts by applying $A$ to its adjoint
from $\unit_{\mathcal B}$ and precomposing with the lax unit of $A$.

The resolution of the identity in the proof of
Lemma~\ref{lem:coefficients-generators} still realizes to the identity
after extension. Indeed extension of functors preserves pointwise
colimits by the restriction equivalence, and $\mathcal W^I$ extends
to $\mathcal V^I$ by freeness. Its terms are therefore sums of
scalar multiples of the $jx_i$ with coefficients obtained from the
$\overline U_\nu$ and the extended matrices. This gives generation and
shows that the $\overline U_\nu$ jointly detect equivalences. They
preserve limits and colimits, so they detect that the initial object
is terminal and that pushouts are exactly pullbacks. Thus
$\bigcoefs_{\mathcal C}$ is stable. The functor $j$ is exact since
$x\mapsto Y_x$ is exact and extension preserves colimits.

Finally, for an adjunction as in the statement the mate construction
above makes its unit and counit lax linear. Transfer carries these
transformations and their triangle identities to the extended
operations. The resulting adjunction is enriched, since in testing
maps out of a scalar multiple the scalar commutes with the
transferred left adjoint.
\end{proof}

\begin{theorem}[Coefficients and operations]\label{thm:coefficients}
For each arithmetic scheme $f:X\to\baseS$ there is a stable
presentable $\Values$-module $\bigcoefs(X)$ with an exact strong
symmetric monoidal functor
$\markfun_X:\Mot(X)\to\bigcoefs(X)$. Use the full subcategory
\[
   \coefs(X)=\thick\{\,\Line_z\cdot\markfun_X M:
                         z\in\CC,\ M\in\Mot(X)\,\}.
\]
On this subcategory the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a closed symmetric tensor product with internal Hom
$\{\, ,\,\}_X$ and separately a $\Values$-enriched Hom $\enHom_X$.
For motives $M,N$ one has
\[
 \{\markfun_X M,\markfun_X N\}_X\simeq\markfun_X[M,N]_X,\qquad
 \enHom_X(\markfun_X M,\markfun_X N)\simeq\Ord(f_*[M,N]_X).
\]
The second formula respects composition, tensor and maps of motives.
All enriched Homs are finite values. The tensor unit is
$\markfun_X\unit_X$ and may again be denoted $\unit_X$.
Twisting by $(a)$ corresponds to the scalar $\Line_{-a}$.
\item For $q:Y\to X$ there are exact enriched adjunctions
$q^*\dashv q_*$ and $q_!\dashv q^!$ with their motivic operations,
units and counits on the images of $\markfun$. Pullback is strong
symmetric monoidal. There are coherent compositions, exceptional
base change, the projection formula for $q_!$, comparison $q_!\to
q_*$ invertible for proper maps and localization for an open and
its closed complement. Pullback and exceptional image give the
span operations of Proposition~\ref{prop:motivic}. For smooth $q$
there is $q_\sharp\dashv q^*$ with smooth base change and projection
formula, and $q^!\simeq q^*(-)\Tt{e}$ in pure relative dimension
$e$. For closed immersions of regular schemes of pure codimension
$c$ one has $q^!\unit_X\simeq\unit_Y\Tt{-c}$.
\item The functor $\dualcoef_X=\{-,\markfun_X\omega_X\}_X$ is
a biduality, interchanging the two inverse images and the two direct
images. Tensor-dual traces of dualizable motives are preserved.
\end{enumerate}
\end{theorem}

The two Hom objects play different roles. The internal Hom gives
duality within the coefficient category. The enriched Hom records
a family of complexes with the operator $u$, in particular the
ordinary realization when the source is the unit.

\begin{proof}
We transfer the motivic operations together with their scalar
actions. We then check localization and purity, identify the two
Hom objects on the generators and pass to the thick subcategories
for finiteness and biduality.

\smallskip
\noindent\emph{Linearity of the motivic operations.}
Use the enhanced operations of Proposition~\ref{prop:motivic},
with the span structure of Theorem~\ref{thm:spans} and the
adjunctions of Theorem~\ref{thm:cd}(i),(ii). On $\Mot(X)$ the
action of $P\in\Mot(\baseS)$ is tensor by $f^*P$. Each operation
on spans is strongly multilinear for this action. Indeed, adjoining
a scalar input to $X$ uses the exterior product and
$\baseS\times_\baseS X\simeq X$. Moving this input through a span
gives the same span under the unit identifications. With several
inputs the unit and symmetry diagrams of the span functor give the
substitution coherences. For $q_!$ this linearity is the projection
formula with a factor from $\baseS$.

Equip $q_*$ and $q^!$ with the mate structures of $q^*$ and $q_!$.
For proper $q$ the mate constraint on $q_*$ is the proper projection
formula, so it agrees with the one on $q_!$. For smooth $q$ the
colax constraints on $q_\sharp$ adjoint to those of $q^*$ are
invertible by the smooth projection formula. They recover the
given constraints on $q^*$ by adjunction, including for open
immersions. Consequently the adjunctions, base changes and projection
formulas are diagrams of lax linear operations. In the projection
formula the two object variables are independent.

The support map is also lax linear. For projections $\pi_1,\pi_2$ of
$Y\times_XY$ to $Y$ and diagonal $\Delta_q$ its adjoint is the
motivic composite of Proposition~\ref{prop:motivic}
\[
      q^*q_!\simeq (\pi_2)_!\pi_1^*
       \longrightarrow (\pi_2)_!(\Delta_q)_*\Delta_q^*\pi_1^*
       \simeq\id .
\]
The middle arrow is the unit for the closed diagonal, and the last
equivalence uses properness of $\Delta_q$. Thus all terms of this
description use span operations and their mates.

\smallskip
\noindent\emph{Realization of the morphism objects.}
Pass to $\mathcal B=\operatorname{Ind}\Mot(\baseS)$ and its
modules $\operatorname{Ind}\Mot(X)$, retaining $\Mot(X)$ as the
distinguished subcategory. Extend $\Ord$ to
$A:\mathcal B\to\Values$ by filtered colimits.
Here $\Values$ is stable presentably symmetric monoidal by
Definition~\ref{def:values}. Colimits are computed blockwise and
tensor over $\kk$ preserves them separately with the sum action
of $u$. By Theorem~\ref{thm:realizations}, $\Ord$ is exact and
lax symmetric monoidal.

The extensions of exact functors preserve colimits. Indeed an arrow
between filtered colimits is a filtered colimit of arrows between
the generators, since maps from a compact source factor at a stage
and finite diagrams of such factorizations agree at a further stage.
Thus the extensions preserve cofibers by exactness on the generators
and coproducts by passage from finite sums. Restriction of functors
preserving filtered colimits is fully faithful by the universal property of
$\operatorname{Ind}$. Applied in each independent variable this
extends the tensor, the actions and all the preceding diagrams,
as well as the lax structure of $A$. In particular both sides of
each adjunction extend, with their units, counits and triangles.

For $M,N\in\Mot(X)$ the $\mathcal B$-valued Hom is $f_*[M,N]_X$.
Indeed, for $P\in\Mot(\baseS)$ we have
\[
   \Mapsp_{\Mot(\baseS)}(P,f_*[M,N]_X)
       \simeq\Mapsp_{\Mot(X)}(f^*P\otimes M,N),
\]
and passing to limits of these mapping spectra tests all scalars.
Evaluation uses the $f^*,f_*$ counit followed by internal
evaluation. Thus composing or tensoring evaluations uses the lax
product of $f_*$ followed by the respective operations on internal
Homs.

Apply Proposition~\ref{prop:change}. This gives $\bigcoefs(X)$,
$\markfun_X$ and the asserted formula for $\enHom_X$ on motives,
with the products and maps just described followed by the lax
structure of $\Ord$. Tensor, its unit and all symmetry constraints
transfer together. Their agreement on distinguished objects gives
the strong symmetric monoidal structure of $\markfun_X$.
The same transfer gives the span operations, the two enriched
adjunctions, the support comparison and the smooth adjunction
with their exchanges. In particular $q^*$ is strong symmetric
monoidal. Every transferred functor is $\Values$-linear and
preserves colimits in each input. Thus the operations are separately
exact and send tuples of translated generators to translated
generators, adding the labels. Exactness and retracts give their
restrictions to $\coefs$.

\smallskip
\noindent\emph{Localization and purity.}
For a closed immersion $i$ with complementary open $l$ use
\[
   l_!l^*\longrightarrow\id\longrightarrow i_*i^*,
              \qquad i_*i^!\longrightarrow\id\longrightarrow l_*l^* .
\]
The null composites come by adjunction from $l^*i_*=0$.
The zero operation transfers to zero since it vanishes on the
generators. Hence the displayed diagrams have the transferred
nullhomotopies. The maps from the cofibers of their first arrows
to the last terms are equivalences on the images of motives by
exactness of $\markfun_X$ and motivic localization. They are
equivalences everywhere by linearity and colimit generation.
The adjunction maps giving full faithfulness of $l_!,l_*,i_*$
transfer as well.

At $\baseS$ the multiplicative Tate translations of
Theorem~\ref{thm:realizations} correspond under enriched adjunction
to maps
\[
      \Line_{-a}\cdot\unit_\baseS\longrightarrow
                          \markfun_\baseS(\unit_\baseS(a)).
\]
They multiply by addition of indices, with identity at $0$.
The maps for $a$ and $-a$ are between mutually inverse pairs of
objects and their tensor product is the identity of the unit.
Thus each is invertible, with inverse obtained by transposing the
other under the two tensor inverses. Pullback and tensor give the
asserted twist on every $X$.

For smooth $q$ of pure relative dimension $e$ and $B\in\coefs(X)$ the map
\[
    q^*B\otimes q^!\unit_X\longrightarrow q^!B
\]
is adjoint to the projection formula followed by the counit.
On images of motives it is the smooth purity equivalence of
Theorem~\ref{thm:cd}(ii) and Proposition~\ref{prop:motivic}.
Both functors of $B$ are exact and the transformation commutes
with scalar lines, so it is invertible on $\coefs(X)$.
Applying $\markfun_Y$ to purity on the unit gives
$q^!\unit_X\simeq\unit_Y\Tt{e}$ in this case and
$q^!\unit_X\simeq\unit_Y\Tt{-c}$ for the regular closed pair.

\smallskip
\noindent\emph{Closedness and finiteness.}
On $\bigcoefs(X)$, tensoring by an object has a right adjoint by
presentability and preservation of colimits. This gives
$\{\, ,\,\}_X$. The adjunction is enriched since we may put a
scalar on the test object. Apply $\markfun_X$ to evaluation to
obtain
\[
    \markfun_X[M,N]_X\longrightarrow
                    \{\markfun_X M,\markfun_X N\}_X .
\]
Testing with $\enHom_X(\markfun_X M',-)$ for $M'\in\Mot(X)$ gives
$\Ord f_*$ applied to
\[
      [M',[M,N]_X]_X\xrightarrow{\sim}[M'\otimes M,N]_X
\]
by compatibility with tensor and evaluation. These tests detect
equivalences since they test ordinary maps from all scalar multiples
of the generators. This proves the internal Hom formula.

For $B_1,B_2\in\bigcoefs(X)$ moving the invertible lines across
the adjunctions gives
\[
 \begin{aligned}
  \{\Line_z\cdot B_1,\Line_w\cdot B_2\}_X
        &\simeq\Line_{w-z}\cdot\{B_1,B_2\}_X,\\
  \enHom_X(\Line_z\cdot B_1,\Line_w\cdot B_2)
        &\simeq\Line_{w-z}\otimes\enHom_X(B_1,B_2).
 \end{aligned}
\]
Both Homs are exact in each variable with the first taken
contravariantly. The first identity gives closure under internal Hom
by thickness in the two variables. In the second, the values on
motives are finite by Theorem~\ref{thm:realizations}.
Translation preserves finiteness, as do retracts and triangles.
Indeed the long exact sequence bounds the degrees, the support lies
in the union of the two known supports, and in an extension the
nilpotence exponents can be added. Thus all enriched Homs on
$\coefs(X)$ are finite.

\smallskip
\noindent\emph{Duality and traces.}
The map $\markfun_X M\to\dualcoef_X^2\markfun_X M$ is the
image under $\markfun_X$ of the motivic bidual map, since
the internal Hom comparison uses evaluation. It is invertible by
Theorem~\ref{thm:cd}(ii), remains so on translates since the first
duality negates the label of the translating line, and hence is
invertible on the thick closure. For $C\in\coefs(Y)$ and
$B,B'\in\coefs(X)$ the projection formula gives
\[
   \{q_!C,B\}_X\simeq q_*\{C,q^!B\}_Y,\qquad
   q^!\{B,B'\}_X\simeq\{q^*B,q^!B'\}_Y .
\]
Indeed, testing the first formula against $B_0\in\coefs(X)$
uses $B_0\otimes q_!C\simeq q_!(q^*B_0\otimes C)$ and the two
adjunctions. Testing the second against $C$ uses
$q_!C\otimes B\simeq q_!(C\otimes q^*B)$. Inserting the dualizing
object and using $q^!\markfun_X\omega_X\simeq\markfun_Y\omega_Y$
gives the exchanges for $q_!$ and $q^*$, and biduality gives the
reverse exchanges. Finally $\markfun_X$ preserves the coevaluation,
symmetry and evaluation whose composite defines a tensor-dual
trace.
\end{proof}

\begin{proposition}[Enriched maps and the operator]\label{prop:underlying}
For $B,C\in\coefs(X)$ the ordinary complex of maps over $\kk$
is
\[
       \fib\bigl(u:\enHom_X(B,C)_0\to\enHom_X(B,C)_0\bigr).
\]
Writing $R_z$ for the free $\kk[u]$ at label $z$, the underlying
$\kk$-complex at label $z$ of $\enHom_X(B,C)$ is instead the complex
of maps from $R_z\cdot B$ to $C$ in $\bigcoefs(X)$. In this
description $u$ is precomposition with multiplication by $u$.
The coproduct $R_{z+w}\to R_z\otimes R_w$ sending $1$ to $1\otimes 1$
computes composition and products in the corresponding blocks.
\end{proposition}

Thus ordinary maps take derived $u$-invariants at label zero.
The free scalar at a label recovers the entire block there.

\begin{proof}
Complexes over $\kk$ act through label zero with trivial operator.
Write $\operatorname{map}_{\kk}$ for the corresponding mapping
complex and put $V=\enHom_X(B,C)$. Testing against a $\kk$-complex
in the enriched adjunction of Theorem~\ref{thm:coefficients} gives
\[
 \begin{aligned}
   \operatorname{map}_{\kk}(B,C)&\simeq\RHom_{\kk[u]}(\kk,V_0),\\
   \operatorname{map}_{\kk}(R_z\cdot B,C)
                       &\simeq\RHom_{\kk[u]}(\kk[u],V_z).
 \end{aligned}
\]
For the first line use the free resolution
$\kk[u]\xrightarrow{u}\kk[u]$ of $\kk$. The second line evaluates
at $1$, so that precomposition by multiplication by $u$ acts as
$u$ on $V_z$.

The coproduct in the statement applies the substitution
$u\mapsto u\otimes1+1\otimes u$ by Definition~\ref{def:values}.
For $C'\in\coefs(X)$ and maps $R_z\cdot B\to C$ and
$R_w\cdot C\to C'$ we use the symmetry and the composite
\[
   R_{z+w}\cdot B\longrightarrow R_w\cdot(R_z\cdot B)
                       \longrightarrow R_w\cdot C\longrightarrow C' .
\]
For products one tensors the two maps after splitting the scalar.
In both cases evaluation at $1$ uses $1\otimes1$, giving the
enriched operation on the indicated blocks. These formulas apply
with arbitrary complex parameters, so they compute the operations
on mapping complexes.
\end{proof}

\begin{proposition}[Extending both supports]\label{prop:extension-support}
For $B\in\coefs(\baseS)$ define
\[
   \Phi(B)(M)=\enHom_\baseS(B,\markfun_\baseS M),
                  \quad M\in\Mot(\baseS).
\]
Tensor insertion gives this the structure of an $\Ord$-module
in $\Exfun(\Mot(\baseS))$. The resulting contravariant enriched
functor is fully faithful and sends $\markfun_\baseS M$ to
$\repfun_{\Ord}(M)$. We have
\[
 \begin{aligned}
    \opbase(B)&=\enHom_\baseS(\unit_\baseS,B)
                 \simeq\enHom_{\Ord}(\Phi(B),\Ord),\\
    \cpbase(B)&=\enHom_{\Ord}(\Phi(B),\Comp)
                 \simeq\dualval\opbase(\dualcoef_\baseS B).
 \end{aligned}
\]
Postcomposition by $\alpha$ extends the comparison to
$\cpbase\to\opbase$. Thus for $B\in\coefs(X)$ we may use
\[
    \Comp_X(B)=\cpbase(f_!B)\longrightarrow
        \opbase(f_*B)=\Ord_X(B)
\]
by also using $f_!\to f_*$. The ordinary value is
$\enHom_X(\unit_X,B)$ and the compact value is
$\dualval\Ord_X(\dualcoef_X B)$. This pair of finite values
with comparison restricts along $\markfun_X$ to
Definition~\ref{def:scheme}.
\end{proposition}

The module structure records how maps out of the unit act by
tensor product. Using a map of modules for the comparison makes
it natural also for coefficient morphisms between cones and
retracts of translated motives.

\begin{proof}
We identify the modules of the motivic generators by currying.
Free evaluation then tests full faithfulness, and the transpose
action computes the target for compact supports.

\smallskip
\noindent\emph{Tensor insertion.}
The functor $\Phi(B)$ is exact by Theorem~\ref{thm:coefficients}.
For $Q,M\in\Mot(\baseS)$ the operation
\[
 \begin{aligned}
  \Ord(Q)\otimes\Phi(B)(M)
     &\simeq \enHom_\baseS(\unit_\baseS,\markfun_\baseS Q)
               \otimes\enHom_\baseS(B,\markfun_\baseS M)\\
     &\longrightarrow\enHom_\baseS(B,\markfun_\baseS(Q\otimes M))
 \end{aligned}
\]
tensors the two maps. For any list of $Q$'s we tensor all the maps
from the unit with the map from $B$. Grouping the former uses
precisely the product of $\Ord$ by Theorem~\ref{thm:coefficients}(i).
The tensor coherences therefore give the module diagrams by
Proposition~\ref{prop:exact-day}. Precomposition
\[
     \enHom_\baseS(B,C)\otimes\Phi(C)(M)\longrightarrow\Phi(B)(M)
\]
commutes with all these insertions by functoriality of tensor.
This gives the contravariant enriched functor and identifies
$\Phi(\unit_\baseS)$ with the regular module $\Ord$. It is exact
in the contravariant argument, since limits of modules are computed
on the underlying functors and finite limits there are pointwise.

\smallskip
\noindent\emph{The free modules.}
For $M,N\in\Mot(\baseS)$ we have a natural identification
\[
     (\Ord\star y_M)(N)\simeq\Ord([M,N]_\baseS).
\]
Indeed, for an exact functor $G:\Mot(\baseS)\to\Values$ a map
$\Ord\star y_M\to G$ amounts to a family
\[
       \Ord(Q)\otimes y_M(P)\longrightarrow G(Q\otimes P)
\]
natural in $Q,P$. Evaluating at the identity of $M$ in the second
variable gives equivalently a transformation
$\Ord(Q)\to G(Q\otimes M)$ by Proposition~\ref{prop:exact-day}
applied with the Day unit as algebra. Taking mates under
$-\otimes M\dashv[M,-]_\baseS$ identifies these transformations
with maps $\Ord([M,-]_\baseS)\to G$. The two directions use
evaluation $[M,N]_\baseS\otimes M\to N$ and its adjunction unit
$Q\to[M,Q\otimes M]_\baseS$.

The identity of $\markfun_\baseS M$ now gives a module map
\[
       \repfun_{\Ord}(M)\longrightarrow\Phi(\markfun_\baseS M)
\]
by free evaluation. Its underlying Day operation evaluated at
$\id_M$ is tensor insertion on this identity. By the tensor and
evaluation formulas of Theorem~\ref{thm:coefficients}(i) this is
exactly
\[
   \Ord(Q)\longrightarrow\Ord([M,Q\otimes M]_\baseS)
\]
induced by the adjunction unit. Its mate is the identity under
the preceding identification. Thus the module map is an equivalence,
natural in $M$ since precomposing the identity by a motivic arrow
gives its image under $\markfun_\baseS$.

\smallskip
\noindent\emph{Full faithfulness.}
For $B,C\in\coefs(\baseS)$ consider
\[
    \enHom_\baseS(B,C)\longrightarrow
             \enHom_{\Ord}(\Phi(C),\Phi(B)).
\]
At $C=\markfun_\baseS M$ free evaluation identifies this map
with the identity on $\Phi(B)(M)$, since it precomposes the
identity of $\markfun_\baseS M$. For a translate we have
$\Phi(\Line_z\cdot C)\simeq\Line_{-z}\otimes\Phi(C)$ as modules
by tensor insertion. Moving the inverse line across the enriched
adjunction thus tensors both sides and the comparison by $\Line_z$.
Both sides are exact in $C$, so the equivalence holds on the
thick closure. Taking $B=\unit_\baseS$ gives the formula for
$\opbase$.

\smallskip
\noindent\emph{The transpose and the support map.}
With the action of Theorem~\ref{thm:comparison} we have
$\Comp=\Ord^\#$ by Definition~\ref{def:realizations}. For any
$\Ord$-module $E$ and $V\in\Values$, Lemma~\ref{lem:transpose}
applied to the pointwise tensor $V\otimes E$ gives
\[
 \begin{aligned}
  \operatorname{Map}_{\Values}(V,\enHom_{\Ord}(E,\Comp))
    &\simeq\operatorname{Map}_{\Values}
                  (V\otimes E(\unit_\baseS),\dualline)\\
    &\simeq\operatorname{Map}_{\Values}
                  (V,\dualval E(\unit_\baseS)).
 \end{aligned}
\]
In the second line we use the tensor--Hom adjunction over $\kk$.
The labels must sum to $1$ and moving the operator across the
pairing gives its negative transpose, as in Definition~\ref{def:values}.
This adjunction on complexes descends to the derived categories
since tensor and linear dual over the field preserve quasi-isomorphisms.
For $E=\Phi(B)$ the enriched tensor adjunction gives
\[
     E(\unit_\baseS)=\enHom_\baseS(B,\unit_\baseS)
                \simeq\opbase(\dualcoef_\baseS B)
\]
since $\omega_\baseS=\unit_\baseS$. This proves the formula for
$\cpbase$.

By Theorem~\ref{thm:comparison}, $\alpha$ is a module map.
Postcomposition with it commutes with enriched precomposition
and at $\markfun_\baseS M$ is $\alpha_M$ by free evaluation.
For $B_X\in\coefs(X)$ use this transformation at $f_!B_X$ followed
by $\opbase$ of the support map. Enriched adjunction and duality in
Theorem~\ref{thm:coefficients} give
\[
 \begin{aligned}
    \opbase(f_*B_X)&\simeq\enHom_X(\unit_X,B_X),\\
    \cpbase(f_!B_X)&\simeq\dualval\opbase(\dualcoef_\baseS f_!B_X)
             \simeq\dualval\opbase(f_*\dualcoef_X B_X).
 \end{aligned}
\]
The first line and finiteness of enriched Homs give finite ordinary
values, and reflection and blockwise duality give finite compact
values in the second. On $\markfun_X M$ the two arrows are
$\alpha_{f_!M}$ and $\Ord$ of the motivic map $f_!M\to f_*M$,
as in Definition~\ref{def:scheme}.
\end{proof}

\section{The coefficient category in finite characteristic}\label{sec:17-weil}

We retain the choices of Set-up~\ref{setup:places} and the
coefficients of Theorem~\ref{thm:coefficients}. Over a finite field
we identify these coefficients with a full subcategory of Weil
complexes. We first make the change of coefficients on the point.
This will distinguish the two roles of Frobenius in the comparison.
Its generalized eigenspaces give the enriched Hom, and its derived
invariants give the complex of maps.

We use the descriptions of constructible complexes in
\cite[Propositions~5.2 and~7.6, Theorem~7.7 and Lemma~7.9]{hemo2023b}
and of Weil descent for one Frobenius in
\cite[\S2.2, Propositions~1.2, 4.4 and~4.11 and Remark~4.5]{hemo2023a}.

\begin{theorem}[Hemo, Richarz and Scholbach]\label{thm:hrs}
On quasi-compact quasi-separated schemes with $\ell$ invertible,
the constructible category for a finite extension of $\QQ_\ell$
is obtained from the limit of constructible complexes of finite
Tor-dimension with coefficients modulo successive powers of the
maximal ideal of its integers, by inverting $\ell$ and completing
idempotents. For $E=\overline{\QQ}_\ell$ one takes the filtered
colimit over finite extensions. These identifications are monoidal
with pullback. For a scheme $X$ of finite type over $\FF_q$, the
constructible Weil category for $E$ is the equalizer, in stable
$\infty$-categories, of the identity and pullback by relative
$q$-Frobenius on geometric constructible complexes.
\end{theorem}

In particular we can change the coefficient field on geometric
complexes before imposing descent. For the two kinds of direct
image we use \cite[\S4.2.7(a), pp.~111--112]{beilinson1982}.

\begin{theorem}[Geometric K\"unneth formula]\label{thm:field-product}
For separated finite type morphisms over an algebraic closure of
a finite field, exterior tensor of bounded constructible
$\QQ_\ell$-complexes commutes with direct images both with and
without compact support, for $\ell$ invertible in the field.
\end{theorem}

We will apply this formula after forgetting the descent
isomorphisms. Forgetting them detects equivalences.

\begin{definition}[Weil complexes]\label{def:weil}
Let $i:x=\Spec\FF_q\to\baseS$, $q=p^a$, $g:X\to x$ separated
of finite type and $\overline X=X\times_x\Spec\overline{\FF}_p$.
Extend the geometric constructible category with coefficients
$E=\overline{\QQ}_{\ell}$ to $\kk$ by taking the compact objects
after extending scalars on its Ind-category along $E\to\kk$.
Let $\mathcal W(X)$ be the homotopy fixed category for geometric
Frobenius on this small category. We write the descent isomorphism
as $\gamma^*A\to A$ with $\gamma$ induced by $a\mapsto a^{1/q}$
on the field. We impose no continuity condition on the iteration
of this isomorphism.
Let $R_X M$ be geometric $\ell$-adic realization with its descent
isomorphism and $\chi_b$ the line from $x$ with Frobenius $b\in
\kk^\times$.
\end{definition}

We use $x$, $i$, $g$ and $\overline X$ as in Definition~\ref{def:weil}
throughout. Write $x_p=\Spec\FF_p$ and factor $i=i_p r$ with
$r:x\to x_p$. Relative $q$-Frobenius on $\overline X$ is the composite
of $\gamma$ and absolute $q$-Frobenius. The latter acts trivially on
the \'etale site up to canonical isomorphism. Indeed the relative
Frobenius of an \'etale object identifies it with its pullback,
as one sees on geometric fibers. This identification is natural
at every torsion level. Thus the convention in
Definition~\ref{def:weil} gives the equalizer of Theorem~\ref{thm:hrs}
over $E$, with the equivalence written as $\gamma^*A\to A$. On the
geometric stalk of an object from $x$ the action is geometric
Frobenius, since it acts on embeddings by postcomposition with
$a\mapsto a^{1/q}$. On the Kummer line of Theorem~\ref{thm:adic}
it acts by $q^{-1}$. A Weil complex at $x$ is thus a perfect
$\kk$-complex with an automorphism.

\begin{proposition}[Changing coefficients over the point]\label{prop:point}
The category $\coefs(x)$ identifies as a symmetric monoidal category
with $\Fun(B\ZZ,\operatorname{Perf}(\kk))$ by inverse suspension of
$\enHom_x(\unit_x,-)$. Here $B\ZZ$ denotes the classifying groupoid
and $\operatorname{Perf}(\kk)$ the perfect complexes.
A translated unit $\Line_z\cdot\unit_x$ corresponds to $\chi_{q^z}$.
The functor $(M,V)\mapsto\markfun_X M\otimes g^* V$ induces
\[
  \operatorname{Ind}\Mot(X)
    \otimes_{\operatorname{Ind}\Mot(x)}\operatorname{Ind}\coefs(x)
            \xrightarrow{\sim}\operatorname{Ind}\coefs(X).
\]
This equivalence is symmetric monoidal and compatible with the
six operations over $x$.
\end{proposition}

Thus every finite coefficient on $X$ is obtained from motives by
allowing the point coefficients and taking finite cones and
retracts. The Ind-categories in the formula are formed from the
finite categories of Theorem~\ref{thm:coefficients}.

\begin{proof}
We identify the period modules at $x$, compute maps on pure tensors
over the point, and then compare the operations by the universal
property of the relative tensor product.

\emph{The periods of the point.}
Put $\Omega_x=\enHom_x(\unit_x,-)$. For $P\in\Mot(x)$ we have
\[
 \Omega_x\markfun_x P
   \simeq \Ord(i_*P)
   \simeq \Susp_p(r_*P)
   \simeq \operatorname{Res}_{\peralg_p}^{\peralg_q}\Susp_q P .
\]
Here restriction retains the underlying object of $\Values$.
The first identification is Theorem~\ref{thm:coefficients}(i).
The second uses the stalk projection of Theorem~\ref{thm:realizations},
with products by Definition~\ref{def:realizations} and
Theorem~\ref{thm:finite}. The last is Proposition~\ref{prop:periodic}.
In particular the enriched endomorphism algebra of the unit is
$\peralg_q$.
Indeed the adjunction for $r$ gives on the direct image of the unit
the product of functions on the geometric fiber. Under restriction
of scalars this is multiplication on $\peralg_q$, since the counit
of extension and restriction is multiplication.

Composition makes $\Omega_x$ a functor to $\peralg_q$-modules.
For $A_0,B_0\in\coefs(x)$, tensoring maps from the unit is
balanced over its endomorphisms, so it gives
\[
 \Omega_x A_0\otimes_{\peralg_q}\Omega_x B_0
                      \longrightarrow\Omega_x(A_0\otimes B_0).
\]
In the bar construction this map tensors the two maps with all
intervening endomorphisms of the unit. Composition and insertion of
identities give the faces and degeneracies, also for several inputs.
On $\markfun_x P,\markfun_x Q$ for $P,Q\in\Mot(x)$ we obtain the
relative product of Proposition~\ref{prop:periodic}, an equivalence.
The same holds on
translates since a line can be moved across the Hom by its inverse.
Separate exactness and retracts prove strong symmetric monoidality.

All motives over $x$ are dualizable. By Theorem~\ref{thm:cd}(iii)
it suffices to take $s_*\unit$ with $s$ projective and source
regular. Over the perfect field the source is smooth. In pure
dimension $e$ the projection formula and purity give
\[
  [s_*\unit,Q]_x\simeq s_*s^!Q
                \simeq (s_*\unit)\Tt{e}\otimes Q
\]
by Theorem~\ref{thm:cd}(i),(ii). We take the sum over dimensions.
The criterion that tensor with the dual computes internal Hom
passes to twists, triangles and retracts. Hence all objects of
$\coefs(x)$ are dualizable as well. For $A_0,B_0$ the comparison
on maps is the free module adjunction
\[
 \begin{aligned}
 \Mapsp_{\kk}(A_0,B_0)
   &\simeq \Mapsp_{\Values}(\Line_0,\Omega_x(A_0^\vee\otimes B_0))\\
   &\simeq \Mapsp_{\Mod_{\peralg_q}(\Values)}
                         (\Omega_x A_0,\Omega_x B_0),
 \end{aligned}
\]
where we use the $\kk$-linear mapping complexes. The first line
takes the fiber of $u$ at zero as in Proposition~\ref{prop:underlying}.
This proves full faithfulness.

\emph{Inverse suspension.}
A module over the algebra $\peralg_q$ of Definition~\ref{def:suspension}
repeats one complex in $D(\kk[u])$ on each coset of $\Lambda_q$.
Indeed the action maps from a representative $z$ identify the
free translate of its block with the whole coset, with inverses
given by the opposite periods. The relative tensor thus convolves
cosets and adds the operators.
The image of $\Omega_x$ consists precisely of bounded families on
finitely many cosets with finite-dimensional cohomology and
nilpotent $u$ in each block. These conditions hold on the generators
by suspension and are thick. Conversely truncation and the
filtration by powers of $u$ build every such family from
$\peralg_q\otimes\Line_z$.

On finite-dimensional spaces the coset $[z]$ corresponds to the
generalized $q^z$-space. The two rules
\[
   F=q^z\exp((\log q)u),\qquad
   u=(\log q)^{-1}\log(q^{-z}F)
\]
are inverse exact tensor identifications by the finite series on
nilpotents and the exponential formula for commuting operators.
We explain why they may be applied to bounded complexes.
For finite-dimensional representations of $\ZZ$, the maps in
$\Fun(B\ZZ,\operatorname{Perf}(\kk))$ are the homotopy equalizer
of the identity and conjugation on the underlying maps. In the
heart this gives intertwiners in degree zero and the cokernel of
conjugation minus identity in degree one. The latter classifies
extensions, by writing the operator in upper triangular form and
changing the vector space splitting. The higher groups vanish.
The abelian category of finite-dimensional representations also
has no higher extensions. Over $\kk[t,t^{-1}]$ every finite torsion
module has a free resolution of length at most one. Thus for a
two-extension spliced from
\[
 0\longrightarrow W_1\longrightarrow W_2\longrightarrow W_3
   \longrightarrow 0,\qquad
 0\longrightarrow W_3\longrightarrow W_4\longrightarrow W_5
   \longrightarrow 0,
\]
the first extension lifts to one of $W_4$ by $W_1$. Its middle term is
still finite-dimensional, so the splice vanishes already in the
finite category. Longer extensions factor through such splices.
The same argument over $\kk[u]$ works for nilpotent modules since
an extension of two of them is nilpotent. Thus in both cases the
termwise functor out of the bounded derived category is fully
faithful on all shifts of the heart, hence on bounded complexes.
Bounded truncations give essential surjectivity. This proves the
derived tensor identification, with $\markfun_x P$ going to $R_x P$
and $\Line_z\cdot\unit_x$ to $\chi_{q^z}$.

\emph{Maps with parameters from the point.}
For $A,B\in\coefs(X)$ the object $g_*\{A,B\}_X$ represents on
$\coefs(x)$ the functor taking $V$ to maps from $g^*V\otimes A$ to $B$.
In particular we have a natural equivalence of period modules
\begin{equation}\label{eq:weil-parameters}
     \enHom_X(A,B)\simeq\Omega_x\bigl(g_*\{A,B\}_X\bigr).
\end{equation}
Indeed the map from right to left uses the counit and evaluation.
It is the identification of Theorem~\ref{thm:coefficients}(i),(ii)
on motives, hence also on translates and their thick closure.
For two composable maps with parameters, the adjunct of their
successive evaluations first multiplies the two direct images by
the lax product of $g_*$ and then applies internal composition.
Tensoring evaluations gives the product formula in the same way.
This works for any string of evaluations, and taking the parameter
to be the unit gives the action of $\peralg_q$ by pullback.

\emph{Extension of scalars.}
Put $\mathcal B=\operatorname{Ind}\Mot(x)$,
$\mathcal V=\operatorname{Ind}\coefs(x)$ and
$\mathcal Z=\operatorname{Ind}\Mot(X)\otimes_{\mathcal B}\mathcal V$,
using $\operatorname{Ind}\markfun_x$ for the scalar map.
For $M\in\Mot(X)$ the adjunction
\[
      (P\mapsto g^*P\otimes M)
                \ \dashv\ (N\mapsto g_*[M,N]_X)
\]
extends to an adjunction of $\mathcal B$-linear colimit-preserving
functors. Indeed both exact functors extend by filtered colimits,
as do the unit, counit and triangle identities. The right mate
for a point scalar is invertible by moving its dual across the
adjunction, first for compact scalars by rigidity and then for
all scalars by colimits. The same argument applies to coefficients.

Tensor this adjunction with $\mathcal V$ by
Theorem~\ref{thm:rz}(iii). For $M,N\in\Mot(X)$ and
$V,W\in\coefs(x)$ it gives
\begin{equation}\label{eq:weil-tensors}
 \Mapsp_{\mathcal Z}(M\otimes V,N\otimes W)
     \simeq \Mapsp_{\mathcal V}
               (V,\markfun_x(g_*[M,N]_X)\otimes W).
\end{equation}
The tensored right adjoint preserves colimits, so $M\otimes V$
is compact. These objects generate. Indeed if $\mathcal Z_0$ is
their thick closure, $\operatorname{Ind}\mathcal Z_0\to\mathcal Z$
is fully faithful by compactness, closed under colimits and
$\mathcal V$-linear by the action on pure tensors. The canonical
functor from $\operatorname{Ind}\Mot(X)$ lands in this subcategory.
By Theorem~\ref{thm:rz}(i) its factorization extends to a
$\mathcal V$-linear functor out of $\mathcal Z$ whose composite
with the inclusion is the identity.

Now extend $\operatorname{Ind}\markfun_X$ by the same universal
property. Its map on \eqref{eq:weil-tensors} is an equivalence.
In fact on the coefficient side the representing object for the
two images of motives is $\markfun_x(g_*[M,N]_X)$, and its
evaluation is the image of
\[
             g^*g_*[M,N]_X\otimes M\longrightarrow N.
\]
Moving $W$ through the right adjoint and testing on $V$ gives
exactly \eqref{eq:weil-tensors}. Full faithfulness follows on
$\mathcal Z_0$ by thickness and on $\mathcal Z$ by compactness.
The image contains all translates of the generators, so the
functor is an equivalence.

\emph{Operations over the point.}
Pullback moves a scalar through tensor by monoidality and
exceptional image by the projection formula. These linearities
respect composition of spans. Indeed one can insert a scalar by
exterior product with $x$ over $\baseS$ and restriction along the
graph of the structure map. The squares of these graphs with a
map over $x$ times $\id_x$ are cartesian. With several scalars the
graph into the product with several copies of $x$ gives the
successive restrictions by pasting. This applies to motives and
coefficients, compatibly with $\markfun$, by
Proposition~\ref{prop:motivic} and Theorem~\ref{thm:coefficients}.
For right adjoints we again move the dual scalar across the
adjunction. By Theorem~\ref{thm:rz}(i) restriction along extension
of scalars is an equivalence on the corresponding linear functor
categories, separately in every input. It therefore extends the
tensor and span comparisons with all their substitutions.
Part~(iii) extends the adjunctions with their units and counits,
and tensor adjunction identifies the closed structures.
\end{proof}

The projection $\overline X\to X$ need not be of finite type.
We record the base changes needed for passage to the geometric
scheme.

\begin{lemma}\label{lem:weil-geometric}
Let $q=p^a$, $x=\Spec\FF_q$, and let $s:Y\to Z$ be a morphism
of separated schemes of finite type over $x$. For $T\in\{Y,Z\}$
write $b_T:\overline T\to T$ for extension to $\overline{\FF}_p$
and write $\bar s$ for the induced morphism. Let $M,N\in\Mot(T)$.
Then the following exchanges on constructible motives are
equivalences.
\[
 \begin{aligned}
    b_Z^*s_*&\longrightarrow\bar s_* b_Y^*,&
    b_Z^*s_!&\longrightarrow\bar s_! b_Y^*,\\
    b_Y^*s^!&\longrightarrow\bar s^! b_Z^*,&
    b_T^*[M,N]_T&\longrightarrow[b_T^*M,b_T^*N]_{\overline T}.
 \end{aligned}
\]
\end{lemma}

We only need continuity along finite extensions of the ground
field. There the tests for the four exchanges descend together
with their maps.

\begin{proof}
We prove continuity from the smooth presentation and then pass
the adjunctions over finite subfields to the limit.

\emph{Finite presentation of the tests.}
Write $T_d=T\times_x\Spec\FF_{q^d}$ for $d\ge1$ and order the
indices by divisibility.
We use the rational plus description of
Theorems~\ref{thm:cd} and~\ref{thm:plus}. Recall the definition
of stable motivic homotopy by pointed projective line spectra.
In rational spectra a local object is given by
$\mathbb A^1$-invariant Nisnevich sheaves of spectra $H_n$ on
smooth schemes of finite presentation, with equivalences
\[
 H_n(U)\simeq
 \fib\bigl(H_{n+1}(U\times\mathbb P^1)
                         \xrightarrow{\infty^*} H_{n+1}(U)\bigr)
 \qquad(n\ge0).
\]
The right adjoint to pullback restricts these presheaves along
base change of smooth schemes. Indeed this restriction preserves
the displayed conditions and its left adjoint takes the free
smooth tests to their base changes.

Here the sheaf test is finite. It requires zero at the empty
scheme and cartesian squares for an open $U_0\subset U$ and
an \'etale $V\to U$ inducing an isomorphism over the reduced
complement. To recall why, one may use separated smooth tests,
which form a basis. For this cover each nonempty fiber power
of $V$ over $U$ splits into the diagonal $V$ and a part over
$U_0$, since the diagonal is open and closed. Excision implies
preservation of finite disjoint unions by taking complementary
opens. Thus in the descent diagram for $U_0,V$ the parts off the
diagonal cancel against their restrictions to $U_0$. More precisely,
for $V_m=V^{\times_U(m+1)}$ restriction to the diagonal identifies
\[
 H_n(U_0)\times_{H_n(V_m\times_U U_0)}H_n(V_m)
   \ \simeq\
 H_n(U_0)\times_{H_n(V\times_U U_0)}H_n(V).
\]
The limit on the left over $m$ is descent for the union of $U_0$
and the image sieve of $V$, since the latter is presented by
the \v Cech nerve of $V$. This proves the test for these covers
in both directions. Every Nisnevich cover refines locally in
finitely many such steps. Indeed over the generic points of the
reduction we can choose sections, spread them over disjoint
dense opens of the components, and repeat on the reduced
complement. This gives a finite filtration by noetherian induction.
Over the last closed stratum a section of the disjoint union of
the chosen \'etale maps is open and closed in the fiber.
Remove the rest of that fiber to obtain $V$. Its intersections
with the original summands form an open and closed decomposition,
with each piece mapping through a member of the cover. Apply
induction on the open complement. These tests persist under base
change.
For precision, let $S_0$ be a sieve for which descent holds
after all base changes, and $S_1$ another sieve on the same
object. The limit over $S_1$ equals that over $S_1\cap S_0$,
by taking the limit over the pullback of $S_0$ on each test
in $S_1$. If $S_1$ satisfies descent on each test in $S_0$,
the same intersection computes the limit over $S_0$. This
proves descent for successive refinements and for every sieve
containing such a refinement.

Every finite diagram of smooth tests over $\overline T$ descends
to some $T_d$, as do equalities of arrows and the squares just
used. Indeed affine presentations, gluing maps and their identities
involve finitely many coefficients. Smooth and \'etale charts and
open covers use finitely many more. The isomorphism on the reduced
complement descends with its inverse, since the extensions are
separable and the reduced strata over these perfect fields stay
reduced.

\emph{Continuity of maps.}
For a spectrum $H$ over $T$ let $H^{(d)}$ be its pullback to $T_d$.
For a smooth test $U$ descending to $U_d$ put
\[
 H^{(\infty)}_n(U)
       =\mathop{\operatorname{colim}}_{d\mid e}
                       H^{(e)}_n(U_d\times_{T_d}T_e).
\]
The transition maps are the units for pullback and restriction.
By finite presentation the category of smooth tests over
$\overline T$ is the filtered colimit of the categories of tests
over the $T_d$. Thus the formula is functorial, independently of
the stage. It satisfies the local conditions, since filtered
colimits commute with finite limits of spectra.
It computes pullback to $\overline T$. In fact for any local
spectrum $J$ there, write $J_d$ for its restriction to the smooth
tests over $T_d$. A map into $J$ from the displayed system amounts
to compatible maps $H^{(d)}\to J_d$. One direction restricts
along the colimit maps. In the other direction restrict every
later map to the tests at stage $d$ and pass to the colimit.
These constructions are inverse on mapping spaces by the same
colimit property, levelwise and with the structure equivalences.
By adjunction the compatible maps are precisely maps $H\to J_1$.

Evaluation at a smooth test in level $n$ is represented by its
suspension spectrum desuspended $n$ times by the pointed projective
line, by the free spectrum adjunction. Positive suspensions by
that line are cofibers on smooth tests, using the section at
infinity. The formula therefore
gives continuity of maps from all twisted smooth generators.
It passes to the rational plus summand by the natural projector,
and to their thick closure by exactness. By
Theorem~\ref{thm:cd} this gives, for $M,N\in\Mot(T)$,
\[
 \mathop{\operatorname{colim}}_d
        \Mapsp_{\Mot(T_d)}(M_d,N_d)
       \xrightarrow{\ \sim\ }
        \Mapsp_{\Mot(\overline T)}(b_T^*M,b_T^*N),
\]
where subscripts indicate pullback. The assertion holds starting
at any stage. Descended smooth tests and their twists generate
over $\overline T$.

\emph{Base change of the adjunctions.}
At finite stages the transition maps are finite \'etale.
Their pullbacks have finite direct image as left adjoint by
Theorem~\ref{thm:cd}(ii). This left adjoint commutes with tensor
by objects from below by the projection formula, with exceptional
images by composition, and with pullback across the square by
proper base change. Taking mates gives respectively the exchanges
for internal Hom, $s^!$ and $s_*$. Exceptional image satisfies
base change at these stages by Theorem~\ref{thm:cd}(i).
For instance, for $Q\in\Mot(Y)$, testing $b_Z^*s_*Q$ against a
descended test gives at each later stage the maps from its
pullback by $s_e$ into $Q_e$, by the pulled back counit. Their
colimit tests $\bar s_*b_Y^*Q$. For internal Hom the source of
the test is tensored with the first argument. For an open immersion
we likewise test extension by zero by mapping out of it into
descended objects and using restriction at each finite stage.
This proves the exchange for $s_!$ by factoring $s$ into an
open immersion and a proper map by Theorem~\ref{thm:nagata},
since proper image was covered by $s_*$. Finally for $s^!$
we send the source of the test forward by $s_!$, using the
exchange just proved. In each case the adjunction identifies
the comparison on a generating family.
\end{proof}

\begin{theorem}[Vertical comparison]\label{thm:weil}
There is a $\kk$-linear exact symmetric monoidal equivalence
\[
 \coefs(X)\xrightarrow{\sim}
   \thick_{\mathcal W(X)}
       \{R_X M\otimes\chi_{q^z}: M\in\Mot(X),\ z\in\CC\}
\]
sending $\Line_z\cdot\markfun_X M$ to the indicated generator.
It respects the six operations, change of supports, internal Hom,
evaluation and finite residue field towers. In this comparison $(1)$
corresponds to $\chi_{q^{-1}}$, and the dualizing object relative
to $\baseS$ is $g^!\unit_x\Tt{-1}$.

For $A,B$ with images $A',B'$ put $V=\RHom_{\overline X,\kk}(A',B')$
with the Frobenius $F$ from their descent data. There are compatible
identifications, with composition,
\[
 \enHom_X(A,B)\simeq\Susp_q(V,F),\qquad
 \operatorname{map}_{\kk}(A,B)\simeq\fib(F-1:V\to V).
\]
The first carries its full period action. In particular the operator
retains the logarithm of the unipotent part.
\end{theorem}

For instance, translating the source by $z$ and the target by $w$
multiplies Frobenius on the geometric Hom by $q^{w-z}$.
A period translates the resulting blocks by the identity, even
when the unipotent part of Frobenius is nontrivial.

\begin{proof}
We compare the operations on motives before descent, extend
realization over the point, and compute the two Homs. We then
check that changing the finite ground field gives the same
comparison.

\emph{Geometric realization and its adjunctions.}
We use Theorem~\ref{thm:adic} on the geometric schemes. They are
excellent, noetherian and finite dimensional, with $\ell$ invertible.
We spell out how to keep the pullback and tensor comparisons in
the stable categories. In the Tate spectrum model of
Theorem~\ref{thm:cd}, the comparison with rational $h$-motives
uses extension of sites and sheafification. On free objects these
functors preserve products of the representing schemes, base
changes and the Tate coordinate. These identities give the
coherent monoidal comparisons on the derived functors by free
resolutions and localization. The comparison from the small
\'etale site uses the same free objects on \'etale schemes,
followed by suspension and completion. Their free sheaves are
flat, since tensoring with one sheafifies the sums indexed by
the representing presheaf.

Integral completion is a monoidal localization for equivalences
modulo $\ell$. Indeed the fiber of the map to the limit of the
derived reductions is the limit of the multiplication by $\ell$
tower, on which $\ell$ is invertible. The reductions and their
limit are right orthogonal to every such inverted object. Thus
the kernel is a tensor ideal preserved by pullback. We can take
pullbacks before completing. The comparison with adic systems
in Theorem~\ref{thm:adic} uses exactly these reductions, which
give the levels in Theorem~\ref{thm:hrs}. Rationalizing the
constructibles inverts $\ell$ on the mapping complexes and
splits idempotents. The comparisons descend in each variable
since they preserve the inverted maps. This realizes the tensor
and pullback diagrams by the indicated functors. Equivalence
of an exact comparison of categories can be tested on homotopy
categories, using all shifts for the mapping spectra.

The geometric adjoints on constructibles are enhanced by
representability. For example a representing counit on the
homotopy category gives an equivalence on mapping spectra by
testing all shifts. This applies also to left adjoints and to
tensor adjunction. In particular the comparisons for proper
image, open extension and internal Hom are obtained by taking
mates or by transposing evaluation. Their adjuncts are the
realized counits, units and evaluations, so these very maps
are equivalences by Theorem~\ref{thm:adic}.

The same descriptions hold after extending scalars.
For a finite extension of $\QQ_\ell$, restriction preserves
constructibles, as one checks on locally perfect complexes on
strata. Restriction of an extended object tensors with the
finite free coefficient space. Hence maps between extended
objects are obtained by tensoring the original maps with
the extension. Every object is a retract of its restriction
extended back, by the separability idempotent. Now pass to $E$
by Theorem~\ref{thm:hrs}. For $E\to\kk$ the same formula on
maps and thick generation by extended objects follow from
the argument of \eqref{eq:weil-tensors}, with the two derived
categories of fields as scalars. Indeed mapping out of a compact
in the original Ind-category preserves colimits by compactness
and exactness. Theorem~\ref{thm:rz}(iii) extends both sides of
the adjunctions, which preserve compacts by the generator test.
Testing tensor adjunction against the extended generators gives
the extended internal Hom, first on pairs of generators and
then by exactness and retracts.

\emph{Descent of the operations.}
We use the open and proper construction of
Theorem~\ref{thm:spans} for the geometric operations.
The two classes are stable under base change and composition,
and factorization is Theorem~\ref{thm:nagata}. Cancellation for
opens follows by restriction and for proper maps by the closed
graph into the base change of the proper composite. Base change
and projection for open extension and proper image are the
six-operation identities of Theorem~\ref{thm:adic}. The mixed
exchange is an equivalence on the open by proper base change,
and both restrictions to the closed complement vanish by
localization and proper base change. These tests persist under
scalar extension.

All these diagrams are equivariant for $\gamma$, by the
cartesian squares with the field automorphism. The operations
therefore act on $\mathcal W$, with adjunctions obtained by
descending their units and counits. Equivalently one takes the
equalizer of the geometric mapping adjunctions. The forgetful
functor detects the resulting equivalences. Here descent is taken
on the small categories of Definition~\ref{def:weil}.

For $b_X:\overline X\to X$ the relation $b_X\gamma=b_X$ supplies
the descent on the realization of $b_X^*M$. At $x$ this is
precisely the geometric stalk of Proposition~\ref{prop:periodic},
since both use the same reductions and the same Galois pullbacks.
By Lemma~\ref{lem:weil-geometric} the motivic pullback $b_X^*$
commutes with the operations over $x$. Thus the preceding
comparison on geometric schemes applies to $R_X$, including
the ordinary direct image, exceptional inverse image and
evaluation. In particular, for $M,N\in\Mot(X)$ it gives
\begin{equation}\label{eq:weil-evaluation}
 R_x(g_*[M,N]_X)\xrightarrow{\ \sim\ }
                 g_*\{R_X M,R_X N\}_X
\end{equation}
in $\mathcal W(x)$, where the braces on the right denote the
descended internal Hom. The adjunct is the realization of the
counit followed by evaluation.

For coherence one can keep the realization arrow as an extra
parameter in the pullback diagrams of Theorem~\ref{thm:spans}.
When passing to open left adjoints and proper right adjoints,
the squares in this direction have precisely the invertible
mates just checked. Indeed in a diagram indexed by an arrow the
inverse mates give the comparisons on the adjoints, and the
triangle identities make the two units and counits maps of
diagrams. Thus forming the operations on cartesian diagrams
and passing to spans carries along the realization arrow, with
the comparisons for composition and tensor.

\emph{Full faithfulness after changing coefficients.}
Identify $\coefs(x)$ with $\mathcal W(x)$ by
Proposition~\ref{prop:point}. By its relative tensor formula
and Theorem~\ref{thm:rz}(i), $\operatorname{Ind}R_X$ extends
linearly to a functor from $\operatorname{Ind}\coefs(X)$ to
$\operatorname{Ind}\mathcal W(X)$ taking
\[
  \markfun_X M\otimes g^*V_0\longmapsto R_X M\otimes g^*V_0
                         \qquad(V_0\in\mathcal W(x)).
\]
The extension preserves compact objects by generation. For two
such inputs with parameters $V_0,W_0$, maps are obtained on either
side by mapping from $V_0$ into the corresponding side of
\eqref{eq:weil-evaluation} tensored with $W_0$. This follows
from \eqref{eq:weil-tensors} on the source, and from the
geometric tensor adjunction and rigidity of $W_0$ on the target.
The induced map is the one in \eqref{eq:weil-evaluation}, since
the extended functor carries the representing evaluation to
its realization. This proves full faithfulness on the generators
in all shifts and hence on the thick closure in both variables.
The construction is $\kk$-linear by the point action. Every
point coefficient is built from characters by truncations and
extensions, and every $b\in\kk^\times$ equals $q^z$ for some $z$.
Thus the image is the indicated thick subcategory.

\emph{Compatibility on the image.}
Tensor and the span operations compare by linear extension in
each input as in Proposition~\ref{prop:point}. Indeed the graph
restrictions giving linearity commute with $R_X$ by the span
comparison above. Restriction along extension of scalars
identifies the categories of multilinear functors and hence
also their comparison diagrams. For the right adjoints the
mate maps are equivalences on motives, then on objects with
a point parameter by moving its dual, and finally on all
finite coefficients by exactness. For internal Hom the same
test moves the dual of the source parameter and tensors with
the target parameter. This proves closure under the operations
and identifies their evaluations, units and counits.
In particular for a separated morphism $s:Y\to Z$ the map
$s_!\to s_*$ compares. Its adjunct, with $p_1,p_2$ the projections
of $Y\times_Z Y$ and $\delta$ its closed diagonal, is
\[
 s^*s_!\simeq p_{2!}p_1^*
   \longrightarrow p_{2!}\delta_*\delta^*p_1^*
   \simeq\id,
\]
using the unit at $\delta$. The Tate line has the action
computed after Definition~\ref{def:weil}. For $i=i_p r$ as above,
codimension one purity for $i_p$ and finite \'etale purity for
$r$ give $i^!\unit_\baseS=\unit_x\Tt{-1}$ by
Theorem~\ref{thm:coefficients}(ii). Thus $g^!\unit_x$ is the
dualizing object over $x$ and $g^!\unit_x\Tt{-1}$ the one over
$\baseS$.

\emph{The two mapping objects.}
By geometric adjunction, the underlying complex of
$g_*\{A',B'\}_X$ is $V=\RHom_{\overline X,\kk}(A',B')$.
In particular $V$ is perfect over $\kk$.
Its action sends a map $m$ to
$\beta_B\circ\gamma^*m\circ\beta_A^{-1}$ for descents
$\beta_A:\gamma^*A'\to A'$ and $\beta_B:\gamma^*B'\to B'$.
Applying \eqref{eq:weil-parameters} and the point equivalence
gives $\Susp_q(V,F)$ with all the periods and their action
on composition. The ordinary maps in the equalizer are the
homotopy equalizer of $\id$ and $F$ on $V$, hence the stated
fiber. Their composition is induced by equivariant composition
on the geometric Hom complexes. To compare with
Proposition~\ref{prop:underlying}, observe that $F-1$ is invertible
off the generalized $1$-space. On this space
$\exp((\log q)u)-1$ is $u$ times an invertible series with
constant term $\log q$. The series can be evaluated on the
finite nilpotent representatives used in the point proof.

\emph{Towers of residue fields.}
Make the comparison first over $x_p$. For $X$ over $x$ its
geometric scheme taken over $x_p$ is a disjoint union indexed by
the $a$ embeddings of $\FF_q$ into $\overline{\FF}_p$. The
generator permutes them transitively. A descent diagram is
equivalent to its restriction to the chosen component with the
return after $a$ steps. Indeed the action groupoid is equivalent
through that component to $B(a\ZZ)$. This identifies the limits
of the diagrams of categories, including maps and tensor products.
It takes the realization from $x_p$ to $R_X$ and the character
$\chi_{p^z}$ to $\chi_{q^z}$.

To see agreement on all point coefficients, the direct image to
$x_p$ is coinduction. For an upstairs operator $F_0$ it is the
shift on sequences $w_{j+a}=F_0w_j$, with counit evaluation at
$j=0$. The direct image of the unit acts by functions on the
components. After suspension at $p$, evaluation at zero on
the block $z$ identifies it with the generalized $q^z$-space
upstairs. In fact on that space put
\[
    G=p^z\exp\bigl(a^{-1}\log(q^{-z}F_0)\bigr).
\]
Then $G^a=F_0$ and the inverse sends $w$ to $(G^jw)_j$.
These subspaces exhaust the sequences. The $a$ distinct roots
for each eigenvalue give independent generalized eigenspaces,
and the sum of their dimensions is $a$ times the dimension
upstairs. The normalized logarithms agree, and the function
$(p^{j\mu})_j$ for
$\mu\in\Lambda_q$ acts by the period shift with entry $1$ at
zero. Thus the identification is $\peralg_q$-linear. It works
termwise on finite complexes, hence also on extensions.
By enriched adjunction
\[
 \enHom_{x_p}(\unit_{x_p},r_*B_0)
       \simeq\enHom_x(\unit_x,B_0)\qquad(B_0\in\coefs(x)).
\]
The action of $r_*\unit_x$ on the left gives the period action
on the right, since the counit at the chosen component is
evaluation there. This identifies
the point functors, and the relative tensor formula identifies
their extensions on $X$. Successive returns are restriction to
successive stabilizers, with transport between components for
a change of embedding. Thus the identifications respect towers.
\end{proof}

\begin{theorem}[Vertical supports and trace]\label{thm:vertical}
For $B\in\coefs(X)$ as in Definition~\ref{def:weil} put
$\Omega_x=\enHom_x(\unit_x,-)$. The pair with its support map is
\[
   \bigl(\Comp_X(B)\longrightarrow\Ord_X(B)\bigr)
      \ \simeq\ 
   \bigl(\Omega_x g_!B\longrightarrow\Omega_x g_*B\bigr)
\]
as an arrow, hence the suspension of the geometric map from compact
to ordinary cohomology with Frobenius of the corresponding Weil
complex. For external products over $x$ both support functors
satisfy the K\"unneth formula for tensor over $\peralg_q$. The
pairing of $\Comp_X(B)$ with $\Ord_X(\dualcoef_X B)$ uses the
suspended Verdier pairing followed by the counit to
$\unit_x\Tt{-1}$ and then the trace
\[
  \peralg_q\otimes\dualline\longrightarrow\dualline,\qquad
                   (\log q)\cdot\text{projection to label }1 .
\]
For a cartesian square with bottom arrow $i:x\to\baseS$, right
arrow $a:Y\to\baseS$ and pullbacks $i',a_x$ respectively,
$i^*a_!\simeq a_{x!}i'^*$ and $i^!a_*\simeq a_{x*}i'^!$.
The ordinary base change map $i^*a_*\to a_{x*}i'^*$ can fail,
already for $q=p$, $a=j_p$ and the unit.
\end{theorem}

The factor $\log q$ comes from the trace of the residue point.
It is independent of $X$ and of the coefficient $B$.

\begin{proof}
We identify the support arrow at the point, compare exterior
products, and factor the duality pairing through the point
counit. We finish with the two base changes and the example.

\emph{The support arrow.}
For $D\in\coefs(x)$ the comparison
\[
     \cpbase(i_*D)\longrightarrow\opbase(i_*D)
                           \simeq\Omega_x D
\]
is an equivalence. The last identification is enriched adjunction.
For $D=\markfun_x M$ the assertion follows by factoring
$i=i_p r$ and applying Theorem~\ref{thm:realizations} to $r_*M$.
By Proposition~\ref{prop:extension-support} the comparison is
postcomposition by $\alpha$ on enriched maps. It therefore
commutes with translation by a line, which acts on the source
of those maps by the inverse line. Exactness and retracts give
the assertion for every $D$. Since $i$ is proper, the arrow of
Proposition~\ref{prop:extension-support} factors as
\[
 \cpbase(i_*g_!B)\xrightarrow{\ \sim\ }
 \opbase(i_*g_!B)\longrightarrow\opbase(i_*g_*B).
\]
The second arrow is induced by $g_!\to g_*$ by compatibility
of support maps with composition. Under the enriched adjunction
this is the asserted arrow at $x$. Proposition~\ref{prop:point}
and Theorem~\ref{thm:weil} identify it with suspension of the
geometric arrow, including its Frobenius.

\emph{Exterior products.}
For a second separated scheme $s:Z\to x$ of finite type, let
$t:X\times_x Z\to x$ be the structure map and take $D'\in\coefs(Z)$.
Under the support identification the two product maps are
$\Omega_x$ applied to
\[
 \begin{aligned}
       g_!B\otimes s_!D'&\longrightarrow t_!(B\boxtimes D'),\\
       g_*B\otimes s_*D'&\longrightarrow t_*(B\boxtimes D').
 \end{aligned}
\]
Indeed the ordinary product is adjoint to tensoring the two
pullback counits. For the compact product, postcomposition by
$\alpha$ intertwines the actions by Theorem~\ref{thm:comparison}.
At $x$ it identifies the compact product with the ordinary
product on the two exceptional images, followed by exceptional
base change and projection for the first arrow. In both cases
the tensor on the values is over $\peralg_q$ by
Proposition~\ref{prop:point}. For either support, after
Theorem~\ref{thm:weil} we can test the product map on geometric
complexes. There it is an equivalence by
Theorem~\ref{thm:field-product}, since the maps are separated
of finite type over the algebraic closure and $\ell\ne p$.
The result passes from $\QQ_\ell$ to $E$ and then to $\kk$ by
scalar extension and thick generation in the two variables,
as in the proof of Theorem~\ref{thm:weil}.

\emph{The pairing factors through the residue point.}
Let $\tau:\cpbase(\unit_\baseS)\to\dualline$ be dual to the
ordinary unit. For $C\in\coefs(\baseS)$ the pairing of
Proposition~\ref{prop:extension-support} is
\[
 \cpbase(C)\otimes\enHom_\baseS(C,\unit_\baseS)
           \longrightarrow\cpbase(\unit_\baseS)
           \xrightarrow{\tau}\dualline .
\]
The first map applies the enriched functor $\cpbase$ to a
parametrized morphism. Indeed the second factor is
$\Phi(C)(\unit_\baseS)$. By Lemma~\ref{lem:transpose}, applied
also after tensoring $\Phi(C)$ with a scalar, a map from
$\Phi(C)$ to $\Comp=\Ord^\#$ pairs with this value by evaluation
at $\unit_\baseS$ and then by $\tau$. This is composition with
the map $\Ord=\Phi(\unit_\baseS)\to\Phi(C)$ corresponding to
the parameter. Hence the formula gives the specified duality
on all coefficients.

Put $J=i^!\unit_\baseS\simeq\unit_x\Tt{-1}$ and take $C=i_*g_!B$.
The second factor is
\[
 \enHom_x(g_!B,J)\simeq\enHom_X(B,g^!J)
                         \simeq\Ord_X(\dualcoef_X B).
\]
By adjunction a map from $C$ to the unit first applies $i_*$
to a map $g_!B\to J$ and then applies the counit for $i$.
The comparison on $i_*$ is enriched natural, so the first
operation after comparison pairs the two point values by
evaluation over $\peralg_q$. Its adjunct on $x$ is
\[
 \begin{aligned}
 g_!B\otimes g_*\dualcoef_X B
   &\longrightarrow g_!(B\otimes\dualcoef_X B)\\
   &\longrightarrow g_!g^!J\longrightarrow J .
 \end{aligned}
\]
The arrows use the projection formula and counit, Verdier
evaluation, and the exceptional counit, respectively. By
Theorem~\ref{thm:weil} this is the suspended geometric pairing
after applying $\Omega_x$.

\emph{Normalization of the trace.}
It remains to compute the fixed functional
\[
 \Omega_x J\xrightarrow{\ \sim\ }\cpbase(i_*J)
      \longrightarrow\cpbase(\unit_\baseS)
      \xrightarrow{\tau}\dualline ,
\]
using the inverse comparison and the counit. For $x=x_p$
this is the trace pairing of the point unit with its dual,
evaluated on the ordinary unit. Here Theorem~\ref{thm:trace}
applies with $e=-1$ and we translate the compact term by
$\Tt{-1}$.
Indeed the dual of the counit is the restriction of that unit.
The inverse comparison on this motive is $t_p^{-1}$ by
Theorem~\ref{thm:realizations}. By Theorem~\ref{thm:local}
it evaluates at the zero period of the translated unit with
factor $\log p$. This period is label $1$ in
$\peralg_p\otimes\dualline$.

For $i=i_p r$ the first counit, that for $r$, is finite \'etale
trace on the pullback of $i_p^!\unit_\baseS$. By
Proposition~\ref{prop:periodic} it is the unnormalized algebra
trace for $\peralg_p\to\peralg_q$ tensored with $\dualline$.
Put $d=[\FF_q:\FF_p]$. The index of $\Lambda_p$ in $\Lambda_q$
is $d$, so multiplication by the zero period has trace $d$.
Periods outside $\Lambda_p$ permute the basis cosets without a
fixed point, and only the zero period in $\Lambda_p$ survives
projection. This gives $d\log p=\log q$.

\emph{Base change and the complementary open.}
Exceptional base change in Theorem~\ref{thm:coefficients}(ii)
gives $i^*a_!\simeq a_{x!}i'^*$. Interchanging the roles of
$i$ and $a$ gives $a^*i_!\simeq i'_!a_x^*$, whose right
adjunction gives $i^!a_*\simeq a_{x*}i'^!$. For $i=i_p$ and
$a=j_p$ the fiber is empty. Yet localization and purity give
\[
  i_p^*j_{p*}\unit
       \simeq\cofib\bigl(\unit_{x_p}\Tt{-1}\longrightarrow
                                            \unit_{x_p}\bigr).
\]
This is nonzero, since under Proposition~\ref{prop:point} the
two terms have cohomology in degrees $2$ and $0$, respectively.
\end{proof}

\section{The regularized determinant}\label{sec:18-determinants}

We return to number rings, with the labels and operator of
Definition~\ref{def:values} and the two lists of
Definition~\ref{def:tables}. We compute the compact determinant
and the reflected ordinary determinant, including
their constant factors. The compact trace on positive times recovers
the finite Euler factors. Before the first prime contributes, the
same trace formula detects the difference between the comparison
image and the signed strip multiplicities.

\begin{definition}[Regularization]\label{def:determinant}
Use $\delta=(2\pi)^{-1}$ and $-\pi<\arg\le\pi$. For a multiset
of labels with multiplicities $m_\lambda$ put
\[
    Z_s(w)=\sum_{\lambda\ne s}m_\lambda
                         [\delta(s-\lambda)]^{-w}.
\]
Use continuation in $w$ from the half-plane of absolute convergence.
The determinant of $\delta(s-\Theta)$ is zero if $m_s>0$, and
$\exp(-Z_s'(0))$ otherwise. Write $\regdet(B,s)$ for the alternating
product of the determinants on $H^i(B)$ with powers $(-1)^{i+1}$
and meromorphic cancellation. In the reflected convention
$\regdet_{\rm ref}$ replace $s-\Theta$ by $\Theta-s$.
\end{definition}

We count each label with the dimension of its block. For an
endomorphism $T$ of the block at $\lambda$ commuting with $u$,
the trace of $T e^{t\Theta}$ is $e^{t\lambda}\tr(T)$, since
$Tu^j$ is nilpotent for $j>0$.
Finite disjoint unions of lists add the series and multiply the
determinants whenever the regularizations exist.

\begin{lemma}[Translation]\label{lem:determinants-translation}
Let $M$ be a locally finite multiset in $\CC$ and let $s_0$ be real
with $\operatorname{Re}\lambda<s_0$ for all $\lambda\in M$.
Suppose $Z_{s_0}(w)$ of Definition~\ref{def:determinant} converges
absolutely for $\operatorname{Re}w>1$ and extends meromorphically
to $\operatorname{Re}w>-1$, regularly at zero and with at most a
simple pole at $1$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $s\in\CC$ the same assertions hold for $Z_s(w)$.
\item The determinant $E_M(s)$ on this list is entire with zero
multiset $M$. For $s$ off the list,
\[
     -(\log E_M)''(s)=\sum_{\lambda\in M}(s-\lambda)^{-2}.
\]
\end{enumerate}
\end{lemma}

Only finitely many factors can meet the cut as $s$ varies in a
bounded disk. We keep them as individual factors in the determinant.

\begin{proof}
Write $s=s_0+y$ with $|y|<r$ for an arbitrary $r>0$. Put
$x_\lambda=s_0-\lambda$ and retain in the tail only
$|x_\lambda|>2r$. There the distance from $x_\lambda$ to the
nonpositive real axis is $|x_\lambda|$. Hence the logarithm changes
by the Taylor series of $\log(1+y/x_\lambda)$. Let
$\mathcal T(w)$ be the unscaled tail sum of $x_\lambda^{-w}$,
with repetitions. It differs from $\delta^w Z_{s_0}(w)$ by a
finite sum. The unscaled tail at $s$ is
\[
 \mathcal T(w)-wy\,\mathcal T(w+1)
 +\sum_{\rm tail} x_\lambda^{-w}
 \left[\left(1+\frac{y}{x_\lambda}\right)^{-w}
                         -1+\frac{wy}{x_\lambda}\right].
\]
The series before subtraction converges absolutely for
$\operatorname{Re}w>1$ by comparison at $s_0$. On compact sets of
$w$ the bracket is $O(|y/x_\lambda|^2)$, so the last sum converges
locally normally for $\operatorname{Re}w>-1$. The factor $w$ removes
the possible pole of $\mathcal T(w+1)$ at zero. Multiplication by
$\delta^{-w}$ and restoration of the omitted nonzero terms give (i).

The negative $w$-derivative of the scaled tail at zero is
holomorphic in $y$. Its exponential is nowhere zero. Each omitted
term contributes exactly $\delta(s-\lambda)$ to the determinant,
independently of its argument, also at $s=\lambda$ by the zero
convention. This proves the assertion about zeros on every disk.
Two $y$-derivatives kill the first two terms of the tail formula.
In the sum they give $w(w+1)(x_\lambda+y)^{-w-2}$ per term before
scaling. Taking the $w$-derivative at zero and including the finite
factors proves (ii).
\end{proof}

\begin{lemma}[Progressions]\label{lem:progressions}
For $\Susp_q(V,F)$ with $V$ a finite-dimensional vector space,
the determinant is $\det(1-q^{-s}F\mid V)$. The trace of
$\exp(t\Theta)$ on the same suspension on positive times is
\[
     (\log q)\sum_{m\ge1}\tr(F^m\mid V)\delta_{m\log q}.
\]
The determinants on the two lists of labels $-2j$ and $-2j-1$,
$j\in\ZZ_{\ge0}$, are $\sqrt2/\GammaR(s)$ and
$\sqrt2/\GammaR(s+1)$, respectively. For all these lists the defining
series converge absolutely for $\operatorname{Re} w>1$ and continue
meromorphically to $\operatorname{Re} w>-1$, regularly at zero.
\end{lemma}

Thus a vertical progression gives an inverse local Euler factor.
The scale $\delta$ enters the constant for a one-sided progression.

\begin{proof}
We evaluate the one-sided product by comparison with the gamma
integral and the vertical product by Fourier series. In both
calculations we start to the right of the labels and use
Lemma~\ref{lem:determinants-translation} to pass to arbitrary $s$.

\medskip\noindent\emph{The one-sided product.}
For $\operatorname{Re}x>0$ put
$\zeta(w,x)=\sum_{j\ge0}(x+j)^{-w}$ for $\operatorname{Re}w>1$.
We have
\[
 \zeta(w,x)=\lim_{N\to\infty}\left(
   \sum_{j=0}^{N-1}(x+j)^{-w}
      +\frac{(x+N)^{1-w}}{w-1}+\frac{(x+N)^{-w}}2\right).
\]
The next approximant minus the current one is the trapezoidal
average of $(x+t)^{-w}$ on $[N,N+1]$ minus its integral. The
second derivative bounds this difference by
$O(N^{-\operatorname{Re}w-2})$ locally uniformly in $w,x$.
Thus the limit continues the series to $\operatorname{Re}w>-1$
with a simple pole of residue one at $1$. Evaluation and
differentiation at zero give
\[
 \begin{aligned}
   \zeta(0,x)&=\tfrac12-x,\\
   \exp(-\partial_w\zeta(0,x))
      &=\lim_{N\to\infty}
          e^{x+N}(x+N)^{1/2-x-N}\prod_{j=0}^{N-1}(x+j).
 \end{aligned}
\]
On the other hand, integration by parts gives
\[
 \frac{N^x(N-1)!}{\prod_{j=0}^{N-1}(x+j)}
   =\int_0^N t^{x-1}(1-t/N)^{N-1}\,dt
   \longrightarrow\Gamma(x),
\]
since $(1-t/N)^{N-1}\le e^{-t/2}$ for $N\ge2$ on this interval.
Multiplying the two approximants gives
\[
     e^N N^{1/2-N}(N-1)!\,e^x(1+x/N)^{1/2-x-N}.
\]
The $x$-dependent factor tends to one, so the product of the
limits is constant in $x$. To evaluate the constant take
$x=1/2$. Separating the odd integers gives
$\zeta(w,1/2)=(2^w-1)\zeta(w,1)$, so the exponential there is
$\sqrt2$. Also $\Gamma(1/2)=\sqrt\pi$ by squaring the Gaussian
integral and using polar coordinates. Consequently
\[
 \exp\left(-\left.\partial_w\big((2\delta)^{-w}\zeta(w,x)\big)
                                      \right|_{w=0}\right)
    =(2\delta)^{1/2-x}\frac{\sqrt{2\pi}}{\Gamma(x)}
    =\frac{\sqrt2}{\GammaR(2x)} .
\]
The last equality uses Definition~\ref{def:completion}.
Take $2x=s$ and $2x=s+1$ in turn. The recurrence
$\Gamma(x+1)=x\Gamma(x)$ from integration by parts continues the
reciprocal gamma function, which is holomorphic on the right
half-plane by the product just proved.

\medskip\noindent\emph{The vertical product and trace.}
Put $\tau=\log q$. For an eigenvalue $\xi$ of $F$ choose $\beta$
with $q^\beta=\xi$. By Definition~\ref{def:suspension} its labels
are $\beta+2\pi\mathrm i n/\tau$, $n\in\ZZ$, each repeated with the
dimension of the generalized eigenspace. We work with one copy.
The series converges absolutely for $\operatorname{Re}w>1$ by
linear growth in $|n|$.

For a continuous $\tau$-periodic function with summable Fourier
coefficients, their sum is the value at zero. Indeed the Ces\`aro
means at zero integrate the function against
\[
  \frac1N\left|\sum_{j=0}^{N-1}e^{2\pi\mathrm i jt/\tau}\right|^2
                       \frac{dt}{\tau}
\]
over a period. These probability measures concentrate at zero
modulo $\tau$ by the geometric sum formula. For $v=s-\beta$ with
$\operatorname{Re}v>0$ and $\operatorname{Re}w>1$, periodize
$t^{w-1}e^{-vt}$ on $t>0$, extended by zero elsewhere. The translates
converge locally uniformly. The $n$th coefficient is
\[
   \frac{\Gamma(w)}{\tau}(v+2\pi\mathrm i n/\tau)^{-w}
\]
by the gamma integral, first for a positive real Laplace parameter
and then by holomorphy on the right half-plane. The coefficients
are absolutely summable. Summation at zero and reversal of $n$ give
\[
 Z_s(w)=\frac{(\tau/\delta)^w}{\Gamma(w)}
                  \sum_{m\ge1}m^{w-1}e^{-m\tau v}.
\]
The sum is entire in $w$, and $1/\Gamma(w)=w/\Gamma(1+w)$ has
derivative one at its simple zero at the origin. Thus the determinant
is
\[
    \exp\left(-\sum_{m\ge1}e^{-m\tau v}/m\right)
                 =1-\xi q^{-s}.
\]
Both products computed in right half-planes now hold everywhere
by the translation lemma and the identity theorem.

For a test function $\varphi$ on positive times, periodize
$\varphi(t)e^{\beta t}$ after extension by zero. Two integrations
by parts give summable Fourier coefficients. Summation at zero
and multiplication by $\tau$ give
\[
 \sum_{n\in\ZZ}\int \varphi(t)e^{(\beta+2\pi\mathrm i n/\tau)t}\,dt
       =\tau\sum_{m\ge1}\varphi(m\tau)\xi^m .
\]
With multiplicities the factors $1-\xi q^{-s}$ have product
$\det(1-q^{-s}F\mid V)$ and the powers $\xi^m$ have sum
$\tr(F^m\mid V)$.
\end{proof}

\begin{proposition}[The strip determinant]\label{prop:strip-det}
Use a finite-image complex representation $U$ of $\Gabs$. Put
$d=\dim U$, $h=\dim\invar(U)$, $a=\dim U^{\CL=1}$,
$b=\dim U^{\CL=-1}$ and
\[
  G_U(s)=2^{-d/2}\GammaR(s)^a\GammaR(s+1)^b,\qquad
  B_U(w,s)=\sum_{j\ge0}\bigl(a(s+2j)^{-w}+b(s+2j+1)^{-w}\bigr).
\]
For $\operatorname{Re}s>1$ and $1<\operatorname{Re}w<2$ one has
\[
\begin{aligned}
  \sum_{z\in\strip}\ord_z\Lart(U^\vee,-)\,(s-z)^{-w}
      &=h(s^{-w}+(s-1)^{-w})-B_U(w,s)\\
      &\quad-\frac{1}{\Gamma(w)}
       \sum_{p,\ m\ge1}
       \frac{(m\log p)^w}{m}p^{-ms}
                       \tr(\frobg_p^m\mid U^{I_p}).
\end{aligned}
\]
The two strip lists admit degreewise continuation as in
Lemma~\ref{lem:progressions} for every $s$. In particular
\[
 \regdet(\stripodd(U)\oplus\stripeven(U),s)=
   (\delta^2s(s-1))^h G_U(s)\Lart(U^\vee,s).
\]
\end{proposition}

The signed series determines a quotient of determinants. The
specific even multiplicities allow us to continue the two series
in that quotient separately.

\begin{proof}
We compute a second logarithmic derivative, integrate it to obtain
the powers in the statement, and then separate the two degrees.

\medskip\noindent\emph{The second logarithmic derivative.}
Write $c_z(U)=\ord_z\Lart(U^\vee,-)$ for $z\in\strip$.
For $\operatorname{Re}s>1$ we first show that
\[
   -(\log X_{\QQ}(U^\vee,-))''(s)
        =\sum_{z\in\strip}\frac{c_z(U)}{(s-z)^2}.
\]
By Lemma~\ref{lem:induced-x} we may work with an entire factor
$X=X_F(\mu,-)$ for a one-dimensional character $\mu$, and then
add with signs. By Lemma~\ref{lem:growth} the zeros lie in $\strip$,
the series of inverse squares converges absolutely, and a disk of
radius $r$ about $s$ contains $O_s(r\log r)$ zeros for large $r$.

Choose arbitrarily large such radii with no zero on the circle.
For each zero $s+\alpha$ inside, counted with multiplicity, divide
$X(s+x)$ by the factor
\[
           \frac{r(x-\alpha)}{r^2-\overline\alpha x}.
\]
The quotient has a holomorphic logarithm on a neighborhood of the
closed disk. Its real part on the boundary is $\log|X(s+x)|$,
since the factors have modulus one there. The mean is the value
at zero,
\[
        \log|X(s)|+\sum_{|\alpha|<r}\log(r/|\alpha|).
\]
This lower bound by $\log|X(s)|$ and the upper bound of
Lemma~\ref{lem:growth} give a mean absolute real part
$O_s(r\log r)$. The second Fourier coefficient of the real part
is $r^2/2$ times the quadratic Taylor coefficient of the logarithm.
Thus the latter is $O_s((\log r)/r)$. The second logarithmic
derivative of each removed factor at zero is
$-1/\alpha^2+\overline\alpha^{\,2}/r^4$. The second terms sum
in absolute value to $O_s((\log r)/r)$. Letting $r$ tend to
infinity gives the formula for $X$. In the signed sum the orders
in $\strip$ are $c_z(U)$, since the factors completing the finite
function in Definition~\ref{def:completion} are units there.

The inertia average identifies $(U^\vee)^{I_p}$ with
$(U^{I_p})^\vee$. Under this identification arithmetic Frobenius
acts by the transpose of $\frobg_p$ on $U^{I_p}$. With
$\tau_{p,m}=m\log p$, expansion of the Euler factors gives the
logarithm
\[
   \log\Lart(U^\vee,s)
       =\sum_{p,\,m\ge1}\frac{e^{-s\tau_{p,m}}}{m}
                            \tr(\frobg_p^m\mid U^{I_p}).
\]
The eigenvalues are roots of unity, so the traces have absolute
value at most $d$. The series is absolutely convergent even with
a fixed power of $\tau_{p,m}$ inserted. Indeed $\tau_{p,m}\ge\log 2$
and any polynomial growth is absorbed by decreasing
$\operatorname{Re}s$ slightly while keeping it above one.
Lemmas~\ref{lem:determinants-translation} and~\ref{lem:progressions}
give $(\log G_U)''(s)=B_U(2,s)$. The invariant and conjugation
dimensions are unchanged on dualizing. Thus the polynomial in the
completion supplies the two polar terms, while the logarithm of
the conductor factor is linear. We obtain
\[
 \begin{aligned}
 \sum_{z\in\strip}\frac{c_z(U)}{(s-z)^2}
    &=h\bigl(s^{-2}+(s-1)^{-2}\bigr)-B_U(2,s)\\
    &\quad-\sum_{p,\,m\ge1}\frac{\tau_{p,m}^2}{m}
             e^{-s\tau_{p,m}}\tr(\frobg_p^m\mid U^{I_p}).
 \end{aligned}
\]

\medskip\noindent\emph{The powers and the normalization.}
Replace $s$ by $s+x$ and integrate for $x>0$ against
$x^{1-w}\,dx/(\Gamma(2-w)\Gamma(w))$ with $1<\operatorname{Re}w<2$.
For $\operatorname{Re}v>0$,
\[
 \int_0^\infty \frac{x^{1-w}}{(v+x)^2}\,dx
             =\Gamma(2-w)\Gamma(w)v^{-w}.
\]
Indeed insert $\int_0^\infty t e^{-(v+x)t}\,dt$ for the inverse
square and integrate first in $x$. Both integrals converge
absolutely in this range. Since $|v+x|^2\ge (|v|+x)^2/2$,
the integral of the absolute value is
$O_w(|v|^{-\operatorname{Re}w})$. This is summable with the
absolute orders by Lemma~\ref{lem:growth}, and also along the
two progressions. The integral of $x^{1-w}e^{-x\tau_{p,m}}$ is
$\Gamma(2-w)\tau_{p,m}^{w-2}$, with absolute summability after
including the Euler coefficients by the preceding bound on traces.
This gives the asserted identity.

The prime sum in that identity is entire in $w$ by local normal
convergence. The progression calculation gives at most a simple
pole at $1$ and regularity at zero for $B_U(w,s)$. Hence the signed
series continues to $\operatorname{Re}w>-1$. Multiply by
$\delta^{-w}$ and exponentiate the negative derivative at zero.
The first terms give $(\delta^2s(s-1))^h$. The determinant on the
progressions is $2^{d/2}/(\GammaR(s)^a\GammaR(s+1)^b)$, so their
minus sign contributes $G_U(s)$. Finally $1/\Gamma(w)$ vanishes
at zero with derivative one, leaving precisely the Euler logarithm
in the exponent.

\medskip\noindent\emph{Continuation in each degree.}
By Definition~\ref{def:strip} and Proposition~\ref{prop:lengths},
the degree-two multiplicity at $z$ is
\[
   2\sum_\chi \dim L_\chi(U)\,\polcorr_\chi(z).
\]
Each nonzero summand uses the whole strip divisor of
$\zeta_{\kernelK_\chi}$ with a fixed multiplicity. This divisor
is the signed divisor just treated for
$\embfun_{\kernelK_\chi}\otimes\kk$, by Theorem~\ref{thm:artin}
on the regular representation \cite[Lemma~2.2(c)]{hu2021}.
Thus the degree-two series has the required continuation for
$\operatorname{Re}s>1$. By Theorem~\ref{thm:strip}(ii) adding it
to the signed series gives the degree-one series. Both series
are regular at zero with at most a simple pole at $1$, and both
converge absolutely for $\operatorname{Re}w>1$ by the height
bound of that theorem. Lemma~\ref{lem:determinants-translation}
now applies separately to both lists. The quotient of the two
entire determinants agrees with the computed product on
$\operatorname{Re}s>1$, hence meromorphically everywhere.
\end{proof}

\begin{lemma}[Excision at finite places]\label{lem:excision}
Remove finitely many finite places $v$ from $\Spec\integers_F$.
With $W=\bigoplus_v\peralg_{Nv}$ over the removed places,
compact cohomology acquires the additional list $W[-1]$ and
ordinary cohomology the list $(W\otimes\Line_1)[-1]$.
The comparison image remains $\stripodd(\embfun_F)$.
For removal of the entire fibers at a finite set $R$ of rational
primes, the lists, with matrix actions, extend to $U$ by replacing
$W$ by $\bigoplus_{p\in R}\Susp_p(U^{I_p},\frobg_p)$.
Write $\compval_R(U),\ordbare_R(U)$ for the resulting compact and
ordinary lists.
\end{lemma}

The two new lists occur in the same degree, at real parts zero and
one respectively. For the determinant and the trace it suffices
to keep the subquotients of the localization sequences.

\begin{proof}
We compute the extra terms by localization and then identify the
matrix actions for whole fibers.

\medskip\noindent\emph{The lists and the image.}
Write $X=\Spec\integers_F$, let $Z$ be the union of the removed
points with its reduced structure, and put $Y=X\setminus Z$.
By Theorem~\ref{thm:vertical} the compact value at each point is
the suspension of the trivial line over its residue field. Thus
$\Comp_Z=W$ in degree zero. The map $\Comp_X\to\Comp_Z$ vanishes
on cohomology by Theorem~\ref{thm:tables}. The compact triangle
of Theorem~\ref{thm:supports} gives
\[
    0\longrightarrow W\longrightarrow H^1(\Comp_Y)
      \longrightarrow H^1(\Comp_X)\longrightarrow0
\]
and isomorphisms in all other degrees.

For $X$ and $Y$ the pairing of Theorem~\ref{thm:trace} has $e=0$.
Indeed generators of $\integers_F$ over $\ZZ$ embed $X$ as a
regular closed subscheme of affine $r$-space over $\baseS$ for
some $r$, of codimension $r$ as seen on the generic fiber.
For $Y$ restrict the factorization to the complement of $Z$ in
the ambient space. Write $\iota:Y\to X$ for the inclusion.
For ordinary $a$ on $X$ and compact $b$ on $Y$ the projection
formula of Theorem~\ref{thm:integration} gives
\[
   \langle \iota^*a,b\rangle_Y
     =\langle a,\iota_!b\rangle_X ,
\]
since compact integration on $Y$ factors through extension by
zero to $X$. Thus ordinary restriction is injective and is an
isomorphism outside degree one. Its cokernel in degree one is
the dual of $W$ with labels $\lambda$ replaced by $1-\lambda$.
Negation preserves each period lattice, giving the claimed shift.
By naturality the support map for $Y$ factors as
\[
    \Comp_Y\longrightarrow\Comp_X\longrightarrow
                 \Ord_X\longrightarrow\Ord_Y .
\]
Indeed the motivic change of supports factors through the unit
on $X$ before proper direct image, as in Definition~\ref{def:scheme}.
On cohomology the first arrow is surjective and the last is
injective. Thus the image identifies with the image of the
middle arrow in Theorem~\ref{thm:tables}.

\medskip\noindent\emph{Actions on whole fibers.}
For the open $j$ of $\baseS$ complementary to $R$, the two
motivic inputs are $j_!j^*\numobj_F$ and $j_*j^*\numobj_F$
by proper base change (Proposition~\ref{prop:motivic}).
Localization is functorial on the matrices
of Proposition~\ref{prop:matrices}. On the compact side that
proposition identifies the reduced fiber and its maps with inertia
invariants, with the residue Frobenius action. This gives the
indicated suspensions by Theorem~\ref{thm:vertical}.

For the ordinary action, duality interchanges $j_!j^*$ and $j_*j^*$
by adjunction and the projection formula
(Proposition~\ref{prop:motivic}). It takes a generic matrix to its
transpose by Proposition~\ref{prop:matrices}. Hence by
Definition~\ref{def:realizations} the ordinary sequence is the
reflected dual of the compact sequence on the dual input.
The inertia average gives a perfect natural pairing of
$U^{I_p}$ with $(U^\vee)^{I_p}$. The Frobenius eigenvalues on
the latter are the inverses of those on the former, so its
suspension labels are negated. Reflection therefore adds one to
the labels on $U^{I_p}$, with the stated matrix action.

The sequences extend by complex linearity and taking images of
idempotents. Indeed every representation of a fixed finite quotient
is a quotient of copies of the regular representation, and averaging
splits the surjection. To split the sequences as lists of vector
spaces with matrix actions, choose splittings at each simple
representation and tensor with the multiplicity spaces. Dimensions
and traces add in each block, so no splitting over $\kk[u]$ is
needed.
\end{proof}

\begin{theorem}[Determinant and trace]\label{thm:determinant}
With $U,R$ as above set
$P_R(U,s)=\prod_{p\in R}\det(1-p^{-s}\frobg_p\mid U^{I_p})$.
The compact and reflected ordinary determinants exist degree by
degree, and
\[
 \begin{aligned}
   \regdet(\compval_R(U),s)&=\Lart(U^\vee,s)P_R(U,s),\\
   \regdet_{\rm ref}(\ordbare_R(U),s)&=\Lart(U,1-s)P_R(U^\vee,1-s).
 \end{aligned}
\]
Thus the compact determinant for $\Spec\integers_F$ is $\zeta_F(s)$,
and deletion of any finite set of finite places multiplies this by
the corresponding factors $1-(Nv)^{-s}$. For every equivariant
endomorphism $T$ of $U$, on $t>0$ one has
\[
  \sum_i(-1)^i\tr(T e^{t\Theta}\mid H^i(\compval_R(U)))
   =\sum_{p\notin R}(\log p)\sum_{m\ge1}
       \tr(T\frobg_p^m\mid U^{I_p})\delta_{m\log p}.
\]
On the left, integrate against the test function before summing
the traces on the finite blocks. For the identity on a number ring,
also with individual places deleted, the right side sums
$(\log N v)\delta_{m\log N v}$ over the retained finite places
and $m\ge1$.
\end{theorem}

In the compact determinant the progression at infinity cancels
the gamma factor of the strip. In the trace the remaining finite
factors contribute at positive multiples of the logarithms of
residue cardinalities.

\begin{proof}
We first make the cancellations and check the reflected branch.
We then invert the second logarithmic derivative for the identity
endomorphism and use additivity to insert $T$.

\medskip\noindent\emph{The two determinants.}
Use $a,b,h,G_U$ of Proposition~\ref{prop:strip-det}.
In Definition~\ref{def:tables} the full progression before
quotienting in $\qfun(U)$ has determinant $G_U(s)^{-1}$ by
Lemma~\ref{lem:progressions}. Removing the invariants at zero
divides this by $(\delta s)^h$. The quotient occurs in degree
one, whereas $\tracefun(U)$ occurs in degree two at label one.
Inserting the strip determinant of Proposition~\ref{prop:strip-det}
gives
\[
 \regdet(\compval(U),s)=
   \frac{(\delta^2s(s-1))^h G_U(s)\Lart(U^\vee,s)}
        {G_U(s)(\delta s)^h(\delta(s-1))^h}
   =\Lart(U^\vee,s).
\]
Each added list in Lemma~\ref{lem:excision} occurs in degree one.
Lemma~\ref{lem:progressions} therefore supplies $P_R(U,s)$.
The strip, progression and finite terms have continuations
separately, and the quotient at label zero removes only finitely
many terms. This proves degreewise existence before meromorphic
cancellation.

By Definition~\ref{def:tables}, Theorem~\ref{thm:strip}(i) and
Lemma~\ref{lem:excision}, the ordinary list is the reflected dual
of the compact list on $U^\vee$. The degrees $i$ and $2-i$ have
the same parity. A compact label $\lambda$ yields the reflected
ordinary factor
\[
        \delta((1-\lambda)-s)=\delta((1-s)-\lambda).
\]
The arguments in the two series agree term by term, including
on the negative real axis, and the zero terms are omitted together.
This gives the second formula with the same normalization.
The permutation representation $\embfun_F$ is self-dual
and induced from the trivial representation over $F$. Its finite
function is $\zeta_F$ by Theorem~\ref{thm:artin}
\cite[Lemma~2.2(b),(c)]{hu2021}. Each individual deletion gives the
factor $1-(Nv)^{-s}$ from $\peralg_{Nv}$.

\medskip\noindent\emph{Inversion on positive times.}
First take $T=\id$ and $R=\varnothing$. Write
$n_{i,\lambda}=\dim H^i(\compval(U))_\lambda$. For
$\operatorname{Re}s>1$, Lemma~\ref{lem:determinants-translation}
and the compact determinant give
\[
 \begin{aligned}
 \sum_{i,\lambda}\frac{(-1)^i n_{i,\lambda}}{(s-\lambda)^2}
      &=(\log\Lart(U^\vee,-))''(s)\\
      &=\sum_p\sum_{m\ge1}\frac{(m\log p)^2}{m}
              p^{-ms}\tr(\frobg_p^m\mid U^{I_p}).
 \end{aligned}
\]
In particular the sign in the trace is the opposite of the
determinant sign.

Take $c>1$ real and $\varphi\in C_c^\infty((0,\infty))$.
Extend $g(t)=\varphi(t)e^{ct}/t$ by zero and set
$\widehat g(y)=\int_{\RR}g(t)e^{\mathrm iyt}\,dt$.
Then
\[
   \int_0^\infty\varphi(t)e^{t\lambda}\,dt
     =\frac1{2\pi}\int_{\RR}
                 \frac{\widehat g(y)}{(c+\mathrm iy-\lambda)^2}\,dy .
\]
Indeed the inverse square is the integral of
$t e^{-(c+\mathrm iy-\lambda)t}$ on $t>0$.
For the inversion of $\widehat g$ use the periodic summation
in the proof of Lemma~\ref{lem:progressions} with period
$2\pi/\epsilon$ for $\epsilon>0$. It gives
\[
   \frac{\epsilon}{2\pi}\sum_{n\in\ZZ}
        \widehat g(n\epsilon)e^{-\mathrm i n\epsilon t}
         =\sum_{m\in\ZZ}g(t+2\pi m/\epsilon).
\]
As $\epsilon\downarrow0$ the right side is eventually $g(t)$ for
fixed $t$. Repeated integration by parts gives rapid decay of
$\widehat g$, so the Riemann sums on the left tend to the inverse
Fourier integral.

For strip labels, grouping by $j\le|y-\operatorname{Im}\lambda|<j+1$
and using Theorem~\ref{thm:strip} bounds the absolute sum of
inverse squares with multiplicities by
\[
    O_{c,U}\left(\sum_{j\ge0}
           \frac{\log(2+|y|+j)}{1+j^2}\right)
          =O_{c,U}(\log(2+|y|)).
\]
The real progressions give a uniform bound by comparison with
the sum at $y=0$, as does the single label one. These
bounds justify summation inside the integral and absolute
convergence of the tested traces. The Euler series converges
absolutely and uniformly on this line. On its $(p,m)$ term
inversion gives the trace coefficient multiplied by
\[
      \frac{(m\log p)^2}{m}p^{-mc}g(m\log p)
            =(\log p)\varphi(m\log p).
\]

\medskip\noindent\emph{Deletions and endomorphisms.}
The degree-one additions subtract exactly the masses for $p\in R$
by Lemmas~\ref{lem:excision} and~\ref{lem:progressions}. Decompose
$U$ over a finite quotient into simples tensored with multiplicity
spaces. An equivariant $T$ acts on those multiplicity spaces.
By the matrix actions of Theorem~\ref{thm:tables} and
Lemma~\ref{lem:excision}, each simple contributes its identity
formula multiplied on both sides by the trace of the corresponding
matrix. This proves the formula for every $T$.

For a number ring the reduced fiber in
Proposition~\ref{prop:matrices} has one Frobenius cycle of length
$f_v=[\kappa(v):\FF_p]$ per $v\mid p$, with $\kappa(v)$ the residue
field. Its contribution to the trace of the $m$th power is $f_v$
if $f_v\mid m$ and zero otherwise. Thus both the spacing and the
mass are $f_v\log p=\log Nv$. Each deleted place subtracts just
this family by Lemma~\ref{lem:progressions}.
\end{proof}

\begin{proposition}[A short-time test on the image]\label{prop:short}
For a finite-image complex representation $U$ of $\Gabs$ let
$I(U)$ be the degree-one comparison image on the corresponding
lists of Theorem~\ref{thm:tables}. Use the numbers $a,b,h$ and
the factor $G_U$ of Proposition~\ref{prop:strip-det}. Set
\[
  D(U,s)=\left(\frac{s(s-1)}{(2\pi)^2}\right)^h G_U(s)\Lart(U^\vee,s),
  \qquad
  S_U(t)=\frac{a+e^{-t}b}{1-e^{-2t}}-(1+e^t)h.
\]
Let $\mathcal B_U$ be the irreducible constituents $\chi$ of
$U^\vee$ for which $\artord_\chi$ takes a negative value in
$\strip$. With $n_\chi$ the multiplicity in $U^\vee$, one has
\[
    \regdet(I(U),s)=D(U,s)
        \prod_{\chi\in\mathcal B_U}
              D(\embfun_{\kernelK_\chi}\otimes\kk,s)^{2n_\chi}.
\]
Fix any nonzero nonnegative $\psi\in C_c^\infty((0,\log(6/5)))$.
Then
\[
 -\sum_{z\in\strip} \dim I(U)_z\int\psi(t)e^{tz}\,dt
                   \ \ge\ \int\psi(t)S_U(t)\,dt .
\]
Equality for this one $\psi$ is equivalent both to
$\mathcal B_U=\varnothing$ and to $\regdet(I(U),s)=D(U,s)$.
\end{proposition}

On these lists a pole for one constituent changes the image by
a positive multiple of a whole field divisor. A single test before
the first prime detects all these changes with the same sign.

\begin{proof}
We compute the extra multiplicities and then evaluate their
contribution to the trace.

\medskip\noindent\emph{The image divisor.}
For any finite-image representation $V$ put
$c_z(V)=\ord_z\Lart(V^\vee,-)$, and for each $\chi\in\mathcal B_U$
put $V_\chi'=\embfun_{\kernelK_\chi}\otimes\kk$.
By Theorem~\ref{thm:tables} the image is $\stripodd(U)$ in degree
one. In Definition~\ref{def:strip} the space $L_\chi(U)$ identifies
with $\Hom_{\Gabs}(U^\vee,V_\chi)$, of dimension $n_\chi$.
Proposition~\ref{prop:lengths} and Theorem~\ref{thm:strip}(ii) give
\[
     \dim I(U)_z=c_z(U)+2\sum_{\chi\in\mathcal B_U}
                               n_\chi c_z(V_\chi'),
        \qquad c_z(V_\chi')=\ord_z\zeta_{\kernelK_\chi}.
\]
Here we used the number ring identity of Theorem~\ref{thm:determinant}.
Thus the series for the image is the indicated sum of signed strip
series on their common half-plane of convergence. Continuation
and Proposition~\ref{prop:strip-det} give the determinant formula
with all constants.

If $\chi\in\mathcal B_U$, choose $z$ at which its Artin order is
negative. Nonnegativity of $\dim M_{\chi,z}$ in
Proposition~\ref{prop:lengths} forces $c_z(V_\chi')>0$.
For every $\chi\in\mathcal B_U$ and $z\in\strip$ we have
$2c_z(V_\chi')=\dim N_{\chi,z}\ge0$ by the same proposition.
These field orders $c_z(V_\chi')$ are the orders of $D(V_\chi',s)$
there by Proposition~\ref{prop:strip-det}.
Thus a nonempty correcting product has a zero and cannot be
identically one. Since $D(U,s)$ is nonzero for real $s>1$,
the determinant equality is equivalent to emptiness of
$\mathcal B_U$.

\medskip\noindent\emph{The sign at short times.}
On $0<t<\log 2$ the compact trace of
Theorem~\ref{thm:determinant} for $V$ with the identity and no
deletions is zero. The terms outside $\strip$ in
Definition~\ref{def:tables} contribute $-S_V(t)$, since the
progression is taken with a minus sign, the invariants are removed
at zero, and the trace vectors contribute at one. Hence
\[
       -\sum_{z\in\strip}c_z(V)\int\psi(t)e^{tz}\,dt
                   =\int\psi(t)S_V(t)\,dt .
\]
Applying this to $U$ and the $V_\chi'$ gives the difference
between the left and right sides of the inequality as
\[
       2\sum_{\chi\in\mathcal B_U}n_\chi
                      \int\psi(t)S_{V_\chi'}(t)\,dt .
\]
The embeddings for $V_\chi'$ form a transitive set. Thus its
invariant dimension is one, and the numerator of its progression
term in $S_{V_\chi'}$ is at least $e^{-t}$. With $x=e^t$ and
$1<x<6/5$ this gives
\[
   S_{V_\chi'}(t)\ \ge\ \frac{1}{x-x^{-1}}-(1+x)
                   \ >\ \frac{30}{11}-\frac{11}{5}>0 .
\]
Every summand is therefore strictly positive for the prescribed
$\psi$. The difference vanishes precisely when the product is
empty, as required.
\end{proof}

\section{Finite correspondences and their returns}\label{sec:19-returns}

With the Frobenius conventions of Set-up~\ref{setup:places}, we
insert deck transformations in the compact trace formula of
Theorem~\ref{thm:determinant}. The finite terms count returns on
the reduced fibers. We show that the strip coefficients detect every
strip label occurring on either support over a fixed Galois cover.

\begin{definition}[Returns on a Galois cover]\label{def:returns}
Let $K/\QQ$ be finite Galois, $G=\Gal(K/\QQ)$, $d=|G|$.
On $\embfun_K$ use the basis $\delta_g$, $g\in G$, and
$\deck_h\delta_g=\delta_{g h^{-1}}$. For $Y_p=\Hom(\integers_K,
\overline{\FF}_p)$ give the point basis of $\kk^{Y_p}$ its
orthonormal metric and let $M_p$ denote pointwise multiplication.
Write $\deck_h$ also for the induced permutation on this basis.
For $m\ge1$ put
\[
  \Pi_{h,p,m}= M_p(1\otimes\deck_h\frobg_p^m)M_p^*,\qquad
  \returnwt_{h,m}(p)=\frac{\tr\Pi_{h,p,m}}{d}.
\]
Define positive measures on $t>0$ by
\[
  \returns_h=\sum_{p,m\ge1}\frac{\log p}{p^m}
                         \returnwt_{h,m}(p)\delta_{m\log p},
     \qquad
  \returns_h^\circ=\sum_{p\ {\rm unramified}}
        \frac{\log p}{p}\returnwt_{h,1}(p)\delta_{\log p}.
\]
\end{definition}

We keep the notation of Definition~\ref{def:returns}, with
$K\subset\QQbar$. The group $G$ acts on the embeddings by left
multiplication. Each $h\in G$ acts on $\integers_K$ and sends
an embedding $g$ to $gh$ by composition, so pullback on functions
sends $\delta_g$ to $\delta_{gh^{-1}}$. These matrices commute with
the left action and satisfy $\deck_h\deck_{h'}=\deck_{hh'}$
for $h,h'\in G$.
By Proposition~\ref{prop:matrices} they give endomorphisms of
$\numobj_K$, acting on both realizations by Theorem~\ref{thm:tables}.

\begin{lemma}[Local formula]\label{lem:returns}
The operators $\Pi_{h,p,m}$ are the diagonal orthogonal projectors
onto the fixed points of $\deck_h\frobg_p^m$ on $Y_p$.
The functions $h\mapsto\returnwt_{h,m}(p)$ lie in $[0,1]$ and
sum to $1$. At unramified $p$,
\[
 \returnwt_{h,m}(p)=
  \sum_{\substack{v\mid p\\ \froba_v^m=h^{-1}}}
                  \frac{[K_v:\QQ_p]}d
  =\frac{\mathbf 1_{\{\froba_p^m\in C(h^{-1})\}}}{|C(h^{-1})|},
\]
where $C(h^{-1})$ is the conjugacy class of $h^{-1}$ and $\froba_p$
is any arithmetic Frobenius over $p$. In particular,
$\returns_1^\circ$ counts just the completely split unramified
primes with weight $(\log p)/p$.
\end{lemma}

The normalization by the generic degree $d$ gives a probability on
$G$ even when the fiber has fewer than $d$ geometric points.

\begin{proof}
We compute the trace on inertia orbits and then count the fixed
embeddings at unramified primes.

\smallskip\noindent
\emph{The projector on the reduced fiber.}
By Proposition~\ref{prop:matrices}, reduction $r_K$ identifies $Y_p$
with $I_p\backslash G$, where inertia acts through its image in $G$.
Pullback takes $\delta_{r_K(g)}$ to the sum of the $\delta_{g'}$ over
$g'\in I_p g$. Thus $\deck_h$ sends $y$ to $y\circ h^{-1}$ on points.
Let $\sigma\in G$ be a lift of arithmetic Frobenius at the chosen
place. It normalizes inertia, and geometric Frobenius acts by its
inverse. Thus
\[
    \deck_h\frobg_p^m(I_p g)=I_p\sigma^{-m}g h^{-1}.
\]
In the orthonormal point basis we have
\[
    M_p^*\delta_y=\delta_y\otimes\delta_y,\qquad
    \Pi_{h,p,m}\delta_y
       =\mathbf 1_{\{\deck_h\frobg_p^m y=y\}}\delta_y .
\]
The map $M_p^*$ intertwines Frobenius with diagonal Frobenius on
the functions on $Y_p\times Y_p$. The fixed set in the second
formula is Frobenius stable since $\deck_h$ commutes with $\frobg_p$.
Thus both matrices give rational correspondences by
Proposition~\ref{prop:matrices}.

The projector trace counts each fixed inertia orbit once.
The deck permutations act transitively on $I_p\backslash G$, so
their average projects onto the constants.
Frobenius fixes this line. Hence the nonnegative weights satisfy
\[
  \sum_{h\in G}\returnwt_{h,m}(p)
    =\tr\left(\left(\frac1d\sum_{h\in G}\deck_h\right)
                    \frobg_p^m\ \middle|\ \kk^{Y_p}\right)=1 .
\]
Both measures are locally finite since only finitely many prime powers
occur in a bounded time interval.

\smallskip\noindent
\emph{The unramified weights.}
At an unramified prime we can identify $Y_p$ with $G$. Now
\[
    \sigma^{-m}gh^{-1}=g
          \quad\Longleftrightarrow\quad
    g^{-1}\sigma^m g=h^{-1}.
\]
Each conjugate of $\sigma^m$ occurs equally often, since the fibers
of the conjugation map are cosets of the centralizer of $\sigma^m$.
Division by $d$ gives the class formula.
For $y=r_K(g)$ above $v$ we have
\[
    y\bigl((g^{-1}\sigma g)x\bigr)=y(x)^p
                     \qquad(x\in\integers_K).
\]
Thus $g^{-1}\sigma g$ induces arithmetic Frobenius at $v$, so it
equals $\froba_v$ since inertia there is trivial. There are
$[\kappa(v):\FF_p]=[K_v:\QQ_p]$ residue embeddings above $v$ by
unramifiedness. Grouping the solutions by $v$ gives the place formula.
For $h=1$ and $m=1$ the weight is one if $\sigma=1$ and zero
otherwise. The equality $\sigma=1$ holds exactly when the $p$th
power map fixes all residue embeddings, that is, when all residue
degrees are one. At an unramified prime this is complete splitting.
\end{proof}

\begin{theorem}[The visible labels]\label{thm:visibility}
On the strip, the virtual character of Proposition~\ref{prop:orders}
satisfies
\[
   \deckchar_z(h)=\sum_i(-1)^{i+1}
              \tr(\deck_h\mid H^i(\Comp(\numobj_K))_z),
       \qquad \deckchar_{1-z}(h)=\deckchar_z(h^{-1}).
\]
The same signed traces result on $\Ord$. A label $z\in\strip$
occurs on either support for some representation through $G$ exactly
when it occurs in $\Img^1(\Spec\integers_K)_z$, equivalently when
$\deckchar_z(1)>0$. This last number equals $\ord_z\zeta_K$.
For $H\le G$, the average of $\deckchar_z$ over $H$ is
$\ord_z\zeta_{K^H}$.

Write $U=\embfun_K\otimes\kk$ and put
\[
 B_h(t)=\frac{\tr(\deck_h\mid U^{\CL=1})+
        e^{-t}\tr(\deck_h\mid U^{\CL=-1})}{1-e^{-2t}}.
\]
There is a distributional identity
\[
 \returns_h=\frac{dt}{d}
       -\frac1d\sum_{z\in\strip}\deckchar_z(h)e^{(z-1)t}\,dt
       +\frac{e^{-t}}{d}\bigl(1-B_h(t)\bigr)\,dt .
\]
The sum of $1+\max_h|\deckchar_z(h)|$ over nonzero characters
$\deckchar_z$ with $|\operatorname{Im}z|\le Y$ grows at most
polynomially in $1+Y$. The last term acts on tests of sup norm
at most one supported in $[T-2,T+2]$ by $O_K(e^{-T})$ as
$T\to\infty$. Replacing $\returns_h$ by $\returns_h^\circ$ gives
the same first two terms with an error $O_K((1+T)^2e^{-T/2})$
on these tests.
\end{theorem}

The character records signed multiplicities. Its value at the
identity detects occurrence on the whole cover even if the odd and
even multiplicities on a summand cancel.

\begin{proof}
We compute the deck action on the multiplicity spaces of the regular
representation. We then identify the occupied labels, evaluate the
compact trace and estimate the cost of retaining only unramified
first returns.

\smallskip\noindent
\emph{The signed deck character.}
For $\chi\in\Irr G$ write $\rho_\chi$ for the action on $V_\chi$
in Definition~\ref{def:strip}. We identify the multiplicity space
$\Hom_G(V_\chi^\vee,U)$ for the left action with
$(U\otimes V_\chi)^G$. We have an isomorphism
\[
  V_\chi\longrightarrow (U\otimes V_\chi)^G,\qquad
  v\longmapsto\sum_{g\in G}\delta_g\otimes\rho_\chi(g)v .
\]
Indeed invariance determines all coefficients from the coefficient
at $1$, which is $v$. After applying $\deck_h$ on the first factor
the coefficient at $1$ is $\rho_\chi(h)v$. Splitting the left
representation into simple summands by averaging projections gives
\[
    U\simeq\bigoplus_{\chi\in\Irr G} V_\chi^\vee\otimes V_\chi ,
\]
with the left action on $V_\chi^\vee$ alone and deck matrix
$1\otimes\rho_\chi(h)$ on the summand indexed by $\chi$.
By additivity on matrices in Theorem~\ref{thm:tables}, its signed
trace at $z$ on either support is $\chi(h)$ times the signed
multiplicity for $V_\chi^\vee$. The latter is
$\ord_z\Lart(V_\chi,s)=\artord_\chi(z)$. Summing gives
$\deckchar_z(h)$. By Proposition~\ref{prop:orders},
\[
   \deckchar_{1-z}(h)
      =\sum_{\chi\in\Irr G}\artord_\chi(z)\chi^\vee(h)
      =\deckchar_z(h^{-1}).
\]
Averaging over $H$ projects onto invariants on each representation.
Hence the average of $\deckchar_z$ is
$\dim\deckchar_z^H=\ord_z\zeta_{K^H}$ by the same proposition.
Taking $H=\{1\}$ gives $\deckchar_z(1)=\ord_z\zeta_K$.

\smallskip\noindent
\emph{Occurrence and growth in the strip.}
In the strip, both supports in Definition~\ref{def:tables} have the
odd term $\stripodd$. Their even terms $\stripeven$ and
$\stripeven^\stripdual$ have equal dimensions at each label by
Theorem~\ref{thm:strip}\textup{(ii)}. Since $f_K$ is finite,
Theorem~\ref{thm:cd}\textup{(i)} gives
$f_{K!}\unit\xrightarrow{\sim} f_{K*}\unit=\numobj_K$.
The comparison in Definition~\ref{def:scheme} is therefore
$\alpha_{\numobj_K}$. By Theorem~\ref{thm:tables} it is the
identity on $\stripodd$ and zero on the other summands, so
\[
    \Img^1(\Spec\integers_K)_z\simeq H^1(\stripodd(U))_z .
\]
By Theorem~\ref{thm:strip}\textup{(iii)}, nonvanishing here is
equivalent both to occurrence on either support for some representation
through $G$ and to $\ord_z\zeta_K>0$.

By Proposition~\ref{prop:orders} the restriction of $\deckchar_z$
to $\langle h\rangle$ is a character, so
$|\deckchar_z(h)|\le\deckchar_z(1)$. For a nonzero character the
latter is at least one and at most $\dim H^1(\stripodd(U))_z$ by
the signed dimension formula. The unit interval bound of
Theorem~\ref{thm:strip} therefore gives
\[
   \sum_{\substack{z\in\strip,\ \deckchar_z\ne0\\|\operatorname{Im}z|\le Y}}
        \bigl(1+\max_{h\in G}|\deckchar_z(h)|\bigr)
       \ll_K (1+Y)\log(2+Y).
\]
For $\psi\in C_c^\infty((0,\infty))$ and any positive integer $N$,
integration by parts gives
\[
  \left|\int_0^\infty\psi(t)e^{zt}\,dt\right|
       \le |z|^{-N}\int_0^\infty|\psi^{(N)}(t)|e^t\,dt
                  \qquad(z\in\strip).
\]
Thus the strip sum converges absolutely after testing, also with
$e^{-t}\psi(t)$ in place of $\psi(t)$.

\smallskip\noindent
\emph{The normalized trace.}
Apply Theorem~\ref{thm:determinant} to $\deck_h$ on $U$ with
$R=\varnothing$. In the orbit basis of Proposition~\ref{prop:matrices},
Lemma~\ref{lem:returns} gives at every prime
\[
    \tr(\deck_h\frobg_p^m\mid U^{I_p})
        =\tr\Pi_{h,p,m}=d\,\returnwt_{h,m}(p).
\]
In particular no ramification index enters the trace. Since
$e^t=p^m$ at the atom $m\log p$, the prime side is $d e^t\returns_h$.

On the compact side $u=0$ by Definition~\ref{def:tables}, and the
signs are $(-1)^i$. Thus label $z\in\strip$ contributes
$-\deckchar_z(h)e^{zt}$.
The line $\invar(U)$ consists of constants fixed by $\deck_h$,
so $\tracefun(U)$ contributes $e^t$ in degree two.
Before taking the quotient in $\qfun(U)$, the even and odd
progressions give
\[
    \sum_{j\ge0} e^{-jt}\tr(\deck_h\mid U^{\CL=(-1)^j})=B_h(t),
\]
locally uniformly on $t>0$. Removing the constant at label zero and
shifting to degree one gives $1-B_h(t)$. We obtain
\[
   d e^t\returns_h
     =\left(e^t+1-B_h(t)
              -\sum_{z\in\strip}\deckchar_z(h)e^{zt}\right)dt .
\]
Multiplication by $e^{-t}/d$ gives the asserted identity.

\smallskip\noindent
\emph{The error for first returns.}
The deck matrix has finite order and preserves both eigenspaces of
$\CL$. Hence $|B_h(t)|\le d/(1-e^{-2})$ for $t\ge1$. On the given
tests the last term of the normalized identity costs $O_K(e^{-T})$.
For large $T$ no ramified prime contributes a first return in
$[T-2,T+2]$, since such primes divide the discriminant of $K$.
For the remaining omitted atoms,
\[
   T-2\le m\log p\le T+2,\quad m\ge2
     \quad\Longrightarrow\quad
   p\le e^{(T+2)/2},\qquad m\le (T+2)/\log 2 .
\]
Each has mass at most $(T+2)e^{2-T}$ by Lemma~\ref{lem:returns}.
Counting all integer bases and exponents in these ranges bounds
the omitted mass by $O((1+T)^2e^{-T/2})$. Together with the
$O_K(e^{-T})$ term this gives the error for $\returns_h^\circ$.
\end{proof}

\section{An upper estimate from adelic tensor comparison}\label{sec:20-tensors}

We retain the notation of Definition~\ref{def:returns}. We seek an
upper bound for the measures $\returns_h$ after averaging over a
common set of shifts. We first use two bounds on the same tensor
to find a dilation at which a weighted prime sum is small. We then
pass from sets to partitions of unity and choose a single average
for all the partitions and all $h\in G$.

\subsection{The period and the bands}

We use the following specialization of Morgan, Rapinchuk and Sury
\cite[Section~3, definition of $\QQ$-split primes and Theorem~3.3]{morgan2018}.

\begin{theorem}[Principal split primes]\label{thm:principal-primes}
For every finite Galois extension $K/\QQ$ there are arbitrarily
large rational primes $q$ split completely in $K$ with a principal
prime $(\alpha)$ above $q$.
\end{theorem}

Here the set of places in the cited theorem consists of the
archimedean places, and both congruence parameters are $1$.
The principal primes it supplies have completion $\QQ_q$. By Galois
conjugacy this holds at every place above $q$, and only finitely
many places lie over any one $q$. We use $\log q$ as a period and
$(\alpha)$ as the place of reduction.

\begin{definition}[Regular bands]\label{def:bands}
Retain $K,G,d$ and $h\in G$. Take $0<\delta<10^{-3}$,
$a=1/2-\delta$, $\xi=\delta/1000$, and fix $q,\alpha$ as in
Theorem~\ref{thm:principal-primes}. Along any sequence $X\to\infty$
let $m=q^{N_X}\asymp X^a$ with $N_X$ a positive integer.
A regular family has compact sets $L^\circ\subset L$ and
$\mathcal H$ in $[m^{-\xi},m^\xi]$ at each scale, satisfying
the following conditions eventually with fixed constants.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each set is a union of at most $m^B$ closed intervals with
lengths and intervening gaps at least $m^{-B}$ for some fixed $B$.
Count touching intervals together. The set $\mathcal H$ has
$\asymp\log m$ components with lengths and gaps after applying
$\log$ bounded above and below by positive constants.
\item The set $L$ is a fundamental domain for multiplication by
$q^\ZZ$ up to endpoints. We have
$\operatorname{dist}(L^\circ,\RR\setminus L)\ge m^{-B}$ and
$\int_{L\setminus L^\circ}dx/x\le m^{-3}$.
\end{enumerate}
\end{definition}

These are the regular data of \cite[Definition~3.2]{openai2026b}.
In logarithmic coordinates $L$ selects one representative modulo
$\log q$ up to endpoints. We will trim the intervals twice, so that
primes counted in the smaller set remain in $L^\circ$ under small
changes of the dilation.

\subsection{The two functionals}

We recall the conventions of \cite[Sections~4.1--4.2]{openai2026b}.
The points in the plane record which indices are available to each local map.

\begin{definition}[Placed tensors and functionals]\label{def:tensors-functionals}
A \emph{placed tensor} over a field is an element of a tensor
product of finitely many based vector spaces of positive finite
dimension, with each factor or \emph{leg} placed at a point of
$\RR^2$. We group legs at the same point by tensor product.
We may reorder legs with their points,
permute basis coordinates and insert or remove trivial one-dimensional
legs. A \emph{local map} acts linearly on the grouped space at one
point. Products are tensor products grouped at each point. For a
direct sum on a nonempty finite set $U$ containing all points of the
summands, we insert missing trivial legs and use disjoint coordinate
blocks for the summands at every point of $U$.

For nonempty compact $U\subset\RR^2$ put
\[
 h_U(P)=\max_{x\in U} x\cdot P,\qquad
 w_U=\int h_U(P)\,d\mu(P),
\]
where $P\in\RR^2$ and $\mu$ is half arc length on the unit circle.
A \emph{tensor functional} takes value $-\infty$ at zero and finite
real values elsewhere. It respects the conventions on legs, adds on
products and is jointly convex in the positions for a fixed nonzero
tensor. Moving a leg of dimension $r$ by distance $t$ changes the
value by at most $t\log r$. A direct sum on $U$ with summand values
$c_j$ has value
\[
 \begin{cases}
  w_U\log\displaystyle\sum_j\exp(c_j/w_U),& w_U>0,\\
  \max_j c_j,& w_U=0,
 \end{cases}
 \qquad \log 0=-\infty.
\]

A tensor functional is \emph{geometric} if it is homogeneous of
degree one under positive dilation of the positions and cannot
increase under local maps. A tensor functional $\mathcal P$ over a
number field $F$ is a \emph{local tensor functional} for a finite
place $v$ and $\lambda>0$ if it cannot increase under local maps
integral at $v$ and satisfies
\[
 \mathcal P(cT)=\mathcal P(T)+\lambda\log|c|_v\qquad(c\in F^\times).
\]
We use absolute values extending the usual ones on $\QQ$ and one
embedding per archimedean place.
\end{definition}

The following comparison is \cite[Theorem~4.2 and Lemmas~4.3--4.4]{openai2026b}.
It uses \cite[Theorem~A.1(1)--(3)]{openai2026a} over totally imaginary
extensions. The width there is $\sqrt{2\pi}\,\mathbb E h_U(g)$
for a standard plane Gaussian $g$. Its direction is uniform and
independent of its radius of mean $\sqrt{\pi/2}$, giving exactly
$w_U$ of Definition~\ref{def:tensors-functionals}.
On restriction to a subfield the coefficient norms are unchanged
and the normalized local degrees above each place sum to its
normalized local degree. The comparison below applies to fields of
every signature.

\begin{theorem}[Adelic comparison and reduction]\label{thm:comparison-input}
Use the placed tensors and tensor functionals of
\cite[Section~4]{openai2026b}, with based legs at points of
$\RR^2$ and tensor product at coincident points. There is a single
geometric functional $H$ over $\QQbar$ with the following properties.
For every number field $F\subset\QQbar$, every $\lambda>0$ and
every finite place $v$, there exist local tensor functionals
$\mathcal P$ for $(v,\lambda)$ satisfying
\[
 \mathcal P(T)\le H(T)+\lambda\log\|T\|_v
\]
for all nonzero $T$ over $F$. Write $B_v(T)$ for the supremum over
the functionals satisfying this inequality on every such tensor.
With the maximum norm at finite places, the Euclidean norm at infinity
and $n_v=[F_v:\QQ_{v_0}]/[F:\QQ]$ for $v$ over $v_0$, one has
\[
 0\le\sum_{v\ {\rm finite}} n_v(B_v(T)-H(T))
      +\lambda\sum_{v\mid\infty}n_v\log\|T\|_v
\]
with convergence. Each of these local functionals has an associated
geometric functional $J$ over the residue field such that
$J(\bar T)\le\mathcal P(T)\le H(T)$ on integral tensors at $v$.
\end{theorem}

The choice of $H$ precedes the field and the tensor. For the regular
data of Definition~\ref{def:bands} we can take $F=K$, $\lambda=1$
and any one of the indicated functionals at $(\alpha)$. Its associated
$J$ over $\FF_q$ is the initial slope of $\mathcal P$ on integral
lifts of nonzero residue tensors as the placement dilates from the
origin \cite[Lemma~4.3]{openai2026b}. We keep this pair $H,J$ fixed
in both estimates.

\subsection{The common hypotheses on the tensors}

We give the conditions on the signals and the local test in full.
The number of outputs may vary freely with the scale.

\begin{definition}[Signals and size bounds]\label{def:tensors-signals}
For a finite nonempty set $E$ and a finite list of functions $f_t$
on $E$ with finite alphabets, a \emph{centered label tensor} is
\[
 T=\sum_{\gamma\in E}\mathbf e_\gamma\otimes
                 \bigotimes_t\mathbf e_{f_t(\gamma)}
\]
with the full label leg at $O=(0,0)$ and the other legs at arbitrary
points. Here the vectors are the basis vectors of the indicated
alphabets. A \emph{signal} is a function on $E$. It is \emph{held}
at a point if the indices there determine it, and on a polytope if
it is held at every vertex. We always use nonempty polytopes.

For a regular family as in Definition~\ref{def:bands}, take at each
scale such a $T$, outputs $y_1,\ldots,y_n$ with $n\ge1$ and a finite
list of low signals $x_i$. All these outputs and low signals are
functions from $E$ to the ring of integers $\integers_K$.
Count output indices separately even if their functions agree.
Each $x_i$ is held on a polytope $K_i$ containing $O$ and is assigned
a point $V_i=(v_i,0)$ with $v_i>0$. For every embedding
$\sigma:K\hookrightarrow\CC$ and label $\gamma\in E$ require
\[
 \log|\sigma(y_j(\gamma))|\le m(\log q)/d+o(\log m),\qquad
 \log|\sigma(x_i(\gamma))|\le h_i,\qquad h_i\ge0,
\]
uniformly over embeddings, labels and indices. Give each $x_i$ a
compact band $S_i\subset\RR_{>0}$, a finite union of closed intervals
of positive length, with
\[
 \bigcup_{j\in\ZZ}q^j S_i=\RR_{>0},\qquad
 \int_{S_i}\frac{dt}{t}=\log q,\qquad \inf S_i\ge s_i>0.
\]
For some fixed $C$, the number of low signals divided by $n$,
the $h_i$, the radii about $O$ and vertex counts of $K_i$, the
interval counts and maxima of $S_i$, and $s_i,v_i,s_i^{-1},v_i^{-1}$
are all at most $\exp((\log m)^C)$. Write $s(P)$ for the first
coordinate of $P$. The \emph{angular bound} is
\[
 \sum_i\frac{1+h_i}{s_i}
  \int_{\{P:\,s(P)>0,\ 2V_i\cdot P\ge h_{K_i}(P)\}}
           s(P)\,d\mu(P)\ \le\ n m^{2+50\xi}.
\]
\end{definition}

These conditions use \cite[Definition~4.1 and Sections~5.1--5.2]{openai2026b}.
The local test also records limits of directions in which individual
linear coordinates can be unbounded.

\begin{definition}[Virtual spectral algebras]\label{def:tensors-spectra}
Let $M$ be the closure of the image of
\[
  \RR^2\longrightarrow[-\infty,\infty]^{(\RR^2)^*},
        \qquad P\longmapsto (\lambda(P))_{\lambda\in(\RR^2)^*}.
\]
We write $P=P'+P''$ if $(P',P'',P)$ lies in the closure in $M^3$
of the graph of addition on the plane. Linear coordinates extend
by projection and polytope support functions by finite maxima.
An \emph{affine cut} has sides $C_-,C_+$ defined on $M$ by
$f\le0$ and $f\ge0$ for a nonconstant real affine function $f$.

For a residue field $\kappa$, a finite nonempty set $E$ and a
positive integer $m$, a \emph{virtual spectral algebra} is a
commutative unital $\kappa$-algebra $\mathcal A$, possibly zero,
with a unital $\kappa$-algebra map $\kappa^E\to\mathcal A$ and
the following structure \cite[Definition~5.1]{openai2026b}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $x\in\mathcal A$ has closed sets
$\Sigma_1(x)\subseteq\cdots\subseteq\Sigma_m(x)\subseteq M$.
We have $\Sigma_m(x)=\varnothing$ exactly for $x=0$ and
$\Sigma_m(1)\subseteq\{O\}$. For all $j$, $x,y\in\mathcal A$ and
$c\in\kappa^\times$,
\[
 \Sigma_j(x+y)\subseteq\Sigma_j(x)\cup\Sigma_j(y),\qquad
 \Sigma_j(cx)=\Sigma_j(x).
\]
\item We say $x$ \emph{passes tag $j$} at $P$ if $P\notin\Sigma_j(x)$.
Let $\tau(x,P)$ be the largest tag passed there, or zero if none
is passed. For all $x,y\in\mathcal A$ and $P\in M$ require
\[
 \tau(xy,P)\ge
 \min\left\{m,\,
   \min_{\substack{P=P'+P''\\P'\in\Sigma_m(x),\ P''\in\Sigma_m(y)}}
     \bigl(\tau(x,P')\oplus\tau(y,P'')\bigr)\right\}.
\]
Here $\oplus$ is addition except at $P'=P''=O$, where it is
maximum, and the empty minimum is $+\infty$.
\item For every affine cut there are $\kappa$-linear maps
$\pi_-,\pi_+$ on $\mathcal A$ with $\pi_-+\pi_+=\id$ and
\[
 \Sigma_j(\pi_\pm x)\subseteq\Sigma_j(x)\cap C_\pm
        \qquad (x\in\mathcal A,\ 1\le j\le m).
\]
\end{enumerate}
\end{definition}

\begin{definition}[Admissible families]\label{def:tensors-admissible}
For the regular data of Definition~\ref{def:bands} and the tensors
of Definition~\ref{def:tensors-signals}, the \emph{tag test} of
\cite[Definition~5.3]{openai2026b} is the following implication.
Take any unramified $p\ge X/m^{5\xi}$, any $v\mid p$ with
$\froba_v=h^{-1}$, and any $\ell\in L^\circ$. In every algebra of
Definition~\ref{def:tensors-spectra} for the residue field $\kappa$
at $v$, the label set $E$ and $m$, interpret integral signals by
reduction followed by $\kappa^E\to\mathcal A$. Apply $h$ to the
integral values whenever indicated, before either operation.

Assume that every $\kappa$-valued function held on a polytope $U$
in $T$ passes tag $m$ wherever $h_U(P)>3/4$. Assume also that each
$h(x_i)$ passes tag $1$ wherever
\[
      \ell s(P)\in\operatorname{int} S_i,\qquad V_i\cdot P>3/4.
\]
Then every $h(y_j)$ must pass tag $m$ at every $P\in M$ with
$s(P)=1$. A family is \emph{admissible} if the holding, size and
angular conditions of Definition~\ref{def:tensors-signals} and
this universal implication hold at every sufficiently large scale.
\end{definition}

The first condition of Definition~\ref{def:tensors-admissible} uses
only the legs of $T$. We now add two kinds of copies and measure
the resulting excess per output as in \cite[(5.1)]{openai2026b}.
We write $c_+=\max(c,0)$.

\begin{definition}[Tensor excess]\label{def:excess}
Fix $H$ as in Theorem~\ref{thm:comparison-input} and $J$ obtained
at $(\alpha)$ over $K$. For a regular family take the class of
admissible families in \cite[Sections~5.1--5.3, Definitions~5.1
and 5.3]{openai2026b}, with all its size, angular and tag conditions.
The tag test is at unramified $p\ge X/m^{5\xi}$ and $\froba_v=h^{-1}$
for each $\ell\in L^\circ$. The automorphism $h$ acts on integral
signals before reduction.

For such a family let $T$ be the centered tensor of labels at a
given scale, with $n\ge1$ outputs in $\integers_K$ and low signals
$x_i$ held on polytopes $K_i$ containing the origin. Set $D=(1,0)$.
The tensor $T^+$ adds copies of $x_i\bmod\alpha$ at the assigned
points $V_i=v_iD$ and of the exact outputs at $D/100$. In evaluating
$J$ reduce coefficients, retaining the distinct output indices.
For $h_{K_i}$ the support function, $\mu$ half arc length on the
unit circle and $b=\log q$, set
\[
 e(T)=\frac1n\left(J(T^+)-H(T)
 - b\sum_i\int (V_i\cdot P-h_{K_i}(P))_+\,d\mu(P)\right).
\]
\end{definition}

In Definition~\ref{def:excess}, two different output values that
are congruent modulo $\alpha$ still give two basis vectors. Only
the low signals are copied as residues.

For an unramified prime $p$, Lemma~\ref{lem:returns} identifies
$\returnwt_{h,1}(p)$ with the sum of $[K_v:\QQ_p]/d$ over the places
with $\froba_v=h^{-1}$ in \cite[(3.3)]{openai2026b}. At such a place
$h(x)^p\equiv x\bmod v$ for $x\in\integers_K$. Thus the same $h$
occurs in the tag test and in the return weight. With
$d_p=(p-1)/p^2$, the hypothesis in part~\textup{(i)} below is
precisely \cite[(3.4)]{openai2026b}. We use that inequality only as
a hypothesis. The two estimates are the manuscript bounds of
\cite[Theorems~5.5--5.6]{openai2026b}.

\begin{theorem}[The two tensor bounds]\label{thm:tensor-bounds}
Use the same regular data and pair $H,J$ in the following statements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If eventually for every $s\in\mathcal H$ one has
\[
 \sum_{\substack{p\ {\rm unramified}\\sp/X\in L^\circ}}
  \returnwt_{h,1}(p)\frac{(p-1)\log p}{p^2}
       \ \ge\ \frac b d+m^{-1+\xi},
\]
then every admissible family has $\limsup e(T)\le0$.
\item For sufficiently large fixed $q$, chosen before the bands,
there exists an admissible family with
\[
 e(T)\ \ge\ \frac{bA}{200}\int_2^3\frac{dt}{(1+t^2)^{3/2}}
                 -o(A),\qquad A=\lfloor\sqrt{\log m}\rfloor .
\]
This existence statement has no hypothesis on the prime sum.
\end{enumerate}
\end{theorem}

The first bound controls every admissible family, including one
chosen after fixing $H$ and $J$. The second produces a family for
that very pair with excess growing at least proportionally to $A$.

\begin{proposition}[Exclusion on regular bands]\label{prop:exclusion}
For every sufficiently large fixed $q$ of
Definition~\ref{def:bands}, every regular family has, at each
sufficiently large scale, some $s\in\mathcal H$ with
\[
 \sum_{\substack{p\ {\rm unramified}\\ sp/X\in L^\circ}}
      \returnwt_{h,1}(p)\frac{(p-1)\log p}{p^2}
       < \frac{\log q}{d}+m^{-1+\xi}.
\]
\end{proposition}

Thus a single fundamental domain with its trimmed core cannot give
the indicated lower bound for all the dilations in $\mathcal H$.

\begin{proof}
Choose $q$ as in Theorem~\ref{thm:principal-primes} above the
threshold of Theorem~\ref{thm:tensor-bounds}\textup{(ii)}.
If the conclusion fails at arbitrarily large scales, restrict to a
subsequence of those scales. The bands are still regular with the
same constants. At every remaining scale the reverse weak inequality
holds for every $s\in\mathcal H$.

Fix $H$ and an associated $J$ at $(\alpha)$ by
Theorem~\ref{thm:comparison-input}. For these data,
Theorem~\ref{thm:tensor-bounds}\textup{(ii)} supplies an admissible
family with $e(T)\to+\infty$, since $b>0$, the integral is positive
and $A\to\infty$. On this subsequence the reverse weak inequality
is the hypothesis of part~\textup{(i)}, which yields
$\limsup e(T)\le0$ for the same family, a contradiction.
\end{proof}

\subsection{From a fundamental domain to a partition of unity}

We work in logarithmic coordinates. The periods of the tests and
of the allowed shifts may differ.

\begin{definition}[Allowed shifts]\label{def:shifts}
For $P>0$, $0<r<P/2$, a phase $\beta\in\RR$ and $A>0$ put
\[
 \phasewin(A,P,r,\beta)=\{u\in[-A,A]:
             \operatorname{dist}(u-\beta,P\ZZ)\le r\}.
\]
A smooth probability density is a nonnegative $C^\infty$ function
on $\RR$ with integral one.
\end{definition}

\begin{definition}[Partitions by translation]\label{def:tensors-partitions}
For $b>0$ we call a nonnegative Borel function $f$ on $\RR$ a
\emph{partition of unity by $b$-translates} if
\[
          \sum_{j\in\ZZ} f(v+jb)=1\qquad(v\in\RR).
\]
In particular $0\le f\le1$. For $K,G,d$ as in
Definition~\ref{def:returns}, $h\in G$, $X>0$ and unramified $p$ put
\[
 w_{h,p}=\returnwt_{h,1}(p)\frac{(p-1)\log p}{p^2},
 \qquad y_p=\log(p/X).
\]
For compactly supported $f$ and $t\in\RR$ write
\[
 R_{h,X}(f,t)=\sum_{p\ {\rm unramified}} w_{h,p} f(y_p+t).
\]
\end{definition}

In Definition~\ref{def:tensors-partitions} the values of $f$ on the
lifts of a point modulo $b$ are probabilities. We adapt OpenAI's
randomized rounding in
\cite[Section~3.4]{openai2026b} to partitions whose Lipschitz
constant can grow with $m$.

\begin{lemma}\label{lem:tensors-rounding}
Fix $K,G,d,h,\delta,a,\xi,q,\alpha$ and a sequence $X,m$ as in
Definition~\ref{def:bands}, with $q$ sufficiently large for
Proposition~\ref{prop:exclusion}. Let the sets $\mathcal H$ satisfy
the conditions on $\mathcal H$ in Definition~\ref{def:bands} along
this sequence. Set $b=\log q$, $\Delta_m=m^{-1+\xi}$ and
$\eta_m=\Delta_m/\log m$. Fix $C>0$. Then at every sufficiently
large scale, every partition of unity $f$ by $b$-translates supported
in $[-(7\xi/8)\log m,(7\xi/8)\log m]$ with Lipschitz constant at
most $Cm$ satisfies
\[
 \min_{s\in\mathcal H} R_{h,X}(f,\log s)
         \le b/d+\Delta_m+\eta_m .
\]
\end{lemma}

The threshold here is uniform over $f$. The minimizing dilation
can depend on $f$.

\begin{proof}
Suppose there is a sequence of failing scales, and choose a violating
$f$ at each of them. We construct random regular bands, bound the
loss at each fixed dilation, and use a second trimming to control
all dilations at once.

\emph{Regularity of the bands.}
On $\RR/b\ZZ$ start with $N=\lceil b m^8\rceil$ equally spaced cuts
of spacing $\lambda=b/N$. Displace the cuts independently and
uniformly in $[-\lambda/10,\lambda/10]$, extending the result
periodically. Given the cuts, choose one lift of each cell with
probabilities $f$ at its lifted midpoints. Use an independent
uniform random variable for each left cut, independent also of the
displacements. Take $\log L$ to be the union of the chosen closed
lifts and $\log L^\circ$ their union after trimming $\tau=m^{-12}$
from each end of each cell.

The lifts tile modulo $b$ up to endpoints. Each chosen midpoint
lies in the support of $f$ almost surely, so the lifts lie in
$[-\xi\log m,\xi\log m]$ for large $m$. Cell lengths lie between
$4\lambda/5$ and $6\lambda/5$. A positive gap before trimming
contains a full cell of the periodic mesh. After trimming, gaps
are at least $2\tau$, the core has distance at least $\tau$ from
the exterior in logarithmic coordinates and the removed length is
at most $2N\tau\le m^{-3}$. Exponentiation reduces lower bounds for
lengths, gaps and distances by a factor of at most $m^\xi$. Thus
one fixed exponent in Definition~\ref{def:bands} works for all
these choices.

\emph{Independence at a fixed dilation.}
For $t\in\log\mathcal H$ let $\chi_p(t)$ indicate that $y_p+t$ lies
in a chosen lift trimmed by $2\tau$ at both ends. For this indicator
and for $f(y_p+t)$ it suffices to consider unramified primes in
\[
                Xm^{-2\xi}\le p\le Xm^{2\xi}.
\]
Only a bounded number of cuts can come within $2\tau$ of the
projection of $y_p+t$, each with probability $O(\tau/\lambda)$.
Otherwise the conditional probability given the cuts is $f$ at a
midpoint within $2\lambda$ of $y_p+t$. Hence
\[
 \mathbb E\chi_p(t)=f(y_p+t)+O(\tau/\lambda+Cm\lambda)
                 =f(y_p+t)+O_C(m^{-4}).
\]

Each indicator uses only the random variables of cuts with original
positions within $4\lambda$ of its projected point. For different
primes $p,p'$ in the range, the distance modulo $b$ is at least
$(2Xm^{2\xi})^{-1}$. Indeed, after interchanging the primes if
needed, the distance is $|\log p-\log(q^\ell p')|$ for an integer
$\ell\ge0$. The two integers are distinct, and if the distance is
less than $\log 2$ both are at most $2Xm^{2\xi}$. The bound follows
by the mean value theorem. Since $1/a+2\xi<8$, this separation
exceeds $8\lambda$ for large $m$. Thus the indicators at fixed $t$
are independent.

\emph{A bound throughout the dilation set.}
Restricting the sums to the displayed prime range, put
\[
 Z(t)=\sum_p w_{h,p}\chi_p(t),\qquad V=\sum_p w_{h,p}^2 .
\]
By Lemma~\ref{lem:returns} and comparison with the
sum of $(\log j)/j$ over integers $2\le j\le Xm^{2\xi}$,
\[
 \sum_p w_{h,p}\ll(\log m)^2,\qquad
 \max_p w_{h,p}\ll m^{2\xi}(\log m)/X .
\]
Consequently $\mathbb E Z(t)=R_{h,X}(f,t)+o(\eta_m)$ uniformly in
$t$, and $V\ll m^{2\xi}(\log m)^3/X$. For $V>0$
we have, with some fixed $c>0$,
\[
 \Pr\bigl(Z(t)<\mathbb E Z(t)-\eta_m/2\bigr)
  \le \exp\left(-\frac{\eta_m^2}{2V}\right)
  \le \exp\left(-\frac{cX}{m^2(\log m)^5}\right).
\]
Indeed the logarithm of the moment generating function of each
centered summand has value and derivative zero at zero. Its second
derivative is the variance under exponential tilting, at most
$w_{h,p}^2/4$ by measuring squared distance to the midpoint of
the range. Integrating twice and using independence gives
\[
 \mathbb E\exp\bigl(z(\mathbb E Z(t)-Z(t))\bigr)
       \le \exp(z^2 V/8).
\]
On the indicated event the exponential on the left exceeds
$\exp(z\eta_m/2)$ for $z>0$. Taking $z=2\eta_m/V$ gives the
probability bound. For $V=0$ the probability is zero.

Subdivide the components of $\log\mathcal H$ to obtain an
$m^{-13}$-net in this set of size $O(m^{13}\log m)$. Since
$X/m^2\asymp X^{2\delta}$, the sum of the failure probabilities
over the net tends to zero. Our choice of $f$ gives
$R_{h,X}(f,t)>b/d+\Delta_m+\eta_m$ throughout $\log\mathcal H$.
We can therefore choose lifts with $Z(t)\ge b/d+\Delta_m$ at every
net point. Each prime counted there with trim $2\tau$ remains in
the core with trim $\tau$ under a shift of at most $m^{-13}$.
By nonnegativity the sum for $sp/X\in L^\circ$ is at least
$b/d+\Delta_m$ for every $s\in\mathcal H$. The resulting regular
family contradicts Proposition~\ref{prop:exclusion}.
\end{proof}

\subsection{One density for all return measures}

\begin{proposition}[A common upper estimate]\label{prop:upper}
Keep $\delta,a,\xi$ as in Definition~\ref{def:bands}. Take $q$
sufficiently large for Proposition~\ref{prop:exclusion} for every
$h\in G$, write $b=\log q$ and let $X\to\infty$ with
$m=q^{N_X}\asymp X^a$ as there. Set $J_m=[-\xi\log m/2,\xi\log m/2]$.
Fix $0<\theta\le\xi/8$, $P>0$ and $0<r<P/2$.
For arbitrary phases $\beta_X$, at every sufficiently large scale
there is a smooth probability density $\nu$ supported in
$\phasewin(\theta\log m,P,r,\beta_X)$ with the following property.
Simultaneously for all $h$ and all nonnegative Borel functions $f$
supported on $J_m$ with $\sum_{j\in\ZZ}f(v+jb)=1$ for every $v$,
\[
  \int_{\RR}\!\int f(t-\log X+u)\,d\returns_h(t)\,\nu(u)\,du
        \ \le\ \frac b d+(1+o(1))m^{-1+\xi}.
\]
\end{proposition}

The density may depend on the phase and the scale. The error is
uniform even for partitions that are merely Borel measurable.

\begin{proof}
We smooth the tests and separate a convex set of their prime sums
to obtain one density for each $h$. We then convolve these densities
and estimate the cost of passing from the prime sums to the full
return measures. Put $\Lambda=\log m$, $\Delta_m=m^{-1+\xi}$ and
$\eta_m=\Delta_m/\Lambda$.

\emph{A finite choice of shifts for one element.}
Choose phases $\beta_{h,X}$ with sum $\beta_X$ modulo $P$.
For fixed $h$ let $U_h$ be the union of all complete intervals
\[
 \left[\beta_{h,X}+jP-\frac{r}{2d},\,
       \beta_{h,X}+jP+\frac{r}{2d}\right]
       \subseteq\left[-\frac{\theta\Lambda}{2d},
                         \frac{\theta\Lambda}{2d}\right],
 \qquad j\in\ZZ.
\]
There are $\asymp\Lambda$ such intervals, of length $r/d$ with
gaps $P-r/d$, uniformly in the phase. Thus $\mathcal H=\exp U_h$
meets the conditions of Lemma~\ref{lem:tensors-rounding}. In
particular the lengths and gaps after exponentiation are bounded
below by a positive constant times $m^{-\xi}$.

Let $g$ range over the partitions of unity by $b$-translates
supported on $J'_m=[-3\xi\Lambda/4,3\xi\Lambda/4]$. This convex
class contains the indicator of $[0,b)$ for large $m$. Fix a smooth
probability density $\rho$ supported on $[-1,1]$ and put
\[
 \rho_m(z)=m\rho(mz),\qquad
 g_m(x)=\int_{\RR}\rho_m(z)g(x+z)\,dz .
\]
The translates of $g_m$ still sum to one. Its support lies in
$[-7\xi\Lambda/8,7\xi\Lambda/8]$ for large $m$, and
$\|g_m'\|_\infty\le\|\rho_m'\|_1=m\|\rho'\|_1$ since $0\le g\le1$.
Take an $m^{-5}$-net $t_1,\ldots,t_N$ in $U_h$ independent of $g$.
By Lemma~\ref{lem:tensors-rounding},
\[
 \min_{1\le j\le N} R_{h,X}(g_m,t_j)
      \le b/d+\Delta_m+2\eta_m=:B_m .
\]
Indeed, moving to a net point costs $O(m^{-4}\Lambda^2)=o(\eta_m)$
by the derivative bound and the bound for the total prime weight
in the proof of the lemma.

\emph{A probability for all partitions.}
The vectors $(R_{h,X}(g_m,t_j))_{j=1}^N$ form a bounded convex
set by linearity in $g$ and the finite prime range. Its compact
closure lies in $\{x:\min_j x_j\le B_m\}$. We claim that some
$\pi_j\ge0$ with $\sum_j\pi_j=1$ satisfy
\[
            \sum_j\pi_j R_{h,X}(g_m,t_j)\le B_m
                      \qquad\text{for every }g.
\]
For $\varepsilon>0$ take closest points $x$ in the closure and $y$
in $[B_m+\varepsilon,\infty)^N$. They exist by compactness of the
first set and restriction of the second to a sufficiently large
ball. For any $x'$ and $y'$ in the respective sets, differentiating
squared distance along segments gives
\[
 (y-x)\cdot x'\le (y-x)\cdot x < (y-x)\cdot y
                                      \le (y-x)\cdot y'.
\]
Allowing any one coordinate of $y'$ to grow gives $y-x\ge0$
coordinatewise. Normalize by its coordinate sum and take $y'$ with
all coordinates $B_m+\varepsilon$. A convergent subsequence of the
normalized vectors as $\varepsilon\downarrow0$ gives the claimed
probabilities. Consequently
\[
 \nu_h(z)=\sum_j\pi_j\rho_m(z-t_j),\qquad
 \int_{\RR} R_{h,X}(g,z)\nu_h(z)\,dz\le B_m
\]
by the formula for $g_m$.

\emph{One density for all $h$.}
Enumerate $G=\{h_1,\ldots,h_d\}$ and put
$\nu=\nu_{h_1}*\cdots *\nu_{h_d}$. This is a smooth probability
density. The sum of shifts in the supports has absolute value at
most $\theta\Lambda/2+d/m$ and distance at most $r/2+d/m$ from
$\beta_X+P\ZZ$. Hence $\nu$ has the required support for large $m$.

Fix $h$ and a test $f$ of the proposition. For any sum $z'$ of
shifts from the other factors we have $|z'|\le\theta\Lambda$.
Thus $g(x)=f(x+z')$ is supported on $J'_m$ since
$\theta\le\xi/8$, and its translates still sum to one. Applying
the estimate for $\nu_h$ to this $g$ and integrating in the other
factors gives
\[
       \int_{\RR} R_{h,X}(f,z)\nu(z)\,dz\le B_m
                    \qquad(h\in G).
\]

\emph{Passage to the full returns.}
Only $p^\ell\in[Y,Xm^{2\xi}]$, with $Y=Xm^{-2\xi}$, can contribute,
by the supports of $f$ and $\nu$. For $\ell=1$ this excludes all
ramified primes for large $X$. By Lemma~\ref{lem:returns} the
coefficients $\returnwt_{h,\ell}(p)$ lie in $[0,1]$. Thus replacing
$(p-1)/p^2$ by $1/p$ costs at most
\[
       \sum_{j\ge Y}\frac{\log j}{j^2}\ll \frac{\log Y}{Y}.
\]
For $Z\ge Y$ there are $O(\sqrt Z\log Z)$ powers $p^\ell\in[Z,2Z]$
with $\ell\ge2$, since $\ell\le\log(2Z)/\log 2$ and $p\le\sqrt{2Z}$.
Each carries weight at most $(\log(2Z))/Z$. Summing over dyadic
intervals from $Y$ bounds their total contribution by
\[
 O\bigl(Y^{-1/2}(\log Y)^2\bigr)
     =O\bigl(X^{-1/2}m^\xi(\log X)^2\bigr)=o(\Delta_m),
\]
since $m/\sqrt X\asymp X^{-\delta}$. These bounds use only
$0\le f\le1$ and the unit mass of $\nu$. Adding both errors to
$B_m$ gives the asserted bound for $\returns_h$.
\end{proof}

\section{Two-sided estimates on finitely many translates}\label{sec:21-averages}

We retain $K,G,d$ and the return measures of
Definition~\ref{def:returns}, with the allowed shifts of
Definition~\ref{def:shifts}. We extend the measures by zero to
$\RR$ and use the convention
\[
  (\nu*Q)(y)=\int \nu(y-t)\,dQ(t).
\]
We turn Proposition~\ref{prop:upper} into a two-sided estimate and
then choose finitely many shifts for the prescribed translates.
The lower bound comes from counting prime powers in factorials.
This count controls the sum over $h$, so we need the upper bounds
for all $h$ with the same averaging measure.

\begin{theorem}[Two-sided estimates]\label{thm:averages}
Let $R>1$, $0<\epsilon<1/10$, $P>0$ and $0<r<P/2$.
For every sufficiently large $T$ and any phase $\beta$, there
is a smooth probability density $\nu$ supported in
$\phasewin(\epsilon T,P,r,\beta)$ such that for $T\le y\le RT$,
$h\in G$ and $Q=\returns_h$ or $\returns_h^\circ$ one has
\[
   \left|\frac{d^j}{dy^j}
       \left((\nu*Q)(y)-\frac1d\right)\right|
           \le C_j e^{(-1/2+\epsilon)y}
          \qquad (j\ge0).
\]
The same $\nu$ works throughout, with
$\|\nu^{(j)}\|_1+\|\nu^{(j)}\|_\infty\le C_j$. The constants
are independent of $T,\beta,h$ and $y$.
\end{theorem}

The interval of uniformity allows us to average the estimate again
against a probability density whose support grows with $T$.

\begin{proof}
We first convolve the densities from finitely many scales to bound
the smoothed returns from above. We combine this bound with a
factorial identity to estimate the integral of each deficit over a
short interval. One more smoothing gives the derivative estimates,
after which we pass to unramified first returns.

\smallskip
\noindent\emph{A partition with restricted shifts.}
Put
\[
 \delta=\epsilon/200,\qquad a=1/2-\delta,\qquad
 \xi=\delta/1000,\qquad \gamma=\xi/1000,\qquad
 \kappa=1/2-\epsilon/4.
\]
By Theorem~\ref{thm:principal-primes} we may fix a prime $q$ split
completely in $K$ with a principal prime above it, large enough
for Proposition~\ref{prop:upper}. We may also require that $P/b$
be irrational for $b=\log q$. Indeed, if two distinct primes
failed this condition, the ratio of their logarithms would be
rational, contrary to unique factorization.

We construct a smooth probability density $\rho$ of compact support
such that
\[
 \sum_{\ell\in\ZZ}\rho(v+\ell b)=1/b\quad(v\in\RR),\qquad
 \operatorname{supp}\rho\subset
       \{v\in\RR:\operatorname{dist}(v,P\ZZ)\le r/4\}.
\]
For any positive integer $n$, two of $0,P,\ldots,nP$ have residues
in the same one of $n$ equal subintervals of $[0,b)$. Subtracting
in the appropriate order gives a multiple of $P$ with residue in
$(0,b/n]$. Successive multiples of this residue up to $b$ leave
gaps at most $b/n$ on the circle. Taking $b/n<r/8$, we can thus
cover the circle modulo $b$ by finitely many intervals of radius
$r/8$ centered at multiples of $P$. Let $\chi$ be the sum on $\RR$ of
smooth nonnegative bumps at these centers, positive within radius
$r/8$ and supported within radius $r/4$. Then
\[
 \rho(v)=\frac{\chi(v)}{b\sum_{\ell\in\ZZ}\chi(v+\ell b)}
\]
has the asserted support and periodization. The denominator is
positive, and integration of the periodization over $[0,b]$ gives
total mass one.

\smallskip
\noindent\emph{A common upper bound on $[T/3,RT]$.}
Choose $s_1,\ldots,s_M$ in $[1/3,R]$ so that each point of this
interval lies within $\gamma$ of some $s_i$. Fix
$0<\theta\le\min\{\xi/8,\gamma/(MR)\}$ and put
\[
 S_i=s_iT,\qquad X_i=e^{S_i},\qquad
 m_i=q^{\lfloor a S_i/b\rfloor}.
\]
Thus $aS_i-b\le\log m_i\le aS_i$ and
$\sum_i\theta\log m_i\le\gamma T$. Apply
Proposition~\ref{prop:upper} at each $X_i$ with radius $r/(4M)$,
phase $\beta$ for $i=1$ and phase zero otherwise. Denote the
resulting densities by $\mu_i$. We may take the error at each
scale to be at most $2m_i^{-1+\xi}$ uniformly in $\beta$ for all
large $T$. Otherwise a sequence of failing scales and phases for
one of the finitely many indices would contradict the proposition.

Set
\[
 \nu_0=\rho*\mu_1*\cdots*\mu_M,\qquad
 g_h=\nu_0*\returns_h .
\]
We have $\|\nu_0\|_\infty\le\|\rho\|_\infty$. Since $\rho$ has
fixed compact support and the phase errors add, $\nu_0$ is
supported in $\phasewin(2\gamma T,P,r/2,\beta)$ for large $T$.
For $T/3\le y\le RT$ choose $i$ with $|y-S_i|\le\gamma T$.
Fix a sum $u'$ of shifts from the supports of the $\mu_j$ with
$j\ne i$. In Proposition~\ref{prop:upper} use
\[
 f(v)=b\rho(y-S_i-u'-v).
\]
Its translates by $b\ZZ$ sum to one. On its support
$|v|\le 2\gamma T+O_\rho(1)$, which is at most
$\xi\log m_i/2$ for large $T$ since $\log m_i\ge aT/3-b$.
Now $f(t-S_i+u)=b\rho(y-t-u'-u)$. Averaging over the other
shifts and dividing by $b$ gives
\begin{equation}\label{eq:averages-upper}
 0\le g_h(y)\le \frac1d+\frac2b m_i^{-1+\xi}
          \le \frac1d+C e^{-\kappa y}
      \qquad (T/3\le y\le RT,\ h\in G).
\end{equation}
Here $S_i\ge y-\gamma T\ge(1-3\gamma)y$ and
\[
 a(1-\xi)(1-3\gamma)
     \ge 1/2-\delta-(\xi+3\gamma)/2>\kappa .
\]

\smallskip
\noindent\emph{The factorial identity for the sum.}
By Lemma~\ref{lem:returns} the local weights sum to one even at
ramified primes. Thus
\[
 \returns_\Sigma=\sum_{h\in G}\returns_h
   =\sum_{p,\,n\ge1}\frac{\log p}{p^n}\delta_{n\log p},
 \qquad
 g_\Sigma=\sum_{h\in G}g_h=\nu_0*\returns_\Sigma .
\]
Put $\tau=\log 2$ and define
\[
 \lambda(v)=\frac{e^{-v}}{\tau}
       \left(\lfloor e^v\rfloor-2\lfloor e^v/2\rfloor\right).
\]
The difference of floors is the remainder of $\lfloor e^v\rfloor$
modulo two. Hence $\lambda$ vanishes for $v<0$, lies between zero
and $e^{-v}/\tau$ everywhere and equals $e^{-v}/\tau$ on $[0,\tau)$.
The substitution $v\mapsto v-\tau$ in the second term gives
\[
 \int_{-\infty}^x\lambda(v)\,dv
   =\frac1\tau\int_{x-\tau}^x e^{-v}\lfloor e^v\rfloor\,dv
     \longrightarrow 1\qquad(x\to\infty).
\]

For $x\ge1$ write $\mathcal F(x)=\log(\lfloor x\rfloor!)$.
Each multiple of $p^n$ up to $x$ contributes one $\log p$ for
that power, so
\[
 \mathcal F(x)=\sum_{p^n\le x}\left\lfloor\frac{x}{p^n}\right\rfloor
                       \log p .
\]
In the convolution at $s$, the factor $e^{-(s-n\log p)}$ cancels
the denominator $p^n$ up to the common factor $e^{-s}$. For $s\ge1$
we obtain
\[
 (\lambda*\returns_\Sigma)(s)
  =\frac{e^{-s}}{\tau}\bigl(\mathcal F(e^s)-2\mathcal F(e^s/2)\bigr)
  =1+O((1+s)e^{-s}).
\]
Indeed the integrals of $\log t$ from $1$ to $\lfloor x\rfloor$
and to $\lfloor x\rfloor+1$ bound $\mathcal F(x)$ from below and
above. Thus $\mathcal F(x)=x\log x-x+O(\log(2x))$, and the main
terms in the difference give $e^s\tau$. Convolving with $\nu_0$
and interchanging the nonnegative integrals gives, for $T\le y\le RT$,
\begin{equation}\label{eq:averages-total}
 (\lambda*g_\Sigma)(y)
    =1+O((1+y)e^{-y+2\gamma T})=1+O(e^{-\kappa y}).
\end{equation}

\smallskip
\noindent\emph{The individual deficits.}
For $x\le RT$ we have the crude bound
\[
 g_\Sigma(x)\le\|\rho\|_\infty
       \sum_{2\le n\le \exp(RT+2\gamma T)}\frac{\log n}{n}
       \ll (1+T)^2 ,
\]
since each prime power occurs once in $\returns_\Sigma$.
Write $x_+=\max(x,0)$ for real $x$. For $T\le y\le RT$ we use
\eqref{eq:averages-upper} as long as $y-v\ge T/3$ and the crude
bound thereafter. This gives
\[
 \begin{aligned}
 \int \lambda(v)\bigl(g_h(y-v)-1/d\bigr)_+\,dv
 &\ll \int_0^{y-T/3} e^{-v-\kappa(y-v)}\,dv
          +(1+T)^2e^{-y+T/3}\\
 &\ll e^{-\kappa y},
 \end{aligned}
\]
since $\kappa<1/2$ and $y\ge T$.
We now use the simultaneity in $h$. From $|x|=2x_+-x$ and
$\int\lambda=1$ we get
\[
 \begin{aligned}
 &\sum_{h\in G}\int\lambda(v)|g_h(y-v)-1/d|\,dv\\
 &\qquad=2\sum_{h\in G}\int\lambda(v)
            \bigl(g_h(y-v)-1/d\bigr)_+\,dv
             +1-(\lambda*g_\Sigma)(y)
   \ll e^{-\kappa y}.
 \end{aligned}
\]
The preceding bound controls the positive parts. For the signed
term we used \eqref{eq:averages-total}, since the common density
$\nu_0$ lets us sum the local weights before smoothing.

\smallskip
\noindent\emph{Derivative estimates for both measures.}
Choose a fixed smooth probability density $\psi$ supported on
$[0,\min\{\tau/2,r/4\}]$ and set $\nu=\psi*\nu_0$.
Since $2\gamma<\epsilon$, its support lies in
$\phasewin(\epsilon T,P,r,\beta)$ for large $T$. Differentiating
$\psi$ bounds both norms of $\nu^{(j)}$ by the corresponding
norms of $\psi^{(j)}$. Also $|\psi^{(j)}|\le C_j\lambda$ since
$\lambda$ is bounded below by a positive constant on this support.
For each $h$ the preceding integral estimate therefore gives
\[
 \left|\frac{d^j}{dy^j}
       \left((\nu*\returns_h)(y)-\frac1d\right)\right|
  =\left|\int\psi^{(j)}(v)\bigl(g_h(y-v)-1/d\bigr)\,dv\right|
  \ll_j e^{-\kappa y}.
\]

Only prime powers at least $Y=\exp(y-\epsilon T)$ contribute at
$y$. For large $T$ this excludes all ramified first returns, since
the ramified primes divide the discriminant of $K$. In $[Z,2Z]$
with $Z\ge Y$, the powers $p^n$ with $n\ge2$ have
$p\le\sqrt{2Z}$ and $n\le\log(2Z)/\tau$. Each has weight at most
$\log(2Z)/Z$ by Lemma~\ref{lem:returns}. Summing over
$Z=2^iY$, $i\ge0$, and using the sup norm of $\nu^{(j)}$ gives
\[
 \begin{aligned}
 \left|\bigl(\nu^{(j)}*(\returns_h-\returns_h^\circ)\bigr)(y)\right|
 &\ll_j \sum_{i\ge0}\frac{\log^2(2^{i+1}Y)}{\sqrt{2^iY}}\\
 &\ll_j (1+y)^2 e^{-(y-\epsilon T)/2}
 \ll_j e^{(-1/2+\epsilon)y}.
 \end{aligned}
\]
Here $y\ge T$, so the last exponential absorbs the polynomial
factor. This gives the stated bounds also for $\returns_h^\circ$.
\end{proof}

We now take finitely many translates in a unit interval. We
identify a probability density with the law it defines.

\begin{definition}[Samples]\label{def:samples}
Fix a smooth probability density $\varphi$ supported in $[0,1]$.
For $T>1$ and $\sigma>0$ set
\[
   \varphi_\sigma(v)=\sigma^{-1}\varphi(v/\sigma),\qquad
   \smoothwt_{T,\sigma}=\varphi_\sigma^{*\,\lceil T\rceil}.
\]
For a distribution $Q$ on $t>0$, a probability law $\nu$ supported
in $[-\epsilon T,\epsilon T]$, $0<\epsilon<1/10$, and a positive
integer $N$, write
\[
 \weighta(Q,a,\nu)=
       \int Q\bigl(\smoothwt_{T,\sigma}(\,\cdot-T-a/N+u)\bigr)
                 \,d\nu(u)\qquad(0\le a\le N,\ a\in\ZZ).
\]
Given a finite group $G$ of order $d$, positive locally finite
measures $Q_h$ indexed by $h\in G$ and a finite-dimensional unitary
representation $V$, define maps on its endomorphism algebra by
\[
 \samplemap_a^V=\sum_{h\in G}\weighta(Q_h,a,\nu)
                   \operatorname{Ad}V(h),\qquad
 \avgmap^V=\frac1d\sum_{h\in G}\operatorname{Ad}V(h).
\]
Here $\operatorname{Ad}U$ sends $B$ to $UBU^*$. The order on
such maps is that of complete positivity. Thus $A\le B$ means that
$B-A$ preserves positive semidefinite matrices after tensoring
with every matrix identity map.
\end{definition}

\begin{theorem}[Finite positive tests]\label{thm:positive}
Use either $Q_h=\returns_h$ for every $h$ or $Q_h=\returns_h^\circ$
for every $h$, for a finite Galois extension $K/\QQ$ as in
Definition~\ref{def:returns}. Fix
\[
 0<\epsilon<1/10,\quad 0<\sigma<\epsilon,\quad P>0,\quad
 0<r<P/6,\quad N\ge1,\ N\in\ZZ.
\]
For each sufficiently large $T$ there exists a probability law
$\nu$ on at most $d(N+1)+1$ points of
$\phasewin(\epsilon T,P,r,0)$ such that, with $E=e^{(-1/2+\epsilon)T}$,
\[
     (1-E)\avgmap^V\le\samplemap_a^V\le(1+E)\avgmap^V
\]
simultaneously for $a=0,\ldots,N$ and every $V$.
For a given $\nu$ the inequalities are equivalent to the ordinary
matrix inequalities obtained by using only the left regular
representation and applying the maps to the orthogonal projector
onto its identity vector. Equivalently
$|\weighta(Q_h,a,\nu)-1/d|\le E/d$ for every $a,h$.
\end{theorem}

The bound on the number of shifts depends only on the number of
scalar samples. In particular it is independent of the dimension
of $V$.

\begin{proof}
We first identify the scalar inequalities detected by the regular
representation. We then obtain all the samples from one smooth
density and preserve their values with a finitely supported law.

\smallskip
\noindent\emph{The scalar inequalities.}
Take $V$ to be the left regular representation with point basis
$(e_h)_{h\in G}$. Since $V(h)e_1=e_h$, Definition~\ref{def:samples}
gives
\[
 \samplemap_a^V(e_1e_1^*)
      =\sum_{h\in G}\weighta(Q_h,a,\nu)e_he_h^*,\qquad
 \avgmap^V(e_1e_1^*)=\frac1d\id .
\]
Thus the matrix inequalities on this projector say precisely that
\[
 \frac{1-E}{d}\le\weighta(Q_h,a,\nu)\le\frac{1+E}{d}
      \qquad (h\in G,\ 0\le a\le N).
\]
Complete positivity of the two differences implies these matrix
inequalities. Conversely the scalar bounds make both differences
nonnegative linear combinations of the conjugations
$\operatorname{Ad}V(h)$ for every $V$. Each conjugation remains
positive at every matrix size, since its amplification is
conjugation by $V(h)\otimes\id$.

\smallskip
\noindent\emph{One density for all samples.}
Apply Theorem~\ref{thm:averages} with $R=2$, phase zero and
$\epsilon/4$ in place of $\epsilon$. The resulting density $\mu$
is supported in $\mathcal I=\phasewin(\epsilon T,P,r,0)$.
Putting $v=t-T-a/N+u$ in the integral over $u$ and interchanging
the integrals gives
\[
 \weighta(Q_h,a,\mu)=\int \smoothwt_{T,\sigma}(v)
                (\mu*Q_h)(T+a/N+v)\,dv .
\]
The convolution power has mass one and support in
$[0,\lceil T\rceil\sigma]$. Thus the arguments of $\mu*Q_h$ lie
in $[T,2T]$ for large $T$. Uniformly in $h$ and $a$ we get
\[
 \left|\weighta(Q_h,a,\mu)-\frac1d\right|
     \le C_0 e^{(-1/2+\epsilon/4)T}\le E/d
\]
for all sufficiently large $T$.

\smallskip
\noindent\emph{Preservation of the samples by a finite law.}
Set $s=d(N+1)$ and consider
\[
 c(u)=\bigl(\weighta(Q_h,a,\delta_u)\bigr)_{h,a}\in\RR^s
       \qquad (u\in\mathcal I).
\]
These coordinates are continuous. Indeed, all tests are supported
in the common compact interval
\[
 [(1-\epsilon)T,\,(1+\epsilon)T+1+\lceil T\rceil\sigma]
       \subset (0,\infty),
\]
where the measures are finite, and the translates vary uniformly
with $u$. By uniform continuity on $\mathcal I$, the vector
$\int c(u)\,d\mu(u)$ is a limit of finite convex combinations of
the $c(u)$.

In a combination with more than $s+1$ positive weights $b_i$,
the vectors $(c(u_i),1)$ are linearly dependent. Take a nonzero
real dependence with coefficients $z_i$. Since $\sum_i z_i=0$,
some $z_i$ are positive. Replacing $b_i$ by $b_i-\vartheta z_i$ with
\[
 \vartheta=\min_{z_i>0} b_i/z_i
\]
keeps the combination and the total mass fixed, leaves all weights
nonnegative and removes at least one term. Iteration gives at most
$s+1$ terms. The set of these combinations is compact as the image
of $\mathcal I^{s+1}$ times the closed probability simplex under
the continuous averaging map. It therefore contains the limit
$\int c(u)\,d\mu(u)$. The corresponding atomic law $\nu$ preserves
every scalar sample, so the scalar inequalities give both complete
positivity bounds simultaneously for all $a$ and $V$.
\end{proof}

\section{Detection of the visible spectrum}\label{sec:22-inversion}

We use the shifts of Definition~\ref{def:shifts} and the samples of
Definition~\ref{def:samples}. For each label to the right of the
critical line we find a finite set of translates on which the
estimates must fail at every sufficiently large scale. We then apply
this criterion to the identity deck transformation.

\begin{theorem}[Inversion on a finite set of translates]\label{thm:inversion}
Let a distribution $Q$ on $t>0$ have on a tail an expansion
\[
   Q=M\,dt+\sum_{z\in Z}c_z e^{(z-1)t}\,dt+\mathcal E,
   \qquad Z\subset\strip,\quad 0\ne c_z\in\CC,\quad M\in\CC.
\]
Assume that for some $B$ and $k\in\ZZ_{\ge0}$,
\[
 \sum_{\substack{z\in Z\\|\operatorname{Im}z|\le Y}}
       (1+|c_z|)\ll(1+Y)^B,\qquad
 |\mathcal E(\psi(\cdot-S))|
       \le e^{-S/2+o(S)}\|\psi\|_{C^k}
\]
as $S\to\infty$, uniformly over smooth tests supported on
$[-2,2]$ with the maximum derivative norm through $k$.
Then $\operatorname{Re}z\le1/2$ for all $z\in Z$ if and only if
the following test holds.

For each sufficiently small $\epsilon>0$ and every
$0<\sigma<\epsilon$, $P>0$, $0<r<P/6$ and positive integer $N$,
at arbitrarily large $T$ there exist a phase $\beta$ and one
probability law $\nu$ supported in $\phasewin(\epsilon T,P,r,\beta)$
with
\[
       |\weighta(Q,a,\nu)-M|\le e^{(-1/2+\epsilon)T},
                   \qquad a=0,\ldots,N .
\]
The sequence of scales may depend on the parameters. There is no
sign condition on the $c_z$ or assumption of a rightmost label.
\end{theorem}

The law may vary with the scale. Since it is common to all the
translates at that scale, each label contributes a geometric
progression in $a$.

\begin{proof}
We compute the progressions and deduce the direct bound. For the
converse we choose the period and smoothing to retain one prescribed
label, bound the contribution of large frequencies and separate the
remaining progressions by interpolation.

\emph{The sampled expansion.}
Take $0<\epsilon<1/10$ and $0<\sigma<\epsilon$. Put $n=\lceil T\rceil$,
$\lambda_z=z-1$ and $\tau_z=\operatorname{Im}z$. For any probability
law $\nu$ on $[-\epsilon T,\epsilon T]$ write
\[
 \Phi_\sigma(\lambda)=\int_{\RR}e^{\lambda v}\varphi_\sigma(v)\,dv,
 \qquad
 \Lambda_\nu(\lambda)=\int e^{-\lambda u}\,d\nu(u).
\]
On $-1\le\operatorname{Re}\lambda\le0$ we have
$|\Phi_\sigma(\lambda)|\le1$. Fix a positive integer $\ell>B+1$.
Integration by parts $\ell$ times and then summation over dyadic
ranges of $1+|\tau_z|$ give
\[
 |\Phi_\sigma(\lambda)|\ll_{\sigma,\ell}
                      (1+|\operatorname{Im}\lambda|)^{-\ell},
 \qquad
 \sum_{z\in Z}|c_z\Phi_\sigma(\lambda_z)|<\infty .
\]

For $0\le a\le N$ and $|u|\le\epsilon T$ the translated test has
support in
\[
 [(1-\epsilon)T,(1+\epsilon)T+1+n\sigma].
\]
Thus it lies in the tail for large $T$. By convolution,
\[
 \int e^{\lambda_z t}
     \smoothwt_{T,\sigma}(t-T-a/N+u)\,dt
   =e^{\lambda_z(T+a/N-u)}\Phi_\sigma(\lambda_z)^n .
\]
The exponential has modulus at most one. A single factor
$\Phi_\sigma$ therefore makes the tested series absolutely summable
uniformly in $a,u$, so we may integrate it against $\nu$.

To estimate $\mathcal E$, use a smooth partition of unity by integer
translates of a function supported in $[-2,2]$. We obtain one by
dividing a nonnegative smooth bump supported there and positive on
$[-1,1]$ by the sum of its integer translates. Differentiating one
convolution factor gives
\[
 \|\smoothwt_{T,\sigma}^{(j)}\|_\infty
                 \le \|\varphi_\sigma^{(j)}\|_\infty
                  \qquad (0\le j\le k).
\]
The partition thus gives $O(T)$ tests with bounded $C^k$ norms,
centered at $S\ge(1-\epsilon)T-2$ with $S=O(T)$. The error bound
on these tests sums to at most $e^{(-1/2+\epsilon/2+o(1))T}$,
uniformly in $a,u$. Each translate of $\smoothwt_{T,\sigma}$ has
integral one. Averaging in $u$ now gives
\begin{equation}\label{eq:inversion-samples}
 \begin{aligned}
 \weighta(Q,a,\nu)-M
    &=\sum_{z\in Z} C_z e^{\lambda_z a/N}
        +O\bigl(e^{(-1/2+\epsilon/2+o(1))T}\bigr),\\
 C_z&=c_z e^{\lambda_z T}\Phi_\sigma(\lambda_z)^n
                         \Lambda_\nu(\lambda_z).
 \end{aligned}
\end{equation}

\emph{The direct bound.}
If $\operatorname{Re}z\le1/2$ on $Z$, then $T-u\ge(1-\epsilon)T$
gives
\[
 \sum_{z\in Z}|C_z|
    \le e^{-(1-\epsilon)T/2}\sum_{z\in Z}|c_z\Phi_\sigma(\lambda_z)|.
\]
Together with the error in \eqref{eq:inversion-samples} this gives
the required estimate for all large $T$. We may take $\beta=0$ and
$\nu=\delta_0$ for every $P,r$.

\emph{A lower bound for one coefficient.}
Conversely, assume the test holds and fix any $\rho\in Z$ with
$\operatorname{Re}\rho=1/2+\delta$, $\delta>0$. Choose $\epsilon$
small enough for the test with $\epsilon<\min(1/10,\delta/4)$.
As $\sigma$ decreases to zero, $\Phi_\sigma(\lambda_\rho)$ tends
to one. Fix $0<\sigma<\epsilon$ with
$|\Phi_\sigma(\lambda_\rho)|\ge e^{-\epsilon}$.
Take $P=2\pi/|\tau_\rho|$ if $\tau_\rho\ne0$ and $P=1$ otherwise.
Set $r=P/8$.

For every phase $\beta$ and every $u\in\phasewin(\epsilon T,P,r,\beta)$,
the angle $\tau_\rho(u-\beta)$ is within $\pi/4$ of $2\pi\ZZ$.
For any probability law supported there we get
\[
 \begin{aligned}
 |\Lambda_\nu(\lambda_\rho)|
 &\ge \operatorname{Re}\bigl(e^{i\tau_\rho\beta}
                                 \Lambda_\nu(\lambda_\rho)\bigr)\\
 &=\int e^{(1-\operatorname{Re}\rho)u}
                     \cos\bigl(\tau_\rho(u-\beta)\bigr)\,d\nu(u)
   \ge \tfrac12 e^{-\epsilon T}.
 \end{aligned}
\]
Since $n\le T+1$, this gives
\[
 |C_\rho|\ge \tfrac12 |c_\rho|e^{-\epsilon}
                        e^{(-1/2+\delta-2\epsilon)T}.
\]

\emph{Reduction to finitely many labels.}
Choose $Y>|\tau_\rho|$ so large that $|\Phi_\sigma(\lambda_z)|\le e^{-2}$
for $|\tau_z|>Y$. One factor still gives summability, and the other
$n-1$ factors give
\[
 \sum_{|\tau_z|>Y}|C_z|
   \le e^{-2(n-1)}\sum_{z\in Z}|c_z\Phi_\sigma(\lambda_z)|
   \ll_\sigma e^{-2T}.
\]
Here $|e^{\lambda_z(T-u)}|\le1$ throughout the support of $\nu$.
The growth hypothesis makes $Z_Y=\{z\in Z:|\tau_z|\le Y\}$ finite.

\emph{Isolation of the prescribed label.}
Fix a positive integer $N\ge |Z_Y|-1$ with $2\pi N>2Y$.
The numbers $\xi_z=e^{\lambda_z/N}$ for $z\in Z_Y$ are distinct.
Indeed, $\xi_z=\xi_{z'}$ implies $z-z'\in 2\pi iN\ZZ$, and
$|\tau_z-\tau_{z'}|\le 2Y$ forces $z=z'$. Write
\[
 \prod_{z\in Z_Y\setminus\{\rho\}}
       \frac{X-\xi_z}{\xi_\rho-\xi_z}
      =\sum_{a=0}^N \gamma_a X^a .
\]
The coefficients are independent of $T,\beta,\nu$. With all test
parameters now fixed, take the arbitrarily large scales and common
laws supplied by the test. Multiply \eqref{eq:inversion-samples}
by $\gamma_a$ and sum over $a$. The polynomial takes value one at
$\xi_\rho$ and zero at the other nodes. The large frequencies
contribute $O(e^{-2T})$ by the preceding bound, so
\[
 C_\rho=\sum_{a=0}^N\gamma_a\bigl(\weighta(Q,a,\nu)-M\bigr)
        +O\bigl(e^{(-1/2+\epsilon/2+o(1))T}\bigr)
        \ll e^{(-1/2+\epsilon)T}.
\]
This contradicts the lower bound since $\delta-2\epsilon>\epsilon$.
\end{proof}

For a finite Galois extension $K/\QQ$ we retain $G,d$ and the
measures $\returns_h,\returns_h^\circ$ of Definition~\ref{def:returns}.

\begin{corollary}[Detection on the identity entry]\label{cor:detect}
For a fixed finite Galois extension $K/\QQ$, use the cohomology
of Definition~\ref{def:scheme} on $\Spec\integers_K$.
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every label in $\Img^1(\Spec\integers_K)$ has weight one.
\item The test in Theorem~\ref{thm:inversion} holds with $M=1/d$
and $Q=\returns_1^\circ$.
\item The same test holds with $Q=\returns_1$.
\end{enumerate}
Each of the complete positivity tests of Theorem~\ref{thm:positive}
implies these conditions. The scalar test in \textup{(ii)} uses
only the unramified rational primes that split completely in $K$.
\end{corollary}

The signed trace at the identity detects every label of the image,
even when the degree-two summand contributes to the trace.

\begin{proof}
We prove the equivalence by identifying the labels in both expansions.
We then deduce the scalar estimates from the map inequalities.

\emph{The common spectrum.}
By naturality of $\alpha$ the comparison in Definition~\ref{def:scheme}
factors as
\[
 \Comp(f_{K!}\unit)\longrightarrow\Comp(\numobj_K)
              \xrightarrow{\alpha_{\numobj_K}}\Ord(\numobj_K),
\]
where the first arrow changes supports. By Theorem~\ref{thm:tables}
the second arrow vanishes off $\stripodd(\embfun_K)$, which is
supported in $\strip$ by Definition~\ref{def:strip}. Put
\[
 Z_K=\{z\in\strip:\deckchar_z(1)\ne0\}.
\]
A nonzero signed trace requires an occupied block on
$\Comp(\numobj_K)$. Thus Theorem~\ref{thm:visibility} identifies
$Z_K$ with the labels of $\Img^1(\Spec\integers_K)$ and gives
$\deckchar_{1-z}(1)=\deckchar_z(1)$.

\emph{Equivalence with purity.}
At $h=1$ the two expansions of Theorem~\ref{thm:visibility} have
$M=1/d$ and $c_z=-\deckchar_z(1)/d$ for $z\in Z_K$. Its polynomial
bound applies to the sum of $1+|c_z|$. On translates of $[-2,2]$
by $S$ the errors for $\returns_1$ and $\returns_1^\circ$ are
bounded in the test sup norm by $O_K(e^{-S})$ and
$O_K((1+S)^2e^{-S/2})$, respectively. Thus
Theorem~\ref{thm:inversion} applies with $k=0$ to both measures.
Each of \textup{(ii)} and \textup{(iii)} is equivalent to
$\operatorname{Re}z\le1/2$ on $Z_K$. Applying the bound at $1-z$
gives the reverse inequality. Thus the bound is equivalent to
$\wt(z)=2\operatorname{Re}z=1$ throughout $Z_K$, which is
\textup{(i)}. Lemma~\ref{lem:returns}
identifies the primes in \textup{(ii)} as precisely the completely
split unramified primes.

\emph{The identity entry.}
For $Q=\returns_1^\circ$ or $Q=\returns_1$, the scalar
form of the corresponding inequalities in Theorem~\ref{thm:positive}
gives at $h=1$
\[
 |\weighta(Q,a,\nu)-1/d|\le e^{(-1/2+\epsilon)T}/d,
                 \qquad a=0,\ldots,N .
\]
At each sufficiently large $T$ one law with phase zero works for
every $a$. Since $d\ge1$, this supplies the corresponding test.
\end{proof}

\section{Purity and the critical line}\label{sec:23-purity}

We retain the realizations of Definition~\ref{def:realizations} and
the support map of Definition~\ref{def:scheme}. We first compare
the width of a strip containing the Dedekind zeros with the error
in the two weight bounds. We then use the finite correspondences
to prove purity. The distinction between a signed multiplicity and
the dimension of the comparison image will enter both arguments.

\begin{theorem}[Weights and the Dedekind divisor]\label{thm:bounds}
For the pair of Definition~\ref{def:realizations} and any real
$\delta\ge0$, the following are equivalent. The bounds in all
cohomological degrees refer to all occupied labels, with the
filtration of Definition~\ref{def:weights}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every number field $F$, each zero $\rho\in\strip$ of
$\zeta_F$ satisfies $|2\operatorname{Re}\rho-1|\le\delta$.
\item For every integer $b$, on motives $M\in\Mot(\baseS)$ of
Chow weights $\le b$, degree $i$ of $\Comp(M)$ has weights
$\le i+b+\delta$.
\item For every integer $b$, on motives $M\in\Mot(\baseS)$ of
Chow weights $\ge b$, degree $i$ of $\Ord(M)$ has weights
$\ge i+b-\delta$.
\item For every arithmetic scheme $X$, $H^i(\Comp_X)$ has
weights $\le i+\delta$.
\item For every regular arithmetic scheme $X$, $H^i(\Ord_X)$
has weights $\ge i-\delta$.
\item For every regular arithmetic scheme $X$, $\Img^i(X)$
has weights in $[i-\delta,i+\delta]$.
\end{enumerate}
Each of the last three conditions may also be tested just on
$\Spec\integers_F$ for all number fields $F$.
\end{theorem}

The pairing on the degree-one image of a number ring exchanges
$z$ with $1-z$. This is why a one-sided bound on number rings
can control both supports on motives.

\begin{proof}
We pass from \textup{(i)} to the ordinary bound, use duality to
obtain the compact bound, and recover \textup{(i)} from each of the
three tests on number rings.

\smallskip
\noindent\emph{The ordinary lower bound.}
Assume \textup{(i)} and let $M$ have Chow weights $\ge b$.
Then $\gen M$ has Chow weights $\ge b$ by
Proposition~\ref{prop:chow}, since generic restriction takes the
regular projective generators into $\Heart$ and preserves shifts,
extensions and retracts. The pullback defining $\ordbase$ gives a
triangle
\[
  \fib(\arch\to\Tatevec)(\gen M)
       \longrightarrow \ordbase(M)\longrightarrow \finfun(M).
\]
In degree $i$ the first term has weights $\ge i+b+1$ by
Proposition~\ref{prop:infinity} and the last has weights $\ge i+b$
by Theorem~\ref{thm:finite}. At a label of weight less than $i+b$
both groups vanish, so the middle group vanishes as well.

For a permutation module $U$, choose a finite Galois extension
$K/\QQ$ through whose group it factors. By
Theorem~\ref{thm:strip}\textup{(iii)}, each label of $\stripodd(U)$
is a zero of $\zeta_K$ in $\strip$. Its weight is at least $1-\delta$
in degree one. The other ordinary prescription
$\stripeven^\stripdual(U)$ is concentrated in degree zero and its
labels have positive weight. Thus both prescriptions satisfy the
lower bound $i-\delta$ in degree $i$ on permutations. By
Proposition~\ref{prop:generic-strip} their extensions on $\gen M$
satisfy the bound $i+b-\delta$. Together with the bound for
$\ordbase$ this proves \textup{(iii)}.

\smallskip
\noindent\emph{Duality and the scheme bounds.}
For a motive $N$ of Chow weights $\le b$, the motive
$\VD_\baseS N$ has weights $\ge -b$ by Proposition~\ref{prop:chow}.
The values are finite by Theorem~\ref{thm:realizations}, so
Definitions~\ref{def:values} and~\ref{def:realizations} give
\[
 H^i(\Comp(N))_z
   \simeq H^{2-i}(\Ord(\VD_\baseS N))_{1-z}^{\vee}.
\]
At an occupied label, \textup{(iii)} gives
\[
  2-\wt(z)=\wt(1-z)\ge 2-i-b-\delta.
\]
This proves \textup{(ii)}, and biduality gives the reverse
implication. For $f:X\to\baseS$, Proposition~\ref{prop:chow}
gives the upper bound zero on $f_!\unit_X$ and, for regular $X$,
the lower bound zero on $f_*\unit_X$. Hence \textup{(ii)} gives
\textup{(iv)} and \textup{(iii)} gives \textup{(v)}.
At each label the image of the support map in
Definition~\ref{def:scheme} is a quotient of the compact group and
a subspace of the ordinary group. The two bounds therefore give
\textup{(vi)}.

\smallskip
\noindent\emph{Recovery on number rings.}
The map $f_F$ is finite, so both direct images of the unit are
$\numobj_F$. The self-dual permutation module $\embfun_F$ is induced
from the trivial character of the stabilizer of an embedding.
Thus $\Lart(\embfun_F^\vee,s)=\zeta_F(s)$ by
Theorem~\ref{thm:artin} \cite[Lemma~2.2(b),(c)]{hu2021}.
In the strip the compact terms are in
degrees one and two, and comparison identifies the entire first
term with the degree-one image. The signed multiplicity formula
of Theorem~\ref{thm:tables} reads
\begin{equation}\label{eq:purity-order}
 \ord_z\zeta_F
  =\dim\Img^1(\Spec\integers_F)_z
     -\dim H^2(\Comp_{\Spec\integers_F})_z
       \qquad(z\in\strip).
\end{equation}
At a zero $\rho$ the left side is positive. Hence $\rho$ occurs
in the image $\stripodd(\embfun_F)$, and the perfect pairing of
Theorem~\ref{thm:strip}\textup{(i)} places $1-\rho$ in the same
image. Both labels occur in degree one on both supports.
Condition \textup{(iv)} on number rings bounds their weights above
by $1+\delta$, and \textup{(v)} bounds them below by $1-\delta$.
Either bound suffices since $\wt(\rho)+\wt(1-\rho)=2$. Condition
\textup{(vi)} gives both bounds directly. Thus each restricted
test implies \textup{(i)}, which proves all the equivalences.
\end{proof}

\subsection*{Purity from the identity entry}

\begin{theorem}[Purity from the finite correspondences]\label{thm:purity}
With the arithmetic input of Theorems~\ref{thm:comparison-input}
and~\ref{thm:tensor-bounds}, all six assertions of
Theorem~\ref{thm:bounds} hold with $\delta=0$. In particular
\[
             \wt(z)=i\quad\text{on }\Img^i(X)_z
                   \quad(X\ \text{regular}).
\]
On $\Spec\integers_F$, $F$ any number field, one has
\[
 \regdet(\Comp_{\Spec\integers_F},s)=\zeta_F(s),\qquad
 \ord_z\zeta_F=\dim\Img^1(\Spec\integers_F)_z
              -\dim H^2(\Comp_{\Spec\integers_F})_z
                 \quad(z\in\strip).
\]
Every occupied strip label for either support, including each
term of the correction before cancellation, has real part $1/2$.
Consequently every zero of $\zeta_F$ in $\strip$ has real part
$1/2$.
\end{theorem}

The finite tests use OpenAI's arithmetic tensor method through
Theorems~\ref{thm:comparison-input} and~\ref{thm:tensor-bounds}
\cite[Theorem~4.2, Lemmas~4.3--4.4 and Theorems~5.5--5.6]{openai2026b}.
This deduction uses no prior estimate on zero locations.
We have not established an intrinsic derivation of purity from
the cohomological operations alone.

\begin{proof}
We first detect the image on a Galois cover and then use visibility
to locate the terms on every number ring below it.

\smallskip
\noindent\emph{The Galois image.}
Fix a finite Galois extension $K/\QQ$ of degree $d$. Use the
unramified first returns in Theorem~\ref{thm:positive}. Fix any
parameters allowed there. For each sufficiently large $T$ there
is a single probability law $\nu$ on at most $d(N+1)+1$ points of
$\phasewin(\epsilon T,P,r,0)$ such that
\[
  \left|\weighta(\returns_1^\circ,a,\nu)-\frac1d\right|
     \le \frac{e^{(-1/2+\epsilon)T}}{d}
       \qquad(0\le a\le N,\ a\in\ZZ).
\]
This identity entry controls all $N+1$ translates with phase zero.
Since $1/d\le1$, it suffices for
Corollary~\ref{cor:detect}\textup{(ii)}, so every label in
$\Img^1(\Spec\integers_K)$ has weight one.

\smallskip
\noindent\emph{The terms before cancellation.}
Let $F$ be any number field and choose $K$ as above containing $F$.
The representation $\embfun_F$ factors through $\Gal(K/\QQ)$.
By Theorem~\ref{thm:visibility}, a strip label on either support
for this representation occurs in $\Img^1(\Spec\integers_K)$.
This applies also to the compact degree-two and ordinary degree-zero
summands of Theorem~\ref{thm:tables}, even if their contributions
cancel in the respective signed multiplicities. Thus every such
label has real part $1/2$.

Theorem~\ref{thm:determinant} gives the stated compact determinant.
By \eqref{eq:purity-order} every strip zero contributes to the
degree-one image for $F$, so it lies on the critical line.
This proves Theorem~\ref{thm:bounds}\textup{(i)} with $\delta=0$.
The other five assertions follow by that theorem, with
\textup{(vi)} giving the equality on regular schemes.
\end{proof}

\subsection*{An alternative input on zero locations}

We use the following result of OpenAI
\cite[Theorem~1.1 and Corollary~1.2]{openai2026b} only for the
next corollary.

\begin{theorem}[OpenAI]\label{thm:external-erh}
For every number field $F$ the divisor of $\zeta_F$ in $\strip$
is supported on $\operatorname{Re}s=1/2$. On the same strip the
zeros of every finite-order Hecke $L$-function over $F$ and the
zeros and possible poles of every finite-image Artin $L$-function
over $F$ have real part $1/2$.
\end{theorem}

Only the assertion about $\zeta_F$ is needed, even for the weights
of summands cut out by Artin characters.

\begin{corollary}[Purity by importing ERH]\label{cor:import}
Assume just the Dedekind assertion of
Theorem~\ref{thm:external-erh} as the input on zero locations.
For the construction of Sections~\ref{sec:03-motives}
through~\ref{sec:14-operations} the five weight assertions of
Theorem~\ref{thm:bounds} follow with $\delta=0$, without using the
finite tests of Sections~\ref{sec:20-tensors}
through~\ref{sec:22-inversion}.
\end{corollary}

Here the input on the zeros supplies exactly the bound that the
finite correspondences established for the same realizations.

\begin{proof}
The Dedekind assertion of Theorem~\ref{thm:external-erh} is
condition \textup{(i)} of Theorem~\ref{thm:bounds} at $\delta=0$.
Its implication to \textup{(ii)}--\textup{(vi)} uses only the
realizations and their calculation on number rings.
\end{proof}

\subsection*{The multiplicity in degree one}

The location of the strip labels leaves open the size of the even
terms in \eqref{eq:purity-order}. We now identify what their
vanishing would mean. The argument uses no bound on zero locations.

\begin{proposition}[The even terms]\label{prop:artin}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every nontrivial irreducible Artin $L$-function over $\QQ$
is entire.
\item On all number rings the strip cohomology for both supports
is concentrated in degree one.
\item On all number rings and for every $z\in\strip$,
$\dim\Img^1(\Spec\integers_F)_z=\ord_z\zeta_F$.
\end{enumerate}
For a fixed finite-image $U$, the only possible additional terms
in $\strip$ for $\compval(U)$ and $\ordbare(U)$ are in degrees
two and zero respectively. They vanish exactly when the nontrivial
irreducibles of $U^\vee$ have entire Artin $L$-functions.
\end{proposition}

The issue is holomorphy for each constituent separately. If one
constituent of a permutation module had a pole in the strip,
zeros of other constituents would cancel it in the product.

\begin{proof}
We determine the vanishing criterion for one representation and
then apply it to the regular representations of finite quotients.

\smallskip
\noindent\emph{The criterion for a fixed representation.}
By Definition~\ref{def:tables}, the only terms besides $\stripodd$
in the strip are $\stripeven$ in compact degree two and
$\stripeven^\stripdual$ in ordinary degree zero. Choose a finite
Galois quotient $G$ through which $U$ factors. In the notation
of Definition~\ref{def:strip}, Proposition~\ref{prop:lengths} and
Theorem~\ref{thm:strip}\textup{(ii)} give the common dimension of
the two even terms at $z\in\strip$ as
\[
    2\sum_{\chi\in\Irr G}\dim L_\chi(U)\,\polcorr_\chi(z).
\]
Here $\dim L_\chi(U)$ is the multiplicity of $\chi$ in $U^\vee$.
By the same theorem the terms vanish identically if and only if
each of these constituents has holomorphic Artin function in
$\strip$. This is also the equality condition in the single test
of Proposition~\ref{prop:short}.

The Artin function of the trivial constituent is holomorphic in
$\strip$ by Theorem~\ref{thm:artin} \cite[Lemma~2.2(a)]{hu2021}.
For a nontrivial irreducible $\chi$,
$h_\chi=0$ in Definition~\ref{def:completion}, so
\[
   \Lart(\chi,s)=A_\chi^{-s/2}\Gamma_\infty(\chi,s)^{-1}
                   X_{\QQ}(\chi,s).
\]
By Lemma~\ref{lem:growth}, $X_{\QQ}(\chi,s)$ has no poles outside
$\strip$. The reciprocal gamma factors are entire. Thus any pole
of $\Lart(\chi,s)$ must lie in $\strip$, proving the assertion
for $U$.

\smallskip
\noindent\emph{Detection of every irreducible.}
Taking $U=\embfun_F\otimes\kk$ and using Theorem~\ref{thm:tables}
shows that \textup{(i)} implies \textup{(ii)}. Conversely, every
irreducible of finite image occurs in the dual of the regular
representation of a finite Galois quotient, obtained this way
by taking $F$ Galois. Thus \textup{(ii)} implies \textup{(i)}.
By \eqref{eq:purity-order}, \textup{(iii)} says exactly that the
compact degree-two term vanishes on the strip for every $F$.
Equality of the two even dimensions makes this equivalent to
\textup{(ii)}.
\end{proof}

\subsection*{Finite schemes and normalization}

\begin{proposition}[The correction under normalization]\label{prop:normalization}
Let $X$ be finite over $\baseS$ and $\pi:X'\to X$ the
normalization of its reduction followed by the inclusion. Put
\[
 D_p=\coker(\kk^{X(\overline{\FF}_p)}\to
                   \kk^{X'(\overline{\FF}_p)}),\qquad
 W=\bigoplus_p W_p(D_p)
\]
using the periodic degree-zero spaces of
Lemma~\ref{lem:finite-schemes} over $\kk$. Only finitely many
primes contribute. The cofiber of pullback is $W$ for both supports,
and comparison induces the identity on these cofibers. Map the
constants on the horizontal components of $X'$ to $W$ by
restriction and passage to the quotient at label zero. With $L$
the cokernel of this map, there is a blockwise isomorphism of
graded spaces
\[
       \Img^*(X)\simeq\Img^*(X')\oplus L[-1].
\]
The compact determinant satisfies
\[
  \regdet(\Comp_X,s)=\regdet(\Comp_{X'},s)
                \prod_p\det(1-p^{-s}\frobg_p\mid D_p).
\]
In particular $\Img^i(X)$ is pure of weight $i$ for every $i$ if
and only if $\pi$ is bijective on all geometric fibers. This is
also equivalent to the lower bound $i$ on $H^i(\Ord_X)$ for every $i$.

For $X=\Spec(\ZZ[\sqrt{-1}]\otimes_{\ZZ}\ZZ[\sqrt{-1}])$ the
space $D_2$ is one-dimensional with trivial Frobenius. The image
in degree one has weight-zero lines at $2\pi\sqrt{-1}\,m/\log 2$
for all nonzero $m\in\ZZ$.
\end{proposition}

Each extra geometric point above a singular fiber contributes to a
periodic space. The horizontal constants can remove classes only
at label zero.

\begin{proof}
We compute the cofiber on the exceptional fibers, determine its
connecting maps for the two supports, and use the resulting lists
to read off the determinant and weights.

\smallskip
\noindent\emph{The cofiber on the exceptional fibers.}
We may pass to the reduction by Theorem~\ref{thm:supports}.
Each vertical irreducible component is a closed point disjoint
from the other components, since otherwise it would be contained
in one of them. It is an isolated finite field component and
normalization leaves it fixed. Each horizontal component has
coordinate ring an order in a number field, since it is a finite
torsion-free $\ZZ$-algebra that becomes a field over $\QQ$.
Its integral closure is the ring of integers by transitivity of
integrality over $\ZZ$. This ring lies in the lattice dual to the
order under the field trace, since traces of integral elements
are integral. Consequently $X'$ is a finite disjoint union of
number rings and the isolated components. The inclusion of the
reduced ring in its normalization becomes an isomorphism over
$\QQ$, so its cokernel is a finite abelian group. Only finitely
many primes are exceptional.

The map is surjective on geometric points. Indeed, after localization
at any point of the reduced scheme the normalization is a nonzero
finite module. Its residue fiber is nonzero, since otherwise a
matrix of relations on generators congruent to the identity modulo
the maximal ideal would be invertible. A residue field of that fiber
embeds in the chosen algebraic closure of the residue field below.

Let $Z$ be the union of the exceptional fibers of $X$ and
$Z'=\pi^{-1}(Z)$. The proper modification square of
Theorem~\ref{thm:supports} identifies the cofiber of pullback
from $X$ to $X'$ with that from $Z$ to $Z'$ for each support.
These identifications respect comparison, since all the maps are
proper and both pullbacks come from the same motivic arrows by
Proposition~\ref{prop:motivic} and Definition~\ref{def:scheme}.
By Proposition~\ref{prop:extension-support} and
Theorem~\ref{thm:vertical}, the pullback from $Z$ to $Z'$ over $p$
is the suspension of pullback on functions on the reduced geometric
point sets, with identity comparison. The map of functions is
injective by surjectivity on points. Frobenius has finite order,
so taking its $p^z$-eigenspace is exact. Thus the cofiber is
$W_p(D_p)$ over $p$ in the notation of
Lemma~\ref{lem:finite-schemes}. Summing gives $W$ with identity
comparison.

\smallskip
\noindent\emph{The image of the connecting map.}
The map from the cohomology of $X'$ to $W$ is restriction to $Z'$
followed by passage to the quotient. It is zero on the isolated
components. On the number rings it is zero for compact supports
and is precisely the stated map of constants for ordinary supports,
by Theorem~\ref{thm:tables}. Since $W$ is in degree zero, we obtain
a commutative diagram with exact rows
\[
 \begin{array}{ccccccccc}
 0&\to&W&\to&H^1(\Comp_X)&\to&H^1(\Comp_{X'})&\to&0\\
  &&\downarrow&&\downarrow&&\downarrow\\
 0&\to&L&\to&H^1(\Ord_X)&\to&H^1(\Ord_{X'})&\to&0 .
 \end{array}
\]
The left arrow is the quotient because comparison on $W$ is the
identity. Thus the image in the middle maps onto the image on the
right with kernel $L$. These two contributions have disjoint
labels. Indeed the labels of $L$ have real part zero, whereas
$\Img^1(X')$ is supported in $\strip$ by Theorem~\ref{thm:tables} and the
degree-zero calculation on finite fields. In degree zero compact
pullback is an isomorphism and ordinary pullback is injective,
so the images agree there. For $i\ne 0,1$ both pullbacks are
isomorphisms. This proves the asserted blockwise description.

\smallskip
\noindent\emph{The determinant and the weight criterion.}
The normalized compact lists admit degreewise regularization by
Theorem~\ref{thm:determinant} on number rings and
Lemma~\ref{lem:progressions} on finite fields. The upper row adds
the multiplicities of $W$ in degree one, with exponent $+1$ in
the determinant. The spectral sums add in their half-plane of
absolute convergence and hence by continuation. By
Lemma~\ref{lem:progressions} the added factor for $p$ is
$\det(1-p^{-s}\frobg_p\mid D_p)$, giving the formula with
meromorphic cancellation.

If every $D_p$ vanishes, pullback identifies the two supports
and comparison with those on the regular scheme $X'$, where
Theorem~\ref{thm:purity} gives both bounds. If $D_p\ne0$, take an
eigenvalue $\lambda$ of $\frobg_p$ there. It is a root of unity.
Infinitely many nonzero $z$ on the imaginary axis satisfy
$p^z=\lambda$. At each such $z$ the corresponding classes survive
in $L$, hence in $\Img^1(X)$ and $H^1(\Ord_X)$. Their weight zero
violates both assertions. By surjectivity on geometric points,
vanishing of all $D_p$ is precisely bijectivity on the geometric
fibers, the generic fiber already being unchanged on points.

\smallskip
\noindent\emph{The fiber at $2$ for the Gaussian integers.}
The two embeddings of $\QQ(\sqrt{-1})$ split the generic tensor
product into two copies of that field. Thus $X'$ consists of two
copies of $\Spec\ZZ[\sqrt{-1}]$. Modulo $2$ the polynomial
$x^2+1$ is $(x+1)^2$, so $X$ has one geometric point there and
$X'$ has two, both fixed by Frobenius. The quotient of $\kk^2$
by the diagonal is the trivial line $D_2$. Its periods
$2\pi\sqrt{-1}\,m/\log 2$ for $m\ne0$ all survive in $L$.
\end{proof}

\subsection*{The role of visibility}

\begin{proposition}[The need for detection]\label{prop:ambiguity}
Fix a quadratic number field $L$, its nontrivial character
$\chi_L$ of $\Gabs$, and a finitely supported function $r:\strip\to\ZZ_{\ge0}$
with $r(z)=r(1-z)$. On permutation modules $U$ write
\[
 R_z(U)=((U\otimes_{\QQ}\kk)\otimes\chi_L)^{\Gabs}
                               \otimes\kk^{r(z)} .
\]
There is a modification of the strip functors in
Definition~\ref{def:realizations}, with the same integral labels
and closed realizations, for which the ordinary functor is still
exact and lax symmetric monoidal, with the transpose action and
comparison properties of
Theorems~\ref{thm:realizations} and~\ref{thm:comparison}.
On number rings it adds two copies of $R_z(\embfun_F)$ to the
degree-one image and to degree one on both supports. It adds two
further copies to compact degree two and ordinary degree zero.
The alternating determinants and all inserted alternating traces
in Theorem~\ref{thm:determinant} are unchanged.

For $L\subseteq F$ the dimension of $R_z(\embfun_F)$ is $r(z)$,
and otherwise it is zero. In particular the modified image can have
a label off the critical line on a regular number ring, even while
the values on any prescribed finite list of number rings are kept
fixed by a suitable choice of $L$.
\end{proposition}

By Theorem~\ref{thm:visibility}, each occupied strip label through
a Galois cover contributes a nonzero signed character on that cover.
The following modification preserves every signed character while
allowing new labels with zero signed character.

\begin{proof}
We pair a new degree-one summand with its reflected dual, verify
linearity of the enlarged comparison, and cancel the additions
in the signed formulas by shifting a copy of the pair.

\smallskip
\noindent\emph{The two strip prescriptions.}
Put the family $R=(R_z)_z$ in degree zero with $u=0$, extending
by zero off $\strip$. Use the same formula over $\kk$ for complex
representations, omitting scalar extension. This gives an additive
functor on all intertwiners. On $R_z(U)$ and $R_{1-z}(U^\vee)$
use evaluation on the representation, $\chi_L\otimes\chi_L\simeq\kk$
on the character lines and the coordinate pairing on the last
factors. The pairing is perfect since $r(z)=r(1-z)$ and averaging
over a common finite quotient projects onto the invariants
on both sides by mutually transposed projectors.

With the duality of Definition~\ref{def:strip} set
\[
  P=R[-1],\qquad J=P\oplus P^\stripdual,\qquad
  \widetilde{\stripodd}=\stripodd\oplus J,\qquad
  \widetilde{\stripeven}=\stripeven\oplus J[-1].
\]
Thus $P^\stripdual\simeq P$ and $J$ consists of two copies in
degree one. Pair the two summands of $J$ by evaluation, with
each summand isotropic and with the cochain symmetry in the
reverse order. This gives a perfect graded symmetric pairing
into $\dualline$, natural with transpose. In the two coordinates
it uses the alternating form, also at $z=1/2$. Take the orthogonal
sum with the old pairing. The reflected dual of the addition
$J[-1]$ is $J[1]$.

\smallskip
\noindent\emph{Extension and duality.}
Put $B=\Tatevec\gen$, $E=P_g\gen$ and $\mathcal J=J_g\gen$.
Propositions~\ref{prop:generic-strip} and~\ref{prop:motivic}
identify $\mathcal J$ with $E\oplus E^\#$. Use the $B$-action by
tensor insertion on $E$ and its transpose on $E^\#$ as in
Lemma~\ref{lem:transpose}. This gives the insertion rule also in
the reflected presentation. Indeed, on the graded Artin parts of
Definition~\ref{def:generic-strip}, insertion of an invariant
vector $a$ sends $x$ to $a\otimes x$. A dual test $\ell$ evaluates
this tensor as $\ell(a\otimes x)$. Thus the adjoint operation is
contraction of $\ell$ with $a$, exactly the map used in
Lemma~\ref{lem:transpose}. The two character lines pair to the
trivial line and the Tate twists cancel in opposite weights.
The identity holds for any string of inserted vectors by tensor
associativity and passes to total complexes with the cochain signs.
The exchange
\[
 t_{\mathcal J}:\mathcal J^\#=E^\#\oplus E^{\#\#}
                 \xrightarrow{\sim} E\oplus E^\#=\mathcal J
\]
uses biduality on $E$. It is a self-adjoint $B$-module equivalence
by Lemma~\ref{lem:transpose}.

In Definition~\ref{def:realizations} we thus obtain
\[
   \widetilde{\Ord}=\Ord\oplus\mathcal J\oplus\mathcal J[1],
   \qquad
   \widetilde{\Comp}=\widetilde{\Ord}^{\#}
          \simeq\Comp\oplus\mathcal J\oplus\mathcal J[-1].
\]
The old and new ordinary strip summands form a single square-zero
ideal with action through $\ordbase\to B$. These are coherent
products by Proposition~\ref{prop:exact-day}. In each arity use
the product of $\ordbase$ on its own inputs, its module action
for one strip input and zero for two or more. Substitution uses
the module laws in the first two cases and vanishes in the last.
Exactness, finiteness and the multiplicative Tate translations
follow from Theorem~\ref{thm:realizations} and
Proposition~\ref{prop:generic-strip}. The additions vanish on
closed motives and have labels $z+n$ with $z\in\strip$ and
$n\in\ZZ$. Hence the closed realizations and the restrictions
to integral labels are unchanged.

\smallskip
\noindent\emph{Linearity of comparison.}
Write $D$ for the sum of the enlarged ordinary strip functors
on the generic point. Projection off $D\gen$ gives a cartesian
square of algebras
\[
 \begin{array}{ccc}
   \widetilde{\Ord}&\longrightarrow&\hord\gen\oplus D\gen\\
   \downarrow &&\downarrow\\
   \ordbase&\longrightarrow&\hord\gen .
 \end{array}
\]
Indeed the action factors through $\hord\gen\to B$ and the top
arrow is the identity on the ideal. Thus its fiber is $\locfun$
with action through $\ordbase$, also as a
$\widetilde{\Ord}$-module. This gives the modified triangle of
Theorem~\ref{thm:realizations}. Together with the odd summand
inclusion it gives a module map
\[
  \widetilde v:\locfun\oplus\stripodd_g\gen\oplus\mathcal J
                 \longrightarrow\widetilde{\Ord}.
\]
On the first summand $t_{\rm loc}$ is linear by
Lemma~\ref{lem:closed-action}. On the old odd summand let
$p_Z:\Ord\to\stripodd_g\gen$ be the projection. It is linear
over $\ordbase$ via the inclusion $\ordbase\to\Ord$.
Restricting Theorem~\ref{thm:comparison} along this inclusion
and using Lemma~\ref{lem:transpose} shows that
$t_Z=p_Z\alpha p_Z^\#$ is $\ordbase$-linear. Thus both maps are
linear over $\widetilde{\Ord}$ via its projection to $\ordbase$.
Together with $t_{\mathcal J}$ and transposition of $\widetilde v$
this proves that
\[
   \widetilde\alpha=
     \widetilde v(t_{\rm loc}\oplus t_Z\oplus t_{\mathcal J})
                   \widetilde v^\#
\]
is a self-adjoint map of $\widetilde{\Ord}$-modules for the
transpose action on $\widetilde{\Comp}$. It is the old comparison
on $\Comp$, invertible on the added odd term and zero on the
added even term. Thus the cofiber acquires precisely
$\mathcal J[1]\oplus(\mathcal J[1])^\#[1]$, as required by
the formula for the unpaired term.

The product $x y=\widetilde\alpha(x)\cdot y$ on compact inputs
is associative and makes $\widetilde\alpha$ multiplicative by
linearity. For symmetry, pair this product on motives $M,N$
against an ordinary input on $\VD_\baseS(M\otimes N)$.
By transposition the pairing evaluates $y$ against the contraction
of $\widetilde\alpha(x)$ times that input. By linearity the
contracted term is $\widetilde\alpha$ applied to the contraction
of the ordinary input acting on $x$. Self-adjointness moves
$\widetilde\alpha$ to $y$, giving the pairing of the reversed
product with the same test. The two contractions are adjoint to
the same motivic evaluation after exchanging $M,N$. These are
identities up to natural homotopy with the cochain symmetry,
so biduality gives the required symmetry of the product.
The trace is dual to the unchanged unit, and the action and
comparison respect translations by the Tate units.

\smallskip
\noindent\emph{The unsigned and signed multiplicities.}
On $\numobj_F$ the generic input is $\embfun_F$ as in
Theorem~\ref{thm:tables}. Thus the new odd term contributes
$R_z(\embfun_F)^{\oplus 2}$ to both supports and to the image.
The new even terms give the same pair in compact degree two and
ordinary degree zero. These descriptions
commute with all equivariant matrices. Removing finite places
leaves the additions unchanged since they factor through generic
restriction and the excised motives have zero generic restriction.
Thus the same calculation holds on the lists of
Theorem~\ref{thm:determinant}, including their complex summands.
On each support the new odd and even blocks have identical labels
and endomorphisms and opposite signs. They cancel in the spectral
sums before differentiation, also in the reflected convention,
and in every inserted alternating trace. The additions are finite,
so degreewise regularization is preserved.

Evaluation at an embedding of $F$ identifies
$(\embfun_F\otimes\kk\otimes\chi_L)^{\Gabs}$ with the fixed space
of $\chi_L$ under the stabilizer of that embedding. This has
dimension one exactly when the embedded field contains $L$, a
condition independent of the embedding since $L/\QQ$ is Galois.
This proves the dimension formula. The compositum of the Galois
closures of any finite list of fields has only finitely many
quadratic subfields. The fields $\QQ(\sqrt p)$ for distinct primes
$p$ are distinct, so we can choose $L$ outside that list of
subfields. For this $L$ choose a real $z$ with $1/2<z<1$ such
that neither $z$ nor $1-z$ is occupied on $\numobj_L$ in the
original pair, using local finiteness. Taking $r$ equal to one
at these two labels and zero elsewhere adds both to the image
on $\Spec\integers_L$ while fixing the prescribed number rings.
\end{proof}

\section{Cycle classes and the cohomology theorem}\label{sec:24-cycles}

We return to the comparison $\alpha$ of Definition~\ref{def:realizations}
and the coefficients of Theorem~\ref{thm:coefficients}. We construct
cycle classes and compute the action and trace of Chow correspondences
on smooth proper schemes. For smooth projective schemes over $\baseS$
we prove a generic restriction property. We then assemble the
cohomology theorem for the same realizations.

\begin{definition}[Dimension of a cycle]\label{def:cycle-index}
Let $B=\baseS$ or $B=\Spec\FF_q$ for a prime power $q$.
For a separated morphism $a:X\to B$ of finite type put
\[
   \dim_B(t)=\operatorname{trdeg}_{\kappa(a(t))}\kappa(t)
                      -\operatorname{codim}_B\overline{\{a(t)\}},
   \qquad t\in X.
\]
Write $\mathrm{CH}_{\dim_B=n}(X)$ for the rational Chow group
of cycles whose generic points have $\dim_B=n$, and
$\mathrm{CH}^r(X)$ for the rational Chow group in codimension $r$.
For $n\in\ZZ$ put $Q_{a,n}=a^!\unit_B\Tt{-n}$. We use the same
notation for its image under $\markfun_X$.
\end{definition}

A closed prime has dimension $-1$ over $\baseS$. We use the
Borel--Moore description of Chow groups with this indexing
\cite[Example~3.1.6, (3.1.6.b), Proposition~3.1.7, Remark~3.1.8(3)
and Corollary~3.1.9]{bondarko2016}.

\begin{theorem}[Bondarko and D\'eglise]\label{thm:bm-chow}
Let $a:X\to B$ be as in Definition~\ref{def:cycle-index} and let
$n\in\ZZ$. There is a canonical isomorphism
\[
  \mathrm{CH}_{\dim_B=n}(X)
       \simeq\Hom_{\Mot(B)}(a_!\unit_X\Tt{n},\unit_B)
\]
compatible with proper pushforward and smooth pullback, the latter
raising $n$ by the relative dimension. In the filtration by dimension
of supports, the differential into the group of cycles of dimension
$n$ from the rationalized multiplicative groups of the residue fields
at points of dimension $n+1$ is the divisor map.
For $X$ smooth of pure relative dimension $x$ over $B$ the group
on the left is $\mathrm{CH}^{x-n}(X)$.
\end{theorem}

In particular, on a support of dimension at most $n$ the group in
the theorem is detected at the generic points of dimension $n$.
There are no relations from dimension $n+1$ on that support.
We shall use this observation before pushing cycles into a smooth
ambient scheme.

\begin{definition}[Operations on cycles]\label{def:cycle-product}
For smooth schemes over $B$ as in Definition~\ref{def:cycle-index},
use specialization to the normal cone followed by inverse vector
bundle pullback for regular closed immersions. Use the graph and
smooth projection for pullback along a morphism of smooth schemes.
Use exterior product followed by diagonal pullback for multiplication.

For two integral cycles over a field take the fundamental cycle of
their product, with generic lengths. Over $\baseS$ use the same
rule when both cycles dominate $\baseS$. Take zero for two vertical
cycles. For one cycle over $p$ and one dominant cycle, take the
product over $\FF_p$ of the vertical cycle with the divisor of $p$
on the dominant cycle and push it into the product over $\baseS$.
\end{definition}

To compute specialization, we need a class of a unit which restricts
to its multiplicative symbol at every generic point. We use the
pullback compatibility in
\cite[Sections~14.1.1--14.1.4, (14.1.4.1), Theorem~14.2.9,
Definition~14.2.13 and Corollary~14.2.14]{cisinski2019}.

\begin{theorem}[Cisinski and D\'eglise]\label{thm:adams-pieces}
On the excellent noetherian schemes of finite dimension used here,
the rational algebraic $K$-theory spectrum $\mathrm{KGL}_{\QQ}$
has a decomposition by Adams weights compatible with pullback.
For $j\in\ZZ$ its summand of weight $j$ is the Beilinson spectrum
twisted by $j$ and shifted by $2j$. On regular schemes this
identification gives the comparison in Theorem~\ref{thm:cd}\textup{(iv)}.
\end{theorem}

We can thus project to weight one on the multiplicative group
itself and then pull back to a possibly singular scheme.

\begin{definition}\label{def:cycles-bm}
For $v:V\to B$ as in Definition~\ref{def:cycle-index} and $i,j\in\ZZ$
the \emph{Borel--Moore groups} are
\[
 \mathrm{BM}_{i,j}(V/B)
   =\Hom_{\Mot(B)}(v_!\unit_V,\unit_B(-j)[-i])
   \simeq\Hom_{\Mot(V)}(\unit_V,v^!\unit_B(-j)[-i]).
\]
In bidegree $(2j,j)$ we denote the class of a cycle by brackets
using Theorem~\ref{thm:bm-chow}. An ordinary motivic class
$\unit_V\to\unit_V(l)[m]$ acts by tensoring in the second description,
lowering the two indices by $m,l$, respectively. For an invertible
function $\varphi$ on $V$ its \emph{symbol}
\[
       \{\varphi\}:\unit_V\longrightarrow\unit_V(1)[1]
\]
is the pullback by $\varphi:V\to\mathbb G_{m,B}$ of the Adams
weight-one projection of the coordinate unit in rational $K_1$.
\end{definition}

We use the oriented purity identifications of
\cite[Sections~1.3.2 and 1.3.6--1.3.10, Proposition~1.3.21 and
Corollary~1.3.22]{bondarko2016}. On a smooth scheme of pure relative
dimension $d$, smooth pullback from $B$ identifies the fundamental
class with the unit under $v^!\unit_B\simeq\unit_V\Tt{d}$.
In particular a cycle of codimension $l$ represents a map
$\unit_V\to\unit_V\Tt{l}$.

For $V$ over $\FF_p$, composition with $i_p$ and
$i_p^!\unit_\baseS\simeq\unit_{\FF_p}\Tt{-1}$ give
\[
   \mathrm{BM}_{i,j}(V/\baseS)
       \simeq\mathrm{BM}_{i+2,j+1}(V/\FF_p).
\]
This takes each cycle to the same cycle. Indeed the purity class
of the closed point gives $1$ over $\FF_p$. Smooth pullback gives
the assertion on a dense smooth open of each integral support over
the perfect field $\FF_p$. The top group on that support detects
the class there, and closed pushforward gives the assertion on $V$.
For the fiber of a smooth $\baseS$-scheme this orientation is the
smooth pullback of the one at $p$, since the normal line pulls back.

\begin{lemma}\label{lem:cycles-residue}
Let $s\in\ZZ$ and let $v:V\to B$ be as in
Definition~\ref{def:cycle-index}, with $V$ integral and its generic
point of dimension $s+1$ over $B$. Let $\varphi$ be a nonzero
regular function on $V$, $D$ its zero scheme and $U=V\setminus D$.
With the symbol of Definition~\ref{def:cycles-bm}, the localization
boundary
\[
 \partial:\mathrm{BM}_{2s+1,s}(U/B)\longrightarrow
                 \mathrm{BM}_{2s,s}(D/B)
\]
satisfies
$\partial(\{\varphi|_U\}\cdot[U])=[\operatorname{div}_V(\varphi)]$.
\end{lemma}

The multiplicities in this formula are the lengths of the Cartier
divisor, including at singular points of $V$.

\begin{proof}
At the generic point of $V$ the input is $\varphi$ in
$\kappa(V)^\times\otimes\QQ$. Indeed the Adams operation of index
$m>0$ takes a unit to its $m$th power, so weight-one projection
preserves its class over a field. Theorems~\ref{thm:cd}\textup{(iv)}
and~\ref{thm:adams-pieces} give this identification also for
restriction in positive characteristic.

Use $V,D$ as successive supports of dimensions at most $s+1,s$.
The boundary restricted to the dimension $s$ points of $D$ is
the differential of Theorem~\ref{thm:bm-chow} on this generic
symbol. Indeed enlarging the second support in the filtration
restricts the input and pushes the boundary forward, retaining
each of those coefficients. The differential takes the divisor
of $\varphi$, with the sign fixed by the residue of the affine line
parameter. These coefficients determine the class on $D$.
\end{proof}

\begin{lemma}\label{lem:cycles-specialization}
Let $B$ be as in Definition~\ref{def:cycle-index}, and let $Y$
be smooth and separated of finite type and pure relative dimension
$d$ over $B$. Let $Z\subset Y$ be an integral closed subscheme of
codimension $l$, and let $\beta:\unit_Y\to\unit_Y\Tt{l}$ be its
motivic class. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $i:T\to Y$ be a regular closed immersion of pure
codimension $c$ with $T$ smooth over $B$. Let $\pi:N\to T$ be
its normal bundle. Then $\pi^*:\mathrm{CH}^l(T)\to\mathrm{CH}^l(N)$
is an isomorphism, and the cycle of the normal cone of $Z\times_Y T$
in $Z$, pushed into $N$, represents $\pi^*i^*\beta$.
\item Suppose $B=\baseS$ and let $\iota_p:Y_p\to Y$ be the closed
fiber at a prime $p$. Then $\iota_p^*\beta$ is represented by the
divisor of $p$ on $Z$ pushed into $Y_p$ if $Z$ dominates $\baseS$,
and is zero if $Z$ is vertical.
\end{enumerate}
\end{lemma}

Thus specialization computes a pullback of ordinary motivic
classes even when the intersection on the support has excess
dimension.

\begin{proof}
We compute the boundary of the deformation parameter in two ways,
then apply the same calculation to a prime and compute the
self-intersection of the fiber.

\emph{The deformation space.}
Let $\mathcal I$ be the ideal of $T$ in $Y$. Form the relative
spectrum $P$ over $Y$ of
\[
       \mathcal O_Y[t,\mathcal I/t]\subset
                        \mathcal O_Y[t,t^{-1}].
\]
Its part with $t$ invertible is $Y\times_B\mathbb G_{m,B}$.
The quotient by $t$ is the associated graded algebra for $\mathcal I$,
so the zero fiber is $N$. In fact $P$ is smooth over
$\mathbb A^1_B$. Near $T$ lift relative smooth coordinates on $T$
and adjoin generators of $\mathcal I$ giving a conormal basis.
Their differentials form a basis by the conormal sequence, giving
an \'etale chart with $T$ cut out by the last $c$ coordinates.
The construction commutes with this flat change of charts, since
each ideal power pulls back. In the coordinate model it replaces
these $c$ coordinates by their quotients by $t$. Off $T$ the
parameter is invertible.

\emph{The class on the normal bundle.}
Write $\rho:P\to Y$ for the projection and $P^\times$ for the
open part. In the localization sequence of $N$ in $P$ take
\[
       \partial\bigl((\rho^*\beta)|_{P^\times}
                           \cdot\{t\}\cdot[P^\times]\bigr)
                  \in\mathrm{BM}_{2(d-l),d-l}(N/B).
\]
An extending class of even degree passes through the boundary,
by applying it to the whole localization triangle.
Lemma~\ref{lem:cycles-residue} on the components of $P$ gives
$\partial(\{t\}\cdot[P^\times])=[N]$. Thus the displayed class
is $\pi^*i^*\beta$ under smooth purity.

On the open part, the action of $\rho^*\beta$ on the fundamental
class gives the cycle of $Z\times_B\mathbb G_{m,B}$ by smooth
pullback. Take its closure in $P$. Its algebra over $Z$ is the
image in $\mathcal O_Z[t,t^{-1}]$, namely
$\mathcal O_Z[t,(\mathcal I\mathcal O_Z)/t]$. Its divisor of $t$
is therefore the normal cone in \textup{(i)}, with its scheme
multiplicities. The symbol acts through the closed pushforward
by the projection formula, and the boundary commutes with that
pushforward by localization. Lemma~\ref{lem:cycles-residue} on
the closure now gives the second computation of the displayed class.

The zero section splits $\pi^*$ on ordinary motivic classes.
For surjectivity, close any cycle of $N$ in the bundle of lines
$\mathbb P(N\oplus\mathcal O_T)$. Its class is a polynomial in
the tautological first Chern class with coefficients pulled back
from $T$, by Theorem~\ref{thm:orientation}. On $N$ the
tautological line is trivial, hence pulled back from $T$ as well.
Restriction to this open recovers the given cycle class by
Theorem~\ref{thm:bm-chow}. This proves the asserted isomorphism.

\emph{Restriction to a closed fiber.}
For dominant $Z$ use $Y$ in place of $P$ and $p$ in place of
$t$. The boundary of the symbol on the fundamental class gives
$[Y_p]$, since the smooth fiber is reduced. The extending class
$\beta$ therefore gives $\iota_p^*\beta$ on this fiber, using the
change of indices from $\baseS$ to $\FF_p$ above. On the closure
$Z$ the same boundary gives the divisor of $p$ by
Lemma~\ref{lem:cycles-residue}.

A cycle on a different fiber restricts to zero by disjointness.
If $Z$ lies in $Y_p$, write $\beta$ as a proper pushforward
along $\iota_p$. This uses the unit of $\iota_p^*\dashv\iota_{p*}$
and the counit of $\iota_{p!}\dashv\iota_p^!$. Applying
$\iota_p^*$ cancels the unit by $\iota_p^*\iota_{p*}\simeq\id$
and leaves multiplication, with the purity shift, by
\[
             \iota_p^!\unit_Y\longrightarrow \iota_p^*\unit_Y .
\]
This is the pullback along $Y_p\to\Spec\FF_p$ of
$i_p^!\unit_\baseS\to i_p^*\unit_\baseS$ by smooth base change
for the counit. The latter map belongs to
$\Hom_{\Mot(\FF_p)}(\unit_{\FF_p},\unit_{\FF_p}\Tt{1})
=\mathrm{CH}^1(\Spec\FF_p)=0$. This proves \textup{(ii)}.
\end{proof}

\begin{theorem}[Cycle classes]\label{thm:cycle-class}
Let $a:X\to B$ be as in Definition~\ref{def:cycle-index} and let
$n\in\ZZ$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Adjunction and $\markfun_X$ give cycle classes
\[
 \mathrm{CH}_{\dim_B=n}(X)
    \longrightarrow \Hom_{\coefs(X)}(\unit_X,Q_{a,n})
    \longrightarrow H^0\enHom_X(\unit_X,Q_{a,n})_0
\]
compatible with proper pushforward and smooth pullback with their
dimension shifts. A cycle supported on a closed subscheme has a
class with ordinary supports there lifting its class on $X$.
\item For $T\in\coefs(X)$, cup with such a class acts on both
cohomologies from coefficient $T$ to coefficient $Q_{a,n}\otimes T$
and commutes with the comparison.
\item Suppose $X$ is smooth of pure relative dimension $x$ over $B$
and put $r=x-n$. The operations of Definition~\ref{def:cycle-product}
descend to Chow groups. The class in \textup{(i)} gives
\[
        \mathrm{CH}^{r}(X)\longrightarrow H^{2r}_o(X,r)
\]
compatible with products, pullbacks between smooth schemes and
proper Gysin maps.
\end{enumerate}
\end{theorem}

The first arrow in \textup{(i)} retains a morphism of coefficients.
The second takes its underlying cohomology class. The distinction
will matter when we restrict correspondences to the generic fiber.

\begin{proof}
We first construct the morphism and its lift with supports. We
then check cup action with the whole enriched Hom as parameter.
Finally we identify the Chow operations before applying the
realizations.

\emph{Classes with supports.}
By Theorem~\ref{thm:bm-chow} and adjunction, a cycle class gives
a map $\unit_X\to Q_{a,n}$ in $\Mot(X)$. Apply $\markfun_X$.
For $E=\enHom_X(\unit_X,Q_{a,n})$, Proposition~\ref{prop:underlying}
identifies the second arrow with
\[
 H^0\RHom_{\kk[u]}(\kk,E_0)\longrightarrow H^0(E_0)
\]
induced by $\kk[u]\to\kk$. Indeed the resolution by multiplication
by $u$ computes the derived invariants as $\fib(u:E_0\to E_0)$.
The map to the underlying complex respects composition and tensor
products by the coproduct $1\mapsto1\otimes1$ on the free parameters.

For a proper $\pi:V\to X$, the operation on a class
$\gamma:\unit_V\to Q_{a\pi,n}\simeq\pi^!Q_{a,n}$ is
\[
  \unit_X\longrightarrow \pi_*\unit_V
     \xrightarrow{\pi_*\gamma}\pi_!\pi^!Q_{a,n}
     \longrightarrow Q_{a,n}.
\]
This is the adjoint form of proper pushforward, which precomposes
the Borel--Moore map with the proper pullback unit inside $a_!$.
For smooth $\pi$ of pure relative dimension $e$, pullback uses
$\pi^*Q_{a,n}\simeq Q_{a\pi,n+e}$ by smooth purity. These operations
pass through $\markfun_V$ and $\markfun_X$ with their units and
counits by Proposition~\ref{prop:motivic} and
Theorem~\ref{thm:coefficients},
and hence also through the second arrow. For a cycle carried by
a closed immersion $i:Z\to X$, take its class on $Z$ first. The
proper formula before the last counit gives a map
$\unit_X\to i_*i^!Q_{a,n}$. Its underlying class lifts the given
one in ordinary cohomology with supports by
Theorem~\ref{thm:supports}.

\emph{Cup action on all coefficients.}
For $T\in\coefs(X)$ use tensor insertion
\[
 E\longrightarrow\enHom_X(T,Q_{a,n}\otimes T).
\]
Applying the enriched functors $\Ord_X$ and $\Comp_X$ of
Proposition~\ref{prop:extension-support} gives the two actions.
For a morphism $c:\unit_X\to Q_{a,n}$ the induced map is application
of the functor to $c\otimes\id_T$. On cohomology it depends only
on the image of $c$ in $H^0(E_0)$, since in each label the action
pairs the underlying complexes over $\kk$.

To see the compatibility for arbitrary arrows of coefficients,
write $f:X\to\baseS$ for the structure map. The comparison is
\[
 \enHom_{\Ord}(\Phi(f_!T),\Comp)
  \xrightarrow{\alpha\circ-}\enHom_{\Ord}(\Phi(f_!T),\Ord)
  \simeq\opbase(f_!T)\longrightarrow\opbase(f_*T).
\]
By enriched associativity, precomposition in the source of the
module Hom commutes with postcomposition by $\alpha$. Moreover
$\Phi$ takes a cofiber sequence to a fiber sequence in
reverse order, and mapping into $\Comp\to\Ord$ reverses it again
to a cofiber sequence of arrows. This works for cones of arbitrary
coefficient maps and preserves retracts.

More explicitly, transpose the parameter to
$\enHom_\baseS(\unit_\baseS,f_*Q_{a,n})$. Its insertion on $f_!T$
uses the projection formula and the counit
\[
 f_*Q_{a,n}\otimes f_!T
   \simeq f_!(f^*f_*Q_{a,n}\otimes T)
   \longrightarrow f_!(Q_{a,n}\otimes T).
\]
This is $f_!$ applied to the original insertion, since pulling
back the transposed parameter and applying the counit recovers
that parameter on $X$. The formula for $f_*$ uses the lax product
adjoint to the tensor of counits. Enriched naturality of
$f_!\to f_*$ on insertion intertwines these formulas. Together
with postcomposition this proves commutation with comparison
for the full parameter $E$ and hence for each class in \textup{(i)}.

For a morphism $\pi:V\to X$ and a coefficient $U\in\coefs(V)$,
the same projection formula identifies insertion of the pulled
back class after $\pi_!$ with insertion on $\pi_!U$. Indeed
\[
        \pi_!(\pi^*Q_{a,n}\otimes U)\simeq Q_{a,n}\otimes\pi_!U
\]
is enriched natural in $Q_{a,n}$ and gives the unit constraint
on replacing $Q_{a,n}$ by $\unit_X$. For proper $\pi$, naturality
of $T\to\pi_!\pi^*T$ now gives compatibility with proper pullback
on compact cohomology.

\emph{Pullback and proper Gysin maps.}
For smooth $X$ of pure relative dimension $x$,
$Q_{a,n}\simeq\unit_X\Tt{r}$. The underlying group in
\textup{(i)} becomes $H^{2r}_o(X,r)$ by
Theorem~\ref{thm:coefficients} and
Definition~\ref{def:scheme}. For a regular immersion of smooth
schemes, Lemma~\ref{lem:cycles-specialization}\textup{(i)}
identifies the rule of Definition~\ref{def:cycle-product} with
motivic pullback. In particular it descends to Chow groups.
The graph of any map of smooth separated $B$-schemes is a section
of a smooth projection, hence a regular immersion. Factoring by
this graph and the other projection proves the general pullback
formula. For proper $\pi:V\to X$ with $V$ smooth of pure relative
dimension $d$ over $B$, composition of the two smooth orientations
gives $\pi^!\unit_X\simeq\unit_V\Tt{d-x}$. The proper formula above
is therefore integration from twist and shift $\Tt{d-n}$ to
$\Tt{x-n}$. The same arguments apply componentwise when the
dimensions vary.

\emph{Exterior products.}
Let $Y$ be another smooth separated scheme of finite type over
$B$, with structure map $b$, and let $m:X\times_B Y\to B$ be
the product map. Under smooth purity the exterior product of
ordinary motivic classes is the tensor of their Borel--Moore
maps under
\[
      a_!\unit_X\otimes b_!\unit_Y
             \simeq m_!\unit_{X\times_B Y}.
\]
Indeed, pull back the two maps from the units and tensor them.
In taking the adjoint for $m$, the purity shifts add and the
exceptional counit factors into the counits for a projection and
its target. Base change and projection thus give the tensor of
the two original Borel--Moore maps. For closed supports the two
proper pullback units in this calculation give the unit for their
product, by base change and composition. Thus the class is pushed
from the product of the supports.

First take integral supports over a field, or two dominant integral
supports over $\baseS$. In the latter case both supports are flat
over $\ZZ$ by torsion freeness. Their product is flat as well, so
all its generic points lie over $\QQ$. Over the relevant perfect
field the two supports have dense smooth opens, and every generic
point of their product lies over these opens by flatness of the
projections over a field. In the dominant case we may shrink to
opens smooth over $\baseS$ at these points. The product has the
sum of the dimensions there and the tensor gives the unit at each
generic point by smooth purity. The top group on the support
therefore gives the fundamental cycle, with generic lengths one.

Now suppose $B=\baseS$ and the first cycle is over $p$. Pull its
closed pushforward to the product by smooth base change. The
projection formula for the fiber inclusion expresses the answer
as the pushforward of the exterior product over $\FF_p$ with the
restriction of the second class to $Y_p$. By
Lemma~\ref{lem:cycles-specialization}\textup{(ii)} this restriction
is the divisor of $p$ on a dominant cycle and zero on a vertical
cycle. Symmetry covers the other order of the factors.

Thus the exterior rule descends, and restriction along the diagonal
is motivic multiplication. Theorem~\ref{thm:integration} carries
these products, pullbacks and proper integrations to the stated
operations on ordinary classes.
\end{proof}

\begin{theorem}[Chow correspondences]\label{thm:cycle-action}
Let $a:X\to B$ and $b:Y\to B$ be as in
Definition~\ref{def:cycle-index}, with $b$ proper. Let $y,r\in\ZZ$
and fix $b^!\unit_B\simeq\unit_Y\Tt{y}$. Then there are maps
\[
 \begin{aligned}
   \mathrm{CH}_{\dim_B=y-r}(X\times_B Y)
      &\simeq\Hom_{\Mot(B)}(a_!\unit_X,b_*\unit_Y\Tt{r})\\
      &\longrightarrow\Hom_{\coefs(B)}(a_!\unit_X,b_*\unit_Y\Tt{r}).
 \end{aligned}
\]
Suppose now that $X,Y$ are smooth proper over $B$ of pure relative
dimensions $x,y$ and use smooth purity. The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The correspondence group on the left is
$\mathrm{CH}^{x+r}(X\times_B Y)$. For a third such scheme $Z$
and projections $p_{ij}$ from $X\times_B Y\times_B Z$, composition
of $A$ from $X$ to $Y$ and $D$ from $Y$ to $Z$ is
\[
    D\circ A=p_{13*}(p_{12}^*A\cdot p_{23}^*D).
\]
The diagonal gives the identity.
\item For any $T\in\coefs(B)$ a correspondence $A$ as in
\textup{(i)} acts from $X$ with coefficient $a^*T$ to $Y$ with
coefficient $b^*T\Tt{r}$ on both supports, by pullback, cup with
its class and integration. It commutes with comparison and acts
on its image. For the unit coefficient the transpose, of degree
$x+r-y$, acts by the adjoint for the ordinary and compact pairings
with their orientation shifts.
\item For $Y=X$ and $r=0$ the categorical trace in $\Mot(B)$ is
\[
              a_*\Delta_X^* A\in\mathrm{CH}^0(B)=\QQ .
\]
Its image in $\coefs(B)$ is this scalar times the identity of the unit.
Over $\FF_q$ the scalar is the supertrace on a single copy of the
geometric cohomology underlying the suspension. Over $\baseS$ it is
that supertrace after restriction to any closed prime.
\end{enumerate}
\end{theorem}

The choice of orientation on $Y$ suffices to turn a cycle into
a morphism. Smooth proper duality on both factors then describes
composition, adjunction and trace by the same evaluation map.

\begin{proof}
We identify the motivic map by adjunction and compute its
contractions by the diagonal. We then pass to coefficients and
evaluate the trace over a point.

\emph{The map of a cycle.}
Let $\pi_X,\pi_Y$ be the projections of $X\times_B Y$ and put
$m=a\pi_X=b\pi_Y$. By exceptional base change and the adjunctions
of Proposition~\ref{prop:motivic},
\[
 \begin{aligned}
 \Hom_{\Mot(B)}(a_!\unit_X,b_*\unit_Y\Tt{r})
  &\simeq \Hom_{\Mot(Y)}(\pi_{Y!}\unit_{X\times_B Y},\unit_Y\Tt{r})\\
  &\simeq \Hom_{\Mot(Y)}(\pi_{Y!}\unit_{X\times_B Y},b^!\unit_B\Tt{r-y})\\
  &\simeq \Hom_{\Mot(B)}(m_!\unit_{X\times_B Y},\unit_B\Tt{r-y}).
 \end{aligned}
\]
The middle equivalence uses the given orientation. The last group
is the required Chow group by Theorem~\ref{thm:bm-chow}. Applying
$\markfun_B$ gives the second arrow by Theorem~\ref{thm:coefficients}.

\emph{Evaluation and composition.}
Assume now that $X,Y$ are smooth proper as in the statement. Put
$M_X=a_*\unit_X=a_!\unit_X$ and similarly for $Y$. For
$P,R\in\Mot(B)$ we have
\[
 \begin{aligned}
 \Hom_{\Mot(B)}(M_X\otimes P,R)
   &\simeq\Hom_{\Mot(X)}(a^*P,a^*R\Tt{x})\\
   &\simeq\Hom_{\Mot(B)}(P,M_X\Tt{x}\otimes R).
 \end{aligned}
\]
The first line uses projection and exceptional adjunction with
smooth purity, and the second uses ordinary adjunction and proper
projection. This exhibits $M_X\Tt{x}$ as the tensor dual of $M_X$.
Under the product identification the evaluation is
\[
    (M_X\otimes M_X)\Tt{x}
       \xrightarrow{\Delta_X^*} M_X\Tt{x}
       \xrightarrow{\int_a}\unit_B .
\]
Indeed the counit $a^*a_*\unit_X\to\unit_X$ is restriction to
the diagonal under proper base change. The base change map is
adjoint to the pullback of this counit, and restricting along the
diagonal cancels the intervening projection. The final arrow is
the exceptional counit.

The dimension index $y-r$ gives codimension $x+r$. Applying
smooth purity for $\pi_Y$ in the first calculation identifies
the class of $A$ with the adjoint
\[
           \unit_B\longrightarrow (M_X\otimes M_Y)\Tt{x+r}.
\]
Its contraction with $M_X$ pulls back along $\pi_X$, multiplies
by the class of $A$ and integrates along $\pi_Y$. Indeed the
diagonal in evaluation identifies the two $X$ variables, and
the integration removes the shift $\Tt{x}$. This computes the
map on every test $P\to M_X$.

For composition, tensor the two adjoints on
$X\times_B Y\times_B Y\times_B Z$. Evaluation of the two middle
factors first restricts along the diagonal of $Y$, giving the
product of the pullbacks by $p_{12}$ and $p_{23}$. It then
integrates along $p_{13}$. These are the Chow operations by the
motivic calculation in Theorem~\ref{thm:cycle-class}. For the
diagonal class the projection formula moves multiplication
inside $(\Delta_X)_*$, and both projections composed with
$\Delta_X$ are the identity. The contraction is therefore the
identity on $M_X$.

\emph{Action with a common coefficient.}
By Theorem~\ref{thm:coefficients} we may apply $\markfun_B$
to these identities. In the coefficient category use the same
notation for the resulting objects. Proper projection gives
\[
   a_!a^*T\simeq M_X\otimes T,\qquad
   b_!b^*T\Tt{r}\simeq (M_Y\otimes T)\Tt{r}.
\]
Tensoring the contraction by $\id_T$ gives the asserted action.
For pullback this follows by adjunction, since the adjoint of
the proper pullback unit acts by the identity on the extra factor.
For cup this is tensor insertion as in
Theorem~\ref{thm:cycle-class}\textup{(ii)}. For integration put
$U=b^*T$. The map
\[
    \pi_{Y!}(\pi_Y^*U\Tt{x})
       \simeq\pi_{Y!}\pi_Y^!U\longrightarrow U
\]
is integration on the unit tensored with $U$ by projection.
Indeed the map $\pi_Y^!\unit_Y\otimes\pi_Y^*U\to\pi_Y^!U$
is adjoint to this tensor of the counit with $\id_U$ under the
projection formula. It gives smooth purity on motivic coefficients
and hence on all $U$ by scalar translation, exactness and retracts.

Let $\iota:B\to\baseS$ be the structure map. All the maps along
which we take direct images here, including $\iota$, are proper.
Applying
$\cpbase\iota_*$ and $\opbase\iota_*$ to the same morphism gives
the two actions by Proposition~\ref{prop:extension-support}.
Naturality of the comparison gives their commutation and the
induced action on the image. Thus the two input coefficients
on the factors come from a single $T$ on $B$. The cup operation
alone allowed an arbitrary coefficient on the scheme carrying
the class.

For $B=\Spec\FF_q$, Theorem~\ref{thm:vertical} identifies
$\cpbase\iota_*\to\opbase\iota_*$ with the identity on
$\Omega_B=\enHom_B(\unit_B,-)$. For a separated scheme
$v:V\to B$ of finite type the comparison on every coefficient
is consequently $\Omega_B(v_!\to v_*)$. For $C_1,C_2\in\coefs(V)$
the insertion formula of Theorem~\ref{thm:cycle-class} then uses
$v_*C_1\otimes v_!C_2\to v_!(C_1\otimes C_2)$.

\emph{Adjunction of the transpose.}
The dual of the motivic map is
\[
              M_Y\Tt{y-r}\longrightarrow M_X\Tt{x}.
\]
By the same evaluation formula its kernel is obtained from $A$
by exchanging the two factors. Removing the source shift gives
degree $x+r-y$. In either order the pairing integrates over
$X\times_B Y$ the product of the two pulled back inputs with the
class of $A$, by projection and composition of counits. The
orientation shifts are even. For the absolute pairing
both duals acquire the additional shift $\Tt{e_B}$, with
$e_B=0$ for $\baseS$ and $e_B=-1$ for $\Spec\FF_q$, since
$\iota^!\unit_\baseS\simeq\unit_B\Tt{e_B}$. The final trace is
the same on both sides by Theorems~\ref{thm:integration}
and~\ref{thm:trace}. Over $\FF_q$, Theorem~\ref{thm:vertical}
identifies the two supports with the suspensions of the geometric
ones and this last functional with $\log q$ times projection to
label $1$ on $\peralg_q\otimes\dualline$. This proves the
transpose identity for the ordinary and compact pairings.

\emph{The categorical trace.}
For $Y=X$ and $r=0$ the trace contracts the adjoint of $A$ with
the evaluation above, giving $a_*\Delta_X^*A$. The fundamental
class of $B$ represents the identity of $\unit_B$. Since
$\markfun_B$ preserves duals and symmetry it carries the trace
to that scalar times the identity.

For $B=\Spec\FF_q$, Theorem~\ref{thm:weil} identifies the marked
proper image with the geometric cohomology complex with Frobenius.
Forgetting Frobenius is symmetric monoidal. Splitting the finite
complex into its cohomology and contractible pairs computes the
trace as the alternating trace on cohomology, with each generalized
eigenspace counted once before suspension. For $B=\baseS$ first
apply the symmetric monoidal pullback $i_p^*$ to the motivic
endomorphism. It preserves the trace scalar, and proper base
change identifies the object with that of the fiber. The same
calculation now applies at every $p$.
\end{proof}

\begin{proposition}[Generic restriction]\label{prop:generic-cycles}
Let $X,Y$ be smooth projective over $\baseS$ of pure relative
dimensions $x,y$, and let $r\in\ZZ$. If two elements of
$\mathrm{CH}^{x+r}(X\times_\baseS Y)$ agree on the generic fiber
in rational Chow, they induce the same morphism in $\coefs(\baseS)$
in Theorem~\ref{thm:cycle-action}. In particular vertical
correspondences induce zero morphisms there.
\end{proposition}

Here the equality holds before applying either support functor.
It concerns the morphisms defined by the cycles and leaves their
arithmetic Chow classes undetermined.

\begin{proof}
We pass to the adjoint of the difference, show that its target
has zero local contributions, and use the generic projection on
the entire enriched Hom.

\emph{The generic class.}
Write $m:X\times_\baseS Y\to\baseS$ and
$M=m_*\unit_{X\times_\baseS Y}\Tt{x+r}$. As in
Theorem~\ref{thm:cycle-action}, the adjoint of the difference
is a map $\gamma:\unit_\baseS\to M$. It has $\gen\gamma=0$.
Indeed a rational equivalence on the generic fiber is a finite
rational sum of divisors of functions on integral subschemes.
Take their closures with the same rational functions. The
horizontal coefficients of each divisor are unchanged since
the corresponding local rings are unchanged by passage to
$\QQ$. Subtracting these divisors leaves a cycle on finitely
many closed fibers. Its motivic class restricts to zero on their
open complement by Theorem~\ref{thm:bm-chow}. Proper base change
over this open and generic pullback as in
Proposition~\ref{prop:motivic} give $\gen\gamma=0$.

\emph{Vanishing of the local contributions.}
The product is smooth projective over $\baseS$ and in particular
regular. Its motive $M$ is dualizable by the smooth proper
calculation above and invertibility of the twist. For every $p$
one has
\[
   i_p^! M\simeq i_p^*M\otimes i_p^!\unit_\baseS .
\]
Indeed, in maps from a point motive, move the dual of $M$ across
the adjunction $i_{p*}\dashv i_p^!$ by the projection formula
of Theorem~\ref{thm:cd}. Under this identification the counit
$i_{p*}i_p^!M\to M$ is the tensor of $M$ with the counit on the
unit. Pulling back by $i_p^*$ gives the tensor of $i_p^*M$ with
$i_p^!\unit_\baseS\to i_p^*\unit_\baseS$, which is zero since
$K_0(\FF_p)_{\QQ}^{(1)}=0$ by rank and
Theorem~\ref{thm:cd}\textup{(iv)}. Suspending this arrow as in
Proposition~\ref{prop:local} gives zero image on cohomology from
$\costalk_p(M)$ to $\stalk_p(M)$.
The regular projective case of Theorem~\ref{thm:local} gives
$\locfun_p(M)=0$ for every $p$.

\emph{Vanishing of the morphism.}
By Theorems~\ref{thm:coefficients} and~\ref{thm:realizations}
we now have the equivalence
\[
 \enHom_\baseS(\unit_\baseS,\markfun_\baseS M)
   \simeq\Ord(M)\xrightarrow{\sim}
              (\hord\oplus\stripodd_g\oplus\mathsf W)(\gen M).
\]
It remains an equivalence on derived $u$-invariants at zero
by Proposition~\ref{prop:underlying}. The marked map is represented
by the ordinary unit followed by $\Ord(\gamma)$. Its composite
with this projection is zero by naturality and $\gen\gamma=0$.
Hence $\markfun_\baseS\gamma=0$ in the homotopy category.
Undoing the adjunction gives the equality claimed.
\end{proof}

We collect the consequences for the original comparison. The
trace of a smooth proper correspondence and the finite operations
used in proving purity play different roles here.

\begin{theorem}[Absolute cohomology]\label{thm:absolute}
Fix the choices in Set-up~\ref{setup:places} and the strip data of
Definition~\ref{def:strip}. With the arithmetic estimates of
Theorems~\ref{thm:comparison-input} and~\ref{thm:tensor-bounds},
the pair of Definition~\ref{def:realizations} has all the following
properties simultaneously.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On arithmetic schemes the two exact realizations of
Definition~\ref{def:scheme} have finite values and a natural
comparison. On motivic coefficients they have the support and
descent properties of Theorem~\ref{thm:supports}, the products
and integrations of Theorem~\ref{thm:integration}, the duality of
Theorem~\ref{thm:trace} under its orientation hypothesis, and the
Chern classes and projective bundle formula of
Proposition~\ref{prop:chern}.
\item The comparison extends to the enriched coefficient categories
of Theorem~\ref{thm:coefficients} with their six operations.
For arithmetic schemes $f:X\to\baseS$, $g:Y\to\baseS$,
$A\in\coefs(X)$ and $D\in\coefs(Y)$, let $p_1,p_2$ be the
projections from $X\times_\baseS Y$ and put $a=fp_1=gp_2$.
In $\coefs(\baseS)$ there is a natural equivalence
\[
           f_!A\otimes g_!D\simeq a_!(p_1^*A\otimes p_2^*D).
\]
Cycle classes and correspondences act as in
Theorems~\ref{thm:cycle-class} and~\ref{thm:cycle-action}.
\item Over a finite field $\FF_q$ both supports on motives give
the periodic suspensions of their geometric $\ell$-adic realizations.
The operator $\exp((\log q)\Theta)$ gives the full geometric Frobenius.
\item In degree $i$ the compact realization of a motive over $\baseS$
of Chow weights $\le b$ has weights $\le i+b$, and the ordinary
realization of one of Chow weights $\ge b$ has weights $\ge i+b$,
for every integer $b$. On the unit of every arithmetic scheme the
compact weights are $\le i$. For regular $X$ the ordinary weights
are $\ge i$ and $\Img^i(X)$ is pure of weight $i$.
\item For every number field $F$ and $X=\Spec\integers_F$ one has
\[
    \regdet(\Comp_X,s)=\zeta_F(s),\qquad
    \dim H^1(\Comp_X)_z=\dim\Img^1(X)_z
       =\ord_z\zeta_F+\dim H^2(\Comp_X)_z\quad(z\in\strip).
\]
In particular purity of these degree-one images forces every zero
of every $\zeta_F$ in $\strip$ to have real part $1/2$.
\end{enumerate}
\end{theorem}

Every zero in the open strip contributes to the degree-one image.
To recover its order we subtract the dimension in degree two.

\begin{proof}
We keep the comparison fixed through the passage to coefficients
and the restriction to finite fields. We then apply the weight
bounds and read the divisor from the two compact degrees.

\emph{Realizations and operations.}
Take $\Comp=\Ord^\#$ and $\alpha=v(t_{\rm loc}\oplus t_Z)v^\#$
as in Definition~\ref{def:realizations}. We use the entire
$\stripeven$ of Definition~\ref{def:strip} and its reflection,
with the multiplicities $2\polcorr_\chi(z)$ of
Proposition~\ref{prop:lengths}. Theorems~\ref{thm:realizations}
and~\ref{thm:comparison} give exactness, finiteness and linearity
of the comparison for the transpose action. For the functors of
Definition~\ref{def:scheme}, Theorem~\ref{thm:supports} gives
localization and descent. Theorems~\ref{thm:integration}
and~\ref{thm:trace} give the products, integration and oriented
pairing. Proposition~\ref{prop:chern} gives the bundle formulas,
completing \textup{(i)}.

\emph{Coefficients and finite fields.}
Theorem~\ref{thm:coefficients} gives the six operations and
Proposition~\ref{prop:extension-support} extends this same
$\alpha$ by postcomposition followed by change of supports.
For the relative compact product of
Proposition~\ref{prop:representation} we can now use arbitrary
coefficients. Projection and exceptional base change give
\[
 \begin{aligned}
 f_!A\otimes g_!D
   &\simeq f_!(A\otimes f^*g_!D)
    \simeq f_!(A\otimes p_{1!}p_2^*D)\\
   &\simeq a_!(p_1^*A\otimes p_2^*D).
 \end{aligned}
\]
This equivalence in $\coefs(\baseS)$ precedes evaluation by $\cpbase$.
Theorems~\ref{thm:cycle-class} and~\ref{thm:cycle-action} supply
the actions in \textup{(ii)}. Over $\FF_q$,
Theorems~\ref{thm:weil} and~\ref{thm:vertical} identify both
supports and the arrow between them with the geometric suspensions.
On the generalized $q^z$-eigenspace of geometric Frobenius $\frobg_q$,
Definition~\ref{def:suspension} gives
$(\log q)u=\log(q^{-z}\frobg_q)$. Exponentiation recovers
$\frobg_q$ including its unipotent part, proving \textup{(iii)}.

\emph{Purity from finite correspondences.}
The trace in Theorem~\ref{thm:cycle-action} contracts a kernel
on a smooth proper scheme. For purity we use the projectors
$\Pi_{h,p,m}$ of Definition~\ref{def:returns}, formed by pointwise
multiplication and its adjoint on finite sets. Their traces count
fixed points on the reduced geometric fibers, including at
ramified primes, by Lemma~\ref{lem:returns}. The arithmetic
cover itself need not be smooth. With the estimates
of Theorems~\ref{thm:comparison-input} and~\ref{thm:tensor-bounds},
Theorem~\ref{thm:purity} gives Theorem~\ref{thm:bounds} at
$\delta=0$ for this pair. Its motivic and scheme bounds give
the inequalities in \textup{(iv)}. On a regular scheme the
comparison preserves labels, so the upper and lower bounds
coincide on its image.

\emph{The determinant and the image.}
For $X=\Spec\integers_F$, finiteness of $f_F$ gives the same
motive $\numobj_F$ for both direct images. On $\embfun_F$,
Theorem~\ref{thm:determinant} with no places deleted gives
\[
      \regdet(\Comp_X,s)=\Lart(\embfun_F^\vee,s)=\zeta_F(s).
\]
In the strip the compact terms of Theorem~\ref{thm:tables} are
$\stripodd(\embfun_F)$ in degree one and $\stripeven(\embfun_F)$
in degree two. Comparison identifies the whole first term with
the image. By Theorem~\ref{thm:strip}\textup{(ii)} the dimension
of the first term minus that of the second at $z$ is
$\ord_z\Lart(\embfun_F^\vee,s)=\ord_z\zeta_F$.
This gives the equality in \textup{(v)}. At a zero the order is
positive, so $\Img^1(X)_z\ne0$ regardless of the dimension in
degree two. Purity of these images alone gives
$2\operatorname{Re}z=1$ there.
\end{proof}

\clearpage
\appendix
\section{Details of the use of generative AI}\label{app:ai}

Pharos is an automated mathematical reasoning system built on
Rethlas~\cite{Ju+26}. Haoshuo Fu made many edits of this system before running on this problem. We describe the run in
Section~\ref{app:ai-run}, reproduce the problem in
Section~\ref{app:ai-problem} and record the guidance in
Section~\ref{app:ai-guidance}.

\subsection{How the system was run}\label{app:ai-run}

The run used \texttt{gpt-6.3-astra}. The main agent ran in
\texttt{persistent} mode. Of seven research workers, three used
reasoning effort \texttt{xhigh} and four used \texttt{max}.
The proof verifier used \texttt{max}. The run began on
12 December 2026 at 11:03 UTC. The automated verifier accepted
the simultaneous cohomology theorem at 02:03 UTC on 13 December,
about fifteen hours later. A separate review covered the Chow
action and trace. The system also checked the individual sections
and the assembled mathematical argument against the statements
and supporting proofs. These checks are automated reviews of
mathematical text. No formal verification or human verification
of the cohomology theorem is claimed.

\subsection{The problem as posed}\label{app:ai-problem}

\begin{quote}\itshape
Construct an absolute cohomology theory for arithmetic schemes. Besides usual axioms for cohomology theory, it should recover extended Riemann hypothsis for number fields. It should have a weight theory to state purity.
\end{quote}

\subsection{Guidance given during the run}\label{app:ai-guidance}

The following instructions were given on 12 December 2026,
Pacific time.

\begin{itemize}
\item At launch the operator supplied a discussion of spectral
realizations, the relation to geometric Frobenius on closed fibers,
regularity in the presence of ramification and the use of adelic
test functions. It served as background. The operator left the
choice of method open.
\item The operator directed the main agent to recover the project
records and continue in persistent mode. Work proceeded from
the recorded approaches and verified results.
\item The operator supplied the OpenAI paper \cite{openai2026b}
and its accompanying
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/384.md}{Lean documentation}.
The operator asked for a check of their scope and a reassessment
of the project, retaining its original objective and distinguishing
purity deduced from the extended Riemann hypothesis from an
independent cohomological explanation. The system checked the
statements and compared the published solution and challenge
exports for the Dedekind and Hecke--Artin families using the
default kernel of Lean 4.36.0. The local comparisons used the
exports with the Lake sandbox disabled. They involved no local
build from source and concern only the external results.
Section~\ref{sec:23-purity} separates the deduction from the
extended Riemann hypothesis from the proof using the earlier
arithmetic estimates of the same work.
\item The operator renewed the recovery instruction and, after
a memory failure, asked for the interrupted section writers to
be restarted in batches with memory checks. The system resumed
with two writers and staggered the remaining restarts.
\end{itemize}

\end{document}